\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[margin=1.08in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,lmodern,microtype}
\usepackage{needspace,booktabs,enumitem,xcolor,tikz}
\usepackage[colorlinks=true,linkcolor=tealref,citecolor=tealref,urlcolor=tealref,
 pdfauthor={Da Wu},pdftitle={Entropy of Nested Loops on Quantum Disks and Random Planar Maps}]{hyperref}
\definecolor{tealref}{HTML}{00665F}
\definecolor{umber}{HTML}{A04021}
\definecolor{slate}{HTML}{435468}
\definecolor{ink}{HTML}{193D58}
\definecolor{mist}{HTML}{F0F3F7}
\definecolor{mint}{HTML}{E1F2EC}
\definecolor{sand}{HTML}{FCECE1}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{principal}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dmu}{\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\Law}{\mathcal L}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sg}{\mathcal S}
\newcommand{\dg}{\delta_\gamma}
\newcommand{\DD}{\mathbb D}
\newcommand{\MI}{\mathsf I}
\newcommand{\cle}{\mathrm{CLE}}
\newcommand{\FF}{\mathcal F}
\newcommand{\LL}{\mathcal L}
\newcommand{\N}{\mathbb N}

\title{\bfseries Entropy of Nested Loops on Quantum Disks and~Random Planar Maps}
\author{Da Wu}
\date{22 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Sample a loop-decorated quadrangulation of perimeter $2p$, then choose a uniform vertex. Its first $k$ enclosing loops give an address, stopping early when necessary. Does a longer boundary make this address more informative? We study the dilute rigid $O(\mathfrak n)$ model with $\mathfrak n=2\cos(\pi(4/\kappa-1))$. For each fixed $24/7<\kappa<4$ and all sufficiently large $p$, the answer changes exactly once as $k$ increases. The mean Shannon entropy decreases from $p$ to $p+1$ at shallow depths and increases at greater depths, with at most one tie. The reversal occurs at $q_\kappa\log p+O(1)$, strictly before the Gaussian transition at $\lambda\log p$, where $\lambda=1/(\pi\tan(4\pi/\kappa))$. The analytic proof compares exponential averages of one function determined by the first generation of loops. We also show that $q_\kappa/\lambda\to1/2$ as $\kappa\uparrow4$.

For $8/3<\kappa<4$, at each fixed depth the entropy converges as $p\to\infty$ in law and moments to the entropy of nested conformal loop ensemble cells on a Liouville quantum disk. The disk mean, after subtracting $2\pi k\tan(4\pi/\kappa)$, increases strictly to $\kappa/(4-\kappa)$. Area bias cancels this correction. Averaging the limiting centered entropy over the loops recovers a conformally invariant derivative of quantum area. The area, the recovered observable and the limit of one exploration have a joint density. The error of a single exploration has a smooth density conditional on the surface.
\end{abstract}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
 \fill[sand] (0,0) rectangle (4.36,.87);
 \fill[mint] (4.36,0) rectangle (13.25,.87);
 \draw[ink,->] (0,0)--(13.79,0) node[below left] {$k$};
 \draw[umber,very thick] (0,.87)--(4.36,.87);
 \draw[tealref,very thick] (4.36,.87)--(13.25,.87);
 \draw[slate,densely dashed,thick] (10.18,-.16)--(10.18,1.99);
 \draw[ink,thick] (4.36,-.16)--(4.36,1.99);
 \node[umber] at (2.15,.42) {$\Delta h(p,k)<0$};
 \node[tealref] at (7.24,.42) {$\Delta h(p,k)>0$};
 \node[tealref] at (11.70,.42) {still positive};
 \node[align=center,ink] at (4.36,2.41) {\textbf{One reversal}\\$q_\kappa\log p+O(1)$};
 \node[align=center,slate] at (10.18,2.41) {\textbf{Gaussian transition}\\$\lambda\log p$};
 \draw[<->,slate] (4.53,1.40)--node[above] {gap of order $\log p$}(10.01,1.40);
 \node[below,anchor=north west] at (-.12,-.08) {shallow addresses};
 \node[anchor=north east] at (13.24,-.08) {deep addresses};
\end{tikzpicture}
\caption{Two depth scales at fixed $24/7<\kappa<4$. The horizontal axis is the number of loops recorded. The sign compares the mean entropies at perimeters $2p+2$ and $2p$ at the \emph{same} depth. A tie, if present, occurs at the solid line. The dashed line marks the center of the later transition in the size of the gain. The spacing is schematic.}
\label{fig:change}
\end{figure}
\clearpage
\begingroup
\small
\setcounter{tocdepth}{2}
\makeatletter
\renewcommand*\l@subsection{\@dottedtocline{2}{1.5em}{3em}}
\makeatother
\setlength{\parskip}{0pt}
\let\tocaddspace\addvspace\renewcommand{\addvspace}[1]{\tocaddspace{.46em}}
\renewcommand{\contentsname}{Contents\enspace\textnormal{\large I\quad Main Results and the Quantum Disk}}
\tableofcontents
\endgroup
\clearpage

\addtocontents{toc}{\protect\noindent Start with Theorem~\protect\ref{thm:principal} on page~\protect\pageref{thm:principal} for the reversal. For the construction of the disk and its loops, start on page~\protect\pageref{sec:intro-disk}. Theorem~\protect\ref{thm:recon} relates the geometry to the entropy.\protect\par\protect\medskip}

\section{Introduction}\label{sec:introduction}

Start with a map drawn in a disk. Pick a vertex uniformly and tell us the first loop around it, then the next, working from the boundary inwards. Stop after $k$ loops, or sooner if there is no further loop to name. How much have we learned about the vertex?

On a fixed map with its loops drawn, let $V$ be the number of vertices and $m_u$ the number with address $u$. All vertices that stop at the same word, including the empty word, are grouped together. The expected information in the address is its Shannon entropy \cite{Shannon},
\[
 H_{p,k}=-\sum_u\frac{m_u}{V}\log\frac{m_u}{V},
 \qquad H_{p,0}=0 .
\]
We use natural logarithms and $0\log0=0$. The subscript $p$ is half the boundary length. At fixed $p$, one more loop refines the address and can only increase its entropy. Figure~\ref{fig:smallmap} gives an example. What happens if we increase the boundary length by two and keep the depth fixed?

\subsection{One Reversal Before the Gaussian Transition}\label{sec:headline}

Embed a finite connected graph in the sphere, up to orientation-preserving homeomorphism, and distinguish an oriented edge. The face to its right is the exterior. We take this face to have degree $2p$, counting edge sides with multiplicity, and every other face to have degree four. Such a map is a quadrangulation with boundary. The loops run in the dual map, avoid the external face and pass straight across each visited quadrangle, entering and leaving by opposite edges. They are simple and mutually disjoint. This is the rigid loop model. Each loop contributes a factor $\mathfrak n$ to the weight. Each unvisited internal face contributes $g$ and each visited face contributes $h$. Write
\[
 8/3<\kappa<4,\qquad a=\frac4\kappa,\qquad
 \mathfrak n=2\cos(\pi(a-1)),\qquad
 v=2\pi\tan(4\pi/\kappa),\qquad \lambda=\frac2v .
\]
For $\mathfrak b=a-1$ the dilute critical weights of \cite{BBG,ADH} are
\[
 h=\frac{\mathfrak b^2(2-\mathfrak b)^2}{(2-\mathfrak n)(\mathfrak b^2-2\mathfrak b+3)},\qquad
 g=\frac{3h}{2(\mathfrak b^2-2\mathfrak b+3)} .
\]
The partition function is finite at these weights. Normalize to a probability $\PP_p$. First draw this \emph{unpointed} map, then choose the vertex. Thus a map with twice as many vertices gets no extra factor of two. Set
\[
 h(p,k)=\EE_p H_{p,k},\qquad \Delta h(p,k)=h(p+1,k)-h(p,k).
\]

\begin{principal}[Global Uniqueness of the Reversal]\label{thm:principal}
Fix $24/7<\kappa<4$ and use the grouped addresses above. For all sufficiently large $p$, as the integer $k$ runs from one to infinity, the sign of $\Delta h(p,k)$ changes exactly once, from negative to positive, with at most one intervening zero. The first strictly positive depth satisfies
\[
 k_{\rm first}(p):=\min\{k\ge1:\Delta h(p,k)>0\}
     =1+q_\kappa\log p+O_\kappa(1),\qquad 0<q_\kappa<\lambda .
\]
\end{principal}

\paragraph{Proof Idea.}
Theorems~\ref{thm:fixed} and~\ref{thm:step} give opposite signs at fixed depth and in the Gaussian window. To rule out further changes, even at consecutive integers, Proposition~\ref{prop:dual6} reduces the sign problem to a weighted average of centered, rescaled \emph{one-split} entropies minus a moving level. Theorem~\ref{thm:count7} counts changes by real zeros of this difference, with multiplicities. A comparison of exponential averages in Theorem~\ref{thm:single8} gives exactly one simple zero.

\paragraph{What the Sign Predicts.}
A longer boundary can make a shallow address \emph{less} informative on average. Once the gain becomes positive, it stays positive at every greater depth. Take $k=\lfloor c\log p\rfloor$ with $0<c<\lambda$ and $c\ne q_\kappa$. The eventual sign is the sign of $c-q_\kappa$, even though $p\,\Delta h(p,k)\to0$ on \emph{both} sides. In each case the centered entropy has the same limiting law as on the disk.

The Gaussian transition describes the size of the gain. In a window of width $\sqrt{\log p}$ around $\lambda\log p$, Theorem~\ref{thm:step} gives a normal distribution function for $p\,\Delta h(p,k)/2$. At the center, $\Delta h(p,k)\sim1/p$. The two depths in Figure~\ref{fig:change} differ by order $\log p$. Conditioning on the exact vertex count gives a different comparison in Theorem~\ref{thm:summary-size}.

\paragraph{Why There Is Only One Change.}
To compute the average, weight the map law by $V/\EE_p V$ and follow a uniform vertex. After undoing this bias, the coefficient controlling the sign has a unique simple zero $r_*$, and
\[
 q_\kappa=\frac{\tan(\pi s_*)}{\pi},\qquad
 s_*=\frac{1}{\pi}\arcsin\!\big(r_*\sin(\pi\beta)\big),\qquad
 \beta=\frac32-\frac4\kappa .
\]
Here $r_*$ solves \eqref{eq:dual6} in the interval prescribed by Theorem~\ref{thm:first6}. For uniqueness, Proposition~\ref{prop:down7} needs only a restriction on where the centered one-split sequence can decrease. We write that sequence as averages of one function $D$ against $j e^{-jx}\dd x$, $j=1,2,\ldots$. Increasing $j$ gives more weight to small $x$. If $D$ crosses a level once, from above, an average equal to that level must rise at the next step. Lemma~\ref{lem:single8} makes this observation precise. Theorem~\ref{thm:single8} verifies the crossing by pairing terms in an elliptic series and comparing two positive integral operators. Appendix~\ref{sec:cert8} gives uniform bounds even as the exponents merge. The limiting laws for $q_\kappa$ in Theorem~\ref{thm:summary-first6} quantify the distance to the Gaussian transition.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \begin{scope}[shift={(-.15,.03)}]
 \fill[mist] (-1.64,-1.64) rectangle (1.64,1.64);
 \fill[mint] (-1.29,-1.29) rectangle (1.29,1.29);
 \fill[sand] (-.66,-.66) rectangle (.66,.66);
 \foreach \r in {1.64,.94,.38} {
  \draw[ink,semithick] (-\r,-\r) rectangle (\r,\r);
 }
 \foreach \i in {-1,1} \foreach \j in {-1,1} {
   \draw[ink] ({1.64*\i},{1.64*\j})--({.38*\i},{.38*\j});
   \foreach \r/\col in {1.64/ink,.94/tealref,.38/umber}
    \fill[\col] ({\r*\i},{\r*\j}) circle (2pt);
 }
 \draw[tealref,line width=1.25pt,rounded corners=2.5pt] (-1.29,-1.29) rectangle (1.29,1.29);
 \draw[umber,line width=1.25pt,dashed,rounded corners=2.5pt] (-.66,-.66) rectangle (.66,.66);
 \draw[ink,->,very thick] (-.5,-1.64)--(.23,-1.64);
 \end{scope}
 \node[ink] at (3.06,1.48) {Depth};
 \node[ink] at (7.64,1.48) {Address (vertex count)};
 \foreach \y/\k in {.85/0,-.06/1,-.97/2}
   \node[ink] at (3.06,\y) {$\k$};
 \filldraw[draw=slate,fill=mist] (4,.52) rectangle (11.38,1.18);
 \node at (7.69,.85) {all $12$ vertices};
 \foreach \y in {-.06,-.97}{
  \filldraw[draw=slate,fill=mist] (4,\y-.33) rectangle (6.46,\y+.33);
  \node at (5.23,\y) {$\varnothing\ (4)$};
 }
 \filldraw[draw=tealref,fill=mint] (6.46,-.39) rectangle (11.38,.27);
 \node[tealref] at (8.92,-.06) {$1\ (8)$};
 \filldraw[draw=tealref,fill=mint] (6.46,-1.30) rectangle (8.92,-.64);
 \node[tealref] at (7.69,-.97) {$1\ (4)$};
 \filldraw[draw=umber,fill=sand] (8.92,-1.30) rectangle (11.38,-.64);
 \node[umber] at (10.15,-.97) {$11\ (4)$};
\end{tikzpicture}
\caption{A quadrangulation with $p=2$ and two concentric dual loops. Each of the three squares has four vertices. At depth one the outer loop groups eight vertices. At depth two the dashed loop splits that group into two equal parts. The entropy rises from $\log3-\frac23\log2$ to $\log3$, a gain of $\frac23\log2$ nats. This is refinement on one fixed map. Theorem~\ref{thm:principal} changes $p$ instead.}
\label{fig:smallmap}
\end{figure}

\paragraph{Why a Quantum Disk Appears.}
An outermost loop enclosing a proportion $m/V$ of the vertices contributes $-(m/V)\log(m/V)$ at the first split. When $p$ grows, the corresponding quantity is the fraction of \emph{quantum area} enclosed by a continuum loop. The convergence of perimeters in \cite{CCM} and of volumes in \cite{ADH} is the starting point for this passage. Theorem~\ref{thm:maps} treats the entropy of the entire partition, including the small cells. This is convergence of the entropy observable. It does not require us to prove joint convergence of embedded maps and curves.

\clearpage
\subsection{From a Field to a Quantum Disk}\label{sec:intro-disk}

The continuum experiment requires two ingredients. We need a random measure to say how much of the surface lies inside a loop, and a law for the loops themselves. Liouville quantum gravity (LQG) supplies the first. The conformal loop ensemble (CLE) supplies the second. Their parameters are related by
\[
 \gamma=\sqrt\kappa,\qquad Q=\frac2\gamma+\frac\gamma2 .
\]
We describe the constructions in disk coordinates. For the broader relation with random maps and conformal field theory, see Holden and Sun \cite{HS}.

\paragraph{The Field and Its Measures.}
If a surface had a smooth area element $e^{\gamma h(z)}\dd^2 z$, its boundary length element would be $e^{\gamma h(w)/2}|\mathrm d w|$. The field we use is rough. Start with a Neumann Gaussian free field (GFF) $h_0$ on the unit disk $\DD$, fixing its additive constant by zero boundary mean. This is a centered Gaussian random distribution. For smooth real test functions $f,g$ supported in the interior, its covariance is
\[
 \EE[(h_0,f)(h_0,g)]
  =\int_{\DD^2} f(z)G(z,w)g(w)\dd^2z\dd^2w,\qquad
 G(z,w)=-\log|z-w|-\log|1-z\overline w|.
\]
For instance, take an orthonormal basis $(e_j)$ for the Dirichlet inner product $(2\pi)^{-1}\int_{\DD}\nabla f\cdot\nabla g\dd^2 z$ modulo constants and take the zero-boundary-mean representative of each $e_j$. With independent standard normals $\xi_j$, the series $\sum_j\xi_j e_j$ defines $h_0$ as a distribution \cite{GFF,HL}. The diagonal logarithmic singularity prevents pointwise evaluation.

Use the circle average $h_\epsilon$ in the interior and a semicircle average at the boundary in a smooth local chart. The quantum area $M_\gamma^h$ and quantum boundary length $\nu_\gamma^h$ are the limits of
\[
 \epsilon^{\gamma^2/2}e^{\gamma h_\epsilon(z)}\dd^2 z,
 \qquad
 \epsilon^{\gamma^2/4}e^{\gamma h_\epsilon(w)/2}|\mathrm d w|,
 \quad\text{respectively}.
\]
The leading variances are $\log(1/\epsilon)$ and $2\log(1/\epsilon)$. For a Gaussian variable of variance $s^2$, exponentiation with parameter $t$ contributes a factor $e^{t^2s^2/2}$ to the mean. This explains both powers of $\epsilon$. The existence of nonzero, atomless limiting measures for $0<\gamma<2$ is a theorem of subcritical Gaussian multiplicative chaos (GMC). We use weak convergence in probability, locally in the interior, with the power normalization of Duplantier and Sheffield \cite[Proposition 2.1 and \S6]{DS}. See also \cite{Ber,RV} and \cite[\S5]{HL} for the disk conventions. The insertions used below require an additional integrability statement.

\paragraph{A Surface and Its Coordinates.}
A $\gamma$-quantum surface is an equivalence class of pairs $(D,h)$. A conformal bijection $\varphi:D'\to D$ gives another representative $(D',h')$ by
\[
 h'=h\circ\varphi+Q\log|\varphi'| .
\]
The composition is understood in the sense of distributions. Under this rule the area of $E\subset D'$ equals that of $\varphi(E)$ in the original chart, and the analogous statement holds for boundary length on the disk \cite{DS,SS,HL}. The cancellation in the area formula is $\gamma Q=2+\gamma^2/2$. It accounts for both the Jacobian and the change of the averaging radius. Figure~\ref{fig:charts6} illustrates why Euclidean area fractions would give different answers in the two charts.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[scale=1.72,font=\small]
\foreach \p/\a in {0/0,4.5/0.5}{
 \begin{scope}[shift={(\p,0)}]
 \filldraw[mist,draw=ink,thick] (0,0) circle (1);
 \foreach \x/\y/\r/\color in {-.39/.14/.46/tealref,.47/.04/.32/umber,-.46/.15/.19/tealref,.05/-.60/.21/slate}{
   \pgfmathsetmacro{\denom}{(1+\a*\x)^2+(\a*\y)^2-(\a*\r)^2}
   \pgfmathsetmacro{\xx}{((\x+\a)*(1+\a*\x)+\a*(\y*\y-\r*\r))/\denom}
   \pgfmathsetmacro{\yy}{(1-\a*\a)*\y/\denom}
   \pgfmathsetmacro{\rr}{(1-\a*\a)*\r/\denom}
   \filldraw[fill=\color!13,draw=\color,thick] (\xx,\yy) circle (\rr);
 }
 \pgfmathsetmacro{\dden}{(1-\a*.45)^2+(\a*.155)^2}
 \fill[ink] ({((-.45+\a)*(1-\a*.45)+\a*.155*.155)/\dden},{(1-\a*\a)*.155/\dden}) circle (1.35pt);
 \end{scope}
}
\node at (0,-1.22) {$(\mathbb D,h')$};
\node at (4.5,-1.22) {$(\mathbb D,h)$};
\draw[->,very thick,slate] (1.13,0)--node[above] {$\displaystyle\phi(z)=\frac{z+1/2}{1+z/2}$} node[below] {$h'=h\circ\phi+Q\log|\phi'|$} (3.37,0);
\end{tikzpicture}
\caption{Two charts of one quantum surface. The same marked point and four illustrative circles are shown before and after a disk automorphism. The map changes radii, yet corresponding patches have the same quantum area. When the area parameter varies, a conformal-radius factor in \eqref{eq:bulkintro} preserves this agreement. The drawing uses the exact images of circles, without simulating a field or a CLE.}
\label{fig:charts6}
\end{figure}

\Needspace{14\baselineskip}
\paragraph{The Probability Law of the Disk.}
The coordinate rule specifies when two fields describe the same surface. For background on this equivalence and on identifying boundary arcs by quantum length, see the author's thesis \cite[\S\S2.3, 3.2]{WuThesis}. We still need to specify a probability law. To obtain the ordinary disk of perimeter one, fix three distinct boundary points $w_1,w_2,w_3$ in cyclic order and put
\[
 \widetilde h=h_0+\frac{\gamma}{2}\sum_{i=1}^3G(\,\cdot\,,w_i),
 \qquad J=\nu_\gamma^{\widetilde h}(\partial\DD).
\]
First weight the law of $h_0$ by
\[
 \frac{J^{2Q/\gamma-3}}{\EE[J^{2Q/\gamma-3}]} .
\]
Under this probability take $h=\widetilde h-(2/\gamma)\log J$ and forget the three marks. These are the boundary insertions of Huang, Rhodes and Vargas \cite{HRV}, in the form of \cite[Definitions 5.3, 5.7 and Remark 5.4]{HL}. Each charge is $\gamma<Q$. The fixed-length integrability condition here is
\[
 Q-\tfrac32\gamma<\min\{2/\gamma,Q-\gamma\},
\]
which holds for our $\gamma$. In particular $0<J<\infty$ almost surely and the normalizing expectation is finite and positive. The law as a surface is independent of the chosen mark locations. Cercl\'e \cite{Cer} identifies it with the quantum disk constructed using a Bessel excursion by Duplantier, Miller and Sheffield \cite[Definition 4.21]{DMS}.

Adding a constant $c$ multiplies length by $e^{\gamma c/2}$ and area by $e^{\gamma c}$. Thus the subtraction fixes the boundary length to one. Adding $(2/\gamma)\log\ell$ gives perimeter $\ell$ and multiplies the area by $\ell^2$. The marks fix coordinates, the tilt selects the disk law, and the shift fixes the unit of length.

\paragraph{A Typical Disk and a Typical Unit of Area.}
The area $A=M_\gamma^h(\DD)$ is random even at fixed perimeter. In the units of \cite[Proposition 2.16]{ACSW}, for perimeter one,
\[
 b_\kappa=\frac1{4\sin(\pi\kappa/4)},\qquad
 \frac{b_\kappa}{A}\sim\operatorname{Gamma}(a,1),\qquad
 \mu=\EE A=\frac{b_\kappa}{a-1},\qquad a=4/\kappa .
\]
Here the gamma law has shape $a$ and rate one. See also \cite{ARS,HL}. Choose a disk, then pick a point from $M_\gamma^h/A$. The marginal law of the disk is unchanged. If instead the disk is sampled with density $A/\mu$ before picking the point, the gamma shape drops to $a-1$. This is also the shape $2(Q-\gamma)/\gamma$ of the area-pointed disk in \cite[Theorem 1.2]{ARS}. The distinction in Figure~\ref{fig:area7} will determine the sign in Theorem~\ref{thm:summary-tilt}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1.21cm,y=7.2cm,font=\small]
 \fill[mist] (-4,0) rectangle (6,.48);
 \foreach \y/\labely in {0/0,.2/.2,.4/.4}{
  \draw[white,line width=.9pt] (-4,\y)--(6,\y);
  \node[left,slate] at (-4.02,\y) {$\labely$};
 }
 \foreach \x in {-4,-2,0,2,4,6}
   \draw[ink] (\x,0)--(\x,-.009) node[below] {$\x$};
 \draw[slate,densely dotted] (0,0)--(0,.48);
 \draw[->,ink] (-4,0)--(6.44,0) node[right] {$y$};
 \draw[->,ink] (-4,0)--(-4,.52) node[right] {density};
 \draw[tealref,line width=1.1pt] plot coordinates {
(-4.00,0.00000067) (-3.95,0.00000152) (-3.90,0.00000331) (-3.85,0.00000691) (-3.80,0.00001388) (-3.75,0.00002685) (-3.70,0.00005014) (-3.65,0.00009053) (-3.60,0.00015830) (-3.55,0.00026848) (-3.50,0.00044234) (-3.45,0.00070893) (-3.40,0.00110675) (-3.35,0.00168520) (-3.30,0.00250574) (-3.25,0.00364255) (-3.20,0.00518250) (-3.15,0.00722424) (-3.10,0.00987639) (-3.05,0.01325466) (-3.00,0.01747815) (-2.95,0.02266479) (-2.90,0.02892623) (-2.85,0.03636245) (-2.80,0.04505640) (-2.75,0.05506898) (-2.70,0.06643473) (-2.65,0.07915841) (-2.60,0.09321275) (-2.55,0.10853752) (-2.50,0.12503986) (-2.45,0.14259593) (-2.40,0.16105379) (-2.35,0.18023724) (-2.30,0.19995048) (-2.25,0.21998336) (-2.20,0.24011694) (-2.15,0.26012902) (-2.10,0.27979967) (-2.05,0.29891627) (-2.00,0.31727804) (-1.95,0.33470002) (-1.90,0.35101620) (-1.85,0.36608200) (-1.80,0.37977591) (-1.75,0.39200045) (-1.70,0.40268236) (-1.65,0.41177233) (-1.60,0.41924399) (-1.55,0.42509265) (-1.50,0.42933357) (-1.45,0.43200005) (-1.40,0.43314125) (-1.35,0.43282004) (-1.30,0.43111073) (-1.25,0.42809689) (-1.20,0.42386919) (-1.15,0.41852344) (-1.10,0.41215872) (-1.05,0.40487572) (-1.00,0.39677522) (-0.95,0.38795680) (-0.90,0.37851770) (-0.85,0.36855192) (-0.80,0.35814940) (-0.75,0.34739549) (-0.70,0.33637041) (-0.65,0.32514902) (-0.60,0.31380055) (-0.55,0.30238858) (-0.50,0.29097095) (-0.45,0.27959994) (-0.40,0.26832233) (-0.35,0.25717960) (-0.30,0.24620822) (-0.25,0.23543983) (-0.20,0.22490159) (-0.15,0.21461644) (-0.10,0.20460342) (-0.05,0.19487796) (0.00,0.18545221) (0.05,0.17633532) (0.10,0.16753373) (0.15,0.15905147) (0.20,0.15089038) (0.25,0.14305039) (0.30,0.13552974) (0.35,0.12832522) (0.40,0.12143233) (0.45,0.11484551) (0.50,0.10855826) (0.55,0.10256334) (0.60,0.09685290) (0.65,0.09141857) (0.70,0.08625161) (0.75,0.08134302) (0.80,0.07668358) (0.85,0.07226396) (0.90,0.06807481) (0.95,0.06410678) (1.00,0.06035059) (1.05,0.05679706) (1.10,0.05343718) (1.15,0.05026212) (1.20,0.04726322) (1.25,0.04443210) (1.30,0.04176060) (1.35,0.03924080) (1.40,0.03686508) (1.45,0.03462608) (1.50,0.03251670) (1.55,0.03053014) (1.60,0.02865988) (1.65,0.02689967) (1.70,0.02524352) (1.75,0.02368573) (1.80,0.02222085) (1.85,0.02084369) (1.90,0.01954933) (1.95,0.01833306) (2.00,0.01719042) (2.05,0.01611718) (2.10,0.01510932) (2.15,0.01416304) (2.20,0.01327474) (2.25,0.01244100) (2.30,0.01165860) (2.35,0.01092449) (2.40,0.01023580) (2.45,0.00958979) (2.50,0.00898391) (2.55,0.00841574) (2.60,0.00788298) (2.65,0.00738349) (2.70,0.00691525) (2.75,0.00647633) (2.80,0.00606496) (2.85,0.00567942) (2.90,0.00531814) (2.95,0.00497961) (3.00,0.00466242) (3.05,0.00436526) (3.10,0.00408688) (3.15,0.00382610) (3.20,0.00358184) (3.25,0.00335306) (3.30,0.00313879) (3.35,0.00293812) (3.40,0.00275020) (3.45,0.00257423) (3.50,0.00240945) (3.55,0.00225516) (3.60,0.00211071) (3.65,0.00197546) (3.70,0.00184884) (3.75,0.00173029) (3.80,0.00161932) (3.85,0.00151544) (3.90,0.00141819) (3.95,0.00132717) (4.00,0.00124196) (4.05,0.00116221) (4.10,0.00108756) (4.15,0.00101770) (4.20,0.00095231) (4.25,0.00089111) (4.30,0.00083383) (4.35,0.00078023) (4.40,0.00073006) (4.45,0.00068311) (4.50,0.00063918) (4.55,0.00059806) (4.60,0.00055959) (4.65,0.00052358) (4.70,0.00048989) (4.75,0.00045837) (4.80,0.00042887) (4.85,0.00040126) (4.90,0.00037543) (4.95,0.00035126) (5.00,0.00032864) (5.05,0.00030748) (5.10,0.00028768) (5.15,0.00026915) (5.20,0.00025182) (5.25,0.00023560) (5.30,0.00022042) (5.35,0.00020623) (5.40,0.00019294) (5.45,0.00018051) (5.50,0.00016888) (5.55,0.00015800) (5.60,0.00014782) (5.65,0.00013829) (5.70,0.00012938) (5.75,0.00012104) (5.80,0.00011324) (5.85,0.00010595) (5.90,0.00009912) (5.95,0.00009273) (6.00,0.00008675)
 };
 \draw[umber,line width=1.1pt,dashed] plot coordinates {
(-4.00,0.00000001) (-3.95,0.00000003) (-3.90,0.00000007) (-3.85,0.00000015) (-3.80,0.00000031) (-3.75,0.00000063) (-3.70,0.00000124) (-3.65,0.00000235) (-3.60,0.00000433) (-3.55,0.00000771) (-3.50,0.00001336) (-3.45,0.00002251) (-3.40,0.00003694) (-3.35,0.00005912) (-3.30,0.00009242) (-3.25,0.00014124) (-3.20,0.00021125) (-3.15,0.00030957) (-3.10,0.00044492) (-3.05,0.00062773) (-3.00,0.00087019) (-2.95,0.00118627) (-2.90,0.00159161) (-2.85,0.00210336) (-2.80,0.00273988) (-2.75,0.00352044) (-2.70,0.00446478) (-2.65,0.00559264) (-2.60,0.00692324) (-2.55,0.00847479) (-2.50,0.01026390) (-2.45,0.01230511) (-2.40,0.01461047) (-2.35,0.01718907) (-2.30,0.02004680) (-2.25,0.02318608) (-2.20,0.02660571) (-2.15,0.03030091) (-2.10,0.03426327) (-2.05,0.03848096) (-2.00,0.04293891) (-1.95,0.04761913) (-1.90,0.05250101) (-1.85,0.05756170) (-1.80,0.06277654) (-1.75,0.06811946) (-1.70,0.07356343) (-1.65,0.07908084) (-1.60,0.08464390) (-1.55,0.09022505) (-1.50,0.09579727) (-1.45,0.10133438) (-1.40,0.10681132) (-1.35,0.11220438) (-1.30,0.11749138) (-1.25,0.12265181) (-1.20,0.12766695) (-1.15,0.13251991) (-1.10,0.13719572) (-1.05,0.14168130) (-1.00,0.14596545) (-0.95,0.15003881) (-0.90,0.15389381) (-0.85,0.15752459) (-0.80,0.16092690) (-0.75,0.16409801) (-0.70,0.16703660) (-0.65,0.16974267) (-0.60,0.17221739) (-0.55,0.17446303) (-0.50,0.17648280) (-0.45,0.17828079) (-0.40,0.17986183) (-0.35,0.18123140) (-0.30,0.18239554) (-0.25,0.18336073) (-0.20,0.18413385) (-0.15,0.18472209) (-0.10,0.18513283) (-0.05,0.18537365) (0.00,0.18545221) (0.05,0.18537622) (0.10,0.18515341) (0.15,0.18479145) (0.20,0.18429793) (0.25,0.18368034) (0.30,0.18294602) (0.35,0.18210216) (0.40,0.18115576) (0.45,0.18011361) (0.50,0.17898231) (0.55,0.17776823) (0.60,0.17647749) (0.65,0.17511600) (0.70,0.17368942) (0.75,0.17220317) (0.80,0.17066244) (0.85,0.16907215) (0.90,0.16743703) (0.95,0.16576153) (1.00,0.16404991) (1.05,0.16230619) (1.10,0.16053417) (1.15,0.15873746) (1.20,0.15691943) (1.25,0.15508328) (1.30,0.15323202) (1.35,0.15136848) (1.40,0.14949529) (1.45,0.14761494) (1.50,0.14572974) (1.55,0.14384187) (1.60,0.14195333) (1.65,0.14006602) (1.70,0.13818168) (1.75,0.13630194) (1.80,0.13442829) (1.85,0.13256214) (1.90,0.13070475) (1.95,0.12885733) (2.00,0.12702096) (2.05,0.12519663) (2.10,0.12338527) (2.15,0.12158770) (2.20,0.11980469) (2.25,0.11803692) (2.30,0.11628502) (2.35,0.11454955) (2.40,0.11283101) (2.45,0.11112985) (2.50,0.10944647) (2.55,0.10778121) (2.60,0.10613438) (2.65,0.10450624) (2.70,0.10289702) (2.75,0.10130691) (2.80,0.09973605) (2.85,0.09818457) (2.90,0.09665257) (2.95,0.09514011) (3.00,0.09364723) (3.05,0.09217395) (3.10,0.09072027) (3.15,0.08928616) (3.20,0.08787158) (3.25,0.08647648) (3.30,0.08510078) (3.35,0.08374438) (3.40,0.08240720) (3.45,0.08108911) (3.50,0.07978999) (3.55,0.07850971) (3.60,0.07724812) (3.65,0.07600508) (3.70,0.07478042) (3.75,0.07357397) (3.80,0.07238557) (3.85,0.07121503) (3.90,0.07006219) (3.95,0.06892684) (4.00,0.06780880) (4.05,0.06670788) (4.10,0.06562388) (4.15,0.06455660) (4.20,0.06350585) (4.25,0.06247142) (4.30,0.06145310) (4.35,0.06045071) (4.40,0.05946402) (4.45,0.05849284) (4.50,0.05753696) (4.55,0.05659618) (4.60,0.05567029) (4.65,0.05475909) (4.70,0.05386237) (4.75,0.05297994) (4.80,0.05211159) (4.85,0.05125711) (4.90,0.05041632) (4.95,0.04958902) (5.00,0.04877500) (5.05,0.04797407) (5.10,0.04718605) (5.15,0.04641073) (5.20,0.04564793) (5.25,0.04489747) (5.30,0.04415914) (5.35,0.04343278) (5.40,0.04271820) (5.45,0.04201521) (5.50,0.04132365) (5.55,0.04064333) (5.60,0.03997408) (5.65,0.03931573) (5.70,0.03866811) (5.75,0.03803105) (5.80,0.03740439) (5.85,0.03678796) (5.90,0.03618160) (5.95,0.03558516) (6.00,0.03499847)
 };
 \fill[ink] (0,.1854522) circle (1.65pt);
 \draw[slate,->] (.64,.26)--(.06,.195);
 \node[slate,anchor=west] at (.56,.278) {$A=\mu$};
 \draw[tealref,line width=1.1pt] (2.1,.416)--(2.84,.416);
 \node[tealref,anchor=west] at (2.94,.416) {ordinary disk};
 \draw[umber,line width=1.1pt,dashed] (2.1,.345)--(2.84,.345);
 \node[umber,anchor=west] at (2.94,.345) {area-biased disk};
\end{tikzpicture}
\caption{The log area $y=\log(A/\mu)$ at $\kappa=3$. By the inverse gamma law the ordinary density is $f(y)=(a-1)^a\exp(-ay-(a-1)e^{-y})/\Gamma(a)$, $a=4/3$. Area bias multiplies it by $e^y$. The curves cross at zero and the heavier right tail comes from choosing larger disks more often. Both curves use the ordinary mean $\mu$.}
\label{fig:area7}
\end{figure}

\Needspace{13\baselineskip}
\subsection{From One Interface to Nested Loops}\label{sec:intro-sle}

\paragraph{Schramm--Loewner Evolution.}
A single interface in a simply connected domain has a natural consistency property. If we reveal its initial segment, the remaining curve in the slit domain should have the original law with the starting point moved to the tip. This is the domain Markov property. Schramm's idea \cite{Sch} was to impose it together with conformal invariance and study the real driving function of a growing hull.

In the upper half-plane $\mathbb H$, from $0$ to $\infty$, chordal Schramm--Loewner evolution ($\mathrm{SLE}_\kappa$) is defined by
\[
 \partial_t g_t(z)=\frac{2}{g_t(z)-W_t},
 \qquad g_0(z)=z,\qquad W_t=\sqrt\kappa\,B_t ,
\]
where $B$ is standard one-dimensional Brownian motion started at zero. The equation runs until $z$ is swallowed. The surviving points form $\mathbb H\setminus K_t$, where $K_t$ is the growing hull. The map $g_t:\mathbb H\setminus K_t\to\mathbb H$ is conformal, normalized by $g_t(z)=z+2t/z+O(|z|^{-2})$ at infinity. With this choice of time, restarting the curve in the coordinates $g_t-W_t$ restarts the driving function with independent stationary increments. Continuity and reflection symmetry lead to Brownian motion, with $\kappa$ its variance per unit time.

For a concrete example, set the driver identically to zero. Integration gives $g_t(z)=\sqrt{z^2+4t}$, with the branch asymptotic to $z$ at infinity. The hull is a vertical slit from $0$ to $2i\sqrt t$. Its tip maps to zero. For a Brownian driver, solving the equation gives growing hulls. The existence of a continuous curve generating them is a separate result. In our range Rohde and Schramm \cite[Theorem 6.1]{RS} show that the trace
$\eta(t)=\lim_{y\downarrow0}g_t^{-1}(W_t+iy)$ is almost surely simple. Conformal transport defines chordal SLE between prescribed boundary points of a Jordan domain. In LQG the same family of interfaces also arises by identifying boundary arcs of equal quantum length, an operation called conformal welding \cite{AHS}. Figure~\ref{fig:sle7} shows how a single interface restarts.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \x in {0,7.84}{
  \fill[mist] (\x,0) rectangle (\x+5.02,2.72);
  \draw[ink,semithick] (\x,0)--(\x+5.02,0);
  \node[slate,anchor=north west] at (\x+.05,2.7) {$\mathbb H$};
 }
 \draw[tealref,line width=1.3pt] (2.44,0) .. controls (2.73,.38) and (3.53,.25) .. (3.36,.76)
  .. controls (3.26,1.03) and (2.28,.58) .. (2.09,.98)
  .. controls (1.84,1.53) and (1.19,1.08) .. (1.45,1.71)
  .. controls (1.66,2.18) and (2.64,1.34) .. (2.85,1.81);
 \draw[umber,dashed,thick] (2.85,1.81) .. controls (3.12,2.32) and (3.92,1.87) .. (3.58,2.72);
 \fill[ink] (2.85,1.81) circle (2.1pt);
 \fill[ink] (2.44,0) circle (1.6pt) node[below] {$0$};
 \node[anchor=south east] at (2.78,1.9) {$\eta(t)$};
 \node[anchor=west,tealref] at (.08,.5) {past};
 \draw[->,tealref] (.95,.55)--(1.93,1.05);
 \draw[->,ink,thick] (5.25,1.38)--node[above] {$g_t-W_t$}(7.61,1.38);
 \draw[umber,thick,dashed] (10.31,0) .. controls (9.72,.56) and (10.72,.62) .. (10.2,1.21)
  .. controls (9.74,1.72) and (11.52,1.41) .. (11.01,2.09)
  .. controls (10.72,2.55) and (10.29,2.12) .. (10.46,2.72);
 \node[umber] at (11.88,1.08) {future};
 \fill[ink] (10.31,0) circle (2.1pt) node[below] {$0$};
 \node[ink] at (2.51,-.81) {slit half-plane};
 \node[ink] at (10.35,-.81) {recentered half-plane};
\end{tikzpicture}
\caption{The domain Markov property of chordal SLE, schematically. Map away the initial segment and translate its tip to zero. Given the past, the image of the future has the original chordal law up to parametrization, driven by $(W_{t+s}-W_t)_{s\ge0}$.}
\label{fig:sle7}
\end{figure}

\Needspace{11\baselineskip}
\paragraph{Conformal Loop Ensemble.}
A chord singles out two boundary points. To give addresses simultaneously throughout the domain, we use a conformally invariant collection of loops. For $8/3<\kappa\le4$, a non-nested $\cle_\kappa$ in a disk is a countable collection of disjoint simple loops with disjoint interiors. Its law has a spatial Markov property. For example, reveal the loops meeting the complement of a simply connected subdomain. After removing these loops and their interiors, the remaining loops in the resulting components are independent CLEs in those components. Sheffield and Werner \cite{SWCLE} characterize the nontrivial simple laws by conformal invariance and this restriction property.

There are two useful ways to construct the law. The Brownian loop soup of Lawler and Werner \cite{LW} is a Poisson point process with intensity proportional to the conformally invariant Brownian loop measure restricted to the domain. Form a cluster by joining loops linked by finite chains of intersections. Take the outer boundaries of the outermost clusters. In units in which the critical soup intensity is one, the corresponding parameter is
\[
 c(\kappa)=\frac{(3\kappa-8)(6-\kappa)}{2\kappa}.
\]
The existence and identification of these simple loop boundaries are the content of \cite[Theorems 1.5 and 1.6]{SWCLE}. Equivalently one can explore the collection by a branching variant of SLE, $\mathrm{SLE}_\kappa(\kappa-6)$, whose branches agree until their targets are separated \cite{SheCLE,SWCLE}. The ordinary chordal equation above explains the driving process. A branching exploration also tracks a marked boundary point, called the force point, which influences the driving term. We only use the resulting ensemble and the disk decomposition below.

\paragraph{The Address of an Area Point.}
Draw the first ensemble independently of the disk field, then draw fresh independent copies inside all loop interiors and iterate. This is the nested CLE. For a concrete example, consider critical Ising spins on square lattice approximations to a disk. Opposite signs on two boundary arcs select a chordal interface whose limit is $\mathrm{SLE}_3$ \cite[Theorem 1]{CDCHKS}. With positive boundary spins, the leftmost spin loops converge to nested $\cle_3$ \cite[Theorem 6]{BH}. These fixed-lattice examples illustrate the two continuum objects. The random maps in Theorem~\ref{thm:principal} have a different law.

Each successive interior is a child of the preceding one. Write $U_\varnothing=D$, $U_u$ for the cell indexed by the word $u$, and
\[
 A_u=M_\gamma^h(U_u),\qquad
 \ell_u=\text{quantum boundary length of the disk in } U_u .
\]
For $\ell_u$ we use the boundary measure in a conformal disk chart for the cut surface. A Euclidean parametrization of a rough loop is unnecessary. The ordering of siblings has no effect on entropy.

Every fixed interior point is surrounded at every generation almost surely \cite{SSW}. This assertion at deterministic points suffices even though quantum area is singular. Condition on the field, integrate the probability of missing a point against $M_\gamma^h/A$, and use independence. For each $k$ the missed area is zero almost surely, hence so it is at all integer depths together. Thus
\[
 \sum_{|u|=k}A_u=A,\qquad
 H_k=\EE\left[-\log(A_{u_k}/A)\,\middle|\,\text{disk and loops}\right]
     =-\sum_{|u|=k}\frac{A_u}{A}\log\frac{A_u}{A},
\]
where $u_k$ is the address of a normalized area point at depth $k$. The gasket, meaning the region left after removing the loop interiors, has zero quantum area at each step. On a finite map it can contain many vertices, which explains the stopping convention in Theorem~\ref{thm:principal}. Figure~\ref{fig:tree7} shows the same observation in the domain and in the tree.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \filldraw[fill=mist,draw=ink,thick] (0,0) circle (2.05);
 \filldraw[draw=tealref,line width=1.05pt,fill=mint] (-.66,.25) .. controls (-1.74,1.34) and (-2.13,-.42) .. (-1.39,-.91)
 .. controls (-1.04,-1.19) and (-.77,-1.62) .. (-.13,-1.18)
 .. controls (.64,-.62) and (.32,.95) .. (-.66,.25) -- cycle;
 \filldraw[draw=tealref,fill=mint,line width=1.05pt] (.36,.72) .. controls (-.97,.47) and (-1.1,1.64) .. (-.24,1.78)
 .. controls (.52,1.92) and (1.53,1.09) .. (1.08,.88)
 .. controls (.77,.73) and (.72,.94) .. (.36,.72) -- cycle;
 \filldraw[draw=tealref,fill=mint,line width=1.05pt] (1.17,-1.26) .. controls (.58,-1.53) and (.25,.1) .. (.74,.48)
 .. controls (1.38,.99) and (1.89,.16) .. (1.76,-.5)
 .. controls (1.68,-.93) and (1.31,-.84) .. (1.17,-1.26) -- cycle;
 \filldraw[fill=white,draw=slate,thick] (-1.16,-.21) ellipse (.39 and .42);
 \filldraw[fill=sand,draw=umber,very thick] (-.26,-.47) ellipse (.41 and .58);
 \filldraw[fill=white,draw=slate] (.14,1.27) ellipse (.45 and .26);
 \filldraw[fill=white,draw=slate] (1.21,-.16) ellipse (.28 and .47);
 \filldraw[fill=white,draw=slate] (-.48,-1.69) circle (.17);
 \fill[ink] (-.19,-.36) circle (2pt) node[below] {$z$};
 \node[slate] at (-1.17,-.21) {$11$};
 \node[tealref] at (-1.02,-.83) {$1$};
 \node[tealref] at (-.55,1.28) {$2$};
 \node[tealref] at (1.09,-.85) {$3$};
 \draw[umber,->] (1.24,-1.93)--(-.02,-.94);
 \node[umber,right] at (1.17,-1.95) {$12$};
 \node[anchor=west,slate] at (3.38,1.67) {disk};
 \node[anchor=west,slate] at (3.38,.18) {level 1};
 \node[anchor=west,slate] at (3.38,-1.22) {level 2};
 \node (r) at (8.02,1.67) {$A$};
 \node[tealref] (a) at (6.23,.18) {$A_1$};
 \node (b) at (8.02,.18) {$A_2$};
 \node (c) at (9.62,.18) {$A_3$};
 \node (d) at (11.04,.18) {$\cdots$};
 \node (e) at (5.50,-1.22) {$A_{11}$};
 \node[fill=sand,draw=umber,rounded corners=1.5pt] (f) at (6.87,-1.22) {$A_{12}$};
 \node (g) at (8.04,-1.22) {$\cdots$};
 \draw[thin,slate] (r)--(b) (r)--(c) (r)--(d) (a)--(e);
 \draw[tealref,very thick] (r)--(a);
 \draw[umber,very thick] (a)--(f);
 \node[slate] at (9.63,-1.24) {$\cdots$};
 \draw[slate,densely dotted] (b)--(8.92,-.96) (c)--(10.32,-.96);
 \node[tealref,anchor=east] at (6.90,1.22) {$A_1/A$};
 \node[umber,anchor=west] at (6.82,-.43) {$A_{12}/A_1$};
\end{tikzpicture}
\caption{A point and its first two enclosing loops. Only a few loops are drawn. Given the decorated disk, the chance of taking the highlighted path is $(A_1/A)(A_{12}/A_1)=A_{12}/A$. The two information gains therefore add. Drawn sizes carry no information about quantum areas.}
\label{fig:tree7}
\end{figure}

\Needspace{12\baselineskip}
\paragraph{What Becomes Independent After Cutting.}
At $\gamma=\sqrt\kappa$, Miller, Sheffield and Werner \cite[Theorem 1.1]{MSW} identify the surfaces inside the loops, conditional on their exploration tree, as independent quantum disks with the prescribed perimeters. The conditional laws depend only on these lengths. By iteration and conditioning on less information, given the perimeter tree through level $k$ the level-$k$ disks are independent and
\[
 (A_u)_{|u|=k}\ \overset{\rm law}{=}\ 
     (\ell_u^2 A^{(u)})_{|u|=k}
 \quad\text{conditionally on the perimeter tree},
\]
with independent copies $A^{(u)}$ of unit-perimeter area. Section~\ref{sec:disk} justifies the ranking and conditioning. If the field and the loop domains are revealed, the areas are already determined. The reconstruction question asks what remains on averaging over the loops alone.

\subsection{Recovering an Observable of the Surface}
We have specified two kinds of measurement. On a finite map the information is bounded by $\log V$. On the disk we may continue the address indefinitely. Can we remove the growth caused by the extra letters and recover a quantity intrinsic to the disk?

\paragraph{Why the Conformal Radius Enters.}
In a simply connected proper domain $D$, define $r_D(z)=|f'(0)|$ for any conformal bijection $f:\DD\to D$ with $f(0)=z$. The value is independent of the rotation used to choose $f$. For example $r_{\DD}(z)=1-|z|^2$. If $\varphi:D'\to D$ is a conformal bijection, then $r_D(\varphi(z))=|\varphi'(z)|r_{D'}(z)$.

Vary the parameter $t$ of the area measure $M_t^h$, keeping both the field and the coordinate charge $Q$ fixed. Write
\[
 F(t)=Qt-t^2/2-2,\qquad F(\gamma)=0,\qquad
 \dg=\gamma F'(\gamma)=2-\gamma^2/2 .
\]
Changing coordinates multiplies the pulled-back measure by $|\varphi'|^{F(t)}$. Differentiating at $t=\gamma$ would therefore leave a term involving $\log|\varphi'|$. The radius transformation cancels the entire power before we differentiate. Put
\begin{equation}\label{eq:bulkintro}
 N_{D,q}=r_D^{F(\gamma q)}M_{\gamma q}^h,\quad B_D(q)=N_{D,q}(D),\qquad
 \sg_D=\log A-B_D'(1)/A,\quad A=B_D(1).
\end{equation}
The derivative is in $q$. The radius power is the one used in the proof of Holden and Lehmkuehler \cite[Theorem 6.1]{HL}. The issue is to differentiate a total mass and to identify this derivative from observations.

\Needspace{14\baselineskip}
\begin{theorem}[Disk Reconstruction]\label{thm:recon}
Let $8/3<\kappa<4$. Sample an ordinary unmarked quantum disk with perimeter one, without any area bias. Given the disk, sample an independent simple $\cle_\kappa$ and iterate inside each loop, independently from cell to cell. Let $A_u$ denote the areas of the generation-$n$ interiors, $\mathcal F$ the original surface information, and put
\[
 H_n=-\sum_{|u|=n}(A_u/A)\log(A_u/A),\quad
 v=2\pi\tan(4\pi/\kappa),\qquad T_D=\sg_D-\frac{\EE[A\sg_D]}{\EE A}.
\]
The total mass in \eqref{eq:bulkintro} has a locally analytic modification in $q$ about one. There are constants $C<\infty$ and $0<\rho<1$ such that
\begin{equation}\label{eq:maincle}
 \EE\,\big|\EE[H_n\mid\FF]-nv-T_D\big|\le C\rho^n .
\end{equation}
In particular the reconstruction converges almost surely and in $L^1$. The observable $T$ is the unique scale-invariant measurable solution $J$, up to disk null sets, in the class $\EE[A|J_D|]<\infty$, $\EE[AJ_D]=0$, of
\begin{equation}\label{eq:rec}
 A J_D=\EE\left[A(H_1-v)+\sum_{|u|=1}A_u J_{U_u}\ \middle|\ \FF\right].
\end{equation}
\end{theorem}

\paragraph{Proof Idea.}
A direct derivative of Liouville area picks up a coordinate term. The radius factor in \eqref{eq:bulkintro} cancels it. The remaining difficulty is to differentiate all the way to the boundary. We first construct the analytic perimeter martingale in Lemma~\ref{lem:mart}. Proposition~\ref{prop:projection} identifies its conditional projection onto the original field with the corrected mass up to a deterministic factor. Proposition~\ref{prop:generation} then permits differentiation across a countable generation. The error is a sum of centered contributions from the remaining disks. Its geometric decay gives \eqref{eq:maincle}. The factor $A$ in \eqref{eq:rec} is needed for uniqueness in the stated integrability class.

\paragraph{What Reconstruction Gives.}
This identifies a conformally invariant surface observable by an experiment using only the relative areas of nested cells. One can approximate it by repeating the exploration on the same disk. The bound in \eqref{eq:maincle} controls the bias from stopping at finite depth. The next question is how much information is lost with only one exploration.

The centering constant also has a geometric meaning. Let $R$ be the conformal radius at $0$ inside its first surrounding loop in $\DD$. The successive losses of log conformal radius at a fixed point are independent copies of $-\log R$ by conformal invariance and fresh sampling \cite{SSW}. Lemma~\ref{lem:transform} gives
\[
 v=\dg\,\EE[-\log R]=-2m'(2),\qquad
 m(s)=\EE\sum_{|u|=1}\ell_u^s .
\]
Thus the loss of conformal radius, the quantum perimeter tree and the rate of growth of address entropy give the same constant. Figure~\ref{fig:overview} distinguishes two limits from a conditional expectation.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\node[draw=slate,rounded corners=2pt,fill=mist,align=center,minimum height=1.12cm,text width=2.6cm] (q) at (0,0) {Uniform vertex\\$H_{p,k}-kv$};
\node[draw=tealref,rounded corners=2pt,fill=mint,align=center,minimum height=1.12cm,text width=2.6cm] (h) at (4.75,0) {Area point\\$H_k-kv$};
\node[draw=tealref,rounded corners=2pt,fill=mint,align=center,minimum height=1.12cm,text width=2.65cm] (l) at (9.5,0) {One exploration\\$L$};
\node[draw=umber,rounded corners=2pt,fill=sand,align=center,minimum height=1.12cm,text width=2.65cm] (t) at (9.5,-2.02) {Surface entropy\\$T_D$};
\draw[->,thick] (q)--node[above] {$p\to\infty$} node[below] {\scriptsize in law} (h);
\draw[->,thick] (h)--node[above] {$k\to\infty$} node[below] {\scriptsize a.s.} (l);
\draw[->,thick,umber] (l)--node[left] {average given the disk} (t);
\node[anchor=west,align=left,text width=5.6cm,slate] at (-1.4,-1.86) {$2p$ is the map perimeter.\\ $k$ is the number of generations.\\ $v$ is the entropy gained per level in the limit.};
\end{tikzpicture}
\caption{From discrete loop addresses to a surface observable. The horizontal limits and the vertical projection answer different questions.}
\label{fig:overview}
\end{figure}

\Needspace{16\baselineskip}
\subsection{What One Exploration Reveals}
The conditional expectation in Theorem~\ref{thm:recon} averages over the loops. It is natural to ask whether we could dispense with this average, or even replace the entire surface by its total area. The next statement answers both questions.

\begin{theorem}[Area, Surface and Exploration]\label{thm:summary-density}
In the setting of Theorem~\ref{thm:recon}, $H_k-kv$ converges almost surely and in each finite $L^r$ to a variable $L$. With $\mu=\EE A$ and $c_A=\EE[A\log A]/\mu$,
\[
 \EE[L\mid\FF]=T_D,\qquad \EE[T_D\mid A]=c_A-\log A .
\]
The triple $(A,T_D,L)$ has a density. Almost surely given the original disk, $L-T_D$ has a smooth bounded density with bounded derivatives of all orders and strictly positive finite variance.
\end{theorem}

\paragraph{Proof Idea.}
Corollary~\ref{cor:single} retains the fluctuations of the perimeter martingale. To separate area and surface entropy we perturb the field along smooth directions with disjoint supports and prove a rank statement for the resulting Jacobian in Theorem~\ref{thm:density}. A different argument gives smoothness with the entire surface fixed. Many first-generation loops have comparable lengths. The conditional characteristic functions from their interiors multiply, and Theorem~\ref{thm:noise} turns contraction on that band into an integrable Fourier bound. Corollary~\ref{cor:regress} computes the exact regression on area.

\paragraph{What One Observation Misses.}
Even knowing both $A$ and $L$ leaves uncertainty about $T_D$. The positive conditional variance quantifies a genuine sampling error. Section~\ref{sec:pred} shows how independent decorations reduce this error. Smoothness and the moment estimates in Lemma~\ref{lem:noiseexp} also make the entropic central limit theorem applicable on almost every fixed disk.

\subsection{How Area Bias Reverses the Centered Gain}
Refining the address can only increase its entropy. This observation alone says little about the sign of $\EE(H_{k+1}-H_k)-v$. Put $a=4/\kappa$. Let $\EE^{(s)}$ denote expectation after giving the disk density $A^s/\EE A^s$ and let $\psi=\Gamma'/\Gamma$.

\begin{theorem}[Strict Increase and Area Bias]\label{thm:summary-tilt}
For $s<a$ the sequence $\EE^{(s)}H_k-kv$ starts at zero and converges exponentially fast to $\psi(a-s)-\psi(a-1)$. It increases strictly for $s<1$, vanishes for $s=1$ and decreases strictly for $1<s<a$. In particular
\[
 0<\EE H_1-v<\EE H_2-2v<\cdots\uparrow\frac{\kappa}{4-\kappa},
 \qquad \EE[AH_k]=kv\,\EE A .
\]
\end{theorem}

\paragraph{Proof Idea.}
Theorem~\ref{thm:tilt} follows the disk containing a sampled area point. Under area bias, its successive unit-perimeter areas have identical marginals and a backward affine recursion. The relative entropy in \eqref{eq:tagkl} determines the sign at one depth. To compare adjacent depths, condition the original tilt on two consecutive areas, integrate the conditional weight in log coordinates and use a strict tangent inequality. The two primitive terms cancel by stationarity. This step needs no reversibility.

\paragraph{Why the Sampling Law Matters.}
For $\kappa=3$, each extra generation contributes $2\pi\sqrt3$ nats in the limit. On an ordinary disk the accumulated excess approaches three nats. Biasing once by area removes the excess at every depth. Thus a simulation that samples a typical unit of area across disks will miss the entire correction. Corollary~\ref{cor:response} gives its sensitivity to the bias as a mean squared change of log area.

\subsection{From Random Maps to a Quantum Disk}
Return to the random quadrangulation of Section~\ref{sec:headline}. The area fraction $A_u/A$ replaces the discrete mass $V_u/V$ of the vertices inside a loop. The relation $\mathfrak n=2\cos(\pi(a-1))$ matches the perimeter cascade in the dilute model with that of the $\gamma$-quantum disk, where $a=4/\kappa$. To locate the depth at which the map runs out of loops, put
\[
 r_0=\mathfrak n/2,\qquad \lambda=2/v,\qquad
 \sigma^2=\frac{r_0}{\pi(1-r_0^2)^{3/2}},\qquad
 x_{p,k}=\frac{k-\lambda\log p}{\sigma\sqrt{\log p}} \quad(p>1).
\]
Denote the standard normal distribution function and density by $\Phi$ and $\phi$.

\begin{theorem}[Map Limit and the Depth Transition]\label{thm:summary-map}
For fixed $k$, $H_{p,k}\Rightarrow H_k$ with convergence of every finite moment as $p\to\infty$. If $k=k(p)\to\infty$ and $k\le(\lambda-\epsilon)\log p$ for fixed $\epsilon>0$, then
\[
 H_{p,k}-kv\Longrightarrow L
\]
with the same moment conclusion. If $x_{p,k}\to x\in\R$, then
\[
 \frac{H_{p,k}-kv}{v\sigma\sqrt{\log p}}\longrightarrow
 -\phi(x)-x\Phi(x)
\]
in every finite $L^r$.
\end{theorem}

\paragraph{Proof Idea.}
Theorem~\ref{thm:maps} controls tiny cells by a power sum and tiny total volumes by the forest estimate in Lemma~\ref{lem:small}. At moving depth a one-vertex nesting law alone cannot control an entropy computed on a single map. We use Budd's generating function \cite{Budd} to center each subtree by a capped expected depth. Lemma~\ref{lem:masscontrol} makes the contribution of later centered generations uniformly small. Lemma~\ref{lem:slow} identifies the cost of stopped addresses, and Lemma~\ref{lem:shortfall} supplies the order-one correction to the Gaussian formula.

\paragraph{How Deep to Observe.}
The leading transition occurs when $kv$ reaches $2\log p$, the scale of $\log V$. For the finer limit in Theorem~\ref{thm:joint}, subtract $C_{p,k}$ in \eqref{eq:center}. The answer is
\[
 (1-\Phi(x))L+\Phi(x)\big(\log(\Lambda A/\mu)-d_*\big)
\]
on the \emph{same} disk. Here $\Lambda$ is the leading volume constant and $d_*$ is the limiting mean log size of the last gasket of a pointed vertex. Corollary~\ref{cor:window} specifies exactly when centering by $kv$ alone still recovers $L$. This supplies a depth criterion for estimating a continuum observable from a finite map. The projection in Theorem~\ref{thm:recon} remains necessary to recover the surface entropy.

\subsection{Which Map Size Is Increasing?}
Recall $h(p,k)=\EE_p H_{p,k}$. Increasing the boundary at fixed depth compares two unpointed ensembles. Increasing the vertex count at fixed boundary conditions one ensemble on successive volumes.

\begin{theorem}[The Two Size Comparisons]\label{thm:summary-size}
Uniformly over $k\ge0$,
\[
 p\big(h(p+1,k)-h(p,k)\big)=2\Phi(x_{p,k})+o(1).
\]
Thus the mean increases strictly at consecutive perimeters throughout and above any fixed transition window for all sufficiently large $p$. When $p,k\to\infty$ the two gains satisfy
\[
 \frac{p}{2}\big(h(p+1,k)-h(p,k)\big)
 +\frac{h(p,k+1)-h(p,k)}{v}=1+o(1).
\]
At every fixed $p$ and $k\ge1$, the sequence $\EE_p[H_{p,k}\mid V=n]$ has infinitely many strict decreases.
\end{theorem}

\paragraph{Proof Idea.}
A comparison at $p$ and $2p$ can conceal oscillations between consecutive perimeters. Lemma~\ref{lem:regular} bounds second differences of the forest averages, permitting a passage from a secant to one boundary step in Theorem~\ref{thm:step}. Comparing adjacent depths on the same map then gives Corollary~\ref{cor:complement}. At exact volume the mechanism changes. In Theorem~\ref{thm:exact} a power of $V$ has infinite expectation, yet multiplying it by the address entropy gives finite expectation. Large volume can be concentrated in just one address.

\paragraph{Two Ways to Increase Size.}
At the center of the transition one extra generation yields half its usual gain, while a unit increase in $p$ adds about $1/p$ nats on average. The sign can fail repeatedly when the boundary is held fixed and one conditions on more vertices. Even at a growing boundary, the leading term $2\Phi(x_{p,k})$ tends to zero for every fixed $k$. The next result decides the sign on that smaller scale.

\subsection{The Fixed-Depth Transition}
Use a single address for the vertices of each stopped gasket. The comparison below already appears when the address records only the first enclosing loop.

\begin{theorem}[The Fixed-Depth Sign]\label{thm:summary-fixed}
At each fixed integer $k\ge1$, for all sufficiently large $p$,
\[
 \begin{array}{lll}
 h(p,k)<h(p+1,k)<\EE H_k &\text{if}&8/3<\kappa\le24/7,\\[2pt]
 h(p,k)>h(p+1,k)>\EE H_k &\text{if}&24/7<\kappa<4 .
 \end{array}
\]
\end{theorem}

\paragraph{Proof Idea.}
Theorem~\ref{thm:fixed} compares two finite-size effects. Lemma~\ref{lem:point5} matches a discrete equation for pointed maps to an integral equation using two distinct powers. Lemma~\ref{lem:vol5} translates the answer back to volume. For one loop the resulting positive correction competes with the entropy lost by grouping all the exterior vertices together. Lemma~\ref{lem:split5} compares the coefficients even at equality of the powers. Lemma~\ref{lem:propagate5} carries the sign through the remaining generations with control of the first difference at each step.

\paragraph{Consequences for Extrapolation.}
At $\kappa=3$ a sufficiently large map underestimates the fixed-depth disk mean, whereas at $\kappa=18/5$ it overestimates it. In the second case the same map ensemble eventually has the opposite perimeter comparison when the depth is near the transition in Theorem~\ref{thm:summary-size}. At the threshold $\kappa=24/7$, there is a further distinction. Recording each stopped vertex individually reverses the fixed-depth sign (Corollary~\ref{cor:opposite}). Thus the same continuum observable can be approached from opposite sides even with two consistent recording rules. Figure~\ref{fig:sign5} uses the grouped convention throughout.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \fill[mint] (0,.05) rectangle (6.86,1.06);
 \fill[sand] (6.86,.05) rectangle (12,1.06);
 \node[tealref] at (3.43,.58) {Mean increases $\nearrow$};
 \node[umber] at (9.43,.58) {Mean decreases $\searrow$};
 \draw[slate,->] (-.15,0)--(12.6,0) node[right] {$\kappa$};
 \foreach \x/\n in {0/{8/3},3/3,6.86/{24/7},8.4/{18/5},12/4}
  {\draw[slate] (\x,.02)--(\x,-.09) node[below] {$\n$};}
 \draw[tealref,thick] (6.86,.04)--(6.86,1.12);
 \filldraw[tealref] (6.86,0) circle(2pt);
 \foreach \x in {0,12} \filldraw[slate,fill=white] (\x,0) circle(2pt);
 \node[ink] at (6,1.48) {Fixed positive depth, one address per stopped gasket};
\end{tikzpicture}
\caption{The sign of $h(p+1,k)-h(p,k)$ for sufficiently large $p$ at each fixed $k$. The filled point belongs to the increasing regime. The two endpoints are excluded.}
\label{fig:sign5}
\end{figure}

\paragraph{A Bias Correction from One Map.}
At $\kappa=24/7$, let $H^+_{p,k}$ be the entropy when a vertex whose address stops before depth $k$ is identified individually. Compute both statistics on the same decorated map. With $\omega_*\simeq .31959$ at every fixed $k\ge1$, Corollary~\ref{cor:mix6} gives
\[
 \EE_p\!\left[\omega_*H_{p,k}+(1-\omega_*)H^+_{p,k}\right]
 =\EE H_k+O_k\!\left(p^{-1/3}(\log p)^{k-1}\right).
\]
Each separate bias is of order $p^{-1/3}(\log p)^k$. The cancellation saves a factor of $\log p$ in the mean. The same weight reappears in the speed at which the reversal emerges above $24/7$.

\Needspace{16\baselineskip}

\subsection{The Reversal Depth at Both Ends of the Interval}\label{sec:intro-limits}

Theorem~\ref{thm:principal} says that the perimeter difference of the mean changes sign once. Where is this depth relative to the transition on the map? By Theorem~\ref{thm:first6}, $q_\kappa$ is strictly between $\tan(\pi(3\beta-1))/\pi$ and $\lambda$. To quantify the separation, put $\theta=3\beta-1$, $\delta=1-2\beta$ and recall $\beta=3/2-4/\kappa$.

\begin{theorem}[Onset and Half the Transition Depth]\label{thm:summary-first6}
For the grouped model of Theorem~\ref{thm:principal}, let $q_\kappa$ be the limiting ratio of the first positive depth to $\log p$. Then
\begin{align*}
 q_\kappa&=\frac{\theta}{1-\omega_*}+O(\theta^2)
    &&(\kappa\downarrow24/7),\\
 \frac{q_\kappa}{\lambda}&=\frac12+O(\delta|\log\delta|)
    &&(\kappa\uparrow4),
\end{align*}
where $\omega_*\simeq .31959$ is the weight of the grouped rule in the bias cancellation of Corollary~\ref{cor:mix6}. In each limit $p$ tends to infinity first.
\end{theorem}

\paragraph{Proof Idea.}
In the one-split formula \eqref{eq:dual6} a small power competes with the logarithmic entropy lost on the gasket. As $\theta\downarrow0$ the combination $(p^\theta-1)/\theta$ retains both terms. Their balance gives the onset constant in Theorem~\ref{thm:onset7}. At the other endpoint, successive powers of $t^\delta$ coalesce in the integral for one split. Lemma~\ref{lem:uniform7} keeps their full geometric sum. Theorem~\ref{thm:edge7} identifies the zero of the resulting series by telescoping. The common input at both endpoints is Corollary~\ref{cor:sharp8}, which identifies the logarithmic cost with bounded error.

\paragraph{A Sign Invisible in the Gaussian Limit.}
At $k=k_{\rm first}(p)$ the positive difference is $o(1/p)$ by Theorem~\ref{thm:summary-size}, since $q_\kappa<\lambda$. Nevertheless Theorem~\ref{thm:principal} guarantees a positive difference at every later depth. For instance, $\kappa=40/11$ gives $\beta=2/5$, $.2312<q_\kappa<\lambda\simeq .97966$, and the exploratory quadrature of Table~\ref{tab:split7} gives $q_\kappa\simeq .31057$. Near four the two depth scales both diverge in units of $\log p$, with their ratio tending to $1/2$. Figure~\ref{fig:half7} distinguishes the two endpoint results from numerical estimates in the interior.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, font=\small]
 \fill[mist] (0,0) rectangle (12,3.6);
 \draw[white,thick] (0,1.2)--(12,1.2) (0,2.4)--(12,2.4);
 \draw[dashed,slate] (0,3)--(12,3);
 \foreach \x/\t in {0/{1/3},2.4/{.367},4.8/{.400},7.2/{.433},9.6/{.467},12/{1/2}}{
  \draw[slate] (\x,0)--(\x,-.08) node[below] {$\t$};}
 \foreach \y/\t in {0/0,1.2/{.2},2.4/{.4},3/{.5}}{
  \draw[slate] (0,\y)--(-.08,\y) node[left] {$\t$};}
 \draw[->,ink] (0,0)--(12.65,0) node[right] {$\beta$};
 \draw[->,ink] (0,0)--(0,3.94) node[above right] {$q_\kappa/\lambda$};
 \draw[tealref,thick] (0,0)--(1.4, .933);
 \node[tealref,align=left,anchor=west] at (.34,2.08) {Onset at $24/7$};
 \draw[tealref,->] (1.23,1.85)--(.88,.83);
 \foreach \x/\y in {0.48/0.298464,1.92/0.999771,4.8/1.9021212,6.96/2.3425146,9.12/2.6672496,10.56/2.8412184,11.28/2.9200992}
  \fill[umber] (\x,\y) circle (2.4pt);
 \draw[tealref,line width=1.2pt,fill=white] (0,0) circle(3pt) (12,3) circle(3pt);
 \node[tealref,anchor=east] at (11.9,3.34) {Limit $1/2$ as $\kappa\uparrow4$};
 \fill[umber] (7.35,.54) circle (2.4pt);
 \node[anchor=west,umber] at (7.50,.54) {Numerical estimates};
\end{tikzpicture}
\caption{The first increase as a fraction of the Gaussian transition depth. Open circles mark the proved limiting values. The short segment is the tangent from Theorem~\ref{thm:onset7}. The dots use the quadrature of Table~\ref{tab:split7}, with one further estimate at $\beta=.49$ (ratio $.48668$). They do not establish monotonicity.}
\label{fig:half7}
\end{figure}

\subsection{Why Disks?}\label{sec:scope}
The area construction in Section~\ref{sec:bulk} is local, and the cutting rule in Section~\ref{sec:cuts} applies whenever its stated hypotheses hold. The distributional theorems use more. They require the ordinary disk law, regeneration inside loops and the area law at fixed perimeter. The map boundary then supplies an exterior from which the address starts.

A related single cut illustrates the role of the boundary data. In the author's work on a boundary-rooted $\mathrm{SLE}_\kappa(\rho)$ bubble \cite[\S\S4.6, 5]{WuBubble}, the bubble surrounds a marked bulk point. With the insertions specified there, cutting produces a marked disk inside and a surface of weight $\rho+2$ outside. The welding formula integrates the product of the two measures over the common seam length. For nested loops we need a further input, namely the joint law of the disks inside an entire generation and the possibility of repeating the cut.

There is a useful marked case. In the notation of Ang, Sun and Yu \cite[Definition 2.17]{ASY}, the thick triangle $\mathrm{QT}(W_1,W_2,W_3)$ has boundary charges $\beta_i=\gamma+(2-W_i)/\gamma$. At $(2,2,2)$ these are the three ordinary insertions $\gamma$. After disintegrating at total perimeter one and normalizing, the deterministic factors cancel. Transporting the three marks to the circle gives precisely the law of \cite[Definitions 5.3 and 5.7]{HL}. Forgetting the marks gives the disk studied here. Consequently all the statements about area addresses on this disk hold for this triangle when the marks play no role in the exploration. This argument does not identify the laws for general weights or for conditioning on the three side lengths.

For a sphere there is no exterior boundary and no disk conformal radius on the entire surface. A root, a reference geometry and a law for the first cut must be specified before a comparable reconstruction statement can be made. The construction of spheres with holes from CLE on a disk by Sun, Wu and Xu \cite{SWX} is relevant to that question. An annulus instead has two boundary components and a conformal modulus. For both geometries the drift and the law seen from an area point require a separate analysis. Figure~\ref{fig:surfaces6} illustrates the difference.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[scale=1.02,font=\small]
\begin{scope}[shift={(0,0)}]
 \filldraw[mint,draw=tealref,thick] (0,0) circle (1.14);
 \draw[thick,umber] (-.18,.17) ellipse (.61 and .48);
 \draw[umber] (-.32,.28) circle (.21);
 \fill[ink] (-.34,.23) circle (1.7pt);
 \node at (0,-1.53) {Disk};
 \node[slate] at (0,-1.98) {\footnotesize one exterior};
\end{scope}
\begin{scope}[shift={(3.36,0)}]
 \fill[mint] (0,0) circle (1.14);
 \draw[very thick,tealref] (90:1.14) arc (90:210:1.14);
 \draw[very thick,umber] (210:1.14) arc (210:330:1.14);
 \draw[very thick,slate] (330:1.14) arc (330:450:1.14);
 \foreach \a in {90,210,330} \fill[ink] (\a:1.14) circle (2.6pt);
 \node at (0,.03) {$(2,2,2)$};
 \node at (0,-1.53) {Triangle};
 \node[slate] at (0,-1.98) {\footnotesize three boundary marks};
\end{scope}
\begin{scope}[shift={(6.9,0)}]
 \filldraw[mist,draw=slate,thick] (0,0) circle (1.14);
 \filldraw[white,draw=slate,thick] (0,0) circle (.44);
 \draw[umber,<->] (.44,0)--(1.14,0);
 \draw[dashed,tealref,thick] (0,0) circle (.78);
 \node at (0,-1.53) {Annulus};
 \node[slate] at (0,-1.98) {\footnotesize two boundaries};
\end{scope}
\begin{scope}[shift={(10.18,0)}]
 \filldraw[mist,draw=slate,thick] (0,0) circle (1.14);
 \draw[slate!65] (0,0) ellipse (.44 and 1.14);
 \draw[slate!65] (-1.14,0) arc (180:360:1.14 and .36);
 \draw[dashed,slate!65] (-1.14,0) arc (180:0:1.14 and .36);
 \draw[thick,umber] (0,.45) ellipse (.77 and .29);
 \fill[ink] (-.13,.60) circle (1.9pt);
 \node at (0,-1.53) {Sphere};
 \node[slate] at (0,-1.98) {\footnotesize no exterior};
\end{scope}
\end{tikzpicture}
\caption{Which surface carries the address? On the disk a point has a first enclosing loop. A quantum triangle is a disk with three distinguished boundary points. At weights $(2,2,2)$ one can forget those marks here. On the annulus a loop can separate the two boundaries, and on the sphere a choice is needed to say which side is inside. These are topological schematics. Euclidean sizes do not indicate quantum areas.}
\label{fig:surfaces6}
\end{figure}

\Needspace{15\baselineskip}
\section{Background and Related Work}\label{sec:background}
\subsection{Notation and the Three Sampling Laws}
All entropies use natural logarithms. The same depth is sometimes denoted by $n$ in an argument about the perimeter martingale and by $k$ when the half-perimeter varies. A word $u$ in the nesting tree indexes one cell. We always use a different symbol for the loop fugacity $\mathfrak n$. A superscript $\bullet$ refers to the last row of Table~\ref{tab:three}.

\begin{table}[!ht]
\centering\small
\caption{A map with $V$ vertices, $G$ of them on the outer gasket. The density in the middle column is relative to the ordinary map, after forgetting the point.}
\label{tab:three}
\begin{tabular}{@{}p{.29\linewidth}p{.29\linewidth}p{.35\linewidth}@{}}
\toprule
Law & Density on maps & What is being sampled\\
\midrule
$\mathbb P_p$ & $1$ & Loop entropy on an ordinary Boltzmann map.\\
$\mathbb Q_p$ & $G/\mathbb E_p G$ & A gasket vertex. Use the iid forest and then fill the holes.\\
$\mathbb P_p^\bullet$ & $V/\mathbb E_p V$ & A vertex of the whole map. Use its nesting count $N$.\\
\bottomrule
\end{tabular}
\end{table}

On the continuum side $\PP$ is the ordinary disk law with its independent decoration, $\PP^{(s)}$ weights by the $s$th power of the area, and $\widehat\PP$ adds the area point to $\PP^{(1)}$. Quantum area in a cell is $A_u$ and its quantum length is $\ell_u$. Their discrete counterparts are the vertex count $V_u$ and the half-perimeter $\chi_u$. The mean transform of the relative lengths is $m$, while $m_V(p)$ denotes a mean volume. The same letter $h$ is used for a field in a chart, a face weight in the map law and the mean entropy $h(p,k)$ with two arguments. The context and arguments distinguish them.

\begin{table}[!htb]
\centering\small
\caption{Parameters that connect the map and the disk. The last column specializes the formulas to $\kappa=3$. At this parameter the mean increases with perimeter at each fixed positive depth for sufficiently large maps.}
\label{tab:param7}
\begin{tabular}{@{}p{.39\linewidth}p{.40\linewidth}l@{}}
\toprule
Quantity & General formula & $\kappa=3$\\
\midrule
LQG parameter & $\gamma=\sqrt\kappa$ & $\sqrt3$\\
Inverse gamma shape & $a=4/\kappa$ & $4/3$\\
Loop weight & $\mathfrak n=2\cos(\pi(a-1))$ & $1$\\
Stable index for the gasket & $\alpha=a+1/2$ & $11/6$\\
Power in the pointed equation & $\beta=2-\alpha$ & $1/6$\\
Conformal-radius coefficient & $\delta_\gamma=2-\kappa/2$ & $1/2$\\
Entropy rate & $v=2\pi\tan(4\pi/\kappa)$ & $2\pi\sqrt3$\\
Gaussian depth coefficient & $\lambda=2/v$ & $1/(\pi\sqrt3)$\\
\bottomrule
\end{tabular}
\end{table}

For example, the angle in the loop weight can also be written as $\pi(1/2-\beta)$. Consequently $\mathfrak n/2=\sin(\pi\beta)$ and $\lambda=\tan(\pi\beta)/\pi$. In Sections~\ref{sec:fixed} and~\ref{sec:where} we write $\delta=1-2\beta$. This exponent is distinct from the coefficient $\delta_\gamma$ of the conformal correction in Table~\ref{tab:param7}.

\subsection{What Is Revealed by an Exploration}
There are two uses of independence in the construction. The CLE is sampled independently of the original field. Once the decorated disk has been cut, the interiors have a product law conditional on the appropriate perimeter data. Passing between the two descriptions changes the conditioning. For example, revealing all the lengths through level $n$ leaves the level-$n$ areas random. Revealing the full field and the loop domains fixes these areas, but leaves the next loop ensembles to be drawn. Table~\ref{tab:conditioning} records the information retained in the different arguments.

\begin{table}[ht]
\centering\small
\caption{Information used for different calculations. A reduced disk has its perimeter rescaled to one.}
\label{tab:conditioning}
\begin{tabular}{@{}p{.18\linewidth}p{.32\linewidth}p{.425\linewidth}@{}}
\toprule
Information & What is known & Randomness used in the proof\\
\midrule
$\FF$ & Original unmarked surface & Resample the decoration to recover $T_D$.\\
$\LL_n$ & Ranked perimeter tree to depth $n$ & Reduced disks at depth $n$ are independent copies of the unit disk.\\
$\mathcal G_n$ & Marked field and loops to depth $n$ & Further CLEs are conditionally independent. Child surfaces are already known.\\
$\sigma(A)$ & Total quantum area & The residual spread of $T_D$ has a density.\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Where the New Questions Enter}
\paragraph{Area Derivatives.}
For Gaussian multiplicative chaos (GMC) we refer to Rhodes and Vargas \cite{RV} and Berestycki \cite{Ber}. Sheffield and Wang \cite{SS} establish a simultaneous coordinate correspondence. Jego \cite{Jego} supplies local derivatives of chaos. The entropy term in quantum Mabuchi energy studied by Lacoin, Rhodes and Vargas \cite{LRV} is a particularly close motivation for a logarithmic finite part. One must specify the background metric, the compensation and the treatment of the boundary before comparing values. We make no identification of the complete energies. Holden and Lehmkuehler \cite[Theorem 6.1]{HL} already use the conformal-radius power in \eqref{eq:bulkintro} and evaluate its mean. Here we identify a conditional projection at the random surface, differentiate it on the whole disk and recover the derivative from observed cells.

\paragraph{The Perimeter Tree.}
Uniform convergence of analytic branching martingales goes back to Biggins \cite{Biggins}. Chen, Curien and Maillard \cite{CCM} give the cascade and its moment transform. The area and length laws that connect the tree to the disk are recorded in \cite{ARS,ACSW,AG}. Our use of the tree requires separate estimates for a marked sum over countably many cells, differentiation under the surface projection, and a uniqueness argument. For smoothness, there is a substantial literature on recursive distributional equations, for example Leckey \cite{Leckey}. Here even the conditional characteristic functions of the descendants depend on random surfaces. A band of first-generation lengths provides an integrable bound on their product.

\paragraph{The Map Observable.}
Borot, Bouttier and Duplantier \cite[Proposition 2.3]{BBD} study the number of nested loops separating marks or boundary components and give a depth CLT. For rigid quadrangulations Bouttier \cite[Theorem 3.3]{Bou} records the one-vertex CLT at perimeter $2p$. His coefficients $\mathfrak n/(\pi\sqrt{4-\mathfrak n^2})$ and $4\mathfrak n/(\pi(4-\mathfrak n^2)^{3/2})$ are exactly $\lambda$ and $\sigma^2$ in \eqref{eq:constants}. We distinguish the sampling laws in Table~\ref{tab:three} and derive the estimates we need under whole-map pointing from the exact generating function. We measure the information in the entire distribution of addresses on each sampled map, first at fixed depth and then as the depth grows. A\"id\'ekon, Da Silva and Hu \cite{ADH} prove the scaling limit of the total number of vertices. Entropy requires control near zero both for the normalizing volume and for every unresolved cell. Budd \cite[Theorem 5]{Budd} computes the generating function for the count at a single vertex under the pointed law. For fixed depth we use the forest estimate of Lemma~\ref{lem:small} to control inverse volume and the cascade power sums to control omitted cells. For growing depth we compare capped counts in the pointed model and return to the ordinary map using centered sums over a generation. For the increment at consecutive sizes we need additional regularity of forest averages. That increment cannot be read off from the limit at a fixed ratio of sizes.

\paragraph{The Unique Reversal.}
The same generating exponent that governs the one-vertex law also enters the answer at logarithmic depths. Precise-deviation estimates based on analytic generating functions are classical, see for example F\'eray, M\'eliot and Nikeghbali \cite{FMN}. The series in Section~\ref{sec:where} has signed coefficients. Its leading factor can vanish, and a second power meets the leading power at a smaller depth. We treat these two effects separately. The model-dependent quantity is a weighted sum of one-split entropies in \eqref{eq:dual6}. For comparison, Kammerer \cite{Kam} identifies the stable gaskets of the critical $O(2)$ model. Here $\mathfrak n$ stays strictly below two while the perimeter tends to infinity. The upper endpoint analysis then lets $\mathfrak n\uparrow2$ along the dilute curve. This order of limits is part of the half-depth assertion.

\paragraph{Two Comparisons with Classical Entropy.}
The Shannon chain rule explains the effect of refinement in Section~\ref{sec:cuts}. It gives no sign after subtracting the linear growth. Section~\ref{sec:tilt} obtains the strict sign using stationarity at an area point. The increase of differential entropy along normalized iid sums \cite{ABBN,Barron} concerns a different parameter. It applies here after we show that a single exploration error on a fixed disk has finite differential entropy. We use the classical theorem only for those iid sums.

\begin{table}[ht]
\centering\small
\caption{Different ways of increasing the available information.}
\label{tab:limits}
\begin{tabular}{@{}p{.25\linewidth}p{.325\linewidth}p{.35\linewidth}@{}}
\toprule
Parameter increased & Quantity & Conclusion\\
\midrule
Nesting depth $k$ & $\EE H_k-kv$ & Strict increase on the ordinary disk\\
Map perimeter $2p$ & $H_{p,k}$ at fixed depth & Convergence in law and moments\\
Consecutive $p,p+1$ & Mean at fixed $k\ge1$ & Eventual sign changes at $\kappa=24/7$\\
Consecutive $p,p+1$ & Mean in the depth transition & Strict increase for large $p$\\
Depth at fixed large $p$ & Sign of $\Delta h$, $\kappa>24/7$ & One reversal before the Gaussian window\\
Exact volume $n$ & Mean given $V=n$, fixed $p,k\ge1$ & Infinitely many decreases\\
Depth at fixed $p$ & $H_{p,k}$ & Refinement, bounded by $\log V$\\
Vertex samples $m$ & Mean empirical entropy & Increase to the map entropy\\
Independent CLE draws & Standardized error of the sum & Decreasing relative entropy to the normal law\\
\bottomrule
\end{tabular}
\end{table}

\noindent
Sections~\ref{sec:bulk} and~\ref{sec:cuts} are local and deterministic where possible. Sections~\ref{sec:disk}--\ref{sec:projection} establish Theorem~\ref{thm:recon}. Section~\ref{sec:density} proves both density results. Section~\ref{sec:tilt} proves the strict sign. Sections~\ref{sec:maps}--\ref{sec:perimeter-size} proceed from the fixed-depth limit to growing depths and the two size comparisons. Section~\ref{sec:fixed} computes the first correction at every fixed positive depth. Section~\ref{sec:where} counts the reversals for $\kappa>24/7$ and evaluates the first depth near both endpoints. Proposition~\ref{prop:down7} and Theorem~\ref{thm:single8} give uniqueness throughout this range. Section~\ref{sec:pred} returns to statistical questions on the disk. Appendix~\ref{sec:cert8} gives the transform estimates used for both the uniqueness proof and the endpoint laws.

\section{A Derivative with a Conformal Correction}\label{sec:bulk}
For a positive differentiable function $B$ near one define
\begin{equation}\label{eq:operator}
 \sg[B]=\log B(1)-\frac{B'(1)}{B(1)}
       =-\left.\partial_q\log(B(q)/B(1)^q)\right|_{q=1}.
\end{equation}
It adds under products, is invariant under $B\mapsto c^q B$ and changes by $\log c$ under $B\mapsto cB$, for $c>0$. These follow from the ordinary product rule. For $\sum p_j^q$ it gives Shannon entropy. For a probability $Q_0$ and a density $w$ of finite positive mass, the choice $B(q)=Q_0(w^q)$ gives $-\KL(wQ_0/Q_0(w)\Vert Q_0)$. Both calculations follow by differentiation. For the latter the left derivative suffices, with infinite cost allowed, by monotone convergence of the secants on $w>1$ and domination for $0\le w\le1$. The convention is $0\log 0=0$. The bulk derivative need not have either sign.

\subsection{A Local Finite Part}
Suppose on an interior patch $h=X+f$ with $X$ a centered Gaussian generalized function of covariance $\log(1/|z-w|)+g(z,w)$, $g$ smooth, and $f$ deterministic smooth. Take a smooth compactly supported nonnegative radial mollifier $\varrho$ of integral one and write $L_\delta=\log(1/\delta)+\iint\log(1/|u-v|)\varrho(u)\varrho(v)\dd^2u\dd^2v$. Define
\[
 M_{t,\delta}=\exp(t h_\delta-t^2L_\delta/2)\dd^2z .
\]
This normalization agrees in the limit with power-normalized circle averages by the usual uniqueness of subcritical GMC and the deterministic variance conversion \cite{Ber,RV}. For a compact set $K$ in the patch with nonempty interior write $A_\delta(t)=M_{t,\delta}(K)$, $p_\delta=\dmu M_{\gamma,\delta}/(A_\delta(\gamma)\dd^2 z)$. We have exactly
\begin{align}
 \gamma A_\delta'(\gamma)&=\int_K(\gamma h_\delta-\gamma^2 L_\delta)\dd M_{\gamma,\delta},\notag\\
 -\int_K p_\delta\log p_\delta\dd^2z+\tfrac12\gamma^2 L_\delta
 &=\log A_\delta(\gamma)-\frac{\gamma A_\delta'(\gamma)}{A_\delta(\gamma)}.\label{eq:subtraction}
\end{align}
The right hand side converges in probability to $H_0(K)=\log A-\gamma\partial_t M_t^h(K)|_\gamma/A$, $A=M_\gamma^h(K)$. Indeed the compact Wick derivative theorem \cite[Theorem 1.1]{Jego} applies to bounded tests. To convert it, multiply by
$\exp(t f_\delta+t^2(\Var X_\delta-L_\delta)/2)$, which converges uniformly on $K$ with its first parameter derivative. The Wick test operators and their derivatives are uniformly bounded from bounded measurable tests on $K$ with sup norm to $L^1$, by the uniform boundedness principle along any sequence of cutoffs, since each fixed test converges in $L^1$. Thus changing tests is legitimate. Here the derivative of a tested mass can initially be read in $L^1$. Indeed \cite[Theorem 1.1]{Jego} gives the power series for each fixed Wick test. For a changing test $w_t$, split the increment into the fixed-test increment and the Wick mass at the new parameter applied to $w_t-w_\gamma$. Its difference quotient converges in $L^1$ by uniform convergence of the test quotient, the bounded first moment of the Wick mass, and continuity on the fixed limiting test. In particular we have continuity in probability for compact tests. Positivity of $A$ justifies division.

A locally smooth random shift independent of the field can be handled by conditioning. For a random constant, even one depending on the field, multiply the entire family by $e^{tc}$ samplewise. Absolute continuity of a tilted law preserves convergence in probability. These are the extensions needed for the marked-disk chart below. We do not use arbitrary field-dependent continuous perturbations or assume a signed derivative measure of finite variation.

\subsection{Changing Coordinates}
For a conformal bijection $\psi:\widetilde D\to D$, set $\tilde h=h\circ\psi+Q\log|\psi'|$. The subcritical coordinate rule at $t$ has background charge $Q_t=2/t+t/2$. Applying that rule and shifting by the difference of charges gives
\[
 M_t^{\tilde h}=|\psi'|^{F(t)}\psi^*M_t^h,\qquad
 r_D\circ\psi=|\psi'|r_{\widetilde D}.
\]
Here $t(Q-Q_t)=F(t)$. These are equalities of measures, with pullback including the area Jacobian. Hence $N_{\widetilde D,q}=\psi^* N_{D,q}$. Differentiating the uncorrected local masses on corresponding compact sets gives $\widetilde H_0-H_0=-\dg\widetilde P(\log|\psi'|)$, with $\widetilde P$ the normalized pulled-back area. It follows that
\begin{equation}\label{eq:intrinsic}
 \sg[B_K]=H_0(K)-\dg P_K(\log r_D),\qquad
 B_K(q)=N_{D,q}(K),\quad P_K=M_\gamma^h|_K/A .
\end{equation}
A dilation forces this coefficient among corrections proportional to the average log radius. The family itself is unchanged under re-embedding. A constant field shift $c$ multiplies it by $e^{\gamma cq}$, which leaves \eqref{eq:operator} unchanged. The appearance of a derivative of chaos has a precedent in the quantum Mabuchi functional of \cite[(3.1), (3.9)]{LRV}, which also involves a Green energy. A comparison on closed surfaces requires fixing a background and matching the regularization conventions. We claim no identification with that functional here. For a whole disk we use \eqref{eq:bulkintro} directly. No interchange between a boundary exhaustion and a derivative is implicit.

For each fixed $t$ simultaneous conformal covariance on interior patches can be taken from the field--measure correspondence \cite{SS}, localized by the zero-boundary plus harmonic decomposition. Use the charge $Q_t$ there before applying the additional smooth shift. It suffices to fix a countable set of parameters, adding any prescribed finite list. For a cut independent of the field one may first condition on the decoration and work with deterministic inclusions on a countable exhaustion. In the disk theorem we use the surface functional of \cite[proof of Theorem 6.1]{HL} for every such parameter. Analytic modifications will be identified on a dense countable subset, so no simultaneous covariance claim for uncountably many parameters is needed.

\section{What an Observation Costs}\label{sec:cuts}
Two pieces of information enter a cut. The label of the piece containing the sampled point has an ordinary Shannon entropy. Changing the ambient domain also changes the conformal radius. We first separate the label algebra from the geometric correction.

\begin{proposition}[Refinement]\label{prop:refine}
Let $B=\sum_j B_j$ be a sum of positive families differentiable at one and set $p_j=B_j(1)/B(1)$. If the sum is finite, or if the mass at one is finite, $H(p)<\infty$ and the derivatives can be summed absolutely with $B'(1)=\sum B_j'(1)$, then
\[
 \sg[B]=H(p)+\sum_jp_j\sg[B_j].
\]
Here $H(p)=-\sum_jp_j\log p_j$. Identically zero terms may be deleted.
\end{proposition}
\begin{proof}
Use $\log B_j(1)=\log B(1)+\log p_j$ and $\sum p_j B'_j(1)/B_j(1)=B'(1)/B(1)$. Both series are absolutely convergent under the stated hypotheses.
\end{proof}

Let a seam split $D$ into components $U_j$ carrying the restricted field. Write $P=M_\gamma^h/A$, $p_j=P(U_j)$ and $\tau(z)=\log(r_D(z)/r_{U_j}(z))$ in $U_j$. For hyperbolic surfaces use the covering radius normalized by the disk. Then $\tau\ge0$ by Schwarz--Pick. Put $\tau=\infty$ on the seam. At each parameter for which it is null and restriction holds,
\begin{equation}\label{eq:cut-moment}
 B_*(q):=\sum_j B_{U_j}(q)=\int e^{-F(\gamma q)\tau(z)}N_{D,q}(\dd z).
\end{equation}
Radius losses add pointwise under successive cuts. A nonseparating cut leaves a single component with zero label entropy. In that case the entire change in \eqref{eq:cut} below comes from the radius term.

\begin{proposition}[Cutting]\label{prop:cuts}
Suppose $B_D,B_*$ are differentiable at one and $B_D(1)=B_*(1)=A>0$. Suppose \eqref{eq:cut-moment} holds at one and along a deterministic sequence of exponents distinct from one tending to one, and that, along the sequence,
\begin{equation}\label{eq:tau-hyp}
 N_{D,q}(\tau\wedge k)\to N_{D,1}(\tau\wedge k)\quad(k\in\N),\qquad
 N_{D,q}(e^{a\tau})=O_P(1)
\end{equation}
for some $a>0$, with finite limiting exponential integral at one. Convergence of tested masses in probability suffices. Then almost surely
\begin{align}
 \sg[B_*]-\sg_D&=\dg P(\tau),\label{eq:cut-pooled}\\
 H(p)+\sum_j p_j\sg_{U_j}-\sg_D&=\dg P(\tau)\label{eq:cut}
\end{align}
where the second line additionally assumes Proposition~\ref{prop:refine} for the children.
\end{proposition}
\begin{proof}
For $b=q-1$ set $a_b=F(\gamma q)$. The functions $(1-e^{-a_b x})/b$ tend uniformly to $\dg x$ on bounded intervals and have absolute value at most $C x e^{ax/2}$ for $x\ge0$ and small $|b|$. On $x>k$ this last bound divided by $e^{ax}$ tends uniformly to zero as $k$ grows. Truncate first, using tightness of $B_D(q)$ for the bounded part. Thus the difference quotient $(B_D(q)-B_*(q))/b$ tends to $\dg N_{D,1}(\tau)$ in probability. Its almost sure derivative limit must coincide. Apply \eqref{eq:operator} and Proposition~\ref{prop:refine}.
\end{proof}
The same proof gives the derivative of the pooled mass in probability if only the parent derivative is available. Equation \eqref{eq:cut-pooled} then uses that weaker convention. Section~\ref{sec:projection} verifies the stronger assertions for simple CLE, including the sum over all children.

\section{Two Ways to Condition a Disk}\label{sec:disk}
Return to \eqref{eq:bulkintro}. Here $F$ is the quadratic radius exponent. Throughout the rest of the paper $8/3<\kappa=\gamma^2<4$. We give the details of which law is sampled at each stage. In particular the first generation means \emph{all} the loops of a non-nested CLE. It does not mean following the loop containing an area-typical point.

\subsection{Input Laws and Normalizations}
Use the ordinary quantum disk of perimeter one in \cite[Definition 5.7]{HL}, forgetting the three boundary marks. We may work in its three-mark embedding in the unit disk and sample independent loops, since the observables are invariant under re-embedding. Conditional expectation over the decoration in this chart gives a function of the unmarked surface by conformal invariance. More precisely, let $\mathcal H$ be the field information in this marked embedding and let $\FF\subseteq\mathcal H$ be the completed information generated by the unmarked surface. For any integrable intrinsic functional, the conditional expectation given $\mathcal H$ is the integral against the independent decoration kernel. A change of representative transports that kernel and leaves the integral invariant. Thus the conditional expectation is already $\FF$-measurable. For the mass identities below one can also condition first on $\mathcal H$ and then project onto $\FF$, since the right hand sides are explicitly intrinsic. We use the measurable surface conventions of \cite[\S5]{HL}. A disk of perimeter $\ell$ is obtained by adding $(2/\gamma)\log\ell$ to the field. Thus its $B(q)$ scales by $\ell^{2q}$, its $A$ by $\ell^2$ and its $\sg$ is scale invariant.

Use $U_u$ for the interior at vertex $u$ of the nesting tree, $\ell_u$ for its quantum perimeter in the original units and $\ell_\varnothing=1$. Denote the length tree down to generation $n$ by $\LL_n$. Conditionally on $\LL_n$, the surfaces at that generation, with external data forgotten, are independent disks of the prescribed perimeters. For the first generation add a boundary root sampled by normalized quantum length and the auxiliary exploration randomness of \cite[pp.~5--7, Theorem 1.1]{MSW}. The root sampling kernel has mass one and the underlying disk is unchanged. Given the resulting exploration tree the loop interiors are independent quantum disks of the prescribed perimeters. The identification of the unmarked disk in these descriptions is reviewed after \cite[Definition 5.7]{HL}, via \cite{Cer}. The product depends only on the lengths. Rank by decreasing length, breaking ties independently, and test first on finitely many coordinates. The tower property gives the claim given the ranked lengths alone. The ordering is legitimate by the finite length moment below, which can first be proved for the unordered sum by conditioning on the full exploration tree. Iteration follows by applying the same kernel in each disk with independent new loops, testing cylinder functions and then using monotone classes. In particular the relative offspring lengths have the same law at each vertex and are conditionally independent across the current generation. Here the independence is given $\LL_n$, with no conditioning on the field, the Euclidean shapes or the child areas.

To separate the indexing from the independence of the decoration, construct all generations before ranking, for example by enumerating interiors using the first point they contain in a fixed countable dense list. Give each interior a fresh independent decoration by conformal transport. The sums and the cell of a fixed point are unchanged by ranking. For the branching calculation only, reorder by quantum length with the tie convention above. For the radius calculation, the point and its descendants are selected geometrically. Restriction of the field gives precisely the quantum surfaces in the exploration theorem. At a fixed real parameter the chaos in each interior is the restriction of the parent chaos in that chart, by locality on compact subsets. This holds conditionally on the geometric cuts by independence, then on a common event for countably many cells and parameters. The area of a child is therefore the original area of its interior. The charged mass of a child uses its own radius.

Let $A$ denote the original area, $\mu=\EE A$, and $C(q)=\EE B_D(q)$. We will use
\begin{equation}\label{eq:momarea}
 0<A<\infty\ \text{a.s.},\qquad \EE A^b<\infty\quad(-\infty<b<4/\kappa).
\end{equation}
These follow from the inverse gamma law in \cite[Proposition 2.16]{ACSW}, with the identification in \cite[Definition 5.7 and proof of Lemma 8.8]{HL}. A deterministic choice of unit for area has no effect on these bounds. The fixed-perimeter unmarked law is essential.

\begin{lemma}[Mean and Radius]\label{lem:transform}
The function $C$ is positive and real analytic near one. Write $R$ for the conformal radius at zero of the interior of the loop surrounding zero in $\DD$. For real $s$ near two,
\begin{equation}\label{eq:transform}
 m(s):=\EE\sum_{|u|=1}\ell_u^s
 =\EE R^{F(\gamma s/2)}
 =\frac{\cos(4\pi/\kappa)}{\cos(4\pi/\kappa-\pi s)}.
\end{equation}
In particular $m(2)=1$, $m'(2)=-\pi\tan(4\pi/\kappa)<0$ and
\begin{equation}\label{eq:slope}
 v=-2m'(2)=\dg\,\EE[-\log R] .
\end{equation}
\end{lemma}
\begin{proof}
In \cite[Theorem 6.1 and its proof]{HL} put $\alpha=\gamma q$. Their observable $\Psi$ is exactly $B_D(q)$, since $\alpha(Q_\gamma-Q_\alpha)=F(\alpha)$. The interval $2/\gamma+\gamma/4<\alpha<2$ contains $\gamma$ precisely in our range. They give finiteness of its mean there. For analyticity, use both identities of \cite[Proposition 5.5]{HL} with test one, boundary length one and cosmological constant zero. The two boundary length integrations in the first identity multiply by one. Up to a positive factor independent of $q$, $C(q)$ is the fixed-length partition function with bulk insertion $\gamma q$ at zero and boundary insertion $\gamma$ at one. In \cite[Definition 5.3, (5.8)]{HL}, the Green term of zero vanishes on the unit circle and the radius at zero is one. Consequently the underlying random boundary length $L_0$ with this boundary insertion is independent of $q$, and
\[
 C(q)=c_0\,\EE L_0^{\,2Q/\gamma-1-2q}
      =c_0\,\EE L_0^{\,4/\kappa-2q}.
\]
The expectation here uses the Gaussian field before the length bias. Finite moments on a real neighborhood give the holomorphic extension by domination between two endpoint powers.

Every fixed interior point is surrounded almost surely and its child-to-parent radius ratio has law $R$. This follows from conformal invariance and the surrounding-loop law \cite{SSW,HL}. Integrate first at fixed field against $N_{D,q}$, using independence and Tonelli. Thus the complement of the interiors has zero mass almost surely at each fixed $q$. Restricting to the interiors gives
\[
 \EE\sum_{|u|=1} B_{U_u}(q)= C(q)\,\EE R^{F(\gamma q)} .
\]
On conditioning on the exploration tree the left side is $C(q)m(2q)$. The radius transform of \cite[Theorem 6.1]{HL} gives the cosine formula, with the exponent as in that theorem's statement. In particular the expectation of the unordered sum is finite independently of the ranking. The sign in the radius exponent can be checked directly. For $\gamma q>\gamma$ near $\gamma$ it is positive, so the radius expectation decreases below one. This agrees with the cosine quotient and distinguishes the two orders of the charges that occur in the proof in \cite{HL}. In particular $R$ has a negative moment as $F$ crosses zero with positive derivative. Differentiate using that moment and use $4\pi/\kappa\in(\pi,3\pi/2)$ to obtain \eqref{eq:slope}.
\end{proof}

\section{An Analytic Martingale of Perimeters}\label{sec:perimeters}
The area of a cell scales as the square of its perimeter when the reduced disk is fixed. This suggests raising the perimeter to a power near two and differentiating. The next lemma controls this operation simultaneously at every generation.

For complex $s$ near two let
\[
 W_n(s)=m(s)^{-n}\sum_{|u|=n}\ell_u^s,\qquad W_0(s)=1,
\]
using real logs for positive bases. By induction the expected unnormalized sum at a real $s$ equals $m(s)^n$. Two real endpoint sums dominate the series uniformly on compact substrips, so these sums and $m$ are holomorphic there. Shrink to a neighborhood where $m$ is nonzero. The branching property makes $W_n$ a martingale for $\LL_n$ for each such $s$.

\begin{lemma}[Local Uniform Convergence]\label{lem:mart}
There exist $1<p<\min(2,4/\kappa)$, a closed disk about two of positive radius and $\rho<1$ such that $W_n$ converges to a random holomorphic function $W$ there, almost surely and with
\[
 \EE\sup_s\big(|W_n(s)-W(s)|^p+|W'_n(s)-W'(s)|^p\big)\le C_1\rho^n.
\]
Here and below a closed disk in such a statement lies inside an open domain of holomorphy.
\end{lemma}
\begin{proof}
At two, $W_1(2)=\EE[A\mid\LL_1]/\mu$ by mass conservation and the disk law. Thus it has a $p_0$ moment for some $1<p_0<4/\kappa$. Write $S(x)=\sum_{|u|=1}\ell_u^x$. For small $b>0$ both $S(2\pm b)$ have a first moment. H\"older on the sum gives
$S(2\pm\lambda b)\le S(2)^{1-\lambda}S(2\pm b)^\lambda$.
H\"older on the probability space now gives a uniform $p$ moment when $p[(1-\lambda)/p_0+\lambda]\le1$. First choose $p>1$ close enough to one that $p<p_0$ and $m(2p)<1$ by \eqref{eq:slope}. Then take a small closed complex disk on which
\begin{equation}\label{eq:contraction}
 \sup_s\EE|W_1(s)|^p<\infty,\qquad
 \sup_s\frac{m(p\re s)}{|m(s)|^p}\le\rho<1 .
\end{equation}
This uses $|\ell^s|=\ell^{\re s}$ and continuity.

For independent centered complex variables $\xi_i$, $1<p\le2$, we use
$\EE|\sum_i\xi_i|^p\le 2^p\sum_i\EE|\xi_i|^p$ for finite lists. Subtract independent copies by Jensen, insert independent random signs by symmetry, and bound the sign $p$-moment by the second moment to the power $p/2$. Subadditivity of that power proves the claim. The conditional version follows by the same calculation. Thus for marks $Z_u$ independent and centered given $\LL_n$, with a uniformly bounded conditional $p$-moment,
\begin{equation}\label{eq:mark}
 \EE\left|m(s)^{-n}\sum_{|u|=n}\ell_u^s Z_u\right|^p
 \le C_2\left(\frac{m(p\re s)}{|m(s)|^p}\right)^n.
\end{equation}
For countable sums apply the estimate to finite truncations and use Fatou. Absolute convergence for fixed $n,s$ follows by the first-moment bound and the finite expected sum at $\re s$.

Apply \eqref{eq:mark} to $W_{n+1}-W_n$, whose marks are copies of $W_1(s)-1$. Cauchy's integral formula on the bounding circle controls the supremum of the increment and its derivative on a smaller disk by a constant times the integral of its absolute value on the circle. Jensen and Tonelli give the same geometric $p$-moment bound for these suprema. The sum of the $L^p$ norms is finite. This gives almost sure locally uniform convergence, holomorphy, and the two tail bounds by Minkowski, after one further shrinkage. This is the branching martingale argument of \cite{Biggins} in the range needed here.
\end{proof}

\subsection{Projection Onto the Surface}
\begin{proposition}[Projection at the Original Field]\label{prop:projection}
For each real $q$ near one, with the same $W$ as in Lemma~\ref{lem:mart},
\begin{equation}\label{eq:projection}
 B_D(q)=C(q)\EE[W(2q)\mid\FF]\quad\text{a.s.},\qquad
 W(2)=A/\mu\quad\text{a.s.}
\end{equation}
The right side supplies a modification analytic in a complex neighborhood of one, with local supremum and first derivative in $L^p$.
\end{proposition}
\begin{proof}
Put $X_n(q)=m(2q)^{-n}\sum_{|u|=n}B_{U_u}(q)$. Successive independent decorations give a product of $n$ radius ratios, each with law $R$, at every fixed point. As in Lemma~\ref{lem:transform}, integrate at fixed field. The factors have mean $m(2q)$ after raising them to $F(\gamma q)$. Consequently
$\EE[X_n(q)\mid\FF]=B_D(q)$, including when the fixed embedding retains the original three boundary marks.

Now condition on $\LL_n$. The difference $X_n(q)-C(q)W_n(2q)$ is a sum as in \eqref{eq:mark} with centered marks distributed as $Z=B_D(q)-C(q)$. We only know $Z\in L^1$ at this point. For a truncation level $K$ use $Z\one_{|Z|\le K}-\EE[Z\one_{|Z|\le K}]$ and apply \eqref{eq:mark}. The remaining $L^1$ error is at most $2\EE[|Z|\one_{|Z|>K}]$ because the real weights are positive and their expected sum equals one. Let $n$ and then $K$ tend to infinity. Thus $X_n(q)\to C(q)W(2q)$ in $L^1$. In particular this step uses neither differentiability of the unknown disk mass nor a higher moment of $B_D(q)$ away from one. Projection proves the first identity. At $q=1$ we have $X_n(1)=A$ exactly, which gives the second.

To project analytically, integrate $W$ against the independent decoration law in the given chart. Its local supremum is integrable, so outside one null set of fields the projected function is analytic by Fubini and the contour formula. Jensen gives $L^p$ control of its local supremum and derivative. Multiply by $C$ from Lemma~\ref{lem:transform}. Agreement for each real $q$ proves the modification assertion. Simultaneous agreement on a countable dense set including one determines the derivative intrinsically. For clarity, fix rational points in the interval including one and form all Taylor coefficients at one by forward differences of orders $k$, with deterministic rational meshes tending to zero. Each coefficient is measurable in those masses. Take the Taylor sum on a smaller deterministic disk and assign zero on the measurable failure event. This is a single measurable rule for the unit-perimeter law. Define its value at perimeter $\ell$ by first reducing to perimeter one and then multiplying by $\ell^{2q}$. It agrees at every prescribed real $q$ almost surely, by the modification just proved. It applies to all the countably many children on a common event by their conditional disk laws. This avoids conditioning separately on uncountably many exceptional events indexed by length.
\end{proof}

\section{Reconstruction from the Cells}\label{sec:projection}
The projection of the perimeter martingale identifies the analytic mass. We now differentiate on the entire partition. Two issues remain for this step, namely the infinite number of cells and the unbounded radius loss near a loop.

\subsection{Differentiation Across All Cells}
\begin{proposition}[Finite Generation, Countably Many Pieces]\label{prop:generation}
Let $\tau_n(z)=\log(r_D(z)/r_{U_u}(z))$ in the generation-$n$ cell containing $z$, with value $+\infty$ elsewhere. Put $P=M_\gamma^h/A$. On one event of probability one, for every $n\ge1$,
\begin{equation}\label{eq:generation}
 H_n+\sum_{|u|=n}\frac{A_u}{A}T_{U_u}-T_D=\dg P(\tau_n).
\end{equation}
The sums converge absolutely and all three terms on the left are integrable.
\end{proposition}
\begin{proof}
At fixed $n$, use the modifications of Proposition~\ref{prop:projection}. On a small closed disk $|q-1|\le\delta$, the conditional expectation given $\LL_n$ of the sum of the suprema of $|B_{U_u}(q)|$ is at most
\[
 C_3\sum_{|u|=n}\big(\ell_u^{2-2\delta}+\ell_u^{2+2\delta}\big).
\]
The conditional disk law, scaling and the integrable supremum on the unit disk give this estimate. Its mean is finite by \eqref{eq:transform}. Thus the analytic sum converges absolutely uniformly almost surely, and its derivatives can be summed absolutely on a smaller disk by Cauchy. Also $\EE\sum A_u^{1\pm\delta}=\EE[A^{1\pm\delta}]\,m(2\pm 2\delta)^n<\infty$. Hence $\sum A_u|\log A_u|<\infty$ and $H_n<\infty$ almost surely. At one the mass sum equals $A$.

Fix a deterministic sequence $q_j\ne1$ tending to one inside the smaller interval. The measures $N_{D,q_j}$ converge weakly in probability on the open disk to $N_{D,1}$. In fact Section~\ref{sec:bulk} gives convergence on each continuous compact test in the three-boundary-mark embedding. The pinned Gaussian has smooth covariance remainder on interior patches, the insertion drift is smooth there, and the perimeter tilt and random additive constant are allowed by Section~\ref{sec:bulk}. The deterministic radius factors converge uniformly on compact sets. Take a subsequence converging almost surely on a countable convergence-determining family for vague convergence and in total mass by Proposition~\ref{prop:projection}. Positivity and convergence of total masses upgrade vague to weak convergence. Every subsequence admits this further extraction. This also works on the joint space with the decoration.

The function $\tau_n\wedge k$ is bounded continuous for each realization. At a point of the complement of the interiors, use $r_U(z)\le4\operatorname{dist}(z,\partial U)$ even for varying cells and continuity of the positive parent radius. The preceding subsequence argument thus gives convergence on these random tests. For small $a_0>0$,
\[
 \EE N_{D,q}(e^{a_0\tau_n})=C(q)(\EE R^{-a_0})^n
\]
by integration over the loops first. This is uniformly bounded near one for each fixed $n$. The complement is null simultaneously at one and the sequence by the same conditioning. Hence Proposition~\ref{prop:cuts} applies to the analytic sum and gives \eqref{eq:generation}, as the common centering cancels.

For integrability, $A\sg_D=A\log A-B_D'(1)$ has a moment of order $p>1$ by \eqref{eq:momarea} and Proposition~\ref{prop:projection}, decreasing $p$ if necessary. Thus the same holds for $Y=A T_D$. Then $T_D$ is integrable by H\"older and inverse moments. Conditionally on $\LL_n$, $\sum A_u|T_{U_u}|$ is distributed as a sum with weights $\ell_u^2$ and marks $|Y|$. Its conditional $L^p$ norm is at most $\|Y\|_p W_n(2)$, integrable to power $p$ by Lemma~\ref{lem:mart}. Divide by $A$ using H\"older again. Finally $\EE[P(\tau_n)\mid\FF]=n\EE[-\log R]$ by Tonelli. This proves integrability of $H_n$ from the identity. Also $\EE[A H_n]<\infty$, either by multiplying the identity by $A$, or directly from $A H_n=A\log A-\sum A_u\log A_u$ and the preceding moment bounds. Intersect the full events over $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:recon}]
Take conditional expectations of \eqref{eq:generation} given the surface and use \eqref{eq:slope}. For $n=1$ the projected identity gives \eqref{eq:rec} with $J=T$, since all terms before and after multiplication by $A$ are integrable. The pull-out formula for the unbounded factor follows by first restricting to $\{1/j\le A\le j\}$ and exhausting. For every $n$,
\begin{equation}\label{eq:error}
 \EE[H_n\mid\FF]-nv-T_D
   =-\EE\left[A^{-1}\sum_{|u|=n} A_u T_{U_u}\ \middle|\ \FF\right].
\end{equation}
Conditionally on $\LL_n$ the numerator is a weighted sum with weights $\ell_u^2$ and independent marks of law $Y$. They are centered because of the area-biased constant in $T$. Choose $p$ close enough to one that $\EE |Y|^p<\infty$ and $m(2p)<1$. Equation \eqref{eq:mark} bounds the $p$-moment of the numerator by $C_4 m(2p)^n$. Hence the $L^1$ norm after division and projection is at most $C_4^{1/p}\|A^{-1}\|_{p/(p-1)}m(2p)^{n/p}$. Summability gives almost sure convergence as well, by Tonelli.

For uniqueness we use the area-multiplied equation as stated. If $\EE[A|J_D|]<\infty$, the absolute sum in that equation has mean $\EE[A|J_D|]$ by the conditional disk law and $m(2)=1$. Integrability of the expression divided by $A$ would require a further argument for an arbitrary candidate. Let $J$ be the difference of two centered solutions. Iterate with independent fresh cuts to get
\[
 A J_D=\EE\left[\sum_{|u|=n} A_u J_{U_u}\ \middle|\ \FF\right].
\]
Indeed the child identity holds for almost every child by the length disintegration. Conditional integration of fresh cuts uses only that child's surface. At every step $\EE\sum A_u|J_{U_u}|=\EE[A|J_D|]$, justifying the iteration. Conditional on lengths the numerator has centered integrable marks of law $A J_D$. Truncation and recentering as in Proposition~\ref{prop:projection} send the sum to zero in $L^1$. Thus $J_D=0$ almost surely. Without centering, additive constants are exactly the ambiguity within this class.
\end{proof}

\subsection{One Exploration and Its Radius Loss}
\begin{corollary}[One Exploration and Its Projection]\label{cor:single}
Let $c_A=\EE[A\log A]/\mu$. On the decorated disk,
\begin{align}
 H_n-nv&\longrightarrow L:=\log A-c_A-2W'(2)/W(2),\qquad
 \EE[L\mid\FF]=T_D,\label{eq:single}\\
 \dg\big(P(\tau_n)-n\EE[-\log R]\big)&\longrightarrow L-T_D.\label{eq:radiusfluct}
\end{align}
Both limits hold almost surely and at an exponential rate in $L^1$.
\end{corollary}
\begin{proof}
For complex $q$ near one set $Y_n(q)=m(2q)^{-n}\sum_{|u|=n}A_u^q$. Given $\LL_n$, the marks after factoring out $\ell_u^{2q}$ are copies of $A^q$. Choose the neighborhood and $p$ in \eqref{eq:contraction} so that $p\re q<4/\kappa$. The marks have a uniformly bounded $p$-moment. The two real endpoint bounds as in Proposition~\ref{prop:generation} give holomorphy. Apply \eqref{eq:mark} to $Y_n(q)-\EE[A^q]W_n(2q)$ and then the Cauchy estimate of Lemma~\ref{lem:mart}. The derivative at one tends exponentially fast in $L^p$ to
$\EE[A\log A]W(2)+2\mu W'(2)$.
Since $Y_n(1)=A$ and
$Y'_n(1)=\sum A_u\log A_u+nvA$,
we have $H_n-nv=\log A-Y'_n(1)/A$. Use \eqref{eq:projection}, inverse moments and summability to prove the first convergence. Projection in $L^1$ and Theorem~\ref{thm:recon} identify the conditional mean. As a check, differentiating \eqref{eq:projection} in $L^p$ gives $B_D'(1)=C'(1)A/\mu+2\mu\EE[W'(2)\mid\FF]$. Since $\EE W(s)=1$, also $\EE B_D'(1)=C'(1)$. Substituting into $T_D$ cancels $C'(1)$ exactly. Subtract $nv$ in \eqref{eq:generation} and use the same unprojected bound on the weighted remainder as in \eqref{eq:error} to get \eqref{eq:radiusfluct}.
\end{proof}
The limit separates the observable recoverable on the original disk from a conditionally centered term. We will see below that this term cannot vanish on almost every decoration of a typical disk.

\section{Information Beyond Total Area}\label{sec:density}
The reconstruction theorem leaves open how much of the answer is determined by total area. First we vary the field with the marked chart fixed. We then keep the field fixed and vary the exploration. These two operations separate the three observations in Theorem~\ref{thm:summary-density}.

\begin{theorem}[A Density for Area and Surface Entropy]\label{thm:density}
Under the unmarked perimeter-one disk law of Theorem~\ref{thm:recon}, the pair $(A,T_D)$ is absolutely continuous with respect to plane Lebesgue measure. In particular, for almost every area under this law, the conditional distribution of the centered observable has a density.
\end{theorem}
\begin{proof}
We use finite-dimensional translations of the field. For related density arguments for spectral observables of Liouville Brownian motion see \cite{Cai,CaiInfo}. Here a derivative in the chaos parameter supplies a particularly simple test for full rank.

In the three-boundary-mark chart take disjointly supported, nonzero, nonnegative smooth interior bumps $f,g$. Set $w_1=f$, $w_2=f^2$, $w_3=g$, and $u=\sum_{i=1}^3 t_i w_i$. Adding any such $u$ to the fixed-perimeter field gives an equivalent law. Indeed before the boundary length weighting it is a Cameron--Martin translation of the free field pinned by boundary mean. Its trace vanishes and its Dirichlet energy is finite. In detail the field in \cite[Definition 5.3]{HL} is obtained from a boundary-mean-zero Neumann GFF by adding the deterministic boundary charges, tilting by a power of the finite positive boundary length, and subtracting $(2/\gamma)$ times its logarithm. A translation supported strictly inside is a Cameron--Martin vector in that pinning. It leaves all sufficiently fine boundary approximations unchanged. Hence the map used in the last step intertwines the translations almost surely for each deterministic shift. Equivalence survives the positive tilt, the normalization and the projection forgetting the marks. No transformation of a field chosen canonically on the quotient is assumed.

Write $A[w]=N_{D,1}(w)$ and $D[w]=\partial_q N_{D,q}(w)|_{q=1}$ for compact smooth tests, with $D[1]=B_D'(1)$. Use a subscript $u$ for evaluation after translation. For each deterministic $u$, the shift rule at a countable sequence through one and Section~\ref{sec:bulk} give
\begin{align*}
 A_u[1]&=A+A[e^{\gamma u}-1],\\
 D_u[1]&=D[1]+D[e^{\gamma u}-1]+\gamma A[u e^{\gamma u}].
\end{align*}
In the second identity take the difference quotient of the compactly supported change. The varying test quotient converges uniformly on its support, and the local positive masses are tight. For a compact smooth test $w$ the formulas read
\[
 A_u[w]=A[w e^{\gamma u}],\qquad
 D_u[w]=D[w e^{\gamma u}]+\gamma A[w u e^{\gamma u}].
\] The derivatives of these expressions in a parameter adding $w_i$ are therefore
\[
 \partial_i A_u[w]=\gamma A_u[w w_i],\qquad
 \partial_i D_u[w]=\gamma(D_u[w w_i]+A_u[w w_i]).
\]

Here are details on versions. For the countably many monomials in the bumps use the compact construction of Section~\ref{sec:bulk} before the perimeter weighting and additive normalization, on one compact containing the supports. Its $L^1$ bounds for $A[w],D[w]$ are at most a constant times $\|w\|_\infty$ there. Consequently the exponential series in the three parameters, and all finitely differentiated series above, converge absolutely locally uniformly almost surely by the factorial denominators, Tonelli and a countable exhaustion. Indeed for any finite parameter box the expected sum of the absolute terms of each series is bounded by a finite constant times an exponential series in the three sup norms, also after multiplying the summands by a fixed polynomial in the three indices. The series give the deterministic-test evaluations for each fixed parameter by $L^1$ continuity. The random additive shift multiplies local $A$ by a finite factor and changes $D$ by the same factor times $D$ plus a finite multiple of $A$. Absolute continuity transfers the full event. Thus we have real analytic versions on $\R^3$, agreeing with the translated observables for almost every parameter for almost every field by Fubini. In this Fubini step choose the total derivative by the measurable difference-quotient rule of Proposition~\ref{prop:projection}. Equality after a fixed shift follows by uniqueness of the limit in probability of those same quotients. Thus the event of agreement is jointly measurable in the marked field and shift. We differentiate the series versions, on which the identities hold everywhere in the parameters. Positivity of $A_u[w_i]$ holds simultaneously by full support and the positive exponential.

Write $M_i=A_u[w_i]$, $Z_i=D_u[w_i]$ and $\Delta_{i3}=Z_iM_3-M_iZ_3$ for $i=1,2$. The two indicated minors of the Jacobian of $(A_u[1],D_u[1])$ equal $-\gamma^2\Delta_{i3}$. Disjointness makes $M_3,Z_3$ constant as $t_1$ varies. Hence
\begin{equation}\label{eq:minor}
 \partial_1\Delta_{13}=\gamma(\Delta_{23}+M_2M_3).
\end{equation}
At every simultaneous zero of these two minors the derivative in \eqref{eq:minor} is strictly positive. For fixed $(t_2,t_3)$ all such zeros are isolated zeros of the first minor on the line, hence countable. Fubini gives rank two for almost every parameter. This argument only needs the first derivatives of the displayed analytic versions.

For any planar null Borel set, its inverse image under the parameter map has zero three-dimensional volume. Indeed, around a rank-two point adjoin the unused coordinate to the two outputs and apply the inverse function theorem. The image to be excluded lies in a planar null set times the line, and the local inverse is locally Lipschitz. A countable cover suffices. Randomize $t$ independently with a smooth positive density. Fubini and the version argument above give absolute continuity of the pair for the mixture. A mixture of laws each equivalent to the original has exactly its null sets, so the result transfers to the original disk. The $C^1$ change $(A,D[1])\mapsto(A,T_D)$ on $A>0$ has second-coordinate derivative $-1/A$. Disintegrating the resulting joint density proves the conditional assertion.
\end{proof}

\subsection{The Part Predicted by Area}
\begin{corollary}[Regression on Total Area]\label{cor:regress}
Let $a=4/\kappa$ and $c_A=\EE[A\log A]/\mu$. Under the original disk law,
\begin{equation}\label{eq:regression}
 \EE[T_D\mid A]=c_A-\log A,\qquad
 \EE H_n=nv+\frac1{a-1}+O(\rho^n).
\end{equation}
In particular $\EE[H_n\mid A]-nv$ converges to the displayed regression in $L^1$ and almost surely. Theorem~\ref{thm:density} shows that the projection onto the surface recovers strictly more than this regression.
\end{corollary}
\begin{proof}
Write $U(q)=B_D(q)/C(q)$. Under the probability with density $U(q)$ the area is inverse gamma of shape $a+1-2q$ with the same scale as under the original disk. To see the comparison explicitly, apply \cite[Proposition 5.5]{HL} at perimeter one with cosmological constant $\Lambda\ge0$ and divide by the same identity for $\Lambda=0$. As in the proof of \cite[Lemma 8.8]{HL}, the Laplace transform is that of the area with one bulk charge $\gamma q$ at zero and one boundary charge $\gamma$ at one. The inverse gamma law is \cite[Theorem 1.2]{ARS}, with shape $2(Q-\gamma q)/\gamma$ and scale $b=1/(4\sin(\pi\kappa/4))$ in those units. Here $\gamma q\in(\gamma/2,Q)$ and we keep $2q-1<a$. Dividing by the original density of shape $a$ yields
\[
 \EE[U(q)\mid A]=\frac{A^{2q-1}}{\EE A^{2q-1}} .
\]
The left side is differentiable in $L^1$ by Proposition~\ref{prop:projection} and contraction. On the right differentiate using neighboring powers from \eqref{eq:momarea}. At one this gives $2(A/\mu)(\log A-c_A)$. Now $A T_D=A(\log A-c_A)-\mu U'(1)$. Condition this integrable identity on $A$ before dividing to get \eqref{eq:regression}. With $\psi=\Gamma'/\Gamma$ we have $c_A=\log b-\psi(a-1)$ and $\EE\log A=\log b-\psi(a)$ by the inverse gamma moments. Their difference is $1/(a-1)$. Apply the tower property and $L^1$ contraction to \eqref{eq:maincle}. The errors are summable, giving both assertions.
\end{proof}

\subsection{The Part Left by the Loops}
\begin{proposition}[Randomness of the First Radius Loss]\label{prop:noise}
For almost every disk the law of $P(\tau_1)$ given $\FF$ is atomless. In particular the conditional law of the single-exploration limit $L$ in \eqref{eq:single} is nonconstant for almost every disk.
\end{proposition}
\begin{proof}
Draw two conditionally independent first generations on the same surface, with losses $\tau,\tau'$. At each fixed interior point these have independent copies of the law of $-\log R$, which has a density by \cite[Theorem 1]{SSW}. Conditional on the marked field, Fubini gives $\tau\ne\tau'$ almost everywhere for its area measure almost surely. Both losses are integrable against that measure almost surely by Proposition~\ref{prop:generation}. Thus
$\xi=(\tau-\tau')M_\gamma^h$ is almost surely a nonzero finite signed Radon measure. On the common null seam define the difference as zero.

Choose a countable determining collection of real smooth compact tests in $\DD$, by uniform approximation on a compact exhaustion. For any one such $w$, consider the event
$\xi(1)=0$ and $\xi(w)\ne0$. For a fixed field and fixed decorations translate the field by $tw$. The masses defining the event are now $g(t)=\xi(e^{\gamma tw})$ and $g'(t)/\gamma$. The losses themselves are geometric, so are unchanged when the field varies in this fixed chart. As for the preceding theorem, the shift relation for the area holds for each deterministic $t$, hence jointly almost everywhere by Fubini. Zeros with nonzero derivative are isolated. Averaging $t$ with a smooth density therefore gives the event probability zero. Equivalence under each fixed shift, with the independent decorations left unchanged, gives probability zero for the original law as well. A countable union shows $\PP(\xi(1)=0)=0$. The conditional probability that two independent draws of $P(\tau_1)$ coincide is the sum of squared atomic masses, proving atomlessness.

Let $\mathcal G_1$ contain the marked field and the first geometric generation, with no future decorations. By independence of subsequent generations at each point,
\[
 \EE[P(\tau_n)\mid\mathcal G_1]=P(\tau_1)+(n-1)\EE[-\log R].
\]
Take the $L^1$ limit in \eqref{eq:radiusfluct}. Then
\[
 \EE[L-T_D\mid\mathcal G_1]=\dg\big(P(\tau_1)-\EE[-\log R]\big).
\]
On any positive-probability surface event on which $L$ were conditionally constant it would equal $T_D$ there by \eqref{eq:single}. This contradicts the first assertion on that event. We next use this nondegeneracy to study the full limit.
\end{proof}

\subsection{Regularity of the Single-Exploration Limit}
\begin{lemma}[Exponential Moments and Rates]\label{lem:noiseexp}
For some $b>0$,
$\EE\exp(b|L|)+\EE\exp(b|T_D|)<\infty$.
The limits in \eqref{eq:single}--\eqref{eq:radiusfluct} and the projected limit in \eqref{eq:maincle} hold at exponential rates in each finite $L^r$, $1\le r<\infty$, with rates allowed to depend on $r$.
\end{lemma}
\begin{proof}
Let $p_u=A_u/A$. For small $s>0$ concavity or Jensen followed by Cauchy--Schwarz on the probability vector gives
\[
 e^{sH_n}\le\sum p_u^{1-s}\le\Big(\sum p_u^{1-2s}\Big)^{1/2}.
\]
Cauchy--Schwarz in probability, \eqref{eq:momarea} and the conditional disk law now give
\[
 \EE e^{sH_n}\le
 \left(\EE A^{-(1-2s)}\,\EE A^{1-2s}\,m(2-4s)^n\right)^{1/2}.
\]
Thus $\EE e^{s|H_n-nv|}\le C e^{Kn}$ for a finite $K>0$. For large $x$ use $n=\lfloor\eta x\rfloor$ with $0<\eta<s/(4K)$. The probability that $|H_n-nv|>x/2$ is at most $C e^{-sx/4}$. The probability that $|L-H_n+nv|>x/2$ is at most $2C\rho^n/x$ by \eqref{eq:single}. This proves an exponential tail for $L$, and Jensen gives the result for $T_D$. For fixed $r$, integrating the bound $\min(1,Ce^{Kn-sx})$ gives $\|H_n-nv\|_{2r}=O_r(1+n)$. The radius sum has an $O_r(n)$ bound in the same norm by Jensen against $P$ and the fixed-point sum of $n$ losses with exponential tails. Interpolate each exponentially small $L^1$ error with the polynomial $L^{2r}$ estimate. Projection is a contraction.
\end{proof}

\begin{theorem}[The Error of a Single Exploration]\label{thm:noise}
Set $X=L-T_D$ and $Z=AX$. Given almost every original surface, $X$ has a bounded $C^\infty$ density with bounded derivatives of all orders, strictly positive finite variance and a finite exponential moment of its absolute value. The same density regularity holds given the marked field and the first generation. For either conditioning $\mathcal C$, there are deterministic $C,c>0$ with
\begin{equation}\label{eq:rootexp}
 \EE\left|\EE[e^{itZ}\mid\mathcal C]\right|
 \le C\exp(-c\sqrt{|t|}),\qquad t\in\R .
\end{equation}
In particular $(A,T_D,L)$ has a joint density.
\end{theorem}
\begin{proof}
We estimate the absolute value before averaging. This matters since arbitrary mixtures of smooth densities can be unbounded. We first work with the marked disk, the loop ensembles and their countable enumerations on standard Borel spaces. Conditional laws for real variables can be taken before completing the conditioning sigma fields, and all identities then pass to their completions. On the surface use the intrinsic decoration kernel described in Section~\ref{sec:disk}. Write $\varphi_D(t)=\EE[e^{itZ}\mid\FF]$ in its continuous version. The exponent here involves $A$ so that the normalized child contributes at frequency $t\ell_u^2$.

\par\medskip\noindent\textbf{A Set of Disks of Positive Probability.}
By Proposition~\ref{prop:noise} the conditional law of $Z$ is nonconstant almost surely. Its conditional second moment is finite almost surely by Lemma~\ref{lem:noiseexp} and finiteness of the area on each surface. For a given such surface, applying the characteristic function expansion to the difference of two independent copies gives
$|\varphi_D(t)|^2=1-t^2A^2\Var(X\mid\FF)+o(t^2)$ as $t\to0$.
There exist deterministic $c,\epsilon>0$ such that the set of surfaces
\[
 \mathcal B=\{D:|\varphi_D(t)|\le e^{-ct^2}\text{ for all }|t|\le\epsilon\}
\]
has probability $\beta_0>0$. Take countably many $c,\epsilon$ decreasing to zero and use rational tests and continuity. This step needs no uniform lower bound on conditional variances over all disks.

\par\medskip\noindent\textbf{Independent Factors.}
Write $\mathcal G_n$ for the marked field and geometric decorations through generation $n$ including any auxiliary labels. Put $w_u=\ell_u^2$ and let $D_u$ denote the child reduced to perimeter one. For each finite selection $I$ of generation-$n$ cells measurable at that stage,
\begin{equation}\label{eq:noiseproduct}
 \left|\EE[e^{itZ}\mid\mathcal G_n]\right|
 \le\prod_{u\in I}|\varphi_{D_u}(tw_u)|.
\end{equation}
Indeed $H_{n+m}=H_n+\sum p_u H_m^{(u)}$ exactly by Shannon refinement. Subtract $(n+m)v$, multiply by $A$ and subtract $AT_D$. Remove the finitely many terms $A_u(H_m^{(u)}-mv-T_{U_u})$ for $u\in I$. The remainder depends only on $\mathcal G_n$ and the other subtrees. It converges almost surely as $m\to\infty$ since the total and removed terms do, by Corollary~\ref{cor:single} on the original disk and the countably many reduced children. Its limit therefore retains that measurability. The removed limits are independent given $\mathcal G_n$ and independent of the remainder given $\mathcal G_n$, by the independent future decorations. This proves \eqref{eq:noiseproduct} without interchanging a limit with a countable sum. One may first take deterministic finite selections and rational $t$ and then intersect and use continuity.

\par\medskip\noindent\textbf{Frequencies and Jump Sizes.}
Take $r=\epsilon/4$. Uniformly for $r\le |z|\le4r$,
$\EE|\varphi_D(z)|\le 1-\beta_0(1-e^{-cr^2})=:\rho<1$.
For $t\ne0$ put $x=\sqrt{r/|t|}$ and let $N_x$ be the number of first-generation loops with lengths in $[x,2x]$. This is finite almost surely by $m(2)=1$. Select just these loops in \eqref{eq:noiseproduct}. Given $\LL_1$ the reduced disks are iid, so the tower property gives
\begin{equation}\label{eq:band}
 \EE|\varphi_D(t)|\le\EE\left|\EE[e^{itZ}\mid\mathcal G_1]\right|
 \le\EE \rho^{N_x}.
\end{equation}
The two conditionings have different uses. Independence of \emph{decorations} given the geometry and the field gives the product. Independence of \emph{disks} given the lengths bounds its expectation.

Use the jump description of \cite[Proposition 5.1]{ACSW}, stated also in \cite[Theorem 3.11]{AG}. Put $\alpha=4/\kappa+1/2\in(3/2,2)$. For a spectrally positive strictly $\alpha$-stable process $S$ started at zero with jump intensity $dy/y^{1+\alpha}$, let $\tau$ be its first passage to $-1$. The ranked lengths have the law of the jump sizes up to $\tau$ tilted by $\tau^{-1}/\mathbb E_0\tau^{-1}$. Here $\mathbb E_0$ is expectation for the untilted process. We give the small-band estimate because conditioning a Poisson count on this stopping time would be unjustified.

Write $\mathbb E_0 e^{-\lambda S_u}=\exp(Ku\lambda^\alpha)$, $K>0$. Stopping the exponential martingale at $\tau\wedge u$ gives
\[
 \mathbb P_0(\tau\le u)\le \exp(-\lambda+Ku\lambda^\alpha).
\]
For instance, $\lambda=(2Ku)^{-1/(\alpha-1)}$ shows that all inverse moments of $\tau$ are finite. Set $u=x^{\alpha-1}$. The preceding bound is then $e^{-c_1/x}$. The count $J$ in the band up to the deterministic time $u$ is Poisson of mean $c_2 u x^{-\alpha}=c_2/x$. On $\{\tau\ge u\}$ it is bounded by the count up to $\tau$. Thus for $0<x\le1$,
\[
 \EE\rho^{N_x}
 \le\frac{(\mathbb E_0\tau^{-2})^{1/2}}{\mathbb E_0\tau^{-1}}
 \left(\mathbb P_0(\tau<u)+\mathbb E_0\rho^{2J}\right)^{1/2}
 \le C_1e^{-c_3/x}.
\]
Together with \eqref{eq:band} this proves \eqref{eq:rootexp}, after enlarging the constant for bounded frequencies.

\par\medskip\noindent\textbf{Inversion.}
Tonelli gives integrability in $t$ of the conditional characteristic function times every nonnegative integer power of $|t|$, simultaneously almost surely. Fourier inversion gives measurable smooth densities $f_{\mathcal C}$ of $Z$ with
\[
 \EE\|f_{\mathcal C}^{(j)}\|_\infty
 \le (2\pi)^{-1}\int_\R |t|^j Ce^{-c\sqrt{|t|}}\dd t
 \le C_2 C_3^j(2j+1)! .
\]
Since $A$ is known, $A f_{\mathcal C}(A\,\cdot)$ is a density of $X$. By Cauchy--Schwarz and Lemma~\ref{lem:noiseexp}, $\EE\exp(b|X|/2)<\infty$. Conditioning gives a finite exponential moment and hence a finite second moment. Absolute continuity excludes zero variance, even after the first generation is revealed. The conditional Taylor expansion above uses only the second moment on each disk, equivalently one can localize on $\{A\le j\}$. No unconditional second moment of $Z$ is needed. For a null set in $\R^3$, its vertical sections are null for almost every $(A,T_D)$ by Theorem~\ref{thm:density} and Fubini. Conditioning on the surface gives the last assertion.
\end{proof}

\Needspace{18\baselineskip}
\section{Strict Increase After Centering}\label{sec:tilt}
There is no general reason for a refining partition to keep increasing in entropy after one subtracts a positive cost per step. Here the sign is determined exactly by how we sample the disk. Write $\mathrm d\PP^{(s)}=A^s\mathrm d\PP/\EE A^s$ for $s<a=4/\kappa$, and put $H_0=0$. Let $\psi$ be the logarithmic derivative of the gamma function.

\begin{theorem}[Area Weighting and Monotonicity]\label{thm:tilt}
The finite part $b_k(s)=\EE^{(s)} H_k-kv$ starts at zero and converges exponentially fast to
\[
 b_\infty(s)=\psi(a-s)-\psi(a-1).
\]
It increases strictly at every step for $s<1$, vanishes at every step for $s=1$, and decreases strictly at every step for $1<s<a$. In particular
\begin{equation}\label{eq:strict}
 0<\EE H_1-v<\EE H_2-2v<\cdots\uparrow\frac1{a-1}.
\end{equation}
\end{theorem}

\subsection{The Disk Containing a Sampled Point}
Under $\widehat\PP$ bias by $A/\mu$ and then sample a point by $P$. Write $U_i$ for its depth-$i$ cell in this section, and $\mathcal A_i$ for its area in perimeter-one units, with $\mathcal A_0=A$. For a split of the tagged disk at level $i-1$ let $\omega_i$ be the squared relative length of the chosen child and $Y_i$ the total sibling area in parent perimeter-one units. Then
\begin{equation}\label{eq:reverse}
 \mathcal A_{i-1}=Y_i+\omega_i\mathcal A_i,\qquad Y_i,\omega_i>0.
\end{equation}
The pairs $(Y_i,\omega_i)$ are iid up to any level $k$, independently of the terminal tagged disk there. Each $\mathcal A_i$ has the inverse gamma law $\pi$ of shape $a-1$ and the original scale.

Indeed, if the unit children have areas $a_j$ and the squared relative perimeters are $w_j$, the joint weight of choosing $j$ and biasing the parent is $w_ja_j/\mu$. Given the lengths, the child disks are independent before biasing. The factor $w_j$ weights the length law and the choice of index, with total mass $\EE\sum w_j=1$. The factor $a_j/\mu$ biases the chosen child alone and the point in that child is again sampled from normalized area. Iteration gives the assertion, including independence from the continuation at $k$. There are siblings almost surely, for instance by the stable jump description. Also $\mathcal A_i\ne \mathcal A_{i+1}$ almost surely by \eqref{eq:reverse} since, given the next pair, equality would prescribe at most one value of the independent continuous variable $\mathcal A_{i+1}$.

More explicitly, for any bounded test $F$ of the squared lengths, the index, the siblings and the continued tagged child,
\[
 \widehat\EE F
 =\EE_{\rm lengths}\sum_j w_j
   \int F\big((w_i),j,(D_i)_{i\ne j},D_*\big)
      \Big(\bigotimes_{i\ne j}\PP\Big)(\dd D_i)\,\widehat\PP(\dd D_*).
\]
Here the disk coordinates include independent future loops, and $D_*$ includes its point. One obtains the formula first for nonnegative cylinder tests by disintegration and Tonelli, then by monotone classes. The length law on the right is the original one. Figure~\ref{fig:spine} shows the recursion. This proves independence of the continued tagged disk from the earlier coefficients without asserting independence of $Y_i$ and $\omega_i$ within a pair.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\t in {0/0,3/1,6/2,9/3}{
 \node[draw=tealref,fill=mint,circle,inner sep=5pt] (v\t) at (\x,0) {$\mathcal A_{\t}$};}
\foreach \x/\i/\j in {1.5/1/0,4.5/2/1,7.5/3/2}{
 \draw[->,thick,tealref] (v\i)--node[above] {$\times \omega_{\i}$} (v\j);
 \node[draw=umber,fill=sand,inner sep=4pt] (y\i) at (\x,-.95) {$Y_{\i}$};
 \draw[->,umber] (y\i)--(\x,0);}
\end{tikzpicture}
\caption{Follow the point to the right. Read the area recursion to the left. At each step multiply the child's area by the squared relative perimeter and add its siblings' area. This gives a stationary sequence without assuming reversibility.}
\label{fig:spine}
\end{figure}

\subsection{An Entropy Identity on the Tagged Sequence}
Set $h_s(x)=\mu x^{s-1}/\EE A^s$, so $\pi(h_s)=1$. We have
\begin{align}
 b_k(s)&=\widehat\EE\left[h_s(\mathcal A_0)\log(\mathcal A_k/\mathcal A_0)\right],\label{eq:tag}\\
 (1-s)b_k(s)&=\KL\big(h_s(\mathcal A_0)\widehat\PP\,\Vert\,h_s(\mathcal A_k)\widehat\PP\big).
 \label{eq:tagkl}
\end{align}
To see this, take expectation in \eqref{eq:generation} under $\PP^{(s)}$. At each fixed point the mean radius loss is $k\EE[-\log R]$, independently of the field, so the mean right side is $kv$ by \eqref{eq:slope}. By \eqref{eq:regression}, the mean parent term is $\EE^{(s)}(c_A-\log A)$. For the children condition on $\LL_k$ and their areas. These determine the parent area, and by the disk law the conditional mean of each $T_{U_u}$ is $c_A-\log(A_u/\ell_u^2)$. Averaging the difference using the area point gives \eqref{eq:tag}. This conditioning can first be applied to finite subsums. Indeed $h_s\in L^{1+\epsilon}(\pi)$ for some $\epsilon>0$ by \eqref{eq:momarea}. The tagged $T$ and log area have all polynomial moments by H\"older, Lemma~\ref{lem:noiseexp} and the area law. Thus the expected absolute sum is finite by tagging and H\"older. Taking the log ratio of the two probability densities gives \eqref{eq:tagkl}.

\begin{proof}[Proof of Theorem~\ref{thm:tilt}]
Relative entropy gives the sign but comparison at two depths requires another argument. Write $\mathcal A_0=\mathcal B_k+\mathcal C_k \mathcal A_k$ by composing \eqref{eq:reverse}, starting with $(\mathcal B_0,\mathcal C_0)=(0,1)$. Then $\mathcal C_k>0$ and the coefficients are independent of $(\mathcal A_k,\mathcal A_{k+1})$. Put
\[
 f_k(x)=\widehat\EE h_s(\mathcal B_k+\mathcal C_kx),\qquad
 G_k(u)=\int_0^u f_k(e^z)\dd z .
\]
The function $f_k$ is finite on $(0,\infty)$ by monotonicity, full support of $\pi$ and $\pi(f_k)=1$. It is continuous by domination on compact intervals by the endpoint values of the random integrand. It is strictly decreasing for $s<1$ and strictly increasing for $s>1$. Subtract \eqref{eq:tag} at consecutive depths and condition on the pair to obtain
\[
 b_{k+1}(s)-b_k(s)=\widehat\EE f_k(\mathcal A_k)(\log \mathcal A_{k+1}-\log \mathcal A_k).
\]
For $s<1$ strict concavity of $G_k$ implies, for $y\ne x$,
\[
 f_k(x)(\log y-\log x)>G_k(\log y)-G_k(\log x).
\]
At $(\mathcal A_k,\mathcal A_{k+1})$ the right side has mean zero by equality of marginals. Integrability follows from $|G_k(\log x)|\le|\log x|(f_k(1)+f_k(x))$ and conditional Jensen. For $s>1$ reverse the tangent inequality. At $s=1$ use \eqref{eq:tag} directly. Finally $A^s$ has a moment of order larger than one under $\PP$. Lemma~\ref{lem:noiseexp} and H\"older give exponential convergence to $\EE^{(s)} T_D$. The inverse gamma regression evaluates this as stated. At $s=0$ use $\psi(a)=\psi(a-1)+1/(a-1)$.
\end{proof}

\begin{corollary}[Response to Changing the Area Bias]\label{cor:response}
With covariance under the area-biased disk,
\[
 \operatorname{Cov}^{(1)}(H_k,\log A)
 =-\tfrac12\widehat\EE(\log \mathcal A_k-\log \mathcal A_0)^2
 \ \downarrow\ -\psi'(a-1).
\]
The decrease is strict.
\end{corollary}
\begin{proof}
Differentiate \eqref{eq:tag} at one, justified by neighboring area powers and logarithmic moments. Expand the square using equal marginals. For strict decrease repeat the tangent argument with $h(x)=\log x$ in place of $h_s$. Its integrability and continuity argument uses the absolute values at both endpoints, since $h$ can have either sign. The limit follows by convergence to $L$ in weighted moments and \eqref{eq:regression}, giving minus the variance of $\log A$ under $\PP^{(1)}$.
\end{proof}

\addtocontents{toc}{\protect\clearpage\protect\fontsize{9.5}{11.1}\protect\selectfont\protect\noindent{\protect\Large\protect\bfseries Contents\protect\enspace\protect\textnormal{\protect\large II\protect\quad From Maps to the Disk}}\protect\par\protect\medskip\protect\noindent For the global reversal read Sections~\protect\ref{sec:fixed} and~\protect\ref{sec:where}, especially Theorem~\protect\ref{thm:single8} on page~\protect\pageref{thm:single8}. The analytic estimates are in Appendix~\protect\ref{sec:cert8}.\protect\par\protect\medskip}
\section{Loop Entropy of Random Quadrangulations}\label{sec:maps}
Consider a rooted quadrangulation with external degree $2p$. Its boundary need not be simple. Draw disjoint simple dual loops avoiding the exterior and exiting each crossed quadrangle through the opposite edge. Take the probability proportional to
$g^{f-l}h^l\mathfrak n^{\,j}$, where $f$ counts internal faces, $l$ counts crossed faces and $j$ counts loops. We use the dilute critical point of \cite[(1.3)]{ADH}. More explicitly,
\[
 \mathfrak b=a-1,\qquad \mathfrak n=2\cos(\pi \mathfrak b),\qquad
 g=\frac{3}{2+\mathfrak b^2}\left(h-\frac{2-\mathfrak n}{2\mathfrak b^2}h^2\right)
   =\frac{3h}{2(\mathfrak b^2-2\mathfrak b+3)},\qquad h>0 .
\]
Thus $\alpha=a+1/2=3/2+\mathfrak b\in(3/2,2)$. In this section $p$ denotes the half-perimeter. We use $\PP_p$ for this law, $\EE_p$ for expectation in this ensemble and omit its subscript where the input perimeter is clear.

\subsection{What the Vertex Records}
Cut out the outermost loops together with their necklaces of crossed faces. On the outside remains a map called the gasket. Inside each necklace is another quadrangulation. Each vertex belongs to exactly one of the gasket and these inner maps, as is also seen by the gluing description in \cite[\S2.1]{ADH}. The two sides of a necklace have separate vertices. Iterate this decomposition. Let $\chi_u$ and $V_u$ be the half-perimeter and number of vertices of the map at $u$, with $V=V_\varnothing$ and $\chi_\varnothing=p$. Use decreasing perimeter order with ties settled without looking at the fillings. Absent cells have both marks zero.

Given the map and its loops, take a uniform vertex. Record its first $k$ enclosing loops in order, stopping at its last loop if there are fewer. The conditional Shannon entropy of this address is $H_{p,k}$, with $H_{p,0}=0$. Each stopped address is one residual cell. Alternatively one may separate every residual vertex into a singleton when it first stops, giving $H^+_{p,k}$. These choices bound every refinement confined to the stopped addresses. Write $R_{p,k}$ for the count of vertices that have stopped before level $k$. See Figure~\ref{fig:stops}.

\Needspace{15\baselineskip}
\begin{theorem}[Entropy in the Map Limit]\label{thm:maps}
For each fixed integer $K\ge0$, jointly as $p\to\infty$,
\[
 \left(\frac{V}{\EE_p V},(H_{p,k},H^+_{p,k})_{0\le k\le K}\right)
 \ \Longrightarrow\
 \left(\frac A\mu,(H_k,H_k)_{0\le k\le K}\right).
\]
The entropy coordinates converge in all finite moments, including mixed moments among them. The same conclusion holds for intermediate choices at stopped addresses. In particular,
\begin{align}
 \lim_{k\to\infty}\lim_{p\to\infty}
  \Law(H_{p,k}-kv)&=\Law(L),\label{eq:iter}\\
 \lim_{k\to\infty}\lim_{p\to\infty}(\EE_pH_{p,k}-kv)
 &=\frac1{a-1}.\label{eq:iterm}
\end{align}
The inner limits in \eqref{eq:iterm} increase strictly with $k$. The limit in \eqref{eq:iter} holds in every finite Wasserstein order.
\end{theorem}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\filldraw[fill=mist,draw=slate,thick] (0,0) ellipse (2.12 and 1.35);
\filldraw[fill=mint,draw=tealref,thick] (-.7,0) ellipse (1.13 and .95);
\filldraw[fill=mint,draw=tealref,thick] (1.19,.05) ellipse (.55 and .72);
\filldraw[fill=white,draw=tealref] (-.85,.23) ellipse (.65 and .37);
\filldraw[fill=white,draw=tealref] (-.56,-.47) ellipse (.46 and .25);
\node at (-.85,.23) {$11$}; \node at (-.56,-.47) {$12$};
\node at (1.19,.05) {$2$}; \node at (-1.47,-.34) {$1$};
\node at (.52,1) {$\varnothing$};
\draw[thick,->,slate] (2.35,0)--(3.05,0);
\begin{scope}[shift={(5.45,1.03)}]
\node (i) at (0,0) {$V$};
\node (j) at (-1.3,-1) {$V_1$}; \node (k) at (0,-1) {$V_2$};
\node[umber] (o) at (1.4,-1) {$G_\varnothing$};
\node (a) at (-2.1,-2) {$V_{11}$}; \node (b) at (-1.1,-2) {$V_{12}$};
\node[umber] (c) at (-.08,-2) {$G_1$};\node[umber] (d) at (1.1,-2) {$G_2$};
\draw[slate] (i)--(j) (i)--(k) (i)--(o) (j)--(a) (j)--(b) (j)--(c) (k)--(d);
\end{scope}
\end{tikzpicture}
\caption{A schematic map with five addresses at depth two. A vertex in the region marked $1$ stops at $1$. It contributes to the mass $G_1/V$ of the first child's gasket. All five leaf masses sum to one after dividing by $V$.}
\label{fig:stops}
\end{figure}

\subsection{Inputs and a Lower Tail Estimate}
Small total mass need not imply small entropy. Split mass $1/j$ into $\lceil e^j\rceil$ equal parts and leave the rest as one atom. The mass of the small parts tends to zero but their entropy tends to one. The power sum below rules out this loss. Write $m_V(p)=\EE_p V$. The results of Chen, Curien and Maillard \cite[Theorem 1, Lemma 16]{CCM} and A\"id\'ekon, Da Silva and Hu \cite[(1.8), (1.10), Theorem A, Proposition 2.1]{ADH} give the following.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item The finite coordinates of $(\chi_u/p)$ converge jointly to $(\ell_u)$. Indeed the offspring law of the limiting cascade is the stable jump law used in Section~\ref{sec:density}, by \cite[Theorem 3.11]{AG}. The independent disk decomposition identifies the full length tree. For $\alpha<\theta<\alpha+1$ and fixed $k$,
\[
 \EE_p\sum_{|u|=k}(\chi_u/p)^\theta
 \longrightarrow\EE\sum_{|u|=k}\ell_u^\theta<\infty .
\]
\item $m_V(p)\sim\Lambda p^2$ for some $\Lambda>0$, and $V/m_V(p)\Rightarrow A/\mu$. To see the normalization, the limiting variable in \cite{ADH} is the mean-one limit of $\sum_{|u|=n}\ell_u^2$ in the dilute case. This equals $A/\mu$ by \eqref{eq:projection}. The expected number of gasket vertices is asymptotic to $\Gamma_0 p^\alpha$ for $\Gamma_0>0$.
\item Given the half-perimeter tree through $k$, the maps in the generation-$k$ holes are independent with the original laws at their respective half-perimeters. This follows by iterating the gasket decomposition and discarding the exterior. In particular $V=\sum_{|u|=k} V_u+R_{p,k}$.
\end{enumerate}
Convergence in distribution of the total volume alone gives no bound on the logarithm of its reciprocal. The following argument uses only the forest representation and macroscopic holes.

\begin{lemma}[Small Maps]\label{lem:small}
For constants $c,C>0$ depending only on the model,
\[
 \PP_p\{V\le t p^2\}\le C e^{-c/\sqrt t},\quad 0<t\le1 .
\]
Consequently $\sup_p\EE_p(p^2/V)^r<\infty$ for every $r>0$.
\end{lemma}
\begin{proof}
Point the \emph{gasket} at a vertex. In the forest representation of \cite[\S2.2, (2.8)]{ADH} this gives $p$ iid trees. Their positive outdegrees give the half-degrees of internal faces. For internal half-degrees $j_f$, Euler's formula gives the gasket size $G=1+p+\sum_f(j_f-1)$. Thus the multiset alone determines $G$. In the forest this is $1+J_p$ with $J_p$ the total number of leaves, since the sum of all outdegrees equals the number of forest vertices minus $p$. To undo pointing, multiply the forest law $\mathbb Q_p$ by
\[
 D_p=\frac{(1+J_p)^{-1}}{\mathbb E_{\mathbb Q_p}[(1+J_p)^{-1}]}.
\]
Independently mark the positive degrees with the appropriate fillings. Each degree $j\ne2$ receives a fresh perimeter-$2j$ map inside a loop. At $j=2$ choose between a plain face and a loop according to the two terms of \cite[(2.2)]{ADH}. These marks are independent given the forest and local to each tree. Pointing changes only the exterior weight. Thus this construction computes the joint law of the gasket volume and the multiset of filled volumes after multiplication by $D_p$.

The denominator equals the reciprocal of the unpointed mean gasket size, hence is comparable to $p^{-\alpha}$, uniformly for integers $p\ge1$. Split the forest into two independent halves of sizes $j=\lfloor p/2\rfloor$ and $p-j$ for $p\ge2$. Since $(1+J_p)^2\ge(1+J_j)(1+J'_{p-j})$, we get $\sup_p\mathbb E_{\mathbb Q_p}D_p^2<\infty$.
For all large $m$, the unpointed law at $m$ gives probability bounded below to having a first-generation filling of volume at least $\delta m^2$ for some fixed $\delta>0$. Indeed the largest perimeter divided by $m$ converges to a positive variable, and given a perimeter of order at least $m$ the volume limit in (ii) applies uniformly above a fixed multiple of $m$. Cauchy--Schwarz with $D_m$ gives a uniform positive lower bound $\eta$ under $\mathbb Q_m$ as well.

Take $m=\lceil K p\sqrt t\rceil$, with $K$ sufficiently large that $\delta K^2>1$ and that the preceding bound applies when $p\sqrt t\ge1$. For $p\sqrt t<1$ the event is empty. Under $\mathbb Q_p$ each of $\lfloor p/m\rfloor$ disjoint blocks of $m$ trees independently has probability at least $\eta$ of producing a filling larger than $tp^2$. The small-volume event excludes every such success. A second Cauchy--Schwarz bound with $D_p$ gives
$C(1-\eta)^{\lfloor p/m\rfloor/2}\le C' e^{-c/\sqrt t}$, allowing zero blocks by changing $C'$. Integration gives all the claimed inverse moments.
\end{proof}

\subsection{Passage to Shannon Entropy}
\begin{proof}[Proof of Theorem~\ref{thm:maps}]
Fix $k\ge1$ and put $x_u=V_u/p^2$. For finite sets of indices at level $k$, (i)--(iii) and conditioning give joint convergence of their $x_u$ and all fixed perimeter coordinates through $k$. The limiting mass coordinates are
$\Lambda\ell_u^2 A(D_u)/\mu$, with independent unit disk areas conditional on the perimeter tree. Every fixed limiting length is positive almost surely, since the stable process has infinitely many positive jumps before its positive first passage time. Couple the finite perimeter coordinates to converge almost surely. Along each such sequence every selected half-perimeter tends to infinity, and the conditional product of finitely many rescaled volume laws then converges. This proves the assertion by bounded convergence.

Choose $\alpha<\theta<2q<2$ with $q<1$. By conditional Jensen,
\begin{equation}\label{eq:smallpower}
 \EE_p\sum_{u\in I}x_u^q
 \le C\EE_p\sum_{u\in I}(\chi_u/p)^{2q}
\end{equation}
for deterministic subsets of level $k$. The limsup for the complement of growing finite sets tends to zero. For clarity, enumerate a finite set $F$ of level-$k$ words. The expectation of the scaled power sum outside $F$ is at most the full expectation minus the truncated expectation on $F$. For the latter, truncate each summand at $M$ before passing to the length limit and then send $M\to\infty$. Thus
\[
 \limsup_{p\to\infty}\mathbb E_p\sum_{u\notin F,\,|u|=k}x_u^q
 \le C\,\mathbb E\sum_{u\notin F,\,|u|=k}\ell_u^{2q}.
\]
The right side tends to zero along any increasing exhaustion. A bound on the full sums without convergence of their expectations would not by itself imply this conclusion. This also controls the sum of omitted $x_u$ in probability, since $(\sum x_u)^q\le\sum x_u^q$. The identical argument applies to the limiting array. Intermediate gaskets satisfy
\begin{equation}\label{eq:gasketbound}
 \EE_pR_{p,k}
 \le C\sum_{i<k}\EE_p\sum_{|u|=i}\chi_u^\alpha
 \le C_k p^\theta ,
\end{equation}
using integer half-perimeters and (i) at exponent $\theta$. Thus even their singleton masses have vanishing sum of $q$-powers in mean when scaled by $p^2$.

For $K=0$ this is just the volume limit. Otherwise take the last level $K$ first. Its total plus the residual gives $V/p^2$, and summing under a prefix gives its ancestor's mass up to an error at most $R_{p,K}/p^2$. The approximation by finite sums just proved yields the simultaneous finite-coordinate convergence at all levels and of the total. The latter limit is $\Lambda A/\mu>0$. Normalize by this total. The inequalities $-z\log z\le C_qz^q$ on $[0,1]$ and \eqref{eq:smallpower}--\eqref{eq:gasketbound} show, first on $\{V/p^2\ge\epsilon\}$ and then as $\epsilon\downarrow0$, that omitted entropy vanishes in probability. This gives the asserted distributional limit.

For moment convergence let $z_i$ denote the probabilities with singleton residuals at depth $k$. Jensen gives
\[
 \exp((1-q)H^+_{p,k}/2)\le
 \Big(\sum_i z_i^q\Big)^{1/2}
 =(p^2/V)^{q/2}
 \Big(\sum_{|u|=k}x_u^q+p^{-2q} R_{p,k}\Big)^{1/2}.
\]
The expectation is uniformly bounded by Cauchy--Schwarz, Lemma~\ref{lem:small} and the two preceding estimates. This proves uniform integrability of all fixed powers. Apply Lemma~\ref{lem:noiseexp} and Theorem~\ref{thm:tilt} for the iterated limits. Weak convergence with convergence of moments of the given order is equivalent to convergence in the corresponding Wasserstein metric on the real line.
\end{proof}

\subsection{Three Different Monotonicity Questions}\label{sec:size}
\begin{corollary}[Depth, Perimeter and Saturation]\label{cor:sizes}
On each finite decorated map, $H_{p,k}$ is nondecreasing in $k$. For each fixed $K$, for all sufficiently large $p$,
\[
 0<\EE_p H_{p,1}-v<\cdots<
 \EE_p H_{p,K}-Kv.
\]
This fails for unbounded depths at any fixed $p$. More precisely,
\begin{equation}\label{eq:budget}
 \EE_pH_{p,k}-kv\le\log m_V(p)-kv=2\log p-kv+O(1).
\end{equation}
There is a nondecreasing deterministic $K(p)\to\infty$ for which the strict inequalities hold through $K(p)$ and $H_{p,k(p)}-k(p)v\Rightarrow L$ with convergence of all finite moments whenever $k(p)\to\infty$ and $k(p)\le K(p)$.
\end{corollary}
\begin{proof}
Each new address refines the previous one. Apply the chain rule. The strict inequalities follow by convergence of finitely many expectations and the strict gaps in Theorem~\ref{thm:tilt}. The address is a function of a uniform vertex once the map and loops are fixed, so its entropy is at most $\log V$. Jensen gives \eqref{eq:budget}. For each $j$ choose a strictly increasing integer threshold $p_j$ so all the gaps through $j$ are positive and the order-$j$ Wasserstein distance to $H_i$ is at most $1/j$ for each $i\le j$ whenever $p\ge p_j$. Use $K(p)=\max(\{j:p_j\le p\}\cup\{0\})$. Translation by $-iv$ preserves these distances. The triangle inequality and Lemma~\ref{lem:noiseexp} finish the proof.
\end{proof}

\noindent
In particular, when $kv-2\log p\to+\infty$ the centered entropy tends to $-\infty$ in probability by Markov's inequality applied to $V$. This upper bound alone does not locate the transition. Theorem~\ref{thm:joint} gives an explicit range for convergence, without asserting strict depth gaps throughout that range.

Changing $p$ at fixed depth is a different operation. There is no refinement map in the perimeter limit theorem. On independent draws the event of a split at $p$ and no loop at $p+1$ has positive probability. Indeed the gluing construction gives an allowed map with one loop, and a plane tree gives an allowed map without loops. This rules out a pathwise ordering for independent samples. For fixed positive $k$, Theorem~\ref{thm:fixed} determines the eventual sign of $\EE_{p+1}H_{p+1,k}-\EE_pH_{p,k}$ by computing its first nonzero term. Theorem~\ref{thm:step} treats the transition and higher depths. One consequence comparing genuinely different sizes is that if $kv>\log m_V(p)$ then every sufficiently large $p'$ has $\EE_{p'}H_{p',k}>\EE_pH_{p,k}$, by the strict lower bound on $\EE H_k$ and \eqref{eq:budget}.

\subsection{How Much Can the Outside Vertices Change a Size Comparison?}
\begin{proposition}[Resolution of the First Gasket]\label{prop:resolution}
Write $h_p=\EE_pH_{p,1}$ and $h_p^+=\EE_pH^+_{p,1}$. For all sufficiently large $p$ and positive constants depending only on the model,
\begin{equation}\label{eq:gapmap}
 c\,p^{\alpha-2}\log p\ \le\ h_p^+-h_p\ \le\ C\,p^{\alpha-2}\log p .
\end{equation}
Every sufficiently large dyadic interval $[P,2P)$ contains an integer $p$ with $h_p^+>h_{p+1}$, and an integer $q$ with $h_{q+1}^+>h_q$. Thus the limiting observable alone cannot impose a sign on all consecutive-size comparisons uniformly over the choices at the two sizes.
\end{proposition}
\begin{proof}
Let $G$ be the number of vertices of the first gasket. Splitting its single address into $G$ equal pieces gives the exact gap
\[
 h_p^+-h_p=\EE_p\frac{G\log G}{V}
  =(\EE_pG)\,\mathbb E_{\mathbb Q_p}\frac{\log G}{V}.
\]
This is precisely the pointing used in Lemma~\ref{lem:small}. Before the last Cauchy--Schwarz step of that proof the same small-volume bound holds under $\mathbb Q_p$. In particular $p^2/V$ has uniformly bounded mean there. With $y=V/p^2$, use $\log G\le2\log p+\log^+y$ and $\sup_{y>0}y^{-1}\log^+y<\infty$. This gives the upper bound since $\EE_pG\asymp p^\alpha$.

For the lower bound, $\EE_p(1/G)=\mathbb E_{\mathbb Q_p}D_p^2/\EE_pG=O(p^{-\alpha})$. Markov's inequality applied to $1/G$ and $V$ gives constants $\delta,M>0$ for which $G\ge\delta p^\alpha$ and $V\le Mp^2$ simultaneously with probability at least $1/2$. Use this event in the first expectation for the gap. Finally if $h_{p+1}\ge h_p^+$ throughout $[P,2P)$, then $h_{2P}-h_P$ is at least a constant times $P^{\alpha-1}\log P$, contradicting convergence. If $h_{q+1}^+\le h_q$ throughout, apply the same argument to $h_P-h_{2P}$ using the gap at $q+1$.
\end{proof}

In particular, choosing the resolution separately at different sizes can give infinitely many rises and falls. Select one pair from each of a sequence of disjoint, separated dyadic intervals, alternating the two inequalities, with the indicated conventions at the endpoints of the chosen pairs. This leaves the scaling limit unchanged. The proposition gives no counterexample for the single fixed choice $h_p$.

\subsection{What Is Predictable from the Number of Vertices?}
The Shannon entropy of the uniform vertex itself is $\log V$. Its finite part is different from the loop statistic, but the two have an explicit relation. Put $U_p=V/m_V(p)$ and $d_a=\log(a-1)-\psi(a-1)$.
\begin{corollary}[Volume and Address]\label{cor:vol}
We have $\log V-2\log p\Rightarrow\log(\Lambda A/\mu)$ with convergence of every finite moment. For every bounded continuous function $f$ on $(0,\infty)$,
\begin{equation}\label{eq:weakvol}
 \lim_{k\to\infty}\lim_{p\to\infty}
 \EE_p\left[f(U_p)\big(H_{p,k}-kv+\log U_p-d_a\big)\right]=0 .
\end{equation}
In particular the limiting covariance of $H_{p,k}-kv$ with $\log V$, in the same order, is $-\psi'(a)$.
\end{corollary}
\begin{proof}
All log moments are uniformly integrable by Lemma~\ref{lem:small} for the lower tail and $\EE_pU_p=1$ for the upper tail. Use Theorem~\ref{thm:maps} and the convergence to $L$. By \eqref{eq:regression}, $\EE[L\mid A]=d_a-\log(A/\mu)$ since $\mu=b/(a-1)$ for inverse gamma scale $b$. This proves \eqref{eq:weakvol}. Products with $\log U_p$ are uniformly integrable at fixed $k$ by H\"older, and the same holds in the continuum as $k$ increases by Lemma~\ref{lem:noiseexp}. The covariance therefore tends to $-\Var(\log A)$, as claimed.
\end{proof}
This is a statement about prediction against fixed volume tests. It does not give convergence of regressions at a prescribed integer value of $V$.

\subsection{How Many Vertices Must Be Sampled?}
\begin{proposition}[A Monotone Discrete Approximation]\label{prop:empirical}
Sample $m$ uniform vertices with replacement on a decorated map. Write $\widehat H_{p,k,m}$ for the plug-in entropy of their address frequencies. Given the map and loops its mean increases to $H_{p,k}$, strictly if there are at least two cells of positive mass. At fixed $k$ the same strict increase holds in the limit $p\to\infty$ for $k\ge1$. For \emph{any} $m(p)\to\infty$, $\widehat H_{p,k,m(p)}\Rightarrow H_k$ with convergence of every finite moment.
\end{proposition}
\begin{proof}
The full frequency vector is the average of the $m+1$ leave-one-out vectors from a sample of size $m+1$. Strict concavity gives the claim after expectation, since two different observed addresses have positive probability. For a fixed countable distribution of finite entropy, strong laws on each finite coarsening give the lower bound on the limiting mean by Fatou. Jensen on each coordinate gives the upper bound.

For fixed $m$ the sampling law passes to the limit by the finite-coordinate convergence and tail mass control above. For growing $m$, a finite coarsening has expected frequency error in each coordinate at most $1/(2\sqrt m)$ given the masses. The omitted empirical tail entropy is bounded in conditional mean by the true tail entropy by concavity. Its mean goes to zero as the finite set grows by the proof of Theorem~\ref{thm:maps}, including uniform integrability. Finally conditional Jensen on the powers of the frequencies bounds the mean empirical sum of $q$-powers by the true sum. For the exponential bound use concavity of the square root as well. The same uniform exponential estimate as in the proof of that theorem results.
\end{proof}

The number of samples in this proposition and the number of boundary edges in a map play distinct roles. There is also a distinction between a limit of the decorated maps and reconstruction on the underlying disk. The latter requires the conditional projection in Theorem~\ref{thm:recon}. The single-decoration limit already has an additional random term by Theorem~\ref{thm:noise}. A convergence theorem for a conditional expectation given a bare discrete map would require additional joint information, for instance about two decorations on the same map. The perimeter and volume results do not supply that coupling.

\section{When the Perimeter and Depth Grow Together}\label{sec:joint}

Write $\mathbb P_p$ for the unpointed map law of Section~\ref{sec:maps}, with expectation $\mathbb E_p$. Put $m_V(p)=\mathbb E_p V$. Under $\mathbb P_p^\bullet$ give the map density $V/m_V(p)$ and then point it at a uniform vertex. Write $N$ for the number of loops around that vertex and $G_*$ for the size of the gasket at which its address ends. We use the following constants throughout the rest of the paper.
\begin{equation}\label{eq:constants}
 r_0=\mathfrak n/2,\qquad
 \lambda=\frac{r_0}{\pi\sqrt{1-r_0^2}}=\frac2v,\qquad
 \sigma^2=\frac{r_0}{\pi(1-r_0^2)^{3/2}} .
\end{equation}
Let $\Phi$ and $\phi$ denote the standard normal distribution function and density. Define
\begin{align}
 x_{p,k}&=\frac{k-\lambda\log p}{\sigma\sqrt{\log p}}\quad(p>1),
 &B_j(p)&=v\mathbb E_p^\bullet(N-j)_+,\label{eq:scale}\\
 d_{p,k}&=\mathbb E_p^\bullet[\log G_*\,\one_{\{N<k\}}],
 &b_*&=\lim_{p\to\infty}(B_0(p)-2\log p).\label{eq:correction}
\end{align}
The limit in \eqref{eq:correction} exists by Lemma~\ref{lem:depth}. The model constant $d_*=\lim_{p\to\infty}\mathbb E_p^\bullet\log G_*$ exists by Lemma~\ref{lem:slow}. Write $s_p=\sigma\sqrt{\log p}$ and $c_3=(1+2r_0^2)/(6(1-r_0^2))$. Our explicit centering at $x=x_{p,k}$ is
\begin{equation}\label{eq:center}
 C_{p,k}=kv-vs_p\big(\phi(x)+x\Phi(x)\big)-v c_3 x\phi(x).
\end{equation} All references to moment convergence below concern the entropy coordinate. The map parameters, including the convention of one address per stopped gasket, remain fixed.

\begin{theorem}[Simultaneous Limit]\label{thm:joint}
Suppose $p,k\to\infty$ and $x_{p,k}\to x\in[-\infty,\infty]$. Jointly with $V/m_V(p)\Rightarrow A/\mu$, we have, with convergence of all finite moments of the centered entropy,
\begin{equation}\label{eq:joint}
 H_{p,k}-C_{p,k}
 \ \Longrightarrow\
 (1-\Phi(x))L+\Phi(x)\bigl(\log(\Lambda A/\mu)-d_*\bigr).
\end{equation}
Here $\Lambda=\lim_{p\to\infty} m_V(p)/p^2$. In particular $H_{p,k}-kv\Rightarrow L$ with all finite moments if $k\le(\lambda-\epsilon)\log p$ for a fixed $\epsilon>0$. For finite $x$,
\begin{equation}\label{eq:rounding}
 \frac{H_{p,k}-kv}{v\sigma\sqrt{\log p}}
 \longrightarrow -\phi(x)-x\Phi(x)
\end{equation}
in every finite $L^r$. If $k/\log p\to c\in[0,\infty]$, then $H_{p,k}/\log p\to\min(vc,2)$ in every finite $L^r$.
\end{theorem}

The two terms on the right of \eqref{eq:joint} are on the \emph{same} decorated disk. At large depths nearly all vertices have run out of loops and the only remaining random term on this scale is log volume. In \eqref{eq:center} the first correction records the missing depth of a pointed vertex. The second comes from the third cumulant of that depth. The constant $d_*$ measures the information lost by keeping the vertices of a terminal gasket together. Figure~\ref{fig:transition} compares the shortfall in \eqref{eq:rounding} with the consecutive-perimeter law of Section~\ref{sec:perimeter-size}. Figure~\ref{fig:proof5} outlines the proof.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[x=.98cm,y=1.25cm]
 \node[ink] at (0,2.54) {Mean gain per boundary step};
 \draw[slate,->] (-3,0)--(3.38,0) node[right] {$x$};
 \draw[slate,->] (-3,0)--(-3,2.28);
 \foreach \t in {-3,0,3} \draw[slate] (\t,.04)--(\t,-.04) node[below] {$\t$};
 \foreach \t in {1,2} {\draw[slate,densely dotted] (-3,\t)--(3,\t);
  \node[left,slate] at (-3,\t) {$\t$};}
 \draw[slate,densely dotted] (0,0)--(0,1);
 \draw[tealref,very thick] plot[smooth] coordinates {(-3.00,0.00270) (-2.85,0.00437) (-2.70,0.00693) (-2.55,0.01077) (-2.40,0.01640) (-2.25,0.02445) (-2.10,0.03573) (-1.95,0.05118) (-1.80,0.07186) (-1.65,0.09894) (-1.50,0.13361) (-1.35,0.17702) (-1.20,0.23014) (-1.05,0.29372) (-0.90,0.36812) (-0.75,0.45325) (-0.60,0.54851) (-0.45,0.65271) (-0.30,0.76418) (-0.15,0.88076) (0.00,1.00000) (0.15,1.11924) (0.30,1.23582) (0.45,1.34729) (0.60,1.45149) (0.75,1.54675) (0.90,1.63188) (1.05,1.70628) (1.20,1.76986) (1.35,1.82298) (1.50,1.86639) (1.65,1.90106) (1.80,1.92814) (1.95,1.94882) (2.10,1.96427) (2.25,1.97555) (2.40,1.98360) (2.55,1.98923) (2.70,1.99307) (2.85,1.99563) (3.00,1.99730)};
 \fill[tealref] (0,1) circle (1.7pt);
 \node[tealref] at (1.8,1.08) {$2\Phi(x)$};
\end{scope}
\begin{scope}[shift={(7.7,0)},x=.98cm,y=.83cm]
 \node[ink] at (0,3.825) {Shortfall from linear growth};
 \draw[slate,->] (-3,0)--(3.38,0) node[right] {$x$};
 \draw[slate,->] (-3,0)--(-3,3.42);
 \foreach \t in {-3,0,3} \draw[slate] (\t,.06)--(\t,-.06) node[below] {$\t$};
 \foreach \t in {1,2,3} \node[left,slate] at (-3,\t) {$\t$};
 \draw[slate,dashed] (0,0)--(3,3);
 \draw[umber,very thick] plot[smooth] coordinates {(-3.00,0.00038) (-2.85,0.00064) (-2.70,0.00106) (-2.55,0.00171) (-2.40,0.00272) (-2.25,0.00423) (-2.10,0.00647) (-1.95,0.00970) (-1.80,0.01428) (-1.65,0.02064) (-1.50,0.02931) (-1.35,0.04090) (-1.20,0.05610) (-1.05,0.07568) (-0.90,0.10043) (-0.75,0.13117) (-0.60,0.16867) (-0.45,0.21367) (-0.30,0.26676) (-0.15,0.32842) (0.00,0.39894) (0.15,0.47842) (0.30,0.56676) (0.45,0.66367) (0.60,0.76867) (0.75,0.88117) (0.90,1.00043) (1.05,1.12568) (1.20,1.25610) (1.35,1.39090) (1.50,1.52931) (1.65,1.67064) (1.80,1.81428) (1.95,1.95970) (2.10,2.10647) (2.25,2.25423) (2.40,2.40272) (2.55,2.55171) (2.70,2.70106) (2.85,2.85064) (3.00,3.00038)};
 \fill[umber] (0,.39894) circle (1.7pt);
 \node[umber] at (-.86,2.03) {$\phi(x)+x\Phi(x)$};
\end{scope}
\end{tikzpicture}
\caption{Two limits at depth $\lambda\log p+x\sigma\sqrt{\log p}$. On the left, the mean gain multiplied by $p$ at a common depth (Theorem~\ref{thm:step}). On the right, the shortfall $kv-H_{p,k}$ in units of $v\sigma\sqrt{\log p}$, with the line $y=x$ for $x\ge0$. The first curve is twice the derivative of the second. Both curves are analytic predictions.}
\label{fig:transition}
\end{figure}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \node[fill=mint,draw=tealref,rounded corners,align=center,text width=3.45cm,minimum height=1.32cm] (a) at (0,0) {One-vertex law\\Lemma~\ref{lem:depth}};
 \node[fill=mint,draw=tealref,rounded corners,align=center,text width=3.45cm,minimum height=1.32cm] (b) at (0,-2) {Volume moments\\Lemmas~\ref{lem:g-moment}--\ref{lem:masscontrol}};
 \node[fill=mist,draw=slate,rounded corners,align=center,text width=3.55cm,minimum height=1.32cm] (c) at (4.75,0) {Explicit centering\\Lemma~\ref{lem:shortfall}};
 \node[fill=mist,draw=slate,rounded corners,align=center,text width=3.55cm,minimum height=1.32cm] (d) at (4.75,-2) {Terminal cost\\Lemma~\ref{lem:slow}};
 \node[fill=sand,draw=umber,rounded corners,align=center,text width=3.25cm,minimum height=1.46cm] (e) at (9.4,-1) {Entropy on a map\\Theorem~\ref{thm:joint}};
 \draw[thick,->,slate] (a)--(c);
 \draw[thick,->,slate] (b)--(d);
 \draw[thick,->,slate] (a.south east)--(d.north west);
 \draw[thick,->,slate] (c.east)--(e.north west);
 \draw[thick,->,slate] (d.east)--(e.south west);
\end{tikzpicture}
\caption{Two parts of the proof of Theorem~\ref{thm:joint}. The one-vertex calculation locates the transition. The volume bounds allow a sum over an entire generation and control its random error. Equation~\eqref{eq:fullidentity} brings these estimates together.}
\label{fig:proof5}
\end{figure}

\subsection{The Pointed Depth and Its First Differences}
Set $\delta(y)=\pi^{-1}\arccos y$ and $C(y)=2^{1-2\delta(y)}/((1+y)\Gamma(1-\delta(y)))$. Use the branches analytic on $|y|<1$ with $\delta(0)=1/2$.

\begin{lemma}[Pointed Asymptotics]\label{lem:depth}
Let $P_p(z)=\mathbb E_p^\bullet z^N$. For some $1<R<1/r_0$ and $\eta>0$, as $p\to\infty$ uniformly for $|z|\le R$,
\begin{equation}\label{eq:quasi}
 P_p(z)=D(z)p^{\omega(z)}(1+O(p^{-\eta})),\qquad
 D(z)=C(r_0z)/C(r_0),\quad
 \omega(z)=\delta(r_0)-\delta(r_0z).
\end{equation}
In particular $b_*=vD'(1)$, and $(N-\lambda\log p)/(\sigma\sqrt{\log p})$ under $\mathbb P_p^\bullet$ converges to a standard Gaussian with all finite moments. Also
\begin{equation}\label{eq:lipschitz}
 |B_j(q)-B_j(p)|\le C_0(1+|\log(q/p)|),\qquad
 0\le B_j(p)-B_{j+1}(p)\le v.
\end{equation}
For $q/p\to u\in(0,\infty)$ and $x_{p,k}\to x$,
\begin{align}
 B_k(q)-B_k(p)&\longrightarrow 2(1-\Phi(x))\log u,\label{eq:depth-diff}\\
 B_{k-1}(q)-B_k(q)&\longrightarrow v(1-\Phi(x))\quad(k\ge1).\label{eq:depth-step}
\end{align}
\end{lemma}
\begin{proof}
By Budd \cite[Proposition 5, (23) and Theorem 5]{Budd}, $P_p(z)=h_{r_0 z}(p)/h_{r_0}(p)$ and, for $p\ge1$,
\[
 h_y(p)=\frac{1}{1+y}[w^{2p}]
   \left(\frac{1+w}{1-w}\right)^{1-\delta(y)} .
\]
Indeed the two terms of the hyperbolic cosine have equal even coefficients. The identity extends analytically from real $z$ to $|r_0 z|<1$ by the probability generating function and Budd's range of real arguments. To justify the uniform complex error used here, set $d=1-\delta(y)$. On $|y|\le r_0R<1$ the real part of $d$ stays in a compact subinterval of $(0,1)$. Deform the coefficient contour onto the cuts from $\pm1$ outwards. The contributions at infinity and at the endpoints vanish since $p\ge1$ and $0<\operatorname{Re} d<1$. The boundary values differ by the factors $e^{\pm i\pi d}$, giving
\[
 (1+y)h_y(p)=\frac{\sin(\pi d)}{\pi}\int_0^\infty e^{-2pt}
 \left(\coth(t/2)^d-\tanh(t/2)^d\right)\dd t .
\]
At zero the difference equals $(2/t)^d(1+O(t^2))+O(t^{\operatorname{Re} d})$ uniformly. The tail from one onwards is exponentially small. The gamma integral and reflection formula give $h_y(p)=C(y)p^{-\delta(y)}(1+O(p^{-\eta}))$ for some $\eta>0$ uniformly, as claimed.

The analytic error may be differentiated on smaller disks. Expanding $\omega(e^t)=\lambda t+\sigma^2t^2/2+O(t^3)$ gives the mean, the CLT by moment generating functions, and uniform exponential moments of the standardized variables for bounded tilts. In particular the maximal point probability tends to zero. Chernoff's bound gives a polynomially small probability outside any fixed positive multiple of $\log p$ from the mean. We will also use
\begin{equation}\label{eq:cf}
 |P_p(e^{it})|\le C_1 e^{-c_1t^2\log p},\qquad |t|\le\pi .
\end{equation}
Indeed the positive Taylor coefficients of $\arcsin$ on its odd powers give the bound just from the linear term.

For the delicate comparison of means, let $u=q/p$ stay in a fixed compact subset of $(0,\infty)$. With $\ell=\log p$, put
\[
 Q(z)=\frac{P_q(z)-P_p(z)}{z-1}-\lambda\log u\,P_p(z).
\]
We claim that the sum of absolute values of its coefficients is $o(1)$ uniformly. Near $z=1$ factor out $P_p(z)$. The ratio $P_q(z)/P_p(z)$ is $u^{\omega(z)}$ times an analytic relative correction $1+O(p^{-\eta})$ equal to one at $z=1$. After division by $z-1$, Cauchy's estimate bounds the contribution of this correction by $O(p^{-\eta})$. The remaining factor is $O(|z-1|)$. By \eqref{eq:cf} and the same bound away from one, the circle $L^2$ norm of $Q$ is $O(\ell^{-3/4})$. Parseval and Cauchy--Schwarz give $O(\ell^{-1/4})$ for the first $\lfloor K\ell\rfloor$ absolute coefficients. On a circle of radius between one and $R$, \eqref{eq:quasi} gives a polynomial bound in $p$, so the remaining sum tends to zero for $K$ large.

The coefficient of $z^i$ in the quotient is $\mathbb P_q^\bullet(N>i)-\mathbb P_p^\bullet(N>i)$. Summing from $i=k$ and using the CLT proves \eqref{eq:depth-diff} since $v\lambda=2$. The same bound uniformly over $k$ and successive doublings gives \eqref{eq:lipschitz}, including the finitely many small comparable pairs. The second difference \eqref{eq:depth-step} is $v\mathbb P_q^\bullet(N\ge k)$.
\end{proof}

\subsection{A Moment Bound for One Split}\label{sec:forestbound}
The proof needs a moment strictly above one for the rescaled map volume. For the question of conditioning on exact size we need a larger moment for the first split alone. The following argument supplies both. Write $G$ for the size of the first gasket.

\begin{lemma}[One Generation]\label{lem:g-moment}
For $1<s<(\alpha+1)/2$,
\[
 \mathbb E_p\Big(G+\sum_{|u|=1}\chi_u^2\Big)^s\le C_s p^{2s}.
\]
Also $\mathbb E_p G^s\le C_s p^{\alpha s}$ in this range.
\end{lemma}
\begin{proof}
Use the iid forest of Lemma~\ref{lem:small}. Let $K_i$ be its successive offspring counts in the walk representation, $S_n=\sum_{i\le n}(K_i-1)$ and $T=\inf\{n:S_n=-p\}$. We have $G=1+\#\{i\le T:K_i=0\}$, and each child perimeter label is a positive $K_i$, with some degree-two entries discarded. The offspring law has mean one and probabilities $O((1+j)^{-1-\alpha})$ at $j$ by \cite[(2.5)--(2.8)]{ADH}. Under the forest law $T$ is the sum of $p$ iid one-tree times with tail bounded by $C t^{-1/\alpha}$ by \cite[(2.18)]{ADH}. A union bound for terms above $t$ and Markov on the truncated sum give
\[
 \mathbb Q_p(T\ge t)\le C\min(1,p t^{-1/\alpha}).
\]
Since $G\le1+T$, unpointing gives $\mathbb E_p G^s=\mathbb E_p G\,\mathbb E_{\mathbb Q_p}G^{s-1}\le C p^{\alpha s}$, using $s-1<1/\alpha$.

Write $U=G+\sum\chi_u^2$. At $T=n$, $\sum_{i\le n}K_i=n-p$, so $U\le C n^2$. The probability of $T=n$ and $G<c n$ is exponentially small in $n$ by the binomial bound at deterministic $n$ for a sufficiently small $c>0$. These terms in $\mathbb E_p U^s=\mathbb E_p G\,\mathbb E_{\mathbb Q_p}(U^s/G)$ cost at most $C p^\alpha\sum_{n\ge p}n^{2s}e^{-c'n}$. On the remaining event replace $1/G$ by $C/T$.

For a dyadic integer $t\ge1$ use the tilted step law with density
$e^{-\xi(K_i-1)}/M(\xi)$, $\xi=t^{-1/\alpha}$, $M(\xi)=\mathbb E e^{-\xi(K_i-1)}$. Its expectation is denoted by $\mathbb E_\xi$. The centered step and the power tail give $1\le M(\xi)\le\exp(C\xi^\alpha)$ by splitting the Taylor remainder at $1/\xi$. The likelihood of the original stopped path relative to this tilt on $t\le T<2t$ is $M(\xi)^T e^{-\xi p}\le C e^{-p/t^{1/\alpha}}$. Under the tilt, $T$ is stochastically smaller by coupling ordered steps. Put $D_i=1+K_i^2$ and $U_t=\sum_{i\le T\wedge 2t}D_i$. Then
\[
 \mathbb E_\xi D_i^j\le C t^{2j/\alpha-1}\quad(j=1,2),\qquad
 \sum_{i\le 2t}\mathbb P_\xi(T\ge i)\le Ct\,m_t,\qquad
 m_t=\min(1,p t^{-1/\alpha}).
\]
The first bound follows by summing the exponentially cut off offspring tail. In the square of $U_t$, for $i<j$ retain only $\{T\ge i\}$, which is independent of both steps. Thus
$\mathbb E_\xi U_t^2\le Ct m_t(\mathbb E_\xi D_1^2+2t(\mathbb E_\xi D_1)^2)\le C m_t t^{4/\alpha}$.
H\"older on $T\ge t$ gives $\mathbb E_\xi[U_t^s\one_{\{T\ge t\}}]\le C m_t t^{2s/\alpha}$. Since $U\le2U_t$ on the block, its unpointed contribution is bounded by
\[
 C p^\alpha t^{2s/\alpha-1} m_t e^{-p/t^{1/\alpha}} .
\]
Summing over dyadic $t\le p^\alpha$ uses the exponential factor. Above $p^\alpha$ the exponent of $t$ is $(2s-1)/\alpha-1<0$. Both sums are $O(p^{2s})$.
\end{proof}

\subsection{Concentration Across a Generation}

For a function of a subtree at perimeter $q$ let $\mathbb E_q$ integrate that entire subtree. Denote the first-level gasket volume at $u$ by $G_u$. The identity $V_u=G_u+\sum_i V_{ui}$ is deterministic. At the root the same identity gives $G=G_\varnothing$.

\begin{lemma}[Contraction and Volume]\label{lem:masscontrol}
There is $r_1>1$ such that for each $1<r\le r_1$ there are $C<\infty$ and $\rho<1$ with
\begin{equation}\label{eq:concrete}
 \mathbb E_p\sum_{|u|=i}\chi_u^{2r}\le C\rho^i p^{2r},
 \qquad \sup_{p\ge1}\mathbb E_p(V/p^2)^r<\infty .
\end{equation}
If centered subtree marks $Y(q)$, possibly from a family, satisfy $\mathbb E_q|Y(q)|^r\le C q^{2r}$ uniformly, then
\[
 \left\|p^{-2}\sum_{|u|=i}Y^{(u)}(\chi_u)\right\|_r\le C'\rho^{i/r}.
\]
The marks are evaluated by the same rule in the independent fillings given the perimeter tree through $i$.
\end{lemma}
\begin{proof}
Take $r_1<(\alpha+1)/2$ so close to one that $m(2r)<1$ on this interval. By \cite[Lemma 16]{CCM} the one-step expectation of the power sum is bounded by $(1-\epsilon)p^{2r}$ at all sufficiently large $p$. To include small sizes take
$w(p)=p^{2r}+C_0m_V(p)$, $w(0)=0$. The deficit
\[
 w(p)-\mathbb E_p\sum_i w(\chi_i)
 =p^{2r}-\mathbb E_p\sum_i\chi_i^{2r}+C_0\mathbb E_p G
\]
is strictly positive on the finite exceptional set for $C_0$ sufficiently large, and elsewhere at least $\epsilon p^{2r}$. Since $w(p)\asymp p^{2r}$, iteration gives the first bound. Conditional independence and the centered-sum inequality used to prove \eqref{eq:mark} give the assertion for marks. Take as a mark $G+\sum_i m_V(\chi_i)-m_V(p)$. Lemma~\ref{lem:g-moment} gives the required moment. Summing this mark over all generations telescopes to $V-m_V(p)$ because the map is finite. Minkowski and the geometric bound give the volume assertion.
\end{proof}

We use three consequences repeatedly. First, write $U=V/p^2$. For a vertex observable $Z(z)$ let $\langle Z\rangle=V^{-1}\sum_z Z(z)$ denote its empirical mean. For nonnegative $Z$,
\begin{equation}\label{eq:point}
 \mathbb E_p[U\langle Z\rangle]=(m_V(p)/p^2)\mathbb E_p^\bullet Z .
\end{equation}
If the pointed moments of all orders are uniformly bounded, all ordinary moments of $\langle |Z|\rangle$ are uniformly bounded by Jensen, Cauchy--Schwarz and Lemma~\ref{lem:small}. For example bound $(\langle|Z|\rangle)^h$ by $\langle |Z|^{2h}\rangle^{1/2}$ and insert $U^{1/2}U^{-1/2}$. A rare pointed event can thus be discarded for any fixed finite moment. Also for $r>1$ sufficiently small above one,
\begin{equation}\label{eq:marked-moment}
 \mathbb E_p|U\langle Z\rangle|^r
 \le(\mathbb E_p U^{2r-1})^{1/2}
       (\mathbb E_p[U\langle |Z|^{2r}\rangle])^{1/2}.
\end{equation}

Second, the chain $S_i$ of half-perimeters surrounding a pointed vertex, killed at zero after time $N$, has transition weights
$\mathbb E_p\sum_{j:\chi_j=q}m_V(q)/m_V(p)$ for $q>0$. Here $S_0=p$. This is the chain of \cite[\S4.1]{ADH}, distinct from the walk used in Lemma~\ref{lem:g-moment}. Given a positive current size $q$, the remaining map has the pointed law at $q$. In particular
\begin{equation}\label{eq:gasket-log}
 \sup_p \mathbb E_p^\bullet(\log G_*)^h<\infty \qquad(h\ge1).
\end{equation}
Indeed the contribution from termination at the current step given size $q$ is $\mathbb E_q[G(\log G)^h]/m_V(q)\le C_h q^{\alpha-2}(1+\log q)^h$, by Lemma~\ref{lem:g-moment} applied to $G/q^\alpha$ and the mean bound. The expected number of visits to $[e^j,e^{j+1}]$ is uniformly bounded by \cite[Proposition 4.8(i)]{ADH}. Summing over these intervals proves \eqref{eq:gasket-log}.

Third, $\log(V/p^2)$ has all finite moments uniformly under the ordinary and the pointed laws by Lemmas~\ref{lem:small} and~\ref{lem:masscontrol}. The same is true of $\log(\chi_i/p)$ seen by a pointed vertex on survival of one step, with value zero upon death. Indeed
\[
 \mathbb E_p^\bullet\big[|\log(S_1/p)|^h\one_{\{S_1>0\}}\big]
 \le C\mathbb E_p\sum_{\chi_i>0}(\chi_i/p)^2|\log(\chi_i/p)|^h
 \le C_h
\]
by the two neighboring powers in \cite[Lemma 16]{CCM}. The probability of termination immediately is $O(p^{\alpha-2})$.

\subsection{The Terminal Gasket and Its Limiting Cost}

\begin{lemma}[The Cost of a Stopped Address]\label{lem:slow}
The limit $d_*=\lim_{p\to\infty}\mathbb E_p^\bullet\log G_*$ exists and lies in $[\log 2,\infty)$. We have $d_{p,k}=d_*\Phi(x_{p,k})+o(1)$ uniformly in $k$. If $q/p\to u\in(0,\infty)$ then $d_{q,k}-d_{p,k}\to0$ for any sequence $k=k(p)\ge0$. Moreover
\begin{equation}\label{eq:dg}
 D_{p,k}^{\rm stop}:=\frac1V\sum_{|w|<k}G_w\log G_w
 =d_{p,k}+o_{L^h}(1),\qquad 1\le h<\infty ,
\end{equation}
as $p\to\infty$, uniformly over $k\ge0$.
\end{lemma}
\begin{proof}
First, changing $k$ by a bounded amount changes $d_{p,k}$ by $o(1)$ uniformly by \eqref{eq:gasket-log} and vanishing maximal atom of $N$. We prove slow variation using two representations of the same expectation.

Set $a_p=\mathbb E_{\mathbb Q_p}G^{-1}=1/\mathbb E_p G\asymp p^{-\alpha}$. The $p$ iid trees of the pointed-gasket forest, marked with their unpointed fillings, contribute leaf counts $J_i$ with $G=1+\sum J_i$. In a single such tree, let $Z_{i,k}$ be the total of $G_w\log G_w$ over the gaskets strictly below the root at generations less than $k$ belonging to that tree's fillings. The variables $(J_i,Z_{i,k})$ are iid for a given $k$. Unpointing gives for $k\ge1$
\begin{equation}\label{eq:slowform}
 a_pm_V(p)d_{p,k}=
 \mathbb E_{\mathbb Q_p}\log G+
 p\,\mathbb E_{\mathbb Q_p}\frac{Z_{1,k}}{G}.
\end{equation}
The first term is $O(1+\log p)$ by the forest tail in Lemma~\ref{lem:g-moment}. The expectation multiplying $p$ is a moment sequence in $p-1$, since inserting $G^{-1}=\int_0^1 t^{G-1}\dd t$ gives a nonnegative mixture of $(\mathbb E t^{J_1})^{p-1}$. Its value is $O(p^{1-\alpha})$ uniformly in $k$ by \eqref{eq:gasket-log}. Its first difference is $O(p^{-\alpha})$ by $(1-z)z^{p-1}\le C p^{-1}z^{\lfloor p/2\rfloor-1}$ on $[0,1]$ for $p\ge2$. Since $a_pm_V(p)\sim c p^{2-\alpha}$, the functions $y\mapsto d_{\lfloor p y\rfloor,k}$ on compact subintervals of $(0,\infty)$ are bounded and asymptotically equicontinuous. Indeed the first term vanishes after normalization, the second numerator after division by $p^{2-\alpha}$ has bounded slopes upon interpolation on the $1/p$ mesh, and the normalized denominator converges locally uniformly to $cy^{2-\alpha}$. For $k=0$ the claim is immediate.

Take any locally uniform subsequential limit $f(y)$ with $k=k(p)$. Pass further to a bounded or diverging sequence of depths. For bounded $k$ the limit is zero by the depth CLT and uniform integrability. Otherwise $k\to\infty$. By the first-step decomposition of the pointed chain the immediate termination term vanishes locally uniformly and the continuation uses $d_{S_1,k-1}$. The law of $S_1/q$ from size $q$ tends to that of $\xi>0$ with law $\mathbb E\sum_i\ell_i^2\delta_{\ell_i}$ by \cite[Proposition 4.2]{ADH} or \cite[Lemma 16]{CCM} and $m_V(q)\sim\Lambda q^2$. Thus $f(y)=\mathbb E f(y\xi)$, by tightness away from zero and infinity and the bounded-change estimate above. This forces $f$ to be constant. For completeness, $\log\xi$ has exponential moments near zero by \eqref{eq:transform} and has an absolutely continuous law by the jump description, since the jumps in a fixed null set are absent on every finite time interval. Its characteristic function equals one only at zero. Taking the Fourier transform of the bounded function $t\mapsto f(e^t)$ as a tempered distribution, the harmonic identity gives a transform supported at zero. Indeed the characteristic function is smooth with bounded derivatives of all orders and one may divide by one minus this multiplier on any compact test supported off zero. For the multiplier step one may pair with a Schwartz function first. Fubini applies by boundedness, and the log jump moments ensure that convolution with this law preserves the Schwartz space. A distribution supported at a point is a finite combination of delta derivatives, so the bounded continuous function is a constant polynomial. This proves the first assertion by subsequences.

\paragraph{A Common Constant at the End of the Address.}
Let $d_p=\mathbb E_p^\bullet\log G_*$. The preceding proof also applies with $k=\infty$, by monotone convergence in \eqref{eq:slowform}. Alternatively approximate both $d_p,d_q$ by their truncations at the same sufficiently large $k=k(p,q)$. Thus $d_q-d_p\to0$ for comparable sizes tending to infinity, uniformly on compact ranges of $q/p$ in $(0,\infty)$.

Fix an integer $M$ and stop the pointed chain from $p>M$ at $\tau=\inf\{i:S_i\le M\}$. This is finite since the map is finite. For $b>0$ we have, uniformly in $p>M$,
\[
 \mathbb P_p^\bullet(S_\tau=0)\le C M^{\alpha-2},
 \qquad
 \mathbb P_p^\bullet(0<S_\tau<M e^{-b})\le C e^{-\epsilon b}
\]
for some $\epsilon>0$. Indeed, for $q\in[M e^j,M e^{j+1}]$ the chance of immediate death is $O((M e^j)^{\alpha-2})$. On a positive step,
$\mathbb E_q^\bullet[(S_1/q)^{-\epsilon}\one_{\{S_1>0\}}]\le C$ for $2-\epsilon>\alpha$, by the same power estimate as for the log ratio. Thus the probability of the second event in one step from this band is at most $C e^{-\epsilon(b+j)}$. Sum both bounds using the uniform occupation estimate of \cite[Proposition 4.8(i)]{ADH}.

On positive entry the conditional expected terminal reward is $d_{S_\tau}$ by the Markov property. For entry by death use Cauchy--Schwarz and \eqref{eq:gasket-log}. Since $d_q$ is bounded,
\[
 \sup_{p>M}|d_p-d_M|\le
 \sup_{M e^{-b}\le q\le M}|d_q-d_M|
 +C\big(M^{(\alpha-2)/2}+e^{-\epsilon b}\big).
\]
First send $M$ to infinity, then $b$ to infinity. This proves the Cauchy criterion for $d_p$ and gives a limit $d_*\ge\log 2$, since a gasket has at least two vertices.

For every $k$, $d_p-d_{p,k}=\mathbb E_p^\bullet[\one_{\{S_k>0\}}d_{S_k}]$. For fixed $M$ we have $\sup_k\mathbb P_p^\bullet(1\le S_k\le M)\to0$. Indeed the chance of immediate termination from any such size is bounded below, whereas $\sup_k\mathbb P_p^\bullet(N=k)\to0$. Replacing $d_{S_k}$ by $d_*$ on survival and using the uniform convergence of the distribution functions to the continuous Gaussian limit gives
\begin{equation}\label{eq:terminal}
 d_{p,k}=d_*\Phi(x_{p,k})+o(1)
\end{equation}
uniformly in $k$.

\paragraph{Concentration on a Single Map.}
To pass to \eqref{eq:dg}, take $k\to\infty$ and first cut at a fixed depth $i$. Earlier stopped vertices have vanishing contribution by \eqref{eq:point}, \eqref{eq:gasket-log} and the depth CLT. Within each surviving cell of half-perimeter $q$ use the centered mark $V_u(D_{q,k-i}^{\rm stop}-d_{q,k-i})$, with the statistic evaluated on its filling. By \eqref{eq:marked-moment} its $r$-moment is bounded by $Cq^{2r}$ for $r>1$ sufficiently close to one. Lemma~\ref{lem:masscontrol}, inverse moments and H\"older bound the $L^1$ norm of the sum divided by $V$ by $C\rho^{i/r}$. The remaining weighted means may be replaced by $d_{p,k}$ in $L^1$ for fixed $i$ by slow variation, the bounded-change estimate and tightness of $S_i/p$ away from zero and infinity under the pointed law \cite[Proposition 4.2]{ADH}. Use \eqref{eq:point} to return to the ordinary law. Now let $i\to\infty$. For bounded $k$ both sides tend to zero. Uniform bounds of every higher order from \eqref{eq:point} and \eqref{eq:gasket-log} finish the proof by interpolation.
\end{proof}

\subsection{The First Correction to the Gaussian Formula}
The depth is integer valued. We derive the correction directly for a continuous piecewise linear payoff, avoiding a pointwise distribution function expansion with a lattice term.

\begin{lemma}[Expected Shortfall]\label{lem:shortfall}
With $s_p=\sigma\sqrt{\log p}$, $x=x_{p,k}$ and $c_3=(1+2r_0^2)/(6(1-r_0^2))$, uniformly over integers $k\ge0$,
\begin{equation}\label{eq:shortfall}
 \mathbb E_p^\bullet(k-N)_+
 =s_p\big(\phi(x)+x\Phi(x)\big)-D'(1)\Phi(x)+c_3 x\phi(x)+o(1).
\end{equation}
\end{lemma}
\begin{proof}
Set $\ell=\log p$, $s=s_p$, $X=(N-\lambda\ell)/s$, $\eta_p=\mathbb E_p^\bullet N-\lambda\ell=D'(1)+O(p^{-\eta})$, and let $F_p$ be the characteristic function of $X$. Compare it to the Fourier transform of the signed density
\[
 \phi(y)\left(1+\frac{\eta_p y+c_3(y^3-3y)}s\right),\qquad
 F_p^0(t)=e^{-t^2/2}\left(1+\frac{\eta_p it+c_3(it)^3}s\right).
\]
The mass and first moment match exactly. We claim
\[
 \int_\R |F_p(t)-F_p^0(t)|\frac{\dd t}{t^2}=O(s^{-2}).
\]
For $|t|\le s^{1/5}$ use \eqref{eq:quasi} near one and take an analytic logarithm there. The exponent is
\[
 \log F_p(t)=-t^2/2+\frac{\eta_p it+c_3(it)^3}s
 +O\big((t^2+t^4)/s^2\big).
\]
Indeed the third derivative of $u\mapsto\omega(e^u)$ at zero is $6\sigma^2 c_3$. After retaining its exact linear term, the logarithm of the analytic prefactor has remainder $O(t^2/s^2)$ by Cauchy's estimate. Exponentiating gives an error bounded by $C e^{-t^2/2}(t^2+t^4+t^6)/s^2$. From $s^{1/5}$ to $\pi s$ use \eqref{eq:cf} and the Gaussian bound for $F_p^0$. Beyond this range $|F_p|$ is periodic of period $2\pi s$, with integral bounded uniformly on each period by \eqref{eq:cf}. The intervals centered at $2\pi m s$, $m\ne0$, contribute at most $C/(m^2s^2)$ each for $F_p$, and the Gaussian tail is negligible. This proves the claim.

Use $|u|=\pi^{-1}\int_\R(1-\cos(tu))\dd t/t^2$ and $2(x-y)_+=|x-y|+x-y$. Both measures have finite absolute first moments. The expected payoff $(x-X)_+$ therefore differs from integration against the signed density by $O(s^{-2})$, uniformly in $x$. Twice integrating by parts gives the corrections $-\Phi(x)$ for $y\phi(y)$ and $x\phi(x)$ for $(y^3-3y)\phi(y)$. Multiply by $s$ to conclude.
\end{proof}

\subsection{Proof of the Simultaneous Limit}

For a fresh map of size $q$ and $j\ge1$ set
\begin{equation}\label{eq:step}
 Y_j(q)=\sum_i V_iB_{j-1}(\chi_i)-VB_j(q).
\end{equation}
Terms for absent children are omitted throughout. The pointed first step centers this quantity exactly. In fact when a child is entered the count is one plus its remaining count, whereas on the gasket $(N-j)_+=0$. Hence
\[
 \mathbb E_q\sum_i V_iB_{j-1}(\chi_i)=
 m_V(q)\,\mathbb E_q^\bullet[B_{j-1}(S_1)\one_{\{S_1>0\}}]
 =m_V(q)B_j(q)
\]
with the value at the cemetery state taken to be zero. By \eqref{eq:lipschitz} the contribution per vertex inside a child is bounded in absolute value by $C(1+|\log(\chi_i/q)|)$. The per-vertex term on the first gasket is $-B_j(q)=O(1+\log q)$ and has pointed probability $O(q^{\alpha-2})$. Thus the per-vertex moments are bounded under the pointed law uniformly in $q,j$. By \eqref{eq:marked-moment} the marks satisfy Lemma~\ref{lem:masscontrol} uniformly for some $r>1$.

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
Let
\[
 Z_{p,k}=\frac{1}{V}\sum_{i=0}^{k-1}\sum_{|u|=i}Y^{(u)}_{k-i}(\chi_u),\qquad
 J_{p,k}=\frac1V\sum_{|u|=k}V_u(\log V_u-B_0(\chi_u)).
\]
All such sums run over present vertices of the perimeter tree. In particular when $k=0$ we use an empty sum and the single root mark. The first sum telescopes to $V^{-1}\sum_{|u|=k}V_u B_0(\chi_u)-B_k(p)$. The sum of $v_i\log v_i$ over the address counts splits into the surviving terms $V_u\log V_u$ and all the earlier $G_w\log G_w$, yielding
\begin{equation}\label{eq:fullidentity}
 H_{p,k}=\log V-B_k(p)-Z_{p,k}-J_{p,k}-D_{p,k}^{\rm stop}.
\end{equation}
This identity isolates the fluctuations at earlier generations, a terminal mark and the stopped vertices.

\paragraph{Early Generations.}
Use a single $r>1$ close enough to one that $2r-1\le r_1$ in \eqref{eq:marked-moment}. For the $i$th level of $Z_{p,k}$, first divide by $p^2$ and apply Lemma~\ref{lem:masscontrol}. Multiplication by $p^2/V$ costs a bounded $L^{r/(r-1)}$ norm by Lemma~\ref{lem:small}. Thus the level has $L^1$ norm at most $C\rho^{i/r}$. Its norms of all higher finite orders are bounded independently of $i,p,k$ by the per-vertex estimate, the pointed chain property at $i$ and \eqref{eq:point}. Interpolating gives an exponentially small tail after level $I$ in each finite norm.

For fixed $I<k$, the sum for $0\le i<I$ equals
\[
 \sum_{|u|=I}\frac{V_u}{V}\big(B_{k-I}(\chi_u)-B_k(p)\big)
 -B_k(p)\frac{R_{p,I}}{V}.
\]
The last term tends to zero in all finite norms by \eqref{eq:gasketbound}, inverse moments and $B_k(p)=O(1+\log p)$. For each retained cell the difference converges, in the joint limit of lengths and masses, to $(1-\Phi(x))(2\log\ell_u+Iv)$ by \eqref{eq:depth-diff}--\eqref{eq:depth-step}. The convergence is uniform for $\chi_u/p$ in compact subintervals of $(0,\infty)$ by the sequential form of those estimates. For the tails, the absolute difference is bounded by $C_I(1+|\log(\chi_u/p)|)$. Its pointed moments on survival are uniformly bounded to all orders by adding the first $I$ log ratios. The pointed probability of omitted indices tends to zero as the finite truncation grows by \cite[Lemma 16]{CCM} at exponent two and $m_V(q)\asymp q^2$. Hence \eqref{eq:point} and Theorem~\ref{thm:maps} give the joint limit, including volume, of the truncated sum as
\[
 (1-\Phi(x))\sum_{|u|=I}\frac{A_u}{A}(2\log\ell_u+Iv).
\]
Without the factor $1-\Phi(x)$, the sum is
$\log A-(H_I-Iv)-\sum_{|u|=I}(A_u/A)\log A(D_u)$.
The last average tends to $c_A$ by the centered mark estimate \eqref{eq:mark} with mark $A(\log A-c_A)$ and inverse area moments. Thus $Z_{p,k}$ converges jointly with volume to $(1-\Phi(x))(\log A-L-c_A)$.

\paragraph{Terminal Cells.}
Let $c(q)=\mathbb E_q^\bullet(\log V-B_0(q))$. The volume limit and the uniform moment above one in Lemma~\ref{lem:masscontrol} imply
\[
 c(q)\longrightarrow c_\infty=\log(\Lambda/\mu)+c_A-b_* .
\]
The function is bounded. Center the marks in $J_{p,k}$ by subtracting $c(\chi_u)$ inside each parenthesis. Their weighted sum tends to zero in $L^1$ by \eqref{eq:marked-moment} and Lemma~\ref{lem:masscontrol}. Uniform higher moments follow from \eqref{eq:point}. On survival, $S_k$ escapes bounded sets in the sense that $\mathbb P_p^\bullet(1\le S_k\le M)\to0$ for fixed $M$. Indeed for each such size the probability of stopping immediately is bounded below by a common positive number, whereas $\mathbb P_p^\bullet(N=k)\to0$. Thus $c(\chi_u)$ can be replaced by $c_\infty$.

The fraction of vertices surviving to $k$ tends to $1-\Phi(x)$ in all finite norms. To verify this, split at a fixed $I$ and center the number surviving in each filling by its volume times $\mathbb P_{\chi_u}^\bullet(N\ge k-I)$. Lemma~\ref{lem:masscontrol} gives an error bounded by $C\rho^{I/r}$ in $L^1$ after division. For fixed $I$ these probabilities converge to $1-\Phi(x)$ uniformly on compact ranges of $\chi_u/p$ by Lemma~\ref{lem:depth}. Use tightness as in Lemma~\ref{lem:slow} and let $I\to\infty$. This proves $J_{p,k}\to(1-\Phi(x))c_\infty$.

\paragraph{Combining the Terms.}
Substitute these limits and Lemma~\ref{lem:slow} into \eqref{eq:fullidentity}, using $B_0(p)-B_k(p)=v\mathbb E_p^\bullet(N\wedge k)$. Collecting the terms gives
\[
 H_{p,k}-v\mathbb E_p^\bullet(N\wedge k)+d_{p,k}
 \ \Longrightarrow\
 (1-\Phi(x))L+\Phi(x)\bigl(\log(\Lambda A/\mu)-b_*\bigr),
\]
including moments by the higher norm bounds. By Lemma~\ref{lem:shortfall} and $vD'(1)=b_*$,
$v\mathbb E_p^\bullet(N\wedge k)=C_{p,k}+b_*\Phi(x_{p,k})+o(1)$.
Now \eqref{eq:terminal} proves \eqref{eq:joint}. For $k\le(\lambda-\epsilon)\log p$ we have $C_{p,k}=kv+o(1)$ by the Gaussian tail bound. At finite $x$ division by $v s_p$ gives \eqref{eq:rounding}. Finally $C_{p,k}=\min(kv,2\log p)+O(s_p+1)$ uniformly by the Gaussian formula, and the remainder in \eqref{eq:joint} is bounded in every finite norm, passing to subsequences of $x_{p,k}$ if necessary.
\end{proof}

\subsection{The Last Depths with the Unshifted Disk Limit}

\begin{corollary}[Boundary of the Disk Regime]\label{cor:window}
Suppose $k\to\infty$ and $z=-x_{p,k}\to+\infty$. Put $w=z^2+4\log z-\log\log p$. If $w\to d\in\R\cup\{+\infty\}$, then
\[
 H_{p,k}-kv\ \Longrightarrow\
 L-\frac{v\sigma}{\sqrt{2\pi}}e^{-d/2}
\]
with convergence of all finite moments. If $w\to-\infty$ the centered entropy tends to $-\infty$ in probability. In particular the unshifted limit $L$ holds for a sequence $p,k\to\infty$ exactly when $z\to+\infty$ and $w\to+\infty$.
\end{corollary}
\begin{proof}
As $z\to+\infty$,
\[
 \phi(z)-z\Phi(-z)=\int_z^\infty(u-z)\phi(u)\dd u
 \sim\frac{\phi(z)}{z^2}.
\]
Indeed substitute $u=z+t/z$ and use dominated convergence. Now
$s_p\phi(z)/z^2=\sigma e^{-w/2}/\sqrt{2\pi}$, while $z\phi(z)\to0$. Apply \eqref{eq:center} and Theorem~\ref{thm:joint}. If $z$ does not tend to $+\infty$, on some subsequence the shortfall $kv-C_{p,k}$ diverges because $\phi(x)+x\Phi(x)$ is strictly positive and increasing, while the corrected variables are tight. Other failures of the stated criterion are excluded by taking a subsequential limit of $w$ and using that a probability distribution cannot equal its nonzero translate.
\end{proof}

\section{Monotonicity in Map Size}\label{sec:perimeter-size}
There are two ways to increase the size of a Boltzmann map. One may prescribe a longer boundary, leaving the number of vertices random. Alternatively one may condition on a larger number of vertices while the boundary is unchanged. The distinction matters even for the direction of an entropy comparison.

\subsection{Consecutive Perimeters with the Same Depth}
Put $h(p,k)=\mathbb E_p H_{p,k}$. Use the same stopped addresses at both sizes.

\begin{theorem}[One Boundary Step]\label{thm:step}
Uniformly in integers $k\ge0$, as $p\to\infty$,
\begin{equation}\label{eq:sizediff}
 p\big(h(p+1,k)-h(p,k)\big)=2\Phi(x_{p,k})+o(1).
\end{equation}
Consequently for every finite $C$, the mean increases strictly from $p$ to $p+1$ at every common depth $k\ge\lambda\log p-C\sqrt{\log p}$ for all sufficiently large $p$. It also increases eventually along any nondecreasing depth schedule satisfying this bound. At fixed positive $k$, the unscaled difference is $o(1/p)$. Theorem~\ref{thm:fixed} determines its eventual sign for grouped stopping.
\end{theorem}

The proof has two parts. The simultaneous limit controls comparisons over a fixed ratio of sizes. A separate estimate for differences of the forest averages excludes oscillations on the scale of one step. We give the estimate since a convergent sequence alone can have large successive differences.

\begin{lemma}[Regularity of the Forest Averages]\label{lem:regular}
Let $\Delta f(l)=f(l+1)-f(l)$. For any $p\ge4$ and $k\ge1$, write $h(l,k)=f(l)+e(l)$ for $p/2\le l\le2p$. The functions may depend on $p,k$. On the interior of this interval one can arrange
\[
 |\Delta^2 f(l)|\le C p^{-2},\qquad
 |\Delta e(l)|\le C p^{\alpha-3}(1+\log p).
\]
The constants are independent of $k$. The bounds use only differences with arguments in the interval.
\end{lemma}
\begin{proof}
In this proof a forest expectation without subscript uses $l$ iid marked trees. Let $J_i$ count leaves, and $T_i$ count leaves plus the volumes of all loop fillings belonging to tree $i$. Thus $G=1+\sum J_i$ and $V=1+\sum T_i$. The mark
\[
 Z_i=\sum_{\text{fillings }w\text{ in tree }i}
 V_w\big(\log V_w-H^{(w)}_{\chi_w,k-1}-B_k(p)\big)
\]
uses the \emph{fixed} reference $B_k(p)$ as $l$ varies. The sum is zero for a tree without a loop filling. Unpoint the gasket and apply the entropy chain rule. With $a_l=\mathbb E G^{-1}$ in this forest notation, we get
\begin{align}
 h(l,k)&=2\log p-B_k(p)+\frac{F_l-lM_l}{a_l}
                    -\frac{R_l}{a_l},\label{eq:regdecomp}\\
 F_l&=\mathbb E\frac{\log(V/p^2)}G,\quad
 M_l=\mathbb E\frac{Z_1}{GV},\quad
 R_l=\mathbb E\frac{\log G-B_k(p)}{V}.\notag
\end{align}
We take $e(l)=-R_l/a_l$.

We record the bounds used to difference these quantities. Below $\asymp p$ may use any fixed compact range of positive ratios, including a further halving. For $l\asymp p$,
\begin{equation}\label{eq:regbounds}
 \mathbb E\frac{|\log(V/p^2)|}G=O(a_l),\qquad
 l\,\mathbb E\frac{|Z_1|}{GV}=O(a_l).
\end{equation}
The first follows by unpointing and the log moments. For the second, the proof of \eqref{eq:fullidentity} gives
\[
 \sup_{q\ge1,j\ge0}\mathbb E_q^\bullet
       |\log V-H_{q,j}-B_j(q)|^2<\infty .
\]
Indeed $Z_{q,j}$ is bounded in every ordinary finite norm by the geometric sum, and $J_{q,j}$ and $D_{q,j}^{\rm stop}$ are uniformly bounded in the same norms by \eqref{eq:point}. Change to the pointed law by H\"older with \eqref{eq:concrete}. In the ratio in \eqref{eq:regbounds} we must control an \emph{ordinary} average of absolute values. Bound $\sum_i|Z_i|$ by the sum over all fillings with the absolute value inside. Dividing by $V$, this is a vertex average. Under whole-map pointing the selected filling has the pointed law at its size. The difference $B_{k-1}(\chi_w)-B_k(p)$ is controlled by \eqref{eq:lipschitz} and the first log-ratio moment bounds, since $l\asymp p$. Thus \eqref{eq:point} and inverse moments bound the ordinary mean. Exchangeability and unpointing prove the second estimate.

Inserting the integrals for $1/G$ and $1/V$ on $[0,1]$ makes $a_l$ a mixture of $z^l$ with $0\le z\le1$, and makes $M_l$ a signed mixture of $z^{l-1}$ with the absolute mixture bounded by the corresponding expression using $|Z_1|$. This works because the trees are iid and the mark $Z_1$ is unchanged as $l$ varies. For $j=0,1,2$ the factor $(1-z)^j$ costs at most $C_j l^{-j}$ on reducing the power to $\lfloor l/2\rfloor-1$. Hence
\[
 |\Delta^j a_l|\le C a_l p^{-j},\qquad
 |\Delta^j M_l|\le C a_l p^{-1-j}.
\]
We need the same bound as for $a_l$ for $\Delta^j F_l$ without a logarithmic loss. Write $\log(V/p^2)=\int_0^\infty(e^{-s}-e^{-s V/p^2})\dd s/s$. After inserting $1/G$ the integrand before differencing is
\[
 e^{-s} z^l-e^{-s/p^2} y^l,\qquad
 z=\mathbb E t^{J_1},\quad y=\mathbb E[t^{J_1}e^{-sT_1/p^2}],\quad 0\le y\le z\le1,
\]
integrated in $t$ on $[0,1]$. For $m=\lfloor l/2\rfloor$ and $u\in[0,1]$ put $P_j(u)=u^l(1-u)^j$. Direct differentiation gives
\[
 |P_j(u)|\le C l^{-j}u^m,\qquad
 |P'_j(u)|\le C l^{-j}m u^{m-1}.
\]
For $s\le1$ the absolute differenced integrand is bounded by
$C l^{-j}(sz^m+z^m-e^{-s/p^2}y^m)$. Its integral against $\dd t\dd s/s$ is $O(l^{-j}a_m)$ by $1-e^{-sV/p^2}\le sV/p^2$ and $m_V(m)=O(p^2)$. For $s>1$ bound by $C l^{-j}(e^{-s}z^m+e^{-s/p^2}y^m)$ and use $\int_1^\infty e^{-su}\dd s/s\le 1/u$ with the inverse volume estimate. These bounds also justify the integral manipulations by first using finite cutoffs. Thus $|\Delta^jF_l|\le C a_l p^{-j}$. Since $a_l\asymp p^{-\alpha}$, these estimates give $|\Delta^j(1/a_l)|\le C p^{-j}/a_l$ for $j=0,1,2$. For $j=1$ use $\Delta(1/a_l)=-\Delta a_l/(a_l a_{l+1})$ and difference this identity for $j=2$. Also $|\Delta^j(lM_l)|\le C a_l p^{-j}$. The product rule with the shifted factors in \eqref{eq:regdecomp} now proves the estimate for $f$.

Finally $\mathbb E(1/V)\le C p^{-2}$ under the forest law for $l\asymp p$ by the block proof of Lemma~\ref{lem:small}. Since $G\le V$ and $B_k(p)=O(\log p)$, this gives $|R_l|\le C(1+\log p)p^{-2}$. Couple $l$ and $l+1$ by adding one tree, using primes for the new totals. The change in the logarithm costs
\[
 \mathbb E\frac{\log G'-\log G}{V'}
 \le \mathbb E\frac{J_{l+1}(1+\log G')}{G'V'}
 \le \frac{1}{l+1}\mathbb E\frac{1+\log G'}{V'} .
\]
The first inequality uses $G\ge1$ and $u/(1-e^{-u})\le1+u$ for $u\ge0$, with the continuous value at zero. For the change of denominator, on $V\le p^5$ bound $|\log G-B_k(p)|$ by $C(1+\log p)$. The expectation of $1/V-1/V'$ is $O(p^{-3})$ by the same mixture bound applied to $\mathbb E(1/V)$. On $V>p^5$ use $\sup_{y>p^5}(\log y+C\log p)/y=O(p^{-5}\log p)$. This gives $\Delta R_l=O((1+\log p)p^{-3})$ and proves the remaining assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:step}]
From any sequence of depths take a subsequence with $x_{p,k}\to x$ in the extended line, then a further subsequence on which $k$ is constant or tends to infinity. For $q=\lfloor up\rfloor$, $1<u<2$, we have
\begin{equation}\label{eq:ratio-step}
 h(q,k)-h(p,k)\longrightarrow 2\Phi(x)\log u .
\end{equation}
For constant depth use Theorem~\ref{thm:maps}. For diverging depths $x_{q,k}$ has the same limit in the extended real line. Use the means in \eqref{eq:joint}. At fixed $k$, view \eqref{eq:center} as a function of $\ell=\log p$. Since $x'=-\lambda/s_p-x/(2\ell)$ and $(\phi+x\Phi)'=\Phi$ as functions of $x$, its derivative in $\ell$ is
\[
 2\Phi(x)-v\,\frac{s_p}{2\ell}\phi(x)
 -v c_3 (1-x^2)\phi(x)x'=2\Phi(x)+O(\ell^{-1/2})
\]
uniformly in $k$. For $\ell'=\ell+O(1)$ the new argument equals $x\sqrt{\ell/\ell'}+O(1/\sqrt{\ell})$, with $x$ here evaluated at $\ell$. This preserves each extended limit uniformly over the interval. Integrating gives \eqref{eq:ratio-step}.

For $k\ge1$, Lemma~\ref{lem:regular} bounds the difference between $p\Delta h(p,k)$ and $p(h(q,k)-h(p,k))/(q-p)$ by $C(q-p)/p+O(p^{\alpha-2}(1+\log p))$ by averaging successive differences. More explicitly, for $m=q-p$ the smooth part costs at most $p(m-1)\sup|\Delta^2 f|/2$ and the remainder costs $2p\sup|\Delta e|$. For fixed $u<2$ all required indices lie in the interval for large $p$. Take $p\to\infty$ first, then $u\downarrow1$, using $\log u/(u-1)\to1$. Depth zero is immediate. Compactness of the extended real line gives the stated uniformity by contradiction. The strict inequalities follow since $\Phi$ is positive on any half-line bounded below, and increasing the depth also refines the address.
\end{proof}

\subsection{Conditioning on the Exact Number of Vertices}

\begin{theorem}[Failure of Monotonicity at Fixed Boundary]\label{thm:exact}
For every fixed $p\ge1$ and $k\ge1$, along the support of the volume,
\[
 \liminf_{n\to\infty}\mathbb E_p[H_{p,k}\mid V=n]=0 .
\]
The conditional mean is positive at some sizes and zero at the minimum. In particular it is not nondecreasing in the vertex count. In fact it has infinitely many strict downward steps.
\end{theorem}
\begin{proof}
The mechanism is a gap between a moment of total volume and the same moment weighted by address entropy. Choose
\[
 a<r<s<(\alpha+1)/2,\qquad a=4/\kappa=\alpha-1/2.
\]
This interval is nonempty since $\alpha<2$. In particular $1<r<s<2$ and $\alpha<2a<2r<\alpha+1$. We first prove $\mathbb E_p V^r=\infty$ for every $p$. The transform $m$ in \eqref{eq:transform} extends on $(\alpha,\alpha+1)$ by the stable jump moment formula \cite[Theorem 1]{CCM} or analytic continuation there, and $m(2a)=m(2)=1$. Strict convexity gives $m(2r)>1$. Hence by \cite[Lemma 16]{CCM}, for some $\epsilon>0$ and all large $q$,
$\mathbb E_q\sum_i\chi_i^{2r}\ge(1+\epsilon)q^{2r}$.
Take $f(q)=(q^{2r}-C m_V(q))_+$ with $C$ large enough to make it zero at the finitely many exceptional sizes. Then $\mathbb E_q\sum_i f(\chi_i)\ge(1+\epsilon)f(q)$, using $\mathbb E_q\sum_i m_V(\chi_i)\le m_V(q)$. For each $p$ with $f(p)>0$ the resulting exponential growth of expected sums contradicts a finite $r$-moment of volume. Indeed condition on any fixed generation and use
\[
 \mathbb E_p V^r\ge \mathbb E_p\sum_{|u|=j}m_V(\chi_u)^r
 \ge c\,\mathbb E_p\sum_{|u|=j} f(\chi_u).
\]
Every smaller size has positive probability of a first-generation child of arbitrarily large size. In the forest one tree can have a root with that many leaf children, all other trees being single leaves. The offspring tail is eventually positive, and a degree above two forces a loop. Unpointing has positive density. The filling law now gives divergence for every $p$.

In contrast, $\mathbb E_p[V^r H_{p,k}]<\infty$. Conditional on the revealed gaskets through the split into level $k$, the address counts $v_i$ consist of the known earlier gasket sizes and the independent volumes of the current fillings. Let $M=\max_i v_i$. Directly from integrality and the contribution of the largest cell,
\[
 H_{p,k}\le(1-M/V)(1+\log V),\qquad
 V^r H_{p,k}\le C_{r,s} V(V-M)^{s-1}
 \le C_{r,s}\sum_i v_i\Big(\sum_{j\ne i}v_j\Big)^{s-1}.
\]
Here $1<s<2$, and $V^{r-s}(1+\log V)$ is bounded on $[1,\infty)$. Conditional independence and Jensen for $s-1$ bound the conditional expectation of the last sum by the $s$th power of the sum of conditional means. This sum is bounded by a constant times
\[
 W_k=\sum_{|u|<k}G_u+\sum_{|u|=k}\chi_u^2 .
\]
For every fixed $k$, $\|W_k\|_{L^s(\mathbb P_p)}\le C_k p^2$. This follows from $W_0=p^2$ by conditional Minkowski on $G+\sum_i W_{k-1}^{(i)}$, then Lemma~\ref{lem:g-moment}. This proves the finite entropy-weighted moment. If the conditional means were eventually bounded away from zero the divergent moment would now be finite, a contradiction.

Finally $V=p+1+f$, where $f$ counts internal faces, by Euler's formula. A plane tree has minimum size and no loops. A gasket with a loop hole and a nonempty filling gives positive entropy at every positive depth. One may take a hole of sufficiently large half-perimeter, a tree filling, and add plain quadrangles inside the filling by inserting faces, keeping the hole boundary fixed. More explicitly, in a face of degree $2m$ draw a two-edge path inside it between corners two steps apart, with a new middle vertex, declaring the cut-off quadrangle internal and the remaining face of degree $2m$ external. Repetition in the exterior of the filling adds one vertex each time. The plain face weight is positive in the dilute range. Thus positive entropy occurs for arbitrarily large sizes and the support contains all consecutive large integers. The zero liminf forces infinitely many strict decreases.
\end{proof}

There is a second consequence of the moment separation. Put $w_n=n^r\mathbb P_p(V=n)$ and $h_n=\mathbb E_p[H_{p,k}\mid V=n]$, extending by zero off the support. Then
\begin{equation}\label{eq:weightedcount}
 \frac{\sum_{n\le m} w_n h_n}{\sum_{n\le m}w_n}\longrightarrow0
\end{equation}
because the numerator is bounded and the denominator diverges. This gives convergence under a truncated volume bias, without asserting a pointwise limit.

The zero lower limit and infinitely many strict decreases also hold under any refinement of the stopped addresses. Indeed
\[
 0\le H^+_{p,k}-H_{p,k}\le V^{-1}W_k\log(1+W_k).
\]
Given the revealed gaskets and sizes, $\mathbb E_p[V^{r-1}\mid\text{revealed data}]\le C W_k^{r-1}$ by concavity. The extra weighted moment is therefore bounded by $C\mathbb E_p W_k^s<\infty$. The lower bound by the original convention preserves positivity at arbitrarily large sizes. The value at minimum volume can change. For arbitrary fixed $k$ the argument does not prove a full conditional limit as $n\to\infty$. The perimeter comparison at fixed depth in Theorem~\ref{thm:fixed} uses different estimates.

\Needspace{14\baselineskip}
\subsection{The Gains from Depth and Perimeter}

\begin{corollary}[Complementary Gains]\label{cor:complement}
Use either $H_{p,k}$ or $H^+_{p,k}$ throughout, denoting the chosen entropy by $\mathcal H_{p,k}$ and its mean by $\bar h(p,k)$. As $p,k\to\infty$, without a restriction on their ratio, for every finite $r\ge1$,
\begin{align}
 \mathcal H_{p,k+1}-\mathcal H_{p,k}
 &=v(1-\Phi(x_{p,k}))+o_{L^r}(1),\label{eq:gain-depth}\\
 \frac{p}{2}\big(\bar h(p+1,k)-\bar h(p,k)\big)
 +\frac{\bar h(p,k+1)-\bar h(p,k)}{v}
 &=1+o(1).\label{eq:complement}
\end{align}
Theorem~\ref{thm:step} holds also for the singleton convention. For this convention Theorem~\ref{thm:joint} holds with $d_*$ replaced by zero.
\end{corollary}
\begin{proof}
The exact difference $H^+_{p,k}-H_{p,k}=D_{p,k}^{\rm stop}$ follows by splitting each stopped address into its individual vertices. Equations \eqref{eq:dg} and \eqref{eq:terminal} prove the stated change to the joint limit.

Pass to any subsequence with $x_{p,k}\to x$. The proof of Theorem~\ref{thm:joint} gives convergence of the two centered entropies at $k$ and $k+1$ jointly to the \emph{same} variable. Indeed the early-generation approximation uses the same first $I$ levels. In detail, for fixed $I$ their early sums both converge jointly with the volume to the same function of the limiting depth-$I$ array, by the same finite truncation and tail bound used in Theorem~\ref{thm:joint}. Their difference therefore converges in probability to zero. The two errors after level $I$ have total $L^1$ norm at most $2C\rho^{I/r}$, and all terminal estimates have matching deterministic limits since $x_{p,k+1}-x_{p,k}=1/s_p$. First take the upper limit in $p$ and then let $I\to\infty$. Thus the difference after centering tends to zero in probability and in each finite norm by the higher moment bounds. At fixed $p$ differentiate \eqref{eq:center} in real $k$. The derivative is $v(1-\Phi(x_{p,k}))+O(1/s_p)$, uniformly since $(1-x^2)\phi(x)$ is bounded. Integrating over one unit proves \eqref{eq:gain-depth} by compactness.

For the singleton convention, repeat Lemma~\ref{lem:regular} with $H^+$ in the child marks. The logarithm of the size of a residual address on the first gasket is now zero, so $R_l=-B_k(p)\mathbb E[1/V]$. Its difference bound follows directly from the mixture estimate. The absolute mark bound \eqref{eq:regbounds} is unchanged by the uniform moments of $D^{\rm stop}$, also under the pointed law by Jensen and \eqref{eq:gasket-log}. For a fixed ratio of perimeters, the change in the added mean tends to zero by Lemma~\ref{lem:slow}. Hence the same passage from ratios to consecutive perimeters gives \eqref{eq:sizediff}. Taking expectations in \eqref{eq:gain-depth} now gives \eqref{eq:complement}.
\end{proof}

At the middle of the transition the limiting gains are $v/2$ for an extra generation and $1$ for the perimeter increment multiplied by $p$. In particular, for every fixed finite $C$, the centered mean decreases strictly with the depth once $k\ge\lambda\log p-C\sqrt{\log p}$ for all sufficiently large $p$. This follows by contradiction from \eqref{eq:gain-depth} since $\Phi(-C/\sigma)>0$. Together with Corollary~\ref{cor:sizes}, this proves a reversal of the centered depth comparison without locating its first reversal or asserting a unique maximum.

\section{The Sign at Fixed Depth}\label{sec:fixed}

The vanishing leading term in Theorem~\ref{thm:step} leaves open two possibilities for a map observed through just one loop. Its mean entropy could approach the disk mean from below or from above. Both occur, even when the rule for recording a vertex is held fixed. Throughout this section a stopped gasket is one address. Use the parameters
\[
 \beta=2-\alpha=\tfrac32-4/\kappa,\qquad
 \delta=1-2\beta=2\mathfrak b,\qquad
 c_0=\frac{\mathfrak n}{2\pi}=\frac{\sin(\pi\beta)}{\pi}.
\]
Thus $0<\beta<1/2$. Here $\delta$ is a constant, distinct from the function in Lemma~\ref{lem:depth}. Write $\Delta$ for the forward difference in $p$ at the same depth, and put $h_{\infty,k}=\EE H_k$.

\begin{theorem}[Fixed-Depth Perimeter Comparison]\label{thm:fixed}
Fix $k\ge1$. There are strictly positive constants $a_k$ or $b_k^\circ$, depending on the indicated range and model, such that
\begin{equation}\label{eq:fixed-sign}
 h(p,k)-h_{\infty,k}\sim
 \begin{cases}
 -a_k p^{-\beta}(\log p)^k,& \beta\le1/3,\\
 b_k^\circ p^{-\delta},&\beta>1/3 .
 \end{cases}
\end{equation}
In both cases
\begin{equation}\label{eq:fixed-der}
 \frac{p\,\Delta h(p,k)}{h(p,k)-h_{\infty,k}}\longrightarrow-\min(\beta,\delta).
\end{equation}
In particular the mean is eventually strictly increasing for $8/3<\kappa\le24/7$ and eventually strictly decreasing for $24/7<\kappa<4$.
\end{theorem}

For $k=1$ the two effects are most transparent. Keeping the first gasket together removes entropy of order $p^{-\beta}\log p$. The approach of the pointed volume generating function to its scaling form gives a positive term of order $p^{-\delta}$ when $\delta<\beta$. We compute both coefficients at equality. A positive integral operator then propagates the comparison to any fixed depth. The estimates will track first differences separately throughout. We use the critical resolvent of Borot, Bouttier and Guitter \cite{BBG} and the exact pointed law of Budd \cite{Budd}. These formulas concern generating functions of maps or the nesting of one vertex. We use them to control a logarithmic sum over all the holes on a map.

\subsection{A Marked Forest and Its Integral Operator}

Under the gasket-pointed law $\mathbb Q_p$ of Lemma~\ref{lem:small}, write $J_i$ for the leaves of tree $i$ and $T_i$ for the leaves plus all filling volumes in that tree. Then $G=1+\sum J_i$, $V=1+\sum T_i$. Define
\[
 \mathcal Z_p(z)=\mathbb E_{\mathbb Q_p}[z^V/G],\quad
 \mathcal Z_p=\mathcal Z_p(1)=1/\mathbb E_pG,\qquad
 e^{-t}=\mathbb E_{\mathbb Q_1}z^{T_1},\quad z=e^{-y(t)} .
\]
Figure~\ref{fig:forest5} illustrates the counts. The parameters $t,y$ run from zero to infinity. They are smooth and strictly increasing in each other on the open interval since $T_1$ is a positive finite integer. Put
\[
 R=(4h)^{-1},\qquad g_2=3gR^2,\qquad
 \rho_j=\frac{\mathfrak n}{2}\frac{\binom{2j}{j}^2}{16^j}
       =\frac{c_0}{j}+O(j^{-2}),\qquad
 (K_t b)_p=\sum_{j\ge1}\frac{p}{p+j}\rho_j e^{-(p+j)t}b_j .
\]
Here $g,h$ are the face weights in Section~\ref{sec:maps}. In particular $h$ in $R$ is the crossed-face weight. The exact identities we need are
\begin{align}
 z&=R e^{-t}-g_2e^{-2t}-\sum_{j\ge1}\rho_j e^{-jt}\mathcal Z_j(z),\label{eq:root5}\\
 A_p(t)&:=\mathcal Z'_p(z)=e^{-pt}+(K_t A(t))_p,\label{eq:op5}\\
 \mathcal Z_p&=\int_0^\infty e^{-pt} L_0(t)\dd t,\quad
 L_0(t)=R e^{-t}-2g_2e^{-2t}-\sum_{j\ge1}j\rho_j\mathcal Z_j e^{-jt}.
 \label{eq:norm5}
\end{align}
The letter $A_p(t)$ denotes a derivative only in this section. In \eqref{eq:op5} the prime differentiates with respect to $z$, before evaluating at $e^{-y(t)}$.

To prove the identities, give leaves weight $w$ and each filled hole its own weight. The generating function $u$ of one tree solves
\[
 R u=w+g_2 u^2+\sum_{j\ge1}\rho_j \mathcal Z_j(z)u^j .
\]
Indeed \cite[(2.2)--(2.8)]{ADH} gives the offspring law. If $F_j$ is the unpointed map partition function, $F_j=\binom{2j}{j}R^j\mathcal Z_j$. This normalization also follows by multiplying the whole-map pointed partition function in \cite[(42)]{Budd} by $\mathbb P_j^\bullet(N=0)=h_0(j)/h_{r_0}(j)$ to obtain the gasket-pointed partition function. Here $h_0(j)=4^{-j}\binom{2j}{j}$ by (23) there. This gives the stated coefficient for a loop hole, with the plain quadrangle term separate. Indeed multiply the offspring probability at degree $j$ by $R$ and use $hR=1/4$. The hole contribution is
\[
 \binom{2j-1}{j-1}\mathfrak n h^{2j} R^j F_j
 =\frac{\mathfrak n}{2}\binom{2j}{j}^{\!2}16^{-j}\mathcal Z_j .
\]
At degree two the plain contribution $3gR^2$ has no filling mark. At $w=z$, $u=e^{-t}$, proving \eqref{eq:root5}.

Unpointing uses $\mathcal Z_p(z)=\int_0^z u(w,z)^p\dd w$. Indeed the integrand is $\mathbb E_{\mathbb Q_p}[w^{G-1}z^{V-G}]$. Integration includes the extra pointed vertex and gives $z^V/G$ exactly. A change in the upper limit contributes $e^{-pt}$. A variation $b_j$ of the filling factors $\mathcal Z_j(z)$ at fixed upper limit changes the integral by
\[
 \int_0^{e^{-t}} p u^{p-1}\sum_j\rho_j u^j b_j\,\mathrm d u=(K_t b)_p.
\]
In fact the derivative of $w$ with respect to $u$ cancels the implicit derivative in the integrand. It is positive below the critical endpoint by the offspring mean one and strict increase of the derivative of the offspring series. This computation first applies to finite nonnegative perturbations, then by monotone convergence to marking one arbitrary child with a nonnegative statistic. It proves \eqref{eq:op5} and allows a mark anywhere inside that child. For \eqref{eq:norm5} change variables in the unperturbed integral at $z=1$. These identities concern sums over fillings, so no order on the forest faces is required.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=.95cm,font=\small]
 \foreach \x/\j/\n in {0/1/2,3.4/2/1,6.8/3/3} {
   \draw[slate,thick] (\x,0)--(\x,1);
   \filldraw[ink] (\x,1) circle(2pt);
   \node[slate] at (\x,1.39) {Tree $\j$};
   \foreach \i in {1,...,\n}{
    \draw[slate] (\x,0)--({\x+(\i-(\n+1)/2)*.7},-.8);
    \filldraw[tealref] ({\x+(\i-(\n+1)/2)*.7},-.8) circle(2.6pt);}
 }
 \draw[slate] (0,.6)--(1.05,.13);
 \draw[slate] (6.8,.6)--(7.85,.13);
 \node[fill=sand,draw=umber,circle,inner sep=3pt] at (1.05,.13) {$5$};
 \node[fill=sand,draw=umber,circle,inner sep=3pt] at (7.85,.13) {$8$};
 \draw[slate,dashed] (8.7,-1.04)--(8.7,1.57);
 \node[anchor=west,ink] at (9,1.20) {$p=3$};
 \node[anchor=west,tealref] at (9,.51) {$G=1+6=7$};
 \node[anchor=west,umber] at (9,-.17) {$V=7+5+8=20$};
 \node[anchor=west,slate] at (9,-.85) {$\displaystyle \frac GV=\frac{7}{20}$};
\end{tikzpicture}
\caption{A schematic of the counts in the marked forest. Dots at the bottom count leaves. Circled numbers are filling volumes, irrespective of the detailed branching. Adding the pointed vertex gives a gasket of size seven. The depth-one probabilities are $7/20,5/20,8/20$. Resolving the first address into seven singletons adds $(7/20)\log 7$ nats.}
\label{fig:forest5}
\end{figure}

\begin{lemma}[Normalization at Consecutive Sizes]\label{lem:norm5}
For some $Z_0>0$,
\[
 \mathcal Z_p=Z_0p^{\beta-2}+O(p^{-2-\beta}),\qquad
 L_0(t)=\frac{Z_0}{\Gamma(2-\beta)}t^{1-\beta}+O(t^{1+\beta}).
\]
The remainder for $\mathcal Z_p$ has forward difference $O(p^{-3-\beta})$.
\end{lemma}
\begin{proof}
Use the explicit critical resolvent in \cite[(6.11)--(6.18)]{BBG}, also given in \cite[Appendix A]{ADH}. Its spectral density at either endpoint, in the variable $w=1-h\xi^2$, is $C w^{1+\mathfrak b}+O(w^{2-\mathfrak b})$ with $C>0$. Indeed the coefficient of $w^{1-\mathfrak b}$ in (6.16) vanishes at the dilute point, while the term of exponent $1+\mathfrak b$ has positive coefficient. The remaining factors of the two powers are analytic there. The spectral integral for $h^p F_p$ therefore has leading term a positive constant times $p^{-2-\mathfrak b}$ with error $O(p^{-3+\mathfrak b})$, by the beta integral, including the analytic Jacobian. Divide by $4^{-p}\binom{2p}{p}$ to get the first estimate.

For clarity we derive the extra cancellation in the second estimate. Since $L_0(0)=0$ by the critical offspring mean, its nonanalytic part is a sum of $j\rho_j\mathcal Z_j(1-e^{-jt})$. The coefficients are $c_0 Z_0j^{\beta-2}+O(j^{-2-\beta})$. The remainder contributes a linear term plus $O(t^{1+\beta})$ by splitting at $1/t$. For the leading sum differentiate once. The sum of $j^{\beta-1}e^{-jt}$ differs from $\Gamma(\beta)t^{-\beta}$ by a constant plus $O(t^{1-\beta})$. Indeed the derivative of this difference is $O(t^{-\beta})$ by bounding sum minus integral by the variation of $x^\beta e^{-tx}$. Integrating gives $L_0(t)=C_1t^{1-\beta}+C_2t+O(t^{1+\beta})$. Its Laplace transform \eqref{eq:norm5} and the first estimate force $C_1=Z_0/\Gamma(2-\beta)$ and $C_2=0$. A forward difference inserts $e^{-t}-1$, giving the claimed gain of one power.
\end{proof}

\subsection{The Two Powers of the Pointed Equation}

Write $w_p(t)=e^{pt} A_p(t)$ and
\[
 (T_t f)_p=\sum_{j\ge1}\frac p{p+j}\rho_j e^{-2tj} f_j,\qquad
 C(t,r)=1+\sum_{j\ge1}\rho_j e^{-(1+r)tj} w_j(t),\quad 0\le r\le1 .
\]
Then $w=1+T_t w$ and $C(t,1)=\lim_{p\to\infty}w_p(t)$ for $t>0$. Let
\[
 c_\nu=\frac{\sqrt{\pi}\,2^{2\nu}}{(1+\sin(\pi\nu))\Gamma(1/2+\nu)}
 \quad(0<\nu<1).
\]
We also use this expression for complex indices in the open strip $0<\Re\nu<1$. The coefficient $c_0$ retains its meaning above. Let $\mathrm B$ be Euler's beta function, and introduce
\begin{align*}
 W(x)&=\frac1{\mathrm B(\beta,\delta)}
       \int_0^\infty e^{-2xu}u^{\beta-1}(1+u)^{\beta-1}\dd u,\\
 M(r)&=c_0 c_\beta\int_0^\infty e^{-(1+r)x}x^{\beta-1}W(x)\dd x,\qquad
 d=2^{-3\delta},\qquad a(t)=(1-dt^\delta)^{-1}.
\end{align*}
The function $M$ is positive and smooth on $[0,1]$. We only use $a(t)$ near zero.

\begin{lemma}[Pointed Expansion]\label{lem:point5}
Uniformly for $0\le r\le1$, as $t\downarrow0$,
\begin{equation}\label{eq:C5}
 C(t,r)=a(t)t^{-\beta}\big(M(r)+O(t^{1-\beta})\big).
\end{equation}
For $0<s\le t$ one also has
\begin{equation}\label{eq:kernel5}
 \sum_{j\ge1}j\rho_j e^{-(t+s)j} w_j(s)
 =a(s)t^{-1-\beta}\big(B(s/t)+O(t^{1-\beta})\big),
 \quad
 B(q)=c_0 c_\beta\int_0^\infty x^\beta e^{-(1+q)x}W(qx)\dd x .
\end{equation}
\end{lemma}

\begin{proof}
We construct two exact solutions at zero, then match them to the integral equation at positive $t$.
\paragraph{Two Exact Sequences.}
Define $f^\nu_p$ by dividing the even coefficient
\[
 [x^{2p}]\left(\frac{1+x}{1-x}\right)^{1/2+\nu}
\]
by $(1+\sin(\pi\nu))4^{-p}\binom{2p}{p}$. To identify the boundary value, point the whole map. Since $N=0$ precisely on the gasket, Lemma~\ref{lem:depth} and its exact coefficient formula give
\[
 A_p(0)=\mathcal Z'_p(1)=\frac{m_V(p)}{\mathbb E_p G}
 =\frac1{\mathbb P_p^\bullet(N=0)}
 =\frac{h_{r_0}(p)}{h_0(p)}=f^\beta_p.
\]
Varying the model parameter in \eqref{eq:op5} at zero now gives $f^\nu=1+T_0 f^\nu$ for $0<\nu<1/2$ with $\mathfrak n=2\sin(\pi\nu)$. This identity holds up to $\nu<1$ by analytic continuation. Here are details of the convergence needed for that step. Uniformly on compact subsets of $0<\Re\nu<1$ the two endpoint expansions give
\[
 f_p^\nu=c_\nu p^\nu+O(p^{\Re\nu-1}).
\]
In fact, subtract $2^{1/2+\nu}(1-x)^{-1/2-\nu}$ before deforming to the two cuts as in Lemma~\ref{lem:depth}. The residual at $1$ is of order $|1-x|^{1/2-\Re\nu}$, and at $-1$ the nonanalytic part is of order $|1+x|^{1/2+\Re\nu}$. Both are integrable. The binomial coefficient formula and Stirling's estimate give the display, including at $\nu=1/2$. Thus for each fixed $p$ the defining series of the equation converges locally normally. The two indices $\nu=\beta,1-\beta$ give the same operator. For the continuation, $1+\sin(\pi\nu)$ has no zero in this strip and the summands for fixed $p$ are bounded by $C_p j^{-2+\sup\Re\nu}$ on each compact subset. Only the index $\beta$ is identified here with the actual pointed derivative at zero.

\paragraph{The Integral Comparison.}
The function $W$ satisfies
\begin{equation}\label{eq:cont5}
 p^\beta W(pt)=c_0\int_0^\infty \frac p{p+u} e^{-2tu}u^{\beta-1}W(tu)\dd u .
\end{equation}
To check it put $x=pt$, divide by $x$ after rescaling, and write $1/(x+y)=2\int_0^\infty e^{-2v(x+y)}\dd v$. On the left use the gamma integral for $x^{\beta-1}$. Comparing the two Laplace integrands reduces, by $c_0\Gamma(\beta)\Gamma(1-\beta)=1$, to
\[
 \int_0^v(v-u)^{-\beta}u^{\beta-1}(1+u)^{\beta-1}\dd u
 =\int_0^\infty u^{\beta-1}(1+u)^{\beta-1}(1+v+u)^{-\beta}\dd u.
\]
Substitute $u=vz$ on the left and $u=(1+v)z/(1-z)$ on the right. Both sides become $\int_0^1 z^{\beta-1}(1-z)^{-\beta}(1+vz)^{\beta-1}\dd z$. All integrands before the Laplace comparison are nonnegative. We will use
\[
 W(x)=1-Lx^\delta+O(x),\qquad
 L=\frac{2^\delta\Gamma(1-\delta)}{\delta\,\mathrm B(\beta,\delta)},
 \qquad Lc_\beta/c_{1-\beta}=d .
\]
The first estimate follows by subtracting $u^{-1-\delta}$ from the unnormalized density in the integral for $1-W(x)$. The difference has a finite absolute first moment, so the derivative of the error is bounded. Indeed gamma duplication gives $L=2^{-\delta}\Gamma(1-\delta/2)/\Gamma(1+\delta/2)$ and $c_\beta/c_{1-\beta}=2^{-2\delta}\Gamma(1+\delta/2)/\Gamma(1-\delta/2)$, giving the last equality.

\paragraph{Comparison on the Integer Lattice.}
Let $E_j^\nu=f_j^\nu-c_\nu j^\nu$. Use the approximation
\[
 \widetilde w_j(t)=a(t)
 \left(c_\beta j^\beta W(jt)+ E_j^\beta-dt^\delta E_j^{1-\beta}\right).
\]
We claim that
\begin{equation}\label{eq:resid5}
 \sup_p |(I-T_t)\widetilde w_p(t)-1|\le C t^{1-\beta}.
\end{equation}
The notation means the $p$th coordinate after applying the operator. Subtract $a(t)(f^\beta-dt^\delta f^{1-\beta})$ with its equation at zero. Its forcing term is exactly one. Subtract also the continuum equation \eqref{eq:cont5} and its two pure powers at zero. The latter identities use $\int_0^\infty v^{\nu-1}/(1+v)\dd v=1/c_0$ for both indices. What remains, up to the bounded prefactor, is the sum of two errors. More precisely put $H_p(u)=p/(p+u)$. After division by $a(t)$ the signed residual is
\begin{align*}
 &\sum_j H_p(j)\rho_j(1-e^{-2tj})(E_j^\beta-dt^\delta E_j^{1-\beta})\\
 &\quad-c_\beta\left(\sum_j H_p(j)\rho_j j^\beta D(tj)
 -c_0\int_0^\infty H_p(u)u^{\beta-1}D(tu)\dd u\right),
\end{align*}
where $D(x)=e^{-2x}W(x)-1+Lx^\delta$. Here $c_\beta L=d c_{1-\beta}$. The second power is subtracted in both equations with the same coefficient.

First the changes in $E_j^\nu$ are bounded by a constant times
\[
 \sum_{j\ge1}j^{-1}\min(tj,1)
 \big(j^{\beta-1}+t^\delta j^{-\beta}\big)=O(t^{1-\beta}).
\]
Second compare the sum and the integral in parentheses.
The bound $|D(x)|+|x D'(x)|\le C\min(x,x^\delta)$ follows from the expansion and integral above. Replacing $\rho_j$ by $c_0/j$ costs at most $C\sum j^{\beta-2}\min(tj,(tj)^\delta)=O(t^{1-\beta})$. The integral of the absolute derivative of $u^{\beta-1}D(tu)p/(p+u)$ is bounded by
$C\int_0^\infty u^{\beta-2}\min(tu,(tu)^\delta)\dd u=O(t^{1-\beta})$.
This controls the quadrature error and proves \eqref{eq:resid5}.

Positivity now gives $|w_j-\widetilde w_j|\le C t^{1-\beta} w_j$. Indeed in the supremum norm with weight $f^\beta$, $T_t$ has norm at most $e^{-2t}$, and its inverse series for $I-T_t$ takes the constant one to $w(t)$. Both sequences are in this space for fixed small $t>0$ since $A_j(t)\le f_j^\beta$ and the equation then bounds $w_j(t)$ uniformly in $j$. Also $w_j(t)\le f_j^\beta$ by the positive series. In detail the norm is $\|b\|=\sup_j |b_j|/f^\beta_j$ and $T_t f^\beta\le e^{-2t}(f^\beta-1)$. For membership of $w$, first insert $w_j\le e^{jt} f_j^\beta$ on the right of its equation. This gives the finite bound $1+\sum_j\rho_j e^{-tj} f_j^\beta$ independently of the left index. Thus application of the series to the residual is justified before using its sign.

\paragraph{The Constant Term in the Sum.}
Let $p$ tend to infinity in the approximation for $w_p(t)$ at fixed small positive $t$. The residual sequences tend to zero and \eqref{eq:cont5} gives the limit of the principal term as $a(t)t^{-\beta}M(1)$. The relative error above proves \eqref{eq:C5} at $r=1$. Indeed the limit of $w_p$ is $C(t,1)$ by dominated convergence, and
\[
 |C(t,1)-a(t)t^{-\beta}M(1)|\le C t^{1-\beta} C(t,1).
\]
Absorb the small multiple on the right. A direct Riemann approximation of the full sum could lose a constant, which at equal powers would affect the answer. For general $r$, subtract this case. The factor $e^{-(1+r)x}-e^{-2x}$ vanishes at zero and is bounded by $C\min(x,1)e^{-x}$. Apply the same two error estimates with this factor times $W(x)$ in place of $D(x)$, using $|xW'(x)|\le C$. The error from $w-\widetilde w$ is $O(t^{1-\beta}t^{-\beta})$. This proves \eqref{eq:C5} without losing a constant at the origin.

Finally in \eqref{eq:kernel5} replace $j\rho_j$ by $c_0$ and $w_j(s)$ by $a(s)c_\beta j^\beta W(js)$. The coefficient and $E^\nu$ errors are bounded by $C(t^{-\beta}+s^\delta t^{\beta-1})=O(t^{-\beta})$. The relative error contributes $O(s^{1-\beta}t^{-1-\beta})$. The quadrature error is $O(t^{-\beta})$ by integrating the absolute derivative, uniformly for $0<s\le t$. This proves the assertion.
\end{proof}

\subsection{Changing from the Tree Parameter to Volume}

\begin{lemma}[Change of Volume Parameter]\label{lem:vol5}
There is a constant $c>0$ such that, with $\eta=\min(1-\beta,2\beta)>\beta$,
\begin{equation}\label{eq:ty5}
 y'(t)=2ct\left(1-dt^\delta+O(t^\eta)\right).
\end{equation}
\end{lemma}
\begin{proof}
First $y(t)\asymp t^2$. To see this let $p=\lfloor1/t\rfloor$. The variables $V/p^2$ under $\mathbb Q_p$ are tight by the unpointed mean bound, the density $G/\mathbb E_p G$, H\"older and Lemma~\ref{lem:g-moment}. They stay away from zero in probability by the block argument of Lemma~\ref{lem:small}. Since $\mathbb E_{\mathbb Q_p}e^{-y(t)(V-1)}=e^{-pt}\to e^{-1}$, neither zero nor infinity can be a subsequential limit of $p^2y(t)$.

Set $\zeta(t)=1-e^{-y(t)}$. Differentiate \eqref{eq:root5} and integrate the difference $\mathcal Z_j-\mathcal Z_j(z)$ using \eqref{eq:op5}. This gives the positive equation
\[
 C(t,1)\zeta'(t)=L_0(t)+
 \int_0^t\zeta'(s)\sum_{j\ge1} j\rho_j e^{-(t+s)j}w_j(s)\dd s .
\]
All differentiated series converge locally uniformly for $t>0$ by the exponential factors and the polynomial bounds. In particular $\mathcal Z_j-\mathcal Z_j(e^{-y(t)})=\int_0^t \zeta'(s)e^{-js}w_j(s)\dd s$. The product of $j\rho_j$ with this difference enters with a plus sign, while the derivative of $\mathcal Z_j(e^{-y(t)})$ supplies the term $C(t,1)-1$ on the left. The integral is $O(t^{-1-\beta}\zeta(t))=O(t^{1-\beta})$. Thus $U(t)=a(t)\zeta'(t)/t$ is bounded. By Lemmas~\ref{lem:norm5} and~\ref{lem:point5},
\[
 M(1)U(t)=Z_0/\Gamma(2-\beta)+\int_0^1 qB(q)U(qt)\dd q+O(t^\eta).
\]
Write $u_-=\liminf_{t\downarrow0}U(t)$, $a_{\rm v}=Z_0/\Gamma(2-\beta)>0$ and $b_{\rm v}=\int_0^1 q B(q)\dd q$. Positivity gives $0<a_{\rm v}/M(1)\le u_-<\infty$. Along a sequence attaining the lower limit, Fatou gives $M(1)u_-\ge a_{\rm v}+b_{\rm v}u_-$, hence $M(1)-b_{\rm v}\ge a_{\rm v}/u_->0$. The constant equation therefore has a unique positive solution, denoted by $2c$. Subtract it and take the supremum of the absolute difference on $(0,t]$. Contraction gives $U(t)=2c+O(t^\eta)$. Since $y'=e^y\zeta'$, this is \eqref{eq:ty5}.
\end{proof}

\subsection{One Loop and the Cost of the Gasket}

For $t>0$ set
\[
 U_{p,k}(t)=\frac{y'(t)}{2ct}\,
 \mathbb E_{\mathbb Q_p}\left[e^{-y(t)V}\frac VG H_{p,k}\right],
 \qquad U^+_{p,k}(t)\ \text{defined using }H^+_{p,k}.
\]
Unpointing and the child-mark calculation give
\begin{equation}\label{eq:transfer5}
 \mathcal Z_p h(p,k)=2c\int_0^\infty t U_{p,k}(t)\dd t,\qquad
 U_{\cdot,k}= U_{\cdot,1}+K_t U_{\cdot,k-1},\qquad U_{\cdot,0}=0.
\end{equation}
Indeed the entropy chain rule multiplies each child entropy by $V_i/V$, so the mark for that filling is its volume times its entropy. The identity for $U^+$ is identical. For fixed $t_0>0$, the integral on $t\ge t_0$ is exponentially small in $p$, also after $p\Delta$, by $V\ge p+1$ and $H^+_{p,k}\le\log V$.

We use the notation $O_1(E_p(t))$ for a remainder bounded together with $p\Delta$ of the remainder by a constant times $E_p(t)$, with $t$ held fixed. In bounds with $x=pt$ the letter $c'$ denotes a positive constant that can decrease between displays.

\begin{lemma}[One Split]\label{lem:split5}
For all sufficiently small $t>0$ and $x=pt$, there is a positive profile $F_0$ such that
\begin{align}
 U_{p,1}(t)
 &=p^\beta F_0(x)-g_*e^{-x}\log p+O_1(e^{-c'x}),
 &&\delta\ge\beta,\label{eq:split-a}\\
 U_{p,1}(t)
 &=p^\beta F_0(x)+p^{\beta-\delta}F_1(x)
       +O_1(p^{\beta-\delta-\varepsilon}e^{-c'x}),
 &&\delta<\beta,\label{eq:split-b}
\end{align}
where in the second case $F_1>0$ and $0<\varepsilon<\beta-\delta$. Both profiles satisfy $|F(x)|+|xF'(x)|\le C e^{-c'x}$ for $x>0$. The coefficient is
\[
 g_*=\alpha-\one_{\{\delta=\beta\}}\frac{4d}{2+\delta}M(0)>0 .
\]
\end{lemma}

\begin{proof}
We first resolve every stopped vertex and then compute the loss from grouping them.
\paragraph{The Entropy with Singleton Stopping.}
Use $\log(V/m)=\int_0^\infty(e^{-u m}-e^{-u V})\dd u/u$ at each address of size $m$. After multiplying by $m$, summing and using the child mark, this yields
\begin{equation}\label{eq:frull5}
 U^+_{p,1}(t)=\frac{y'(t)}{2ct}
 \int_t^\infty\frac{e^{-y(s)}y'(s)}{y(s)-y(t)}
       \int_t^s p e^{-pv} C(s,v/s)\dd v\dd s .
\end{equation}
Indeed set $u=y(s)-y(t)$. Dividing out $e^{-y(s)}$, the first term of the difference contributes $e^{-pt}+(K_t A(s))_p$. To see the weighting of a child of volume $m$, separate $e^{-y(t)(V-m)}m e^{-y(s)m}$ before applying the mark rule. The second term contributes $e^{-ps}+(K_s A(s))_p$. Their difference is the inner integral since differentiating $e^{-(p+j)v}$ cancels the denominator $p+j$. Tonelli applies to the original nonnegative differences. This derivation retains the initial one in $C(s,r)$ coming from the gasket vertices.

Take $0<t\le t_0/2$ with $t_0$ small. The contribution of $s\ge t_0$ is $O_1(e^{-c'x})$, since $C(s,r)$ is uniformly bounded there, the denominator is bounded below and $\int_{t_0}^\infty e^{-y}y'\dd s<\infty$. For the difference use a real extension of $p e^{-pv}$ whose logarithmic derivative in $p$ multiplies it by $1-pv$. The same argument will justify differences of the integral remainders below.

\paragraph{The Sign of the First Correction.}
Write $r=t/s$ and
\[
 J(r)=\frac{2}{2+\delta}\frac{1-r^{2+\delta}}{1-r^2}
      =\frac{\int_r^1 u^{1+\delta}\dd u}{\int_r^1u\dd u},\qquad
 D_1(r)=d(J(r)-r^\delta).
\]
Thus $D_1(r)>0$ for $0\le r<1$, with a continuous zero at one. Equivalently for $0<r<1$, $r^{-\delta}>1-\delta\log r\ge1+\delta(1-r^2)/2$ by the strict exponential tangent and $\log(r^2)\le r^2-1$. Integrate \eqref{eq:ty5} over $[t,s]$ to obtain
\[
 y(s)-y(t)=c(s^2-t^2)\big(1-ds^\delta J(r)+O(s^\eta)\big).
\]
This estimate is uniform even for a shrinking interval. Substituting in \eqref{eq:frull5}, the factor $1-ds^\delta$ in $y'(s)$ cancels $a(s)$ in $C(s,v/s)$. The remaining integrand, including the outer prefactor, is
\begin{equation}\label{eq:kernelentropy5}
 \frac{2s^{1-\beta}}{s^2-t^2}p e^{-pv}
 \left\{M(v/s)\big(1+s^\delta D_1(r)\big)+O(s^{\eta_1})\right\},
 \qquad \eta_1=\min(\eta,2\delta).
\end{equation}
In particular the derivative at $t$ contributes the term $-d r^\delta$. Dropping it would change the coefficient. Explicitly, with $b=ds^\delta$ the exact rational factor from the three principal terms satisfies
\[
 \frac{(1-br^\delta)(1-b)}{(1-b)(1-bJ(r))}
 =1+b(J(r)-r^\delta)+
 \frac{b^2J(r)(J(r)-r^\delta)}{1-bJ(r)} .
\]
Both denominators stay away from zero for small $s$, since $r^\delta\le J(r)\le1$. This proves uniformity also when $s-t$ is very small.

For $0\le l<\beta$ and a bounded function $D$ define
\[
 \mathcal I_l[D](x)=\int_x^\infty
 \frac{2u^{1-\beta+l}}{u^2-x^2}D(x/u)
       \int_x^u e^{-z}M(z/u)\dd z\dd u .
\]
With $u=ps,z=pv$ the principal term gives $p^\beta F_0(x)$ with $F_0=\mathcal I_0[1]$. If $\delta<\beta$ the correction gives $p^{\beta-\delta}F_1(x)$ with $F_1=\mathcal I_\delta[D_1]$. Both profiles are strictly positive. Their bounds follow by splitting the integral at $2x$ and $\max(2x,1)$. Near $x$ the inner integral cancels $u-x$, for $u\le1$ the resulting bound is $C u^{l-\beta}$, and at infinity one integrates $C e^{-x}u^{l-\beta-1}$ for $u\ge2x$. For the derivative rescale $u$ and $z$ by $x$ first. Differentiating in $\log x$ then only introduces bounded coefficients and the extra factor $z$ under the exponential.

More precisely, a bounded error of order $s^l$ in braces in \eqref{eq:kernelentropy5}, integrated up to $t_0$, costs at most
\[
 C e^{-c'x}
 \begin{cases}
 p^{\beta-l},&l<\beta,\\
 1+\log p,&l=\beta,\\
 1,&l>\beta.
 \end{cases}
\]
These bounds follow from the same split with upper endpoint $p t_0$, and hold also with $p\partial_p$ on the unscaled kernel. Extending a retained integral with $l<\beta$ past $t_0$ costs $O_1(e^{-c'x})$. This proves the error required in \eqref{eq:split-b} for any sufficiently small $\varepsilon>0$, since $\eta_1>\delta$ in that case. When $\delta>\beta$ both correction and residual cost $O_1(e^{-c'x})$.

When $\delta=\beta$, the integral of the correction up to $p t_0$ equals
\[
 2D_1(0)M(0)e^{-x}\log p+O_1(e^{-c'x}).
\]
Indeed for $u\ge\max(2x,1)$ replace $D_1(x/u)$ by $D_1(0)$ with error $O((x/u)^\delta)$, $M(z/u)$ by $M(0)$ with error $O(z/u)$, and $(1-(x/u)^2)^{-1}$ by one with error $O((x/u)^2)$. The omitted exponential tail from $u$ to infinity is integrable against $\dd u/u$. The lower cutoff costs at most $C e^{-c'x}$, including the logarithm of $\max(2x,1)$. For $p\partial_p$ the same computation replaces $\int_x^\infty e^{-z}\dd z$ by $\int_x^\infty(1-z)e^{-z}\dd z=-xe^{-x}$, with a bounded error accounting for the derivative of $\log p$. Integrating a derivative over a unit step gives the forward difference estimate. In this calculation $t$ and the endpoints in the original $s$ integral remain fixed. Close to $s=t$ the inner interval still cancels the singular denominator after differentiation. On the remainder use $|1-pv|e^{-pv}\le C e^{-pv/2}$, which gives the same integrable bounds. This is why differentiating a value asymptotic alone is unnecessary.

\paragraph{Restoring the Stopped Address.}
The exact term to subtract is
\[
 U^+_{p,1}(t)-U_{p,1}(t)
 =\frac{y'(t)}{2ct} e^{-y(t)}
 \mathbb E_{\mathbb Q_p}\left[e^{-y(t)\sum T_i}\log G\right]
 =\alpha e^{-x}\log p+O_1(e^{-c'x}).
\]
Here are the details of the difference estimate. Under $\mathbb Q_p$ the variables $\log(G/p^\alpha)$ have all finite moments uniformly. For the upper tail use Lemma~\ref{lem:g-moment} and the density $G/\mathbb E_pG$ and for the lower tail use $\mathbb E_{\mathbb Q_p}G^{-1}=\mathcal Z_p$. The term from $\alpha\log p$ uses the exact transform $e^{-pt}$ and \eqref{eq:ty5}. Its multiplicative error $O(t^\delta+t^\eta)$ absorbs $\log p$ after reducing the exponential rate. For the centered logarithm alone Cauchy--Schwarz and $\mathbb E e^{-2y(t)\sum T_i}\le e^{-pt}$ give the bound on its value.

For its difference use $p+1$ exchangeable trees and remove each tree in turn, averaging the differences. Denote the full leaf and volume totals, with their initial one, by $G',V'$. The change of centering costs $O(e^{-pt}/p)$. For the change of logarithm use
\[
 \sum_i \log\frac{G'}{G'-J_i}
 \le 2+\log\frac{G'}{\min(G^{(1)},G^{(2)})},
\]
where $G^{(1)},G^{(2)}$ are the two half-group totals including one. Terms with $J_i\le G'/2$ sum to at most two and the exceptional removal leaves one half intact. The bound has uniformly bounded second moment by the log estimates. The change of the exponential is bounded in sum using
\[
 \sum_i e^{-y(V'-1-T_i)}(1-e^{-yT_i})
 \le y(V'-1)e^{-y(V'-1)/2}
 +\sum_{b=1,2}e^{-y(V^{(b)}-1)}
\]
with the same halves for $V$, separating a possible term $T_i>(V'-1)/2$. Each term on the right has $L^2$ norm $O(e^{-c'x})$ by the tree transform. The maximum absolute centered logarithm after one removal has bounded second moment by the same half-group comparison. Cauchy--Schwarz and division by $p+1$ prove the assertion. These arguments apply for $p\ge2$, and the bounded remaining terms are absorbed in the constant.

Finally at $\delta=\beta=1/3$ one has $d=1/2$ and
\[
 M(0)\le\frac{c_\beta}{\Gamma(1-\beta)}
 =\frac{\sqrt\pi\,2^{2/3}}{(1+\sqrt3/2)\Gamma(5/6)\Gamma(2/3)}
 <\frac{35}{18}.
\]
Here $W\le1$ and log convexity of $\Gamma$ with $\Gamma(1)=\Gamma(2)=1$ gives $\Gamma(u)\ge1$ for $0<u\le1$. Use $\sqrt\pi<2$, $2^{2/3}<8/5$ and $\sqrt3>5/3$, giving an upper bound of $96/55<35/18$. Thus $2D_1(0)M(0)<5/3=\alpha$, which proves $g_*>0$. When $\delta<\beta$ the stopped term is absorbed in the error in \eqref{eq:split-b}.
\end{proof}

\subsection{From One Loop to Every Fixed Depth}

For $0<\nu<1$ and a profile $F$ obeying the bounds in Lemma~\ref{lem:split5}, define
\[
 (\mathcal K_\nu F)(x)=c_0\int_0^\infty
 \frac{u^{\nu-1}}{1+u} e^{-(1+u)x} F(ux)\dd u.
\]
It preserves positivity and the profile bounds by differentiation under the integral. Two elementary estimates explain the difference between the regimes.

\begin{lemma}[Propagation Through a Split]\label{lem:propagate5}
Writing $x=pt$ and letting $m\ge0$ be a fixed integer, we have
\begin{align*}
 (K_t [j^\nu F(jt)])_p
 &=p^\nu(\mathcal K_\nu F)(x)+O_1(e^{-c'x}),\\
 (K_t [e^{-jt}(\log j)^m])_p
 &=\frac{c_0}{m+1} e^{-x}(\log p)^{m+1}
     +O_1(e^{-c'x}(1+\log p)^m).
\end{align*}
In the second identity for $m=0$ the input power is identically one.
\end{lemma}
\begin{proof}
In the first sum the coefficient error $O(j^{-2})$ is summable after multiplication by $j^\nu$. The integral over $0<u<1$ in the original unscaled variable costs $O(e^{-x})$. On $u\ge1$ the derivative of the integrand after replacing $\rho_j$ by $c_0/j$ is bounded by $C e^{-c'x}u^{\nu-2}$. This controls sum minus integral. The same bounds hold with $p\partial_p$ on the kernel, since this inserts $u/(p+u)-x$ and its derivative in $u$ is bounded by $1/u$. Rescale the integral by $p$ to get the first formula.

In the second sum replace the weight after taking out $c_0 e^{-x}$ by $\one_{\{j\le p\}}/j$. For $j\le p$ the relative error from the rational and exponential factors is at most $(1+2x)j/p$. For $j>p$ use $p/j^2$. The coefficient error is again summable. The truncated log sum is $(\log p)^{m+1}/(m+1)+O(1)$ by integral comparison. To estimate the derivative of the original smooth sum, the factor $-x$ contributes the same leading expression multiplied by $-x$. The factor $j/(p+j)$ makes the remaining sum $O(e^{-c'x}(1+\log p)^m)$ by the same split. This agrees with differentiating the displayed approximation up to the stated error. The proof also shows that an input bounded by $C e^{-c'jt}(1+\log j)^m$ contributes at most $C'e^{-c''x}(1+\log p)^{m+1}$ in value and scaled difference. With a bound $C j^\nu e^{-c'jt}$ the corresponding output bound is $C' p^\nu e^{-c''x}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Set $P_k=\sum_{i=0}^{k-1}\mathcal K_\beta^i F_0$. If $\delta<\beta$ also set $Q_k=\sum_{i=0}^{k-1}\mathcal K_{\beta-\delta}^i F_1$. Iterate \eqref{eq:transfer5} using the last two lemmas. For $\delta\ge\beta$ this gives
\[
 U_{p,k}(t)=p^\beta P_k(x)
 -g_*\,\frac{c_0^{k-1}}{k!}e^{-x}(\log p)^k
 +O_1(e^{-c'x}(1+\log p)^{k-1}).
\]
For $\delta<\beta$ it gives
\[
 U_{p,k}(t)=p^\beta P_k(x)+p^{\beta-\delta}Q_k(x)
 +O_1(p^{\beta-\delta-\varepsilon}e^{-c'x}).
\]
These estimates are uniform for $0<t\le t_0/2$ for each fixed $k$. Integrate with weight $2ct$, using the exponential bound following \eqref{eq:transfer5} on the remaining range. Each profile term integrates to
\[
 2c\int_0^\infty t p^\nu F(pt)\dd t
 =2c p^{\nu-2}\int_0^\infty x F(x)\dd x.
\]
The integrated errors and their scaled differences gain $p^{-2}$. Divide by the normalization in Lemma~\ref{lem:norm5}, whose relative remainder and scaled difference are $O(p^{-2\beta})$. The leading constant is $h_{\infty,k}$ by Theorem~\ref{thm:maps}. In the two regimes, respectively, the positive constants in \eqref{eq:fixed-sign} are
\[
 a_k=\frac{2c}{Z_0}g_*\,\frac{c_0^{k-1}}{k!},
 \qquad b_k^\circ=\frac{2c}{Z_0}\int_0^\infty x Q_k(x)\dd x .
\]
All smaller terms remain smaller after applying $p\Delta$ by the discrete product rule and the explicit bounds above. The scaled difference of $p^{-\nu}(\log p)^m$ divided by this quantity tends to $-\nu$. This proves \eqref{eq:fixed-der}.
\end{proof}

\begin{corollary}[Opposite Approaches to the Same Limit]\label{cor:opposite}
At $\kappa=24/7$ and each fixed $k\ge1$, for all sufficiently large $p$,
\[
 h(p,k)<h(p+1,k)<\mathbb E H_k
 <\mathbb E_{p+1}H^+_{p+1,k}<\mathbb E_p H^+_{p,k}.
\]
\end{corollary}
\begin{proof}
In Lemma~\ref{lem:split5}, omit the subtraction of the first gasket. At equality of the two powers the coefficient of $e^{-x}\log p$ is then $2D_1(0)M(0)>0$. The recursion in \eqref{eq:transfer5} for the singleton convention and Lemma~\ref{lem:propagate5} give the same factor $c_0^{k-1}/k!$ and the same error bound as in the grouped case. After integration the first correction is a positive constant times $p^{-1/3}(\log p)^k$. Its scaled difference has ratio tending to $-1/3$ by the same difference estimates. The common limit follows from Theorem~\ref{thm:maps} and the other side from Theorem~\ref{thm:fixed}.
\end{proof}

\begin{corollary}[Canceling the Leading Bias]\label{cor:mix6}
At $\kappa=24/7$ put $h^+(p,k)=\EE_p H^+_{p,k}$, $\ell_*=4dM(0)/(2+\delta)$ and $\omega_*=\ell_*/\alpha$. For every fixed $k\ge1$ the same weight $0<\omega_*<1$ gives
\begin{equation}\label{eq:mix6}
 \omega_* h(p,k)+(1-\omega_*)h^+(p,k)
 =\EE H_k+O_1\big(p^{-1/3}(1+\log p)^{k-1}\big).
\end{equation}
Here $O_1$ controls the value and the scaled forward difference of the error.
\end{corollary}
\begin{proof}
After removal of the common factor
$(2c/Z_0)(c_0^{k-1}/k!)p^{-1/3}(\log p)^k$, the two leading coefficients in the proof of Corollary~\ref{cor:opposite} are $\ell_*-\alpha$ and $\ell_*$. Their weighted sum vanishes and the remainders have the claimed bound. The weight can be computed without the map partition function. Indeed
\[
 M(0)=\frac{c_0 c_\beta\Gamma(\beta)}{2\mathrm B(\beta,\delta)}
 \mathrm B(\beta/2,1-\beta).
\]
To see this integrate first in $x$ in the definition of $M$. In the remaining integral put $z=u/(1+u)$. Its integrand becomes $z^{\beta-1}(1-z^2)^{-\beta}$ on $(0,1)$, so substituting $z^2$ gives the beta integral. At $\beta=1/3$ this gives $\omega_*=18M(0)/35\simeq0.31959$.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.61cm,y=1.85cm,font=\small]
\draw[->,slate] (0,0)--(15.3,0) node[right] {$\log p$};
\draw[->,slate] (0,-1.38)--(0,.93) node[above right] {leading bias};
\foreach \j in {4,8,12,16} {
 \draw[slate] (\j-3,-.04)--(\j-3,.04);
 \node[below,slate] at (\j-3,-1.34) {$\j$};
 \draw[slate!40,densely dotted] (\j-3,-1.32)--(\j-3,.78);
}
\draw[umber,very thick,domain=4:18,samples=80] plot (\x-3,{.5326502*\x*exp(-\x/3)});
\draw[tealref,very thick,domain=4:18,samples=80] plot (\x-3,{-1.1340165*\x*exp(-\x/3)});
\draw[ink,densely dashed,thick] (1,0)--(15,0);
\node[umber] at (6.7,.59) {singleton};
\node[tealref] at (6.2,-.91) {grouped};
\node[ink] at (12.8,.34) {weighted mean};
\draw[ink,->] (12.8,.23)--(12.8,.015);
\end{tikzpicture}
\caption{Leading biases at $\kappa=24/7$, $k=1$, in units of $2c/Z_0$. The curves plot $\ell_* u e^{-u/3}$ and $(\ell_*-\alpha)u e^{-u/3}$ for $u=\log p$. The dashed line is their weighted sum. Only the leading term cancels. These are plots of the analytic profiles.}
\label{fig:mix6}
\end{figure}

As shown in Figure~\ref{fig:mix6}, the combination in \eqref{eq:mix6} can be computed on each sampled map by counting the stopped vertices both ways. The improvement is a factor of $\log p$ in the order of the bias of the mean. It does not give a variance improvement or a sign for the residual bias.

Theorem~\ref{thm:fixed} requires a fixed depth. It gives no uniform threshold in $k$ or in $\kappa$. In the range $\kappa>24/7$ the perimeter comparison must change sign somewhere between a fixed positive depth and the transition of Theorem~\ref{thm:step}. Section~\ref{sec:where} locates the first strict increase and proves eventual uniqueness in the grouped model. For $8/3<\kappa<24/7$ the sign for singleton stopping remains open. The logarithmic term used here for grouped stopping no longer occurs at one split.

\section{Where and How Often the Perimeter Comparison Reverses}\label{sec:where}

Suppose throughout this section that $24/7<\kappa<4$, with one address for each stopped gasket. Increase $p$ by one at a common integer depth. By Theorems~\ref{thm:step} and~\ref{thm:fixed}, for large $p$ the integer
\[
 k_{\rm first}(p)=\min\{k\ge1:h(p+1,k)>h(p,k)\}
\]
exists and tends to infinity. We determine its leading constant. The answer involves only the one-split law and a linear equation at zero, with no limit over growing depths in its definition.

\subsection{A Formula Using One Split}
Use the notation of Section~\ref{sec:fixed} and set
\begin{equation}\label{eq:tilt6}
 \theta=\beta-\delta=3\beta-1,\quad
 \mathfrak m(s)=\frac{\sin(\pi\beta)}{\sin(\pi s)},\quad
 \xi(z)=\frac{\arcsin(z\sin(\pi\beta))}{\pi},\quad
 r_\theta=\frac1{\mathfrak m(\theta)} .
\end{equation}
Thus $0<\theta<\beta<1/2$, $0<r_\theta<1$ and $\xi(r_\theta)=\theta$. We choose the analytic branch with $\xi(0)=0$. For $0<r\le1$ define
\[
 \tau(r)=r\xi'(r)=\frac{\tan(\pi\xi(r))}{\pi},
 \qquad b(r)=r\tau'(r)>0 .
\]
In particular $\tau(1)=\lambda$. In this section $z$ counts generations. The variable for the volume transform is always written as $e^{-y(t)}$.

Let $f^\beta$ be as in Lemma~\ref{lem:point5}, let $F_0,F_1$ be as in Lemma~\ref{lem:split5} continued to zero, and define
\begin{equation}\label{eq:onesource6}
 u_j=f^\beta_j\,\mathbb E_j^\bullet H_{j,1},\qquad
 R^{\,0}(r)=(I-rT_0)^{-1}u,\qquad
 \mathcal A(r)=\lim_{j\to\infty}j^{-\xi(r)}
 \left(R^{\,0}_j(r)-\frac{F_0(0)}{1-r}j^\beta\right).
\end{equation}
Here $T_0$ is the discrete operator of Lemma~\ref{lem:point5}. The inverse means its Neumann series with parameter $r$. Whole-map pointing is essential in $u_j$ even though the final comparison concerns ordinary maps. Write $u'_j=u_j-v f^\beta_j$ for the centered source. The prime in this notation denotes centering only.

\begin{theorem}[First Increasing Depth]\label{thm:first6}
The limit in \eqref{eq:onesource6} exists and is real analytic for $r_\theta<r<1$. It is positive near $r_\theta$ and negative near one. Let $r_*$ be its smallest zero. Then
\begin{equation}\label{eq:loc6}
 \frac{k_{\rm first}(p)}{\log p}\longrightarrow \tau(r_*),
 \qquad \frac{\tan(\pi(3\beta-1))}{\pi}<\tau(r_*)<\lambda .
\end{equation}
More precisely, write $m$ for the order of this zero and $y_m$ for the least zero of the probabilists' Hermite polynomial $\mathrm{He}_m$. Then
\begin{equation}\label{eq:her6}
 k_{\rm first}(p)=1+\tau(r_*)\log p+
 y_m\sqrt{b(r_*)\log p}+O(1).
\end{equation}
For a simple zero the square-root term vanishes.
\end{theorem}

The location is implicit. It gives a strict separation from the transition window even without evaluating the zero. We have $q_\kappa=\tau(r_*)$ in Theorem~\ref{thm:summary-first6}. We count all reversals in Theorem~\ref{thm:count7} and prove uniqueness near $\kappa=4$ analytically in Theorem~\ref{thm:edge7}. We extend uniqueness to the entire open interval by an analytic comparison in Theorem~\ref{thm:single8}. The proof uses a weighted sum over depths. Lemma~\ref{lem:below6} excludes all earlier depths up to a first candidate scale. The next three results give the coefficient governing the sign above this scale. We finish by checking the meeting of the two powers and the first zero separately. The exponent $\xi$ already occurs in the pointed nesting law. The coefficient $\mathcal A$, which can change sign, comes from the entropy of a full split. This distinction is important when applying a saddle point argument, as in the theory of precise deviations \cite{FMN}.

\subsection{Estimates Uniform in the Number of Splits}

Put $\psi_s(x)=e^{-x}W_s(x)$ where $W_s$ is $W$ in Lemma~\ref{lem:point5} with $\beta$ replaced by $s$ and $\delta$ by $1-2s$. We allow $0<\Re s<1/2$ and use real logarithms of positive arguments in complex powers. Analytic continuation of \eqref{eq:cont5} gives
\[
 \mathcal K_s\psi_s=\mathfrak m(s)\psi_s,\qquad \psi_s(0)=1 .
\]
The symbol $\mathcal K_s$ always uses the original $c_0$. On compact substrips with bounded imaginary part, these profiles satisfy the bounds of Lemma~\ref{lem:split5} and are H\"older at zero uniformly, by the defining integral. We record several details of the estimates, since errors depending exponentially on the number of iterations could change the location in \eqref{eq:loc6}.

\begin{lemma}[Profile Estimates]\label{lem:prof6}
The profiles $F_0,F_1$ have strictly positive finite limits at zero and are H\"older there. For $s=\beta$ or $\theta$ and $F=F_0$ or $F_1$, the functions
$\mathfrak m(s)^{-i}\mathcal K_s^iF$ obey the profile bounds and the H\"older bound uniformly in $i\ge0$. For $F=F_1$ and $s=\theta$,
\[
 \inf_{i\ge0}\mathfrak m(\theta)^{-i}
 \int_0^\infty x(\mathcal K_\theta^i F_1)(x)\dd x>0.
\]
\end{lemma}
\begin{proof}
In $\mathcal I_l[D]$ the value at zero is given by putting $x=0$ in the integral, for $l=0,\delta$ respectively, with $D=1,D_1$. Indeed the part $u<\sqrt x$ is $O(x^{(1+l-\beta)/2})$ for both the original and limiting integrals by the cancellation at the lower endpoint. On $u\ge\sqrt x$ the relative change in the denominator is $O(x)$, the change in $D$ is $O(x^{\delta/2})$ and omitting the inner interval $[0,x]$ costs at most $C x\int_{\sqrt x}^\infty u^{l-\beta-1}\dd u$. The resulting integrals at zero are finite and positive.

For real $s$ the measure $c_0 u^{s-1}\dd u/((1+u)\mathfrak m(s))$ is a probability law. Use iid factors of this law, products $P_j$ with $P_0=1$, and $D_i=\sum_{j=1}^i(P_{j-1}+P_j)$. The normalized iterate is
$\mathbb E[e^{-xD_i}F(xP_i)]$. For sufficiently small $\epsilon>0$,
$\mathbb E P_i^\epsilon=(\mathfrak m(s+\epsilon)/\mathfrak m(s))^i$ decays geometrically, so $\sup_i\mathbb E D_i^\epsilon<\infty$. This proves the assertion at zero and the positive lower bound by integrating on a short fixed interval. For $i\ge1$ use $D_i\ge1$ and $xD_i e^{-xD_i}\le C e^{-x/2}$ to bound the profile and its logarithmic derivative.
\end{proof}

Write $X=\log p$ and $n=k-1$. For $0<s<1/2$ the sequence $f^s$ from Lemma~\ref{lem:point5} is positive, comparable to $p^s$, and satisfies $T_0 f^s=\mathfrak m(s)(f^s-1)$. Thus for input bounded by $C p^s$ the absolute value after $i$ iterations of $K_t$ is bounded by $C' p^s\mathfrak m(s)^i$. For $i\ge1$ this bound gains an exponential $e^{-pt/2}$ and holds for $p\Delta$ as well. Indeed use the first kernel at the root and $|p\partial_p K_t(p,j)|\le(1+pt)K_t(p,j)$. No derivative of the input is needed at that step.

\begin{lemma}[Below the First Candidate Scale]\label{lem:below6}
If $\limsup n/X<\tau(r_\theta)$ then $\Delta h(p,n+1)<0$ eventually.
\end{lemma}
\begin{proof}
Approximate $K_t^iU_{\cdot,1}$ by
$p^\beta(\mathcal K_\beta^iF_0)(pt)+p^\theta(\mathcal K_\theta^iF_1)(pt)$.
For $s<\theta$ sufficiently close to $\theta$ the initial error is $O_1(p^s e^{-c'pt})$ by Lemma~\ref{lem:split5}. At step $i+1$ the new quadrature error is $O_1((1+\mathfrak m(\theta)^i)e^{-c'pt})$ by Lemmas~\ref{lem:propagate5} and~\ref{lem:prof6}. The preceding power bound and geometric summation give an accumulated error through $n$ of $O_1(p^s\mathfrak m(s)^n e^{-c'pt})$, with constants depending on $s$. All estimates here use $t$ in the small fixed interval in Lemma~\ref{lem:split5}. The omitted integrals are exponentially small by \eqref{eq:transfer5} and the uniform profile bounds for $n=O(X)$.

Integrating and dividing by $\mathcal Z_p$, the first profile sum with the leading normalization is independent of $p$ and is $O(n+1)$. The second is $p^{\theta-\beta}$ times a positive number comparable to $\mathfrak m(\theta)^n$, independently of $n$. Its scaled difference at the same $n$ is asymptotic to $\theta-\beta$ times itself. The relative error from the normalization costs $O_1(p^{-2\beta})$. The integrated remainder relative to the second term is bounded by a constant times
\[
 p^{s-\theta}(\mathfrak m(s)/\mathfrak m(\theta))^n=o(1),
\]
since $(\log\mathfrak m)'(\theta)=-1/\tau(r_\theta)$. For example, the logarithm of this error ratio divided by $X$ is $s-\theta+(n/X)\log(\mathfrak m(s)/\mathfrak m(\theta))$. Its derivative at $\theta$ is bounded below by a positive constant for all large $p$. Choosing $s<\theta$ once, sufficiently close to $\theta$, gives a strictly negative uniform upper bound. This includes bounded $n$ and proves the lemma.
\end{proof}

\subsection{A Discrete Equation at Zero and Its Leading Coefficient}

For $|z|<1$ write
\[
 \mathcal P_z=\sum_{i\ge0} z^i\mathcal K_\beta^i F_0,\qquad
 R_p(t,z)=\sum_{i\ge0}z^i(K_t^i U_{\cdot,1}(t))_p-p^\beta\mathcal P_z(pt).
\]
By Lemma~\ref{lem:prof6}, $\mathcal P_z(0)=F_0(0)/(1-z)$. At $t=0$ use $U_{p,1}(0)=u_p$, which follows by pointing with $V$ and $\mathcal Z'_p(1)=f^\beta_p$. The log volume moments give dominated convergence for fixed $p$. The power bound at $s=\beta$ gives absolute convergence of both series uniformly on compact subdisks. Set
\begin{align}
 B_p(t,z)&=U_{p,1}(t)-p^\beta F_0(pt)+z\,\mathcal E_{\beta,t}[\mathcal P_z]_p,
 & (I-zK_t)R(t,z)&=B(t,z),\label{eq:rem6}\\
 \mathcal E_{s,t}[F]_p&=(K_t[j^s F(jt)])_p-p^s(\mathcal K_s F)(pt).\notag
\end{align}
For profiles as above, $\mathcal E_{s,t}=O_1(e^{-c'pt})$ also for complex $s$ in compact subsets of $0<\Re s<1/2$, by the proof of Lemma~\ref{lem:propagate5}. It follows in particular that
\begin{equation}\label{eq:source6}
 B_p(0,z)=F_1(0)p^\theta+O_1(p^{\theta-\epsilon})
\end{equation}
for some $\epsilon>0$ locally uniformly on $|z|<1$. We take $\epsilon<\theta$ throughout. Here and below $O_1$ at zero means a bound on the value and its scaled forward difference. The bounds pass to $t=0$ by first taking the limit at each of $p$ and $p+1$. The estimate on $\mathcal E$ at zero follows by the same argument, with summable majorant $C_p j^{\Re s-2}$ for the lattice tail.

\Needspace{11\baselineskip}
\begin{lemma}[Two Contributions to the Resolvent]\label{lem:mel6}
Fix $r_\theta\le r_c<1$ and write $s_0=\xi(r_c)$. The following estimates hold in a sufficiently narrow annulus about $|z|=r_c$. Use a short arc about the positive real axis and its complement. For some $0<d<s_0$,
\[
 R_p(0,z)=
 \one_{\{s_0=\theta\}}\frac{F_1(0)}{1-z/r_\theta}p^\theta+
 \one_{\{\text{on the short arc}\}}\mathcal A(z)p^{\xi(z)}+
 O_1(p^d).
\]
The real function in \eqref{eq:onesource6} has a holomorphic extension near each interior point of $(r_\theta,1)$. At $r_\theta$ the two poles cancel and the formula uses the removable value of their sum.
\end{lemma}

\begin{proof}
For fixed $z$ put $L(y)=R_{\lfloor y\rfloor}(0,z)$ for $y\ge1$ and zero below one. Define
\[
 \mathcal T L(y)=c_0\int_0^\infty\frac{y}{y+v} L(v)\frac{\dd v}{v},
 \qquad D=L-z\mathcal T L .
\]
The bound $L(y)=O(y^\beta)$ gives $D(y)=O(y)$ at zero. This is uniform in the annulus since the contribution of $v\ge1$ is bounded by $C y\int_1^\infty v^{\beta-2}\dd v$. For $y\ge1$ compare with the integer equation \eqref{eq:rem6}. On $[j,j+1)$ the integrated weight differs from $\rho_j p/(p+j)$ at $y=p$ by at most $Cj^{-2}$, also after applying $p\partial_p$ to the weights. This follows by differentiating $p/(p+v)$ in $v$ and using $\rho_j=c_0/j+O(j^{-2})$. Summation against $O(j^\beta)$ costs $O(1)$. Replacing $y$ by $\lfloor y\rfloor$ in $\mathcal T L$ costs $O(y^{\beta-1})$ by differentiation. Hence
\[
 D(y)=F_1(0)y^\theta+O(y^{\theta-\epsilon})\quad(y\ge1)
\]
and the error has the same bound after $p\Delta$ at integers, using the comparison of differentiated weights there. More explicitly, at integers the difference from $B_p(0,z)$ is
\[
 z\sum_{j\ge1}R_j(0,z)
 \left(\rho_j\frac p{p+j}-c_0\int_j^{j+1}\frac{p}{p+v}\frac{\dd v}{v}\right).
\]
The derivative acts on the bracket alone. Integrating it from $p$ to $p+1$ proves the asserted scaled bound. We never differentiate the step function.

Write $\widehat D(s)=\int_0^\infty D(y)y^{-s-1}\dd y$ and similarly for $L$. Subtracting $F_1(0)y^\theta\one_{\{y\ge1\}}$ gives continuation to $\theta-\epsilon<\Re s<1$ with the single pole $F_1(0)/(s-\theta)$. The remainder $H(s,z)=\widehat D(s)-F_1(0)/(s-\theta)$ is jointly holomorphic. Indeed the subtracted integral is locally dominated uniformly in $z$, and the discrete resolvent series is locally normally convergent. The same majorants bound $H$ on closed vertical substrips. On any line $\beta<\Re s<1/2$ we have $|z\mathfrak m(s)|\le |z|\mathfrak m(\Re s)<1$. The beta integral and Fubini, with absolute convergence from $\int_1^\infty v^{\beta-\Re s-1}\dd v<\infty$, give
\[
 \widehat L(s)=\frac{\widehat D(s)}{1-z\mathfrak m(s)},\qquad
 L(y)-D(y)=\frac1{2\pi i}\int
 y^s\frac{z\mathfrak m(s)\widehat D(s)}{1-z\mathfrak m(s)}\dd s .
\]
The last integral is oriented upwards on this line. Inversion applies to the continuous function $z\mathcal T L$ by Fourier inversion in $\log y$, since the multiplier decays exponentially. This decay also allows one differentiation in $\log y$ and makes the horizontal sides vanish on shifting the contour.

In $0<\Re s<1/2$ the only possible zero of the denominator is $\xi(z)$. The real part of $\xi(z)$ on a circle has its unique maximum at the positive real point by the power series of $\arcsin$, including its linear term. For $s_0>\theta$ move the line to a real part strictly between $\theta$ and $s_0$. On the short arc choose the new line to the left of all $\xi(z)$ there. Off this arc choose a possibly different line strictly to the right of all their real parts and still below $s_0$. For $s_0=\theta$ use lines in $(\theta-\epsilon,\theta)$ with the same separation. This is possible by choosing the arc small first and then the radial interval sufficiently narrow. In each case increase $d<s_0$ to dominate the two line positions and the unretained powers. The estimates on the compact contours are uniform. In particular the two new lines need not be the same. At the ends of the short arc the residue that changes sides is itself $O_1(p^d)$, on enlarging $d$ strictly below $s_0$.

At $\theta$ the residue combines with the leading term of $D$. At $\xi(z)$ the residue is
\begin{equation}\label{eq:amp6}
 \mathcal A(z)=\frac{\widehat D(\xi(z))}{-z\mathfrak m'(\xi(z))}.
\end{equation}
On the shifted line $\Re s=\sigma$ the factor $p\Delta p^s$ is bounded in modulus by $C(1+|s|)p^\sigma$, by integrating the derivative on $[p,p+1]$. The exponential decay absorbs this factor, giving the asserted difference estimate.

For the collision, differentiate $z\mathfrak m(\xi(z))=1$ to get $(-z\mathfrak m'(\xi(z)))^{-1}=z\xi'(z)$. Since $\xi'(r_\theta)\ne0$, \eqref{eq:amp6} gives
\[
 \mathcal A(z)=\frac{r_\theta F_1(0)}{z-r_\theta}+\mathcal A_{\rm reg}(z)
\]
with $\mathcal A_{\rm reg}$ holomorphic near $r_\theta$. Consequently the sum of the two retained terms at $r_\theta$ equals
\[
 p^\theta\big(\mathcal A_{\rm reg}(r_\theta)
             +r_\theta F_1(0)\xi'(r_\theta)\log p\big).
\]
This continuation is consistent on overlaps by \eqref{eq:onesource6} and analyticity.
\end{proof}

\Needspace{14\baselineskip}
\begin{proposition}[A Positive-Weight Test for the Zero]\label{prop:dual6}
For $r_\theta<r<1$ let $s=\xi(r)$ and
\[
 \omega_j(s)=\frac{\rho_j}{j}\left(f^{1-s}_j-f^s_j\right)>0 .
\]
Then $F_0(0)=c_\beta v$ and
\begin{equation}\label{eq:dual6}
 \frac{\mathcal A(r)}{c_s}=
 \frac{\sum_{j\ge1}\omega_j(s) f^\beta_j\left(\mathbb E_j^\bullet H_{j,1}-v\right)}
      {\sum_{j\ge1}\omega_j(s)}
 -\frac{vr}{1-r}.
\end{equation}
Both series converge absolutely. In fact
\begin{equation}\label{eq:total7}
 Z(s):=\sum_{j\ge1}\omega_j(s)
 =\frac{8\sin(\pi\beta)}{(1-2s)(1+\sin(\pi s))}
   \left(\frac1{\sin(\pi s)}-1\right).
\end{equation} In particular the first zero can be defined without solving a discrete integral equation.
\end{proposition}
\begin{proof}
Whole-map pointing weights by $V/m_V(p)$. Theorem~\ref{thm:maps}, the volume moment above one in Lemma~\ref{lem:masscontrol} and the higher entropy moments give $\mathbb E_p^\bullet H_{p,1}\to\EE^{(1)}H_1=v$ by H\"older and Theorem~\ref{thm:tilt}. Compare the leading coefficient at zero in Lemma~\ref{lem:split5} to obtain $F_0(0)=c_\beta v$.

The two sequences in the weights solve $(I-rT_0)f=1$. Their difference is positive by the power series of $\exp((1+2s)\operatorname{arctanh} x)$, since the normalizing denominators for $s$ and $1-s$ agree. The kernel of $T_0$ is symmetric relative to the weights $\rho_j/j$, as both weighted entries at $i,j$ equal $\rho_i\rho_j/(i+j)$. Consequently $\sum_j \omega_j(s)(rT_0)_{ji}=\omega_i(s)$. Also $\omega_j(s)\sim c_0 c_{1-s} j^{-1-s}$.

To evaluate the mass, write $a'=1-2s$, $A=\operatorname{arctanh} x$ and $h_j=4^{-j}\binom{2j}j$. The difference of the two even generating functions in the numerator is
\[
 \cosh((2+a')A)-\cosh((2-a')A)
 =\frac{4x}{a'}\frac{\mathrm d}{\mathrm dx}\cosh(a'A).
\]
Thus $\omega_j$ is $8\sin(\pi\beta)/(a'(1+\sin(\pi s)))$ times $h_j[x^{2j}]\cosh(a'A)$. Average over $(-1,1)$ with density $1/(\pi\sqrt{1-x^2})$ and subtract the constant term. The even moments are $h_j$ and the coefficients are nonnegative. Setting $x=\tanh u$ gives $\int_{\R}\cosh(a'u)\dd u/(\pi\cosh u)=1/\cos(\pi a'/2)$ by the beta integral, proving \eqref{eq:total7}.

By the split expansion $u'_j\sim F_1(0)j^\theta$. Direct substitution in the equation gives
\[
 R_p(0,r)=((I-rT_0)^{-1}u')_p+
 \frac{v}{1-r}\left(f^\beta_p-c_\beta p^\beta-r f^{s}_p\right).
\]
Indeed $f^s$ is the Neumann solution for input one, by contraction in the weight $f^\beta$ and $f^s=O(f^\beta)$. To see the subtraction directly, $(I-rT_0)f^\beta=(1-r)f^\beta+r$, whereas $(I-rT_0)f^s=1$. Hence by Lemma~\ref{lem:mel6} the sequence
\[
 b_j=((I-rT_0)^{-1}u')_j-
 \left(\frac{\mathcal A(r)}{c_s}+\frac{vr}{1-r}\right) f^s_j
\]
is $O(j^d)$ for some $d<s$. This subtraction is necessary since $f^s$ itself is not summable against $\omega$. Now sum $(I-rT_0)b$ against $\omega$. Absolute convergence follows from $\sum \omega_j |b_j|<\infty$ and the left eigenvector identity applied to $|b|$. The result is zero, proving \eqref{eq:dual6}.

The pole in Lemma~\ref{lem:mel6} gives positivity near $r_\theta$. Equivalently the positive tail of the numerator in \eqref{eq:dual6} diverges there. Near one the quotient of sums stays bounded by dominated convergence, using $\theta<\beta$ and the uniform coefficient estimates in Lemma~\ref{lem:point5}. Indeed on compact complex neighborhoods with $\theta<\Re s<1/2$, both the numerator and denominator series converge normally by the bounds $O(j^{-1-\Re s+\theta})$ and $O(j^{-1-\Re s})$. The denominator is nonzero near $\beta$ by \eqref{eq:total7}. Thus $\mathcal A(z)+vc_\beta/(1-z)$ is holomorphic near one by continuation from the real interval. The last term in \eqref{eq:dual6} tends to $-\infty$. Hence there is a first zero of finite order.
\end{proof}

\subsection{Returning to the Ordinary Map}

It is important to keep the leading coefficient after averaging over the random total volume. The following argument transfers it from zero to the entire range $pt=O(1)$. For a profile $F$ put $\mathcal J(F)=(2c/Z_0)\int_0^\infty x F(x)\dd x$.

\Needspace{17\baselineskip}
\begin{lemma}[Generating Function for the Perimeter Gain]\label{lem:gain6}
Use the annulus and arcs of Lemma~\ref{lem:mel6}, narrowing them if necessary. For some $d'<s_0$,
\begin{align}
 \mathcal D_p(z)&:=p^\beta\sum_{n\ge0} z^n p\Delta h(p,n+1)\notag\\
 &=\one_{\{s_0=\theta\}}p^\theta\mathcal B(z)+
 \one_{\{\text{on the short arc}\}}p^{\xi(z)}\mathcal L(z)+O(p^{d'}),\label{eq:gain6}\\
 \mathcal L(z)&=\frac{\xi(z)-\beta}{1-z}\,\mathcal A(z)\mathcal J(\psi_{\xi(z)}).\notag
\end{align}
For some $C_*>0$ the functions
\[
 \mathcal B(z)+\frac{C_*}{1-z/r_\theta},
 \qquad \mathcal L(z)-\frac{C_*}{1-z/r_\theta}
\]
are holomorphic on a disk of radius greater than $r_\theta$ and in a neighborhood of $r_\theta$, respectively. At the common pole take the removable value of the sum in \eqref{eq:gain6}.
\end{lemma}
\begin{proof}
We first match the coefficients at zero and at positive volume parameter. We will then bound the error of this matching before taking a difference in the perimeter.

\paragraph{The Inhomogeneous Profile.}
When $s_0=\theta$ let
\[
 G_z(x)=\frac{F_1(0)\psi_\theta(x)}{1-z/r_\theta}
 +\sum_{i\ge0}z^i\mathcal K_\theta^i(F_1-F_1(0)\psi_\theta)(x).
\]
It satisfies $(I-z\mathcal K_\theta)G_z=F_1$. The series is regular on a larger disk than $|z|\le r_\theta$. Indeed the input is $O(x^\epsilon)$ for small enough $\epsilon>0$ with $\theta+\epsilon<1/2$. The product representation in Lemma~\ref{lem:prof6} bounds the $i$th iterate for $i\ge1$ by $C x^\epsilon e^{-x}\mathfrak m(\theta+\epsilon)^i$. The same estimate with $e^{-x/2}$ holds for its logarithmic derivative. To see this, perform the first integration in the variable $v=xu$. The kernel is $c_0 x^{1-\theta}v^{\theta-1}e^{-x-v}/(x+v)$ and its logarithmic derivative in $x$ costs at most $2+x$. Thus $G_z$ has the profile bounds away from its pole, with $G_z(0)=F_1(0)/(1-z/r_\theta)$.

\paragraph{Matching the Solutions.}
Use precisely the terms retained in Lemma~\ref{lem:mel6}. Denote its exact remainder at zero by $E_p(z)$. With $x=pt$ set
\[
 P_p(t,z)=\one_{\{s_0=\theta\}}p^\theta G_z(x)+
 \one_{\{\text{on the short arc}\}}\mathcal A(z)p^{\xi(z)}\psi_{\xi(z)}(x)
 +e^{-x} E_p(z).
\]
In particular $P(0,z)=R(0,z)$ and the apparent poles cancel at every $x$. Write
$J=(I-zK_t)P-B(t,z)$. For $0<t\le t_0/2$ we have
\begin{equation}\label{eq:err6}
 J_p=O_1(p^{d_1}e^{-c'pt}),\qquad
 |J_p|\le C t^\eta p^{C_1}
\end{equation}
with $d_1<s_0$, $\eta>0$ and $C_1<\infty$, uniformly on the indicated arcs. The second bound concerns the value only. In applying the first one the exponent of the remainder at zero and the two shifted Mellin lines are fixed before $t$ is varied.

For the first estimate apply \eqref{eq:rem6} and the quadrature estimate following it. The term with exponent $\xi(z)$ has zero continuum forcing since $z\mathfrak m(\xi(z))=1$. The term with exponent $\theta$, when retained, supplies exactly $p^\theta F_1(x)$ from Lemma~\ref{lem:split5}. When omitted its exponent is strictly below $s_0$. The last term of $P$ costs $O_1(p^d e^{-c'pt})$ by the power bound. Any $d_1<s_0$ larger than the exponents of these errors suffices. To handle the canceled poles first prove the bounds on a fixed small circle about $r_\theta$ inside the short arc and use the maximum principle on the disk, also for the first differences.

For the second estimate we give details since pointwise convergence at zero would not provide a power saving after inversion. We have $J_p(0,z)=0$. All profiles used above differ from their value at zero by $O(x^\eta)$ with a common sufficiently small $\eta>0$, uniformly away from the pole. Each is multiplied by a power of $p$ with real part bounded by some $b_0<1/2$, enlarging $b_0$ to include $\beta,d$. The same bound applies to $(e^{-x}-1)E_p$ after the factor $x^\eta$ is removed. For the discrete kernels, use $1-e^{-(p+j)t}\le ((p+j)t)^\eta$ and
$\sum_j \rho_j p j^{b_0+\eta}/(p+j)=O(p^{b_0+\eta})$ for $b_0+\eta<1$. The integral kernels satisfy the analogous bound. Finally
\[
 U_{p,1}(t)=\frac{y'(t)}{2ct} f^\beta_p\,
 \mathbb E_p^\bullet[e^{-y(t)V}H_{p,1}].
\]
Use $H_{p,1}\le\log V$, Lemma~\ref{lem:vol5}, $1-e^{-v}\le v^\eta$ and the pointed moment of $(V/p^2)^{2\eta}$ from \eqref{eq:concrete}, decreasing $\eta$ if needed. Indeed $y(t)=O(t^2)$ and $y'(t)/(2ct)=1+O(t^\delta)$. For small $\lambda>0$ the estimate $\log V\le C_\lambda V^\lambda$ gives
\[
 \EE_p^\bullet[(1-e^{-y(t)V})H_{p,1}]
 \le C_\lambda t^{2\lambda}\EE_p^\bullet[V^{2\lambda}]
 \le C'_\lambda t^{2\lambda}p^{4\lambda}.
\]
Here we choose $1+2\lambda\le r_1$ in Lemma~\ref{lem:masscontrol}. The change of law in the last inequality is $\EE_p^\bullet[V^{2\lambda}]=\EE_p[V^{1+2\lambda}]/m_V(p)$ with $m_V(p)\asymp p^2$. Taking $\eta\le\min(\delta,2\lambda)$ suffices. In the kernel term write
$K_tP(t)-K_0P(0)=K_t(P(t)-P(0))+(K_t-K_0)P(0)$.
The preceding sum estimate bounds both terms by $Ct^\eta p^{b_0+\eta}$, using $(p+j)^\eta\le p^\eta+j^\eta$ in the second. The same argument applies to the quadrature term in $B$. Subtraction and the maximum principle give \eqref{eq:err6}.

\paragraph{Inversion with a Strict Gain.}
Choose $0<\nu<1$ so that $d_2=(1-\nu)d_1+\nu C_1<s_0$. Raising the two value bounds to powers $1-\nu$ and $\nu$ gives $|J_p|\le Ct^\omega p^{d_2}e^{-c'pt}$ with $\omega=\nu\eta>0$, decreasing $c'$ if necessary. Choose $s_0<s_1<\min(1/2,s_0+\omega)$ and shrink the annulus so $|z|\mathfrak m(s_1)<1$ uniformly. Indeed $K_tf^{s_1}\le T_0 f^{s_1}=\mathfrak m(s_1)(f^{s_1}-1)$, so the inverse series in the weighted supremum norm bounds $R-P$ by $C t^\omega p^{s_1}$. For fixed $t>0$ both $R$ and $P$ belong to this space by exponential decay, so the inverse gives the actual difference. Applying the outer kernel once in $R-P=zK_t(R-P)-J$, with and without $p\Delta$, now gives
\[
 R_p-P_p=O_1\big((t^\omega p^{s_1}+p^{d_1})e^{-c'pt}\big).
\]
In particular no rate of convergence for the derivative in the second estimate of \eqref{eq:err6} is required.

\paragraph{Integration and the Forward Difference.}
The cumulative entropy series is obtained by dividing the series for the split contributions by $1-z$. By \eqref{eq:transfer5} integrate $p^\beta\mathcal P_z(pt)+R_p(t,z)$ against $2ct\dd t$ and divide by $(1-z)\mathcal Z_p$. Absolute convergence follows by comparison at $|z|$, since $H_{p,k}\le\log V$. The tails outside the small interval are exponentially small, uniformly on these compact subdisks. For the exact series this follows by bounding the cumulative entropies with $\log V$ as in \eqref{eq:transfer5}. The preceding error and its scaled difference, after multiplication by $p^\beta$ and normalization, are $O(p^{\max(s_1-\omega,d_1)})$. Indeed $\int_0^\infty t^{1+\omega}e^{-c'pt}\dd t=O(p^{-2-\omega})$ and $1/\mathcal Z_p=O_1(p^{2-\beta})$. We take the forward difference under the integral at fixed $t$, using $p\Delta(ab)_p=a_{p+1}p\Delta b_p+b_p p\Delta a_p$. The outside factor $p^\beta$ in $\mathcal D_p$ is applied only afterwards. The term $e^{-x} E_p$ costs $O(p^d)$ on this scale.

With the principal normalization the leading profile gives a constant in $p$ and drops out of the difference. The relative error from Lemma~\ref{lem:norm5} is $O_1(p^{-2\beta})$. For each remaining power the order of operations matters. Uniformly for $s$ in compact sets,
\[
 p^\beta p\Delta(p^{s-\beta})=p^s\big(s-\beta+O(p^{-1})\big).
\]
For a colliding pair apply this estimate to the principal terms on a small fixed circle and then continue the sum inside. This last circle concerns only the explicit powers and their amplitudes, so it need not lie in the narrowed annulus for the inverse. All these errors are absorbed by $O(p^{d'})$ for some $d'<s_0$, again using the maximum principle for coincident poles. Thus \eqref{eq:gain6} holds with
\[
 \mathcal B(z)=\frac{\theta-\beta}{1-z}\mathcal J(G_z),
 \qquad C_*=\frac{\beta-\theta}{1-r_\theta}F_1(0)\mathcal J(\psi_\theta)>0 .
\]
The claimed analytic parts follow from the construction of $G_z$ and Lemma~\ref{lem:mel6}. In particular the singular terms combine to $C_*(p^{\xi(z)}-p^\theta)/(1-z/r_\theta)$, whose value at $r_\theta$ is $-C_*r_\theta\xi'(r_\theta)p^\theta\log p$. In particular $\mathcal J(\psi_{\xi(z)})$ is analytic on the arc by local domination and strictly positive for real $z$ there. The factor multiplying $\mathcal A$ in $\mathcal L$ has no real zero in the open interval.
\end{proof}

\subsection{Extracting the First Positive Coefficient}

\begin{proof}[Proof of Theorem~\ref{thm:first6}]
We need the sign of $[z^n]\mathcal D_p(z)$ for $n=k-1$. We first treat a saddle in the open interval, then the meeting of the two powers, and finally a zero of the coefficient.

\paragraph{An Interior Saddle.}
If $n/X\to\tau(r_c)$ for $r_\theta<r_c<1$, choose $r$ by $\tau(r)=n/X$. In Cauchy's formula on $z=r e^{it}$, divide by the positive factor $p^{\xi(r)} r^{-n}$. Lemma~\ref{lem:gain6} gives the integral on a short arc
\begin{equation}\label{eq:saddle6}
 \frac1{2\pi}\int
 \exp\{X(\xi(r e^{it})-\xi(r))-int\}\,\mathcal L(r e^{it})\dd t
\end{equation}
up to an exponentially small error in $X$. The positive series of $\xi$ bounds the modulus of the exponential by $\exp(-cXt^2)$ on $[-\pi,\pi]$ for radii in a compact subinterval of $(0,1)$. Its exponent near zero is $-X b(r)t^2/2+O(X|t|^3)$ by the saddle equation. Thus, when $\mathcal A(r_c)\ne0$, the integral is asymptotic to $\mathcal L(r)/\sqrt{2\pi X b(r)}$. This follows by substituting $t=w/\sqrt{X b(r)}$ and dominated convergence. Its sign is opposite to that of $\mathcal A(r_c)$.

\paragraph{Meeting of the Powers.}
Suppose $n/X\to\tau(r_\theta)$. In \eqref{eq:gain6} subtract the holomorphic function
\[
 C_*\,\frac{p^{\xi(z)}-p^\theta}{1-z/r_\theta}.
\]
The regular part of $p^\theta\mathcal B(z)$ has coefficients $O(p^\theta R^{-n})$ for some $R>r_\theta$. The remaining contribution, for $r$ close enough to $r_\theta$, is bounded by
\[
 O\left(r^{-n}\left(p^{\xi(r)}X^{-1/2}+p^{d'}\right)\right).
\]
Indeed on the short arc the amplitude after subtraction is bounded. Off it the extra term with $p^{\xi(z)}$ is exponentially smaller than $p^{\xi(r)}$ and the denominator is bounded away from zero. This argument applies on the circle through the removable pole.

For $0<r<1$ let $Y_r$ have generating function $\exp\{X(\xi(rz)-\xi(r))\}$. It exists by the nonnegative power series, or by taking independent Poisson counts of jumps of size $j$ with means $X r^j [z^j]\xi(z)$. The coefficient of the subtracted function is exactly
\[
 -C_*p^\theta r_\theta^{-n}\mathbb P(Y_{r_\theta}>n).
\]
For $n\le X\tau(r_\theta)$ take $r=r_\theta$. The tail is bounded below for large $X$, since centering by $X\tau(r_\theta)$ and scaling by $\sqrt{X b(r_\theta)}$ gives a standard Gaussian limit by Taylor expansion of the characteristic function. For larger $n$ solve $\tau(r)=n/X$, so $r\to r_\theta$. For each fixed positive integer $j$,
\[
 p^\theta r_\theta^{-n}\mathbb P(Y_{r_\theta}=n+j)
 =p^{\xi(r)}r^{-n}(r_\theta/r)^j\mathbb P(Y_r=n+j),
 \qquad
 \mathbb P(Y_r=n+j)\sim\frac1{\sqrt{2\pi X b(r)}} .
\]
The last estimate follows from the same integral as \eqref{eq:saddle6} with amplitude $e^{-ijt}$ and the full circle. Summing over any fixed number of $j$ and then letting that number grow shows that the negative term dominates the error. The analytic part $p^\theta R^{-n}$ is smaller exponentially since $n/X$ has a positive limit. This proves negativity at the meeting of the powers, including approaches from either side.

\paragraph{A Zero of Arbitrary Order.}
Let $q_{\rm c}=\tau(r_*)$, $b_{\rm c}=b(r_*)$ for this paragraph only, $y=(n-q_{\rm c}X)/\sqrt{b_{\rm c}X}$ and $m$ be as in the theorem. The amplitude has expansion
\[
 \mathcal L(r_*e^w)=L_m w^m+O(w^{m+1}),\qquad
 (-1)^m L_m<0,
\]
since it is negative immediately to the left. Take the circle of radius $r_*$, leaving the displacement of the saddle as a Fourier phase. Uniformly for bounded $y$,
\begin{equation}\label{eq:local6}
 \frac{[z^n]\mathcal D_p(z)}{p^{\xi(r_*)}r_*^{-n}}=
 \frac{L_m e^{-y^2/2}}{\sqrt{2\pi}(b_{\rm c}X)^{(m+1)/2}}
 \left(\mathrm{He}_m(y)+O(X^{-1/2})\right).
\end{equation}
Indeed after the Gaussian scaling the leading integral has factor $(iw)^m e^{-iyw}$, giving the formula by differentiating the Gaussian transform. On $|w|\le X^{1/12}$ the cubic exponent error is bounded by $C|w|^3/\sqrt X$ and the next amplitude term adds one more power of $|w|/\sqrt X$. The Gaussian bound controls their integrals and the complementary range. Here $\mathrm{He}_m(y)=(-1)^me^{y^2/2}(\mathrm d/\mathrm dy)^m e^{-y^2/2}$. It has $m$ simple real zeros. Indeed integration by parts gives orthogonality to every polynomial of degree less than $m$ under the Gaussian law. If there were fewer than $m$ sign changes, the product of the linear factors at the sign changes would contradict this orthogonality.

For completeness, if $n/X\to q_{\rm c}$ with $y\to-\infty$, the saddle estimate with $r$ solving $\tau(r)=n/X$ still has the relative asymptotic from the interior case. Write $\mathcal L(z)=(z-r_*)^m g(z)$ with $g$ nonvanishing near $r_*$. Now $\sqrt X |r-r_*|\to\infty$. After scaling, the ratio of the amplitude to $\mathcal L(r)$ tends to one on bounded intervals and is bounded by $C(1+|w|)^m$ throughout the short arc. Dominated convergence gives negativity.

Lemma~\ref{lem:below6}, the meeting estimate and the interior estimate exclude any earlier positive coefficients along sequences with limit of $n/X$ strictly below $q_{\rm c}$. For $n/X\to q_{\rm c}$ the preceding paragraph handles unbounded negative displacements. On compact $y$-intervals to the left of $y_m$, \eqref{eq:local6} is negative away from the zero. Simplicity makes $|\mathrm{He}_m(y)|$ bounded below by a positive constant times $|y-y_m|$ near it. Hence for a sufficiently large fixed $C$ the sign is negative up to $n=q_{\rm c}X+y_m\sqrt{b_{\rm c}X}-C$ and positive at the first integer beyond $q_{\rm c}X+y_m\sqrt{b_{\rm c}X}+C$. These exclusions are uniform by taking subsequences if necessary. This proves \eqref{eq:her6}, and \eqref{eq:loc6} follows by strict increase of $\tau$.
\end{proof}

\subsection{Counting All the Reversals}

Delete exact ties when counting sign changes. A change is recorded at the first depth with the new strict sign. This convention leaves $k_{\rm first}$ unchanged.

\begin{theorem}[Number and Locations of Reversals]\label{thm:count7}
List the distinct real zeros $r_i$ of $\mathcal A$ in $(r_\theta,1)$ in increasing order, with multiplicities $m_i$. For all sufficiently large $p$, the sequence $\Delta h(p,k)$ for $k\ge1$ has precisely $\sum_i m_i$ sign changes. Their depths, in order, are
\begin{equation}\label{eq:all7}
 1+\tau(r_i)X+y\sqrt{b(r_i)X}+O(1),\qquad
 \mathrm{He}_{m_i}(y)=0 ,
\end{equation}
with the roots ordered increasingly for each $i$. Each transition has at most one tied depth and all ties occur at these transitions. In particular the number is finite and odd. Eventual uniqueness is equivalent to exactly one real zero in the interval, of order one.
\end{theorem}
\begin{proof}
The pole signs in Proposition~\ref{prop:dual6} and interior analyticity give finiteness. Two issues remain beyond the proof of Theorem~\ref{thm:first6}. We must exclude oscillation on the scale of a single integer and control depths approaching the Gaussian window from below.

\paragraph{At a Zero.}
Fix $r_i$, put $m=m_i$, $B=b(r_i)X$, $y=(n-\tau(r_i)X)/\sqrt B$ and
\[
 a_n=r_i^n p^{-\xi(r_i)}[z^n]\mathcal D_p(z).
\]
Equation~\eqref{eq:local6} applies with the nonzero Taylor coefficient $L_m$ at this zero, of either sign. In the integral for $a_{n+1}-a_n$ on the same circle the extra factor is $e^{-it}-1=-it+O(t^2)$. The same Gaussian estimate, now with one more power of $t$, gives uniformly for bounded $y$
\[
 a_{n+1}-a_n=
 \frac{L_m}{\sqrt{2\pi} B^{(m+2)/2}}
 \left(\frac{\mathrm d}{\mathrm dy}
  \left(e^{-y^2/2}\mathrm{He}_m(y)\right)+O(B^{-1/2})\right).
\]
On a sufficiently short fixed neighborhood of any Hermite root the derivative has constant strict sign and is bounded away from zero. The normalized sequence is therefore strictly monotone there. Its signs are opposite at the ends by \eqref{eq:local6}. Positivity of the normalization gives exactly one crossing and at most one tie there for the original sequence, with bounded error in depth by the simple-root estimate. More explicitly, on either side at distance $C/\sqrt B$ from the root in $y$, and out to the ends of the neighborhood, the leading term controls the sign for a sufficiently large fixed $C$. The lattice spacing is $1/\sqrt B$, so the first index with the new sign differs by $O(1)$ from the displayed center. For a decreasing crossing apply the same argument to $-a_n$. On compact sets disjoint from all Hermite roots the leading term is bounded away from zero after removal of the common scale. For $|y|\to\infty$ with $n/X\to\tau(r_i)$ the moving-saddle argument works on either side, since it uses only $\sqrt X|r-r_i|\to\infty$.

\paragraph{Below the Gaussian Window.}
Suppose $n/X\to\lambda$ and $(n-\lambda X)/\sqrt X\to-\infty$. Solve $\tau(r)=n/X$, so $r\to1$ from below. Since $r\tau'(r)=b(r)$ and $b(1)>0$, the mean value theorem gives $1-r\sim(\lambda X-n)/(b(1)X)$ and $\sqrt X(1-r)\to\infty$. The following bound holds on $|z|=r$ close to one, for some $d'<\beta$ and a fixed short arc about the positive axis,
\begin{equation}\label{eq:near17}
 \mathcal D_p(z)=
 \one_{\{\text{on the short arc}\}} p^{\xi(z)}\mathcal L(z)
   +O\big(p^{d'}(1-r)^{-2}\big).
\end{equation}
Here is a justification of the uniformity. For each such circle multiply $\mathcal P_z,R,B_p$ by $1-r$ throughout the proofs of Lemmas~\ref{lem:mel6} and~\ref{lem:gain6}. The profile bounds including the H\"older estimate are then uniform by Lemma~\ref{lem:prof6}. The zero-parameter sequence is bounded by $Cp^\beta$ after this multiplication, by the power bound at $\beta$. The Mellin argument uses a fixed initial line above $\beta$, and the two shifted lines can be chosen as there with $s_0=\beta>\theta$. The continued transform on these lines is uniformly bounded by the same subtraction. On the short arc $(1-r)\mathcal A(z)$ stays bounded by Proposition~\ref{prop:dual6}. In the matching step no $\theta$-profile is needed, and the exponents in \eqref{eq:err6} can be fixed with $d_1<\beta$. Choose $\beta<s_1<\min(1/2,\beta+\omega)$, so $\mathfrak m(s_1)<1$ even before multiplication by $r$. In the discarded large-$t$ integral the absolute sum of the individual split contributions is bounded by the integral for $\log V$, since the partial sums are nonnegative and bounded by $\log V$. Thus removing the multiplier and dividing by $1-z$ costs at most $(1-r)^{-2}$, proving \eqref{eq:near17}.

On the short arc $(1-z)\mathcal L(z)$ is regular and has value $\lambda v c_\beta\mathcal J(\psi_\beta)>0$ at one. In \eqref{eq:saddle6} divide the amplitude by $\mathcal L(r)$. The ratio is bounded since $|1-r e^{it}|\ge1-r$, and tends to one on the Gaussian scale since $\sqrt X(1-r)\to\infty$. The error in \eqref{eq:near17} is negligible by $d'<\beta$ and $(1-r)^{-1}=o(\sqrt X)$. Indeed after division by $p^{\xi(r)}\mathcal L(r)/\sqrt X$ it is $O(p^{d'-\xi(r)}\sqrt X/(1-r))=o(1)$ since $\xi(r)\to\beta$. This gives strict positivity. All other approaches to or beyond this window are covered, after subsequence extraction, by Theorem~\ref{thm:step}.

Finally, any contrary sequence of depths has a subsequence with a limit of $n/X$ in $[0,\infty]$. The cases just considered, Lemma~\ref{lem:below6} and the meeting and interior estimates exhaust the possibilities. Away from the listed neighborhoods the sign agrees with the adjacent predicted signs. At a zero of order $m$ the extreme signs of $\mathrm{He}_m$ agree with those of the two moving-saddle limits after multiplication by $L_m$. Thus there are no extra changes between neighborhoods. The initial sign is negative and the final one positive.
\end{proof}

\begin{corollary}[Rounding at a Simple Zero]\label{cor:round7}
At a simple zero $r_i$, put $q=\tau(r_i)$, $b=b(r_i)$, $c_3=(r\partial_r)^3\xi(r_i)$, and write $\mathcal L(r_i e^w)=L_1w+L_2w^2+O(w^3)$. With
\[
 t_p=qX+\frac{L_2}{L_1}-\frac{c_3}{2b},
\]
the new strict sign begins at $k=2+\lfloor t_p\rfloor$ whenever $\operatorname{dist}(t_p,\mathbb Z)>C/X$ for a sufficiently large fixed $C$. Within that exceptional range only the sign at the nearest integer $n=k-1$ can be ambiguous.
\end{corollary}
\begin{proof}
In the preceding notation, for bounded $d=n-qX$ expand at $r_i$ with $t=w/\sqrt{B}$. Multiplication by the phase adds $-idw/\sqrt B$ and the exponent adds $c_3(iw)^3/(6b\sqrt B)$ at first order. The second and fourth Gaussian moments are $1$ and $3$. Thus
\[
 a_n=\frac{L_1}{\sqrt{2\pi}B^{3/2}}
 \left(d-\frac{L_2}{L_1}+\frac{c_3}{2b}+O(B^{-1})\right).
\]
Indeed the terms of orders $B^{-1/2}$ and $B^{-3/2}$ inside the scaled integral are odd. Taylor expansion through order three in $B^{-1/2}$ on $|w|\le B^{1/12}$ has error bounded by $C B^{-2}(1+|w|^{14})$ times the Gaussian, and the remaining tails are exponentially small in $B^{1/6}$. The monotonicity just proved settles the neighboring depths.
\end{proof}

\subsection{A Unique Reversal Near Four}

We next determine the asymptotic value of $q_\kappa$ at the upper end of the dilute range. Recall that $\delta=1-2\beta=2(4-\kappa)/\kappa$ and $\lambda=\cot(\pi\delta/2)/\pi$.

\begin{theorem}[Half the Transition Depth]\label{thm:edge7}
There is $\kappa_0<4$ such that for every fixed $\kappa_0<\kappa<4$ the real zero in Theorem~\ref{thm:first6} is unique and simple. Hence there is exactly one reversal for all sufficiently large $p$, with at most one intervening tie. Moreover
\begin{equation}\label{eq:half7}
 \frac{q_\kappa}{\lambda}=\frac12+O(\delta|\log\delta|),
 \qquad q_\kappa\sim \frac1{\pi^2\delta}
       =\frac{\kappa}{2\pi^2(4-\kappa)}\qquad(\kappa\uparrow4).
\end{equation}
\end{theorem}

This is an iterated limit. We do not assert uniformity of the large-$p$ threshold as $\kappa\uparrow4$. The two endpoints for $q_\kappa/\lambda$ in Theorem~\ref{thm:first6} tend to $1/3$ and $1$. To distinguish points between them we need all the powers of $t^\delta$ in the split integral. Keeping only the first correction in Lemma~\ref{lem:split5} would change the answer.

Write $D_\delta=2d/(2+\delta)$ and
\[
 J_\beta(x)=x\int_0^1 e^{-xr} M(r)\dd r,\qquad
 \mathcal M_\beta(z)=\int_0^\infty x^{-1-z}J_\beta(x)\dd x,\qquad 0<\Re z<1 .
\]
In particular $2\mathcal M_\beta(\beta)=F_0(0)=c_\beta v$ by changing variables in $\mathcal I_0[1]$.

\begin{lemma}[Uniform One-Split Estimate]\label{lem:uniform7}
For $0<\delta\le1/50$ the following bound holds uniformly in $\delta$ and $p\ge1$,
\begin{equation}\label{eq:unif7}
 u'_p=u_p-v f^\beta_p
 =2\int_0^1 t^{-1-\beta}
    \frac{D_\delta t^\delta}{1-D_\delta t^\delta}J_\beta(pt)\dd t
    +O(1+\log p).
\end{equation}
\end{lemma}
\begin{proof}
We record the profile bounds used at both endpoints. Inserting the beta integral for $W$ in the definition of $M$ and integrating gives
\begin{equation}\label{eq:M7}
 M(r)=\frac{c_\beta\Gamma(\beta)}{\mathrm B(\beta,\delta)}
   \int_0^1\frac{u^{\beta-1}(1-u)^{-\beta}}
       {(1+r+(1-r)u)^\beta}\frac{\dd u}{\mathrm B(\beta,1-\beta)} .
\end{equation}
In particular $M(r)\asymp\delta$, $|M'(r)|\le C\delta$, and
$|J_\beta(x)|+|xJ_\beta'(x)|\le C\delta\min(x,1)$. These bounds, including \eqref{eq:M7}, hold on the larger interval $1/3\le\beta<1/2$. For the derivative estimate use $J_\beta(x)=M(0)-e^{-x}M(1)+\int_0^1e^{-xr}M'(r)\dd r$ when $x\ge1$. The assertion \eqref{eq:unif7} follows from the stronger estimate of Corollary~\ref{cor:sharp8} below. Its proof uses the marked equations of Section~\ref{sec:fixed} and Appendix~\ref{sec:cert8}, independently of either endpoint theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:edge7}]
Parametrize the full interval by
\[
 1<a<3,\qquad s=\tfrac12(1-a\delta),\qquad
 r=\sin(\pi s)/\sin(\pi\beta),\qquad P(a)=(a-1)(3-a).
\]
Here $a$ is local to this proof. By Proposition~\ref{prop:dual6} the required zeros, with their orders, are those of
\[
 S_\delta(a)=\sum_{j\ge1}\omega_j(s)u'_j-Z(s)\frac{vr}{1-r}.
\]
We will show on the \emph{closed} interval $[1,3]$, with the endpoint products extended by continuity, that
\begin{equation}\label{eq:limit7}
 \frac{P(a)S_\delta(a)}{\pi^2}
 =P(a)\left(\sum_{l=1}^\infty\frac{4a}{(2l+1)^2-a^2}
                -\frac{4a}{a^2-1}\right)
   +O_{C^1}(\delta|\log\delta|).
\end{equation}
The notation controls a value and its $a$-derivative. Without endpoint control, compact convergence in the open interval would allow additional zeros escaping to an endpoint.

\paragraph{Replacing the Sum by an Integral.}
Uniformly for $a\in[1,3]$ we have
\[
 \omega_j(s)=c_0\big(c_{1-s}j^{-1-s}-c_s j^{-2+s}\big)
                  +O_{C^1}(\delta j^{-12/5}),\qquad
 \|\omega_j\|_{C^1}\le C\delta j^{-7/5}.
\]
Indeed use the uniform coefficient estimate of Lemma~\ref{lem:point5}, $\rho_j=c_0/j+O(j^{-2})$, and Cauchy's estimate on a slightly larger fixed neighborhood of $1/2$. Both differences vanish at $s=1/2$, and $|\partial_a s|=\delta/2$. It follows that the error term in \eqref{eq:unif7} contributes $O_{C^1}(\delta)$ to the sum. The main integral in that formula is $O(j^\beta)$, which also makes the weight error summable with this bound.

For $z=s,1-s$ replace the sum of $j^{-1-z}J_\beta(jt)$ by the integral over $(0,\infty)$, equal to $t^z \mathcal M_\beta(z)$. The error and its $a$-derivative are $O(\delta t)$ for $0<t\le1$. Indeed the interval $(0,1)$ costs at most $C\delta t\int_0^1 x^{-\Re z}(1+|\log x|)\dd x$. Above one the integrated variation is bounded by
$C\delta t\int_1^\infty x^{-1-\Re z}(1+\log x)\dd x$
using the bounds after \eqref{eq:M7}. When integrating these errors in $t$, one must retain the difference of the two powers. More precisely the error for a single power and its $z$-derivative both satisfy the same $O(\delta t)$ bound just proved. Hence the difference with the two smooth coefficients, including its $a$-derivative, is $O(\delta^2 t)$. This absorbs the bound $C/\delta$ on the geometric factor in \eqref{eq:unif7}. In particular the integrated error is bounded in $C^1$ by $C\delta\int_0^1 t^{-\beta}\dd t$. The same estimates on $J_\beta$ give $\mathcal M_\beta^{(i)}(z)=O(\delta)$ for $i=0,1,2$ locally uniformly in the strip, by inserting $(-\log x)^i$. For $1<a<3$ each of the main integrals converges absolutely since $s>\theta$. We obtain
\begin{align}
 \sum_j\omega_j(s)u'_j
 &=K_-(a)\sum_{l\ge1}\frac{D_\delta^l}{l+(1-a)/2}
 -K_+(a)\sum_{l\ge1}\frac{D_\delta^l}{l+(1+a)/2}
    +O_{C^1}(\delta),\label{eq:twin7}\\
 K_-(a)&=2c_0c_{1-s}\mathcal M_\beta(s)/\delta,\qquad
 K_+(a)=2c_0c_s \mathcal M_\beta(1-s)/\delta.\notag
\end{align}
This follows by geometric expansion under the integrals. The two sums are individually large, and their difference is essential.

\paragraph{The Two Endpoint Poles.}
On a fixed neighborhood of $1/2$, $\mathcal M_\beta$ and its first derivative are $O(\delta)$ by \eqref{eq:M7}. Using $2\mathcal M_\beta(\beta)=c_\beta v$, $v=2\pi\tan(\pi\delta/2)$, $c_{1/2}=\sqrt\pi$ and $c_0\to1/\pi$ gives $K_\pm=\pi^2+O_{C^1}(\delta)$. Isolate $l=1$ in the first sum before multiplying by $P$. The remaining sums are $O_{C^1}(1+|\log\delta|)$ because $1-D_\delta\asymp\delta$. Thus both coefficients may be replaced by $\pi^2$ with the error in \eqref{eq:limit7}. On taking the difference, the summand without $D_\delta^l$ is $4a/((2l+1)^2-a^2)$. For $l\ge2$ it and its derivative are $O(l^{-2})$. Removing $D_\delta^l$ costs at most $C\sum_{l\ge2}\min(l\delta,1)/l^2=O(\delta|\log\delta|)$. The isolated pole costs $O_{C^1}(\delta)$ after multiplication by $P$.

Finally \eqref{eq:total7} gives $Z(s)=\pi^2 a\delta/2+O_{C^1}(\delta^3)$. The exact factorization
\[
 1-r=\frac{2\sin(\pi(a+1)\delta/4)\sin(\pi(a-1)\delta/4)}
                {\cos(\pi\delta/2)}
\]
shows that $(1-r)/(a^2-1)=\pi^2\delta^2/8+O_{C^1}(\delta^4)$ even at $a=1$. This proves \eqref{eq:limit7}.

\paragraph{Locating the Zero.}
The function in parentheses on the right of \eqref{eq:limit7} has strictly positive derivative on $(1,3)$, term by term. At $a=2$ the sum telescopes to
\[
 \sum_{l=1}^\infty
 2\left(\frac1{2l-1}-\frac1{2l+3}\right)=\frac83.
\]
This cancels $4a/(a^2-1)$. After multiplication by $P$ the limiting function has endpoint values $-4$ and $4$, and a simple zero at two. On a fixed short interval about two its derivative is bounded below by a positive constant. On the compact complement its absolute value has a positive minimum. The $C^1$ estimate therefore yields exactly one simple zero $a_\delta=2+O(\delta|\log\delta|)$. Since $a\mapsto r$ has nonzero derivative in the open interval, Theorem~\ref{thm:count7} applies. Now
\[
 q_\kappa=\pi^{-1}\cot(\pi a_\delta\delta/2),\qquad
 q_\kappa/\lambda=\tan(\pi\delta/2)/\tan(\pi a_\delta\delta/2),
\]
which proves \eqref{eq:half7}.
\end{proof}

\subsection{The First Zero at the Other Endpoint}

The constant $\omega_*$ in Corollary~\ref{cor:mix6} has a second interpretation. It determines how fast the new depth scale emerges as one passes $24/7$.

\begin{theorem}[Onset of the First Reversal]\label{thm:onset7}
As $\kappa\downarrow24/7$ from above, $\theta=3\beta-1\downarrow0$ and
\begin{equation}\label{eq:onset7}
 q_\kappa=\frac{\theta}{1-\omega_*}+O(\theta^2).
\end{equation}
For all $\kappa$ sufficiently close to $24/7$ from above the first zero is simple. Any further zeros have $s=\xi(r)$ bounded away from zero uniformly in this limit.
\end{theorem}
\begin{proof}
Take $1/3<\beta\le .34$. Let $\ell(\beta)=2D_\delta M(0)$, so that $\ell(1/3)=\ell_*=(5/3)\omega_*$. We first show uniformly that
\begin{equation}\label{eq:low7}
 u'_p=\ell(\beta)\frac{p^\theta-1}{\theta}-\alpha\log p+O(p^\theta).
\end{equation}
Here the subtraction of one must precede division by the small exponent.

Expand the geometric factor in Corollary~\ref{cor:sharp8} once. Since $2\delta\ge .64>\beta$ and $D_\delta$ stays bounded away from one here, the remaining integral is bounded by $C\int_0^1 t^{-1-\beta+2\delta}\min(pt,1)\dd t=O(1)$. Thus
\[
 u'_p+\alpha\log p=2D_\delta p^\theta\int_0^p x^{-1-\theta}J_\beta(x)\dd x+O(1).
\]
By \eqref{eq:M7}, $J_\beta(x)=O(x)$ at zero and $J_\beta(x)=M(0)+O(1/x)$ for $x\ge1$, uniformly. Integrating the constant over $[1,p]$ gives \eqref{eq:low7}. The error is $O(p^\theta)$ uniformly down to $\theta=0$, with the quotient interpreted by continuity.

Write $S(s)$ for $\sum\omega_j(s)u'_j-Z(s)vr/(1-r)$ with $r=\sin(\pi s)/\sin(\pi\beta)$. For $\theta<s\le s_0$ with $s_0>0$ small and fixed, the leading weight is $c_0 c_{1-s}j^{-1-s}$ and the error, with its first $s$-derivative, is $O(j^{-3/2})$. Indeed the two-cut estimate for $f^\nu$ in Lemma~\ref{lem:point5} is uniform up to real $\nu=0,1$ since the two integrable exponents of the remainders there stay at least $-1/2$, and differentiation costs at most a logarithm. Also $|u'_j|\le C j^\theta(1+\log j)$, and $Z(s)vr/(1-r)$ is regular at zero by \eqref{eq:total7}. It follows that
\begin{equation}\label{eq:smallS7}
 \frac{S(s)}{c_0 c_{1-s}}=
 \frac{\ell(\beta)}{s(s-\theta)}-\frac{\alpha}{s^2}
 +O\left(\frac1{s-\theta}\right).
\end{equation}
The derivative of the error is $O((s-\theta)^{-2})$. In fact replace the two main sums from \eqref{eq:low7} by their integrals over $[1,\infty)$. Integrated variation gives a bounded error also after $s$-differentiation, using $(x^\theta-1)/\theta\le x^\theta\log x$. The remaining sum and derivative are bounded by the sums of $j^{-1-s+\theta}$ and $j^{-1-s+\theta}\log j$.

Multiply \eqref{eq:smallS7} by $s(s-\theta)$. The result is
$\ell(\beta)-\alpha+\alpha\theta/s+O(s)$.
For $x=s/\theta$ in a fixed bounded interval above one this converges uniformly, right up to one, to $\ell_*-5/3+5/(3x)$, with error $O(\theta)$ by \eqref{eq:M7}. On compact intervals strictly above one the convergence holds also for the first $x$-derivative. Indeed, writing $E$ for the remainder in \eqref{eq:smallS7}, the derivative of $s(s-\theta)E$ in $x$ is bounded by $C\theta((2s-\theta)/(s-\theta)+s/(s-\theta))$. We need only the value estimate near $x=1$. The limit has a single simple zero at $x=1/(1-\omega_*)$. For larger $x$ choose a sufficiently large fixed lower cutoff and then $s_0$ small. Since $\ell_*<5/3$, the sign stays negative up to $s_0$. Thus the first zero has $s=\theta/(1-\omega_*)+O(\theta^2)$ and is simple. Using $\tan(\pi s)/\pi=s+O(s^3)$ proves the assertion.
\end{proof}

\subsection{A Sufficient Test for Uniqueness Throughout the Interval}

The following criterion concerns the actual discrete one-split law. It permits an initial decrease. Put
$L_\theta=v r_\theta/(1-r_\theta)>0$.

\begin{proposition}[A Test on Downward Steps]\label{prop:down7}
Fix $24/7<\kappa<4$. The sequence $u'_j=f^\beta_j(\EE_j^\bullet H_{j,1}-v)$ has only finitely many downward steps. If
\begin{equation}\label{eq:down7}
 u'_{j+1}<u'_j\quad\Longrightarrow\quad u'_j\le L_\theta
 \qquad(j\ge1),
\end{equation}
then the reversal is eventually unique and the zero defining $q_\kappa$ is simple.
\end{proposition}
\begin{proof}
First $p\Delta u'_p\sim\theta F_1(0)p^\theta>0$. To justify this use \eqref{eq:split-b} at zero. The remaining term $E_p^\beta=f^\beta_p-c_\beta p^\beta$ has bounded scaled difference. Indeed
\[
 E^\beta_p=1+(T_0 E^\beta)_p+c_\beta\mathcal E_{\beta,0}[1]_p.
\]
The last term is $O_1(1)$ by the quadrature comparison at zero, and the differentiated sum is bounded by $C\sum_j\rho_j |E_j^\beta|<\infty$. This proves finiteness without giving an effective last index.

We show that the logarithmic derivatives $\partial_s\log\omega_j(s)$ strictly decrease with $j$. Write $a'=1-2s$ and $d_j=[x^{2j}]\cosh(a'\operatorname{arctanh} x)>0$. The generating function $Y$ satisfies $((1-x^2)\partial_x)^2Y=(a')^2Y$, whence
\[
 \frac{d_{j+1}}{d_j}=
 \frac{8j^2+(a')^2-(2j-2)(2j-1)/(d_j/d_{j-1})}
      {(2j+2)(2j+1)},\qquad j\ge1.
\]
Since $d_1/d_0=(a')^2/2$, induction gives a strictly positive derivative of every ratio with respect to $(a')^2$. The coefficient calculation in the proof of Proposition~\ref{prop:dual6} identifies $\omega_j$ up to a common factor with $h_j d_j$, so the claimed strict decrease follows by $a'>0$ and $\partial_s a'=-2$.

At any zero put $L(s)=vr/(1-r)$ with $r=\sin(\pi s)/\sin(\pi\beta)$. Then $L(s)>L_\theta$ and $\sum_j\omega_j(s)(u'_j-L(s))=0$. By \eqref{eq:down7} all negative summands precede all positive ones, with both signs present since $u'_j\to\infty$. Subtract a constant between the corresponding logarithmic derivatives from each logarithmic derivative. The weighted sum is unchanged and
\[
 \sum_j\partial_s\omega_j(s)(u'_j-L(s))<0 .
\]
Differentiation is justified by local normal convergence as in Proposition~\ref{prop:dual6}. The additional term $-Z(s)L'(s)$ is strictly negative as well. Thus every zero crosses strictly downwards in $s$, so there can be only one. Theorem~\ref{thm:count7} concludes the proof.
\end{proof}

The condition concerns only downward steps high enough to affect a crossing. To control intermediate perimeters, where the large-$j$ expansion need not yet be accurate, we will use a continuous representation of the entire sequence.

\subsection{Evaluating the One-Split Formula}

Here is one way to compute the input to Proposition~\ref{prop:dual6} using the same map enumeration as in Section~\ref{sec:fixed}. Let $z(t)=e^{-y(t)}$, $a_j(t)=\rho_j e^{-2jt}$, $Y_j(t)=e^{jt}\mathcal Z_j(z(t))$. The marked forest gives the two linear systems
\begin{align}
 Y_i+\sum_{j\ge1}\frac{j a_j(t)}{i+j}Y_j
    &=\frac{R e^{-t}}{i+1}-\frac{2g_2 e^{-2t}}{i+2},\quad i\ge0,\label{eq:eval7}\\
 w_i-\sum_{j\ge1}\frac{i a_j(t)}{i+j}w_j&=1,\quad i\ge1 .\notag
\end{align}
Indeed change variables from the leaf weight to $u$ in the unpointing integral up to $e^{-t}$ and integrate the derivative of the forest equation term by term. At $i=0$ this is \eqref{eq:root5}, so $Y_0=z(t)$. The second equation is exactly that of Lemma~\ref{lem:point5}. For $t>0$ differentiate \eqref{eq:root5} to get
\[
 -z'(t)=\frac{R e^{-t}-2g_2 e^{-2t}-\sum_j j a_j(t)Y_j(t)}
                  {1+\sum_j a_j(t) w_j(t)}.
\]
Write $\exp(-l(t))=R e^{-t}-g_2e^{-2t}-\sum_j\rho_j e^{-jt}\mathcal Z_j$ and $E_1(x)=\int_x^\infty e^{-u}\dd u/u$. The leaf identity and the zero-parameter case of \eqref{eq:frull5} give
\begin{align*}
 u_p={}&\int_0^\infty\frac{-z'(t)}{y(t)}
 \left(1-e^{-pt}+\sum_{j\ge1}\frac{p\rho_j}{p+j}
 e^{-jt}w_j(t)(1-e^{-(p+j)t})\right)\dd t\\
 &\quad-\int_0^\infty p e^{-pt} E_1(l(t))\dd t .
\end{align*}
For the last integral use $\EE_{\mathbb Q_p}e^{-lG}=e^{-l-pt}$ at $l=l(t)$ in the logarithm integral for $G$. Insert $1-e^{-pt}=\int_0^t p e^{-pv}\dd v$ and use Tonelli. In particular this term accounts for the entire gasket, including the extra vertex.

\begin{table}[htb]
\centering\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$\beta$ & $.34$ & $.36$ & $.40$ & $.43$ & $.46$ & $.48$ \\
\midrule
Estimated $s_*$ & .02872 & .10833 & .24608 & .33449 & .41187 & .45796\\
Estimated $q_\kappa$ & .02880 & .11271 & .31057 & .55597 & 1.12010 & 2.39581\\
Estimated $q_\kappa/\lambda$ & .04974 & .16663 & .31702 & .39042 & .44454 & .47354\\
\bottomrule
\end{tabular}
\caption{Exploratory quadrature of the grouped split, with $\kappa=4/(3/2-\beta)$ and $s_*=\xi(r_*)$. The digits display the scale of the estimates. The tail extrapolation has no certified error bound.}
\label{tab:split7}
\end{table}

Table~\ref{tab:split7} uses Gaussian summation on dyadic blocks of integers and quadrature in $\log t$. We used $9$ and $13$ nodes per block and log steps about $.058$ and $.029$. A cut sum alone can give the wrong sign. For example at $\beta=.40$ and the finer estimated root the contribution of the first $212992$ indices to the numerator of \eqref{eq:dual6} is negative. The positive tail is larger in magnitude.

For specificity, the extrapolation beyond the last block integrates the two leading powers of $\omega_j$ against a continuation of $u'_j$. It starts at the last numerical value and uses the following model for its derivative in $\log j$,
\[
 -\alpha+\sum_{l\ge1:\ e_l\ge-.48}
  2D_\delta^l \Gamma(1-e_l)
 \left(M(1)-\int_0^1 r^{e_l}M'(r)\dd r\right)j^{e_l},
 \qquad e_l=\beta-l\delta .
\]
This is suggested by expanding the geometric factor in \eqref{eq:unif7} and integrating $x^{-e_l}J_\beta'(x)$ by parts in the profile variable. The derivative is used only for numerical continuation. In fact $J_\beta'(x)=M(1)e^{-x}-\int_0^1 r e^{-xr}M'(r)\dd r$, which gives the displayed coefficient for $-1<e_l<1$. Varying the truncation of this model and the last block tests sensitivity. The calculation does not bound the error from discarding other terms or exclude unsampled zeros.

As a separate check on Proposition~\ref{prop:down7}, we evaluated the first 199 adjacent steps of the centered source at each parameter in the table and at $\beta=.49$. At $\beta=.40$ the calculation gives 37 downward steps among these, all starting below $-2.67$, whereas $L_\theta$ is about $3.30$. For all seven parameters every observed decrease started below $L_\theta$. These finite computations only illustrate the test. We next verify it for all indices without selecting a last index for the scan.

\Needspace{17\baselineskip}
\subsection{Global Uniqueness}\label{sec:single8}

\begin{theorem}[One Reversal]\label{thm:single8}
For every fixed $24/7<\kappa<4$, the zero in Theorem~\ref{thm:first6} is unique and simple. For all sufficiently large $p$ the sequence $h(p+1,k)-h(p,k)$, $k\ge1$, is negative up to the transition and positive thereafter, with at most one tie between them. In particular
\[
 k_{\rm first}(p)=1+q_\kappa\log p+O(1).
\]
The rounding rule of Corollary~\ref{cor:round7} applies throughout the interval.
\end{theorem}

The proof covers the entire interval. First we replace a comparison of successive integers by a crossing problem for one function $D$ (Figure~\ref{fig:level8}). Two estimates then suffice. Far from zero $D$ is below the critical level. Near zero we bound its value and derivative together, so it can turn only below that level. Appendix~\ref{sec:cert8} supplies the uniform bounds for this step. The numerical estimates in Table~\ref{tab:split7} play no role.

\paragraph{A Continuous Test for the Discrete Condition.}
For $t,x>0$ use $A_j(t)=e^{-jt}w_j(t)$ from \eqref{eq:op5} and put
\[
 C_t(x)=1+\sum_{j\ge1}\rho_j e^{-jx} A_j(t),\quad
 P(t)=C_t(t),\quad P_0(x)=1+\sum_j\rho_j e^{-jx} f^\beta_j,
 \qquad \zeta(t)=1-z(t).
\]
Thus $C_t(x)=C(t,x/t)$ for $0\le x\le t$. The functions $z,l,E_1$ are those used in \eqref{eq:eval7} and the formulas following it. Consider
\begin{equation}\label{eq:profile8}
 D(x)=\int_x^\infty \frac{\zeta'(t)}{y(t)} C_t(x)\dd t
      -vP_0(x)-E_1(l(x)).
\end{equation}
Here and below $D$ denotes this new function. Reversing the integrals in the one-split formula gives
\begin{equation}\label{eq:Lap8}
 u'_j=j\int_0^\infty e^{-jx} D(x)\dd x .
\end{equation}
Each of the three positive integrals before subtraction is finite. For the middle term use $f^\beta=1+T_0 f^\beta$. For the first term integrate $j e^{-jx}C_t(x)$ up to $t$. This argument avoids differentiating the centered source in its integer index.

\begin{lemma}[A Single Level Crossing]\label{lem:single8}
Suppose $D$ is continuous on $(0,\infty)$, $D(x)<L_\theta$ for $x\ge x_*>0$, and $D'(x)$ exists and is negative wherever $D(x)\ge L_\theta$. Then \eqref{eq:down7} holds.
\end{lemma}
\begin{proof}
Fix $j\ge1$ and let $L=u'_j\ge L_\theta$. By \eqref{eq:Lap8} and $\int_0^\infty j e^{-jx}\dd x=1$, the integral of $D-L$ against this density vanishes. Since $D-L$ is strictly negative on the tail, it is positive somewhere. By continuity there is a point $c$ with $D(c)=L$. At every such point the derivative is strictly negative. If there were two, take a point just to the right of the first where $D<L$ and then the first zero of $D-L$ between that point and the second crossing. The left difference quotients there would be nonnegative, a contradiction. Hence $D>L$ to the left of $c$ and $D<L$ to its right. Subtracting the zero integral multiplied by $(j+1)e^{-c}/j$ gives
\[
 u'_{j+1}-L=(j+1)\int_0^\infty e^{-jx}
 (e^{-x}-e^{-c})(D(x)-L)\dd x>0 .
\]
Both factors change sign at the same point. This is the elementary one-change argument behind variation diminution of a Laplace transform.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \fill[mint] (0,1.25) rectangle (2.55,3.25);
 \fill[mist] (2.55,0) rectangle (6.3,1.25);
 \draw[->,ink] (0,0)--(6.55,0) node[right] {$x$};
 \draw[->,ink] (0,0)--(0,3.42) node[above] {$D$};
 \draw[dashed,slate] (0,1.25) node[left] {$L$}--(6.3,1.25);
 \draw[tealref,very thick] (.52,3.13) .. controls (1.15,2.03) and (2,1.5) .. (2.55,1.25);
 \draw[umber,very thick] (2.55,1.25) .. controls (4,.49) and (4.85,.25) .. (6.12,.72);
 \draw[densely dotted,slate] (2.55,1.25)--(2.55,0) node[below] {$c$};
 \draw[slate] (3.6,0)--(3.6,-.11) node[below] {$x_*$};
 \node[tealref] at (1.91,2.71) {$+$};
 \node[umber] at (4.79,.86) {$-$};
 \node[anchor=west,ink] at (7.18,2.75) {From $j$ to $j+1$};
 \node[anchor=west] at (7.18,1.91) {$D(x)-L$ and $e^{-x}-e^{-c}$};
 \node[anchor=west] at (7.18,1.37) {have the same sign.};
 \node[anchor=west,tealref] at (7.18,.54) {$u'_j=L\ \Longrightarrow\ u'_{j+1}>L$};
\end{tikzpicture}
\caption{The sign test for levels $L\ge L_\theta$, drawn schematically when $u'_j=L$. The profile may turn again below the level. Only the part above the threshold needs a derivative bound.}
\label{fig:level8}
\end{figure}

We use $T=1/10$, $b=\mathfrak b=\delta/2$, $M_1=M(1)$, $p_0=c_0 c_\beta\Gamma(\beta)$ and
\[
 A=8^{-2b},\quad D_\delta=A/(1+b),\quad
 c=\frac{(1+b)^2}{2b(2-b)^2},\quad Z(t)=ct^2(1-D_\delta t^\delta),
\]
\[
 R_t(d)= C_t(t(1-d))/P(t),\quad 0\le d\le1.
\]
The $c$ here agrees with Lemma~\ref{lem:vol5} by the limit below. In this argument $d$ is an angular variable. The function $Z(t)$ is distinct from the weight total in \eqref{eq:total7}.

\begin{lemma}[Effective Transform Bounds]\label{lem:eff8}
For $0<t\le T$, $0<b<1/6$ and $0\le d\le1$, put $R_0(d)=M(1-d)/M_1$. Then
\begin{align}
 .93 Z(t)&\le\zeta(t)\le1.007 Z(t),&
 P(t)&\le\frac{1.001 M_1t^{-\beta}}{1-At^\delta},\label{eq:bdvol8}\\
 1-6.5t^{5/3}&\le
 B_t:=\frac{t\zeta'(t)}{2y(t)}P(t)
             \frac{1-D_\delta t^\delta}{M_1t^{-\beta}}
 \le1+.32 t^2,\label{eq:bdG8}\\
 1+d/9&\le R_0(d)\le1.19,&0&\le R_t'(d),R_0'(d)\le1/\pi,\notag\\
 -.254\sqrt t&\le R_t'(d)-R_0'(d)\le .142\sqrt t,&
 R_t(1)&\le1+\pi^{-1}\log 2.\label{eq:bdang8}
\end{align}
Also $M_1=2\sqrt2\,8^{-b}\tan(\pi b/2)$, $P(t)\zeta'(t)\le1.01\cdot 2cM_1 t^{1-\beta}$ and $\zeta'(t)\le .62$, the last for all $t>0$. Uniformly at zero, $\zeta/Z$ and $P(t)(1-At^\delta)/(M_1 t^{-\beta})$ are $1+O(t^{5/3})$, and $R_t-R_0=O(t^{1/2+\epsilon})$ for some absolute $\epsilon>0$.
\end{lemma}

Appendix~\ref{sec:cert8} proves the lemma. Differentiation of the two marked systems eliminates one of them. The remaining odd frequencies give a monotone error whose sign is preserved on integration. For the angular variable we compare positive integral operators on the half-line. Decimal constants in the estimates denote rational numbers.

\begin{lemma}[Two Comparisons at Zero]\label{lem:zero8}
For all $x>0$ one has
\begin{align}
 p_0 x^{-\beta}\le P_0(x)&\le 1+p_0x^{-\beta},
 & P_0'(x)&\ge-\beta p_0x^{-1-\beta},\label{eq:P8}\\
 g(x):=1-e^{-l(x)}&\le P_0(x)\zeta(x),
 & xg'(x)&\le 2g(x).\label{eq:g8}
\end{align}
\end{lemma}
\begin{proof}
Write $\nu=1/2+\beta<1$. Deforming the even coefficient contour to the two cuts gives, for $j\ge1$,
\[
 [z^{2j}]\left(\frac{1+z}{1-z}\right)^\nu
 =\frac{\sin(\pi\nu)}{\pi}\int_0^\infty e^{-2ju}
    \big(\coth^\nu(u/2)-\tanh^\nu(u/2)\big)\dd u .
\]
The endpoint singularity is integrable and the large circle contribution vanishes. By subadditivity the difference is at most $(2/\sinh u)^\nu\le (2/u)^\nu$. Euler reflection and $h_j=4^{-j}\binom{2j}j\le(\pi j)^{-1/2}$ give $\rho_j f^\beta_j\le c_0 c_\beta j^{\beta-1}$. The binomial bound follows from log convexity at $j+1/2$. Integral comparison gives the upper bound on $P_0$.

For the derivative we use $\sum_{j\ge1}j^\beta e^{-jx}\le\int_0^\infty u^\beta e^{-ux}\dd u$. Indeed represent $u^\beta$ as a positive constant times $\int_0^\infty(1-e^{-su})s^{-1-\beta}\dd s$. The comparison follows since $1/x-1/(e^x-1)$ is decreasing by $2\sinh(x/2)\ge x$. Thus $P_0(x)-p_0x^{-\beta}$ is increasing. Its average against $j e^{-jx}\dd x$ tends to zero by $f^\beta_j-c_\beta j^\beta=o(1)$ and $p_0\Gamma(1-\beta)=c_\beta$. Substituting $x=u/j$ and applying monotone convergence to the difference from its upper bound one proves that the limit at zero is zero.

By the root equation and integration in the filling parameter,
$g(x)=\int_0^x \zeta'(s)C_s(x)\dd s$, proving the first inequality of \eqref{eq:g8}. As a function of $a=1-e^{-x}$, $g$ has zero value and first derivative at zero by criticality. Its derivative in $a$ is nonnegative and concave by the offspring equation. The second derivative of $g$ is $2g_2+\sum_j j(j-1)\rho_j\mathcal Z_j(1-a)^{j-2}$, which is decreasing. Integration gives $a\,\partial_a g\le2g$, and $xe^{-x}\le a$ gives the claim.
\end{proof}

\begin{corollary}[Uniform Logarithmic Correction]\label{cor:sharp8}
Uniformly for $1/3<\beta<1/2$ and $p\ge1$, with $\alpha=2-\beta$,
\begin{equation}\label{eq:sharp8}
 u'_p=
 2\int_0^1 t^{-1-\beta}\frac{D_\delta t^\delta}{1-D_\delta t^\delta}
               J_\beta(pt)\dd t-\alpha\log p+O(1).
\end{equation}
The remainder stays bounded even when $\delta\log p$ stays bounded.
\end{corollary}
\begin{proof}
For all sufficiently small $t$, Lemma~\ref{lem:eff8} gives
\[
 \zeta(t)\asymp Z(t),\qquad
 P(t)\asymp\frac{M_1 t^{-\beta}}{1-At^\delta},\qquad
 B_t R_t(1-r)=R_0(1-r)+O(t^{1/2+\epsilon}).
\]
In particular $P(t)\zeta(t)\asymp t^{2-\beta}$. Indeed $c M_1\asymp1$ and
\[
 \frac{1-D_\delta t^\delta}{1-At^\delta}
   =\frac{1+b/(1-At^\delta)}{1+b}\asymp1
\]
since $1-(t/8)^{2b}\ge c' b$ for $0<t\le1$. Similarly $P(t)\zeta'(t)\asymp t^{1-\beta}$ by the definition of $B_t$ and $y(t)\sim\zeta(t)$ uniformly.

For $0<s\le x$, monotonicity in both arguments gives
$P(x)\le C_s(x)\le P(s)$, since $A_j(s)=\mathcal Z'_j(z(s))$ is decreasing. The integral identity in the proof of Lemma~\ref{lem:zero8} now gives
\[
 P(x)\zeta(x)\le g(x)\le\int_0^x P(s)\zeta'(s)\dd s.
\]
Hence $l(x)\asymp x^\alpha$ at zero, uniformly. Thus $E_1(l(x))=\alpha\log(1/x)+O(1)$ there and is bounded beyond a fixed cutoff by monotonicity. Integrate against $p e^{-px}\dd x$ and set $u=px$. The integral of $e^{-u}|\log u|$ is finite, so grouping costs $\alpha\log p+O(1)$.

For the singleton contribution in \eqref{eq:frull5} at zero, the relative error in the main kernel is $O(t^{1/2+\epsilon})$ by the angular estimate and $R_0\ge1$. Since $M_1/(1-D_\delta t^\delta)$ stays bounded for $t\le1$, the error costs at most
$C\int_0^1 t^{-1/2-\beta+\epsilon}\min(1,pt)\dd t=O(1)$. At any fixed sufficiently small cutoff $t_0>0$ the remaining actual integral is bounded by $C_{t_0}(0)E_1(y(t_0))=O(1)$ and the comparison kernel integrates uniformly from $t_0$ to one. Subtract $2p^\beta\mathcal M_\beta(\beta)=c_\beta v p^\beta$ by the change of variables preceding Lemma~\ref{lem:uniform7}. The portion of this leading term above one is bounded, as is $v(f_p^\beta-c_\beta p^\beta)$ by the two-cut estimate. This proves \eqref{eq:sharp8}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:single8}]
By Lemma~\ref{lem:single8} it suffices to show that $D(x)<L_\theta$ for $x\ge T$ and $D'(x)<0$ whenever $D(x)\ge L_\theta$. In \eqref{eq:profile8} differentiation is local on $x>0$. Indeed on $x\ge a>0$ the series for $C_t(x)$ and its $x$-derivative are dominated by $1+\sum_j(1+j)\rho_j e^{-ja} f^\beta_j$ and $\int_a^\infty \zeta'/y=E_1(y(a))<\infty$. The variable lower limit contributes $-\zeta'(x)P(x)/y(x)$.

\paragraph{Constants at the Cutoff.}
Let $\ell=\log 80$, $u=e^{-2\ell b}$, $N=M_1 T^{-\beta}$ and
\[
 P_*=\frac{N}{1-u}=\frac{\sqrt{20}\tan(\pi b/2)}{\sinh(\ell b)},\quad
 H_*=\frac{(1+b)N}{1+b-u},\quad
 F(w)=\frac{2Nu e^{\theta w}}{1+b-u e^{-2bw}} .
\]
We use the following bounds, including their slack:
\begin{equation}\label{eq:cut9}
 N<1.16,\quad P_*<1.605,\quad H_*<1.50,\quad
 .0092<Z(T)<.0125,\quad \frac{1.01\cdot2c N T^2}{2-\beta}<.025 .
\end{equation}
For details, $4.382<\ell<4.383$ and $1\le\tan(\pi b/2)/(\pi b/2)\le1+b^2$ by the sine and cosine series. Thus $N\le\pi\sqrt{20}\, b(1+b^2)e^{-4.38b}$, increasing on this interval. For $P_*$ use $\sinh(\ell b)\ge\ell b(1+3.19b^2)$. For $H_*$ the same bound gives the upper estimate
\[
 \frac{1.604(1+b^2)(1+b)}
 {(1+b)(1+3.19b^2)+(1-4.39b)/8.78}<1.50 ,
\]
since after clearing denominators the difference is at least $.066-.855b+3.18b^2>0$. Here the extra term in the denominator comes from $b e^{-\ell b}/(2\ell b)$, using $\ell<4.39$ when the numerator is positive.
For $Z(T)$ use $800 Z(T)=(1+b)(1-b/2)^{-2}(1+(1-u)/b)$. This lies between
\[
 (1+2b)\big(1+8.76 e^{-4.39b}(1+3.19b^2)\big)
 \quad\text{and}\quad (1+2.36b)\left(1+\frac{8.77}{1+4.38b}\right).
\]
The lower bound decreases to a value above $7.36$. Its exponential term, including the factor $1+2b$, exceeds $4$ and has logarithmic derivative at most $2-4.39+6.38/6<-1.32$. For the second use $\tanh(\ell b)\le\ell b$ and clear the denominator to bound it by $10$. The last bound of \eqref{eq:cut9} follows from $(1+b)^2/(1-b/2)^2\le e^{3.1b}$ and the bound on $N$.

\paragraph{The Tail.}
Write $\Psi(z)=E_1(-\log(1-z))$. We use
\[
 -.578-\log s+s-s^2/4\le E_1(s)\le-.577-\log s+s
\]
by integrating $(1-e^{-s})/s$ and using $.577<\gamma_{\rm E}<.578$. Also $E_1(s)\ge-.578-\log s$ for all $s>0$. By \eqref{eq:cut9} and Lemma~\ref{lem:eff8}, $\Psi(\zeta(T))<4.20$, $\zeta(T)<.013$, $P(T)<1.61$ and $C_T(0)<1.97$. Since $-\Psi'(z)\le1/z$ and $g(x)\le P_0(x)\zeta(x)$,
\[
 D(x)\le (P(T)-1)\Psi(\zeta(T))+\log P_0(x)-v P_0(x),\qquad x\ge T .
\]
Indeed $C_t(x)\le C_x(x)\le P(T)$ when $t\ge x\ge T$. Now $r_\theta=\cos(3\pi b)/\cos(\pi b)$, so $v+L_\theta=\pi/\sin(2\pi b)\ge 2\pi/\sqrt3$. If $v\ge1$, use $\log s\le s-1$ at $s=P_0(x)\ge1$. If $v<1$, then $v+L_\theta>\pi^2$ and $P_0(x)\le1+(e^x-1)^{-1}<11$ since $\rho_j f_j^\beta\le1$. For the latter coefficient bound, $\rho_j f_j^\beta$ is $a h_j/(1+a)$ times the even coefficient in Lemma~\ref{lem:zero8}, which is at most two by positivity of the series in the exponent $\nu\le1$. Both cases give $D(x)<L_\theta$.

For smaller $x$ we will use the following integrated tail bound:
\begin{equation}\label{eq:inttail9}
 \int_T^\infty C_t(0)\frac{\zeta'(t)}{y(t)}\dd t<7.15 .
\end{equation}
Here are elementary details to retain the saving from the decrease in $C_t(0)$. Put
\[
 m(s)=-\frac{\log(1-e^{-s})}{\pi}
       -\left(\frac1\pi-\frac14\right)e^{-s}
       -\left(\frac1{2\pi}-\frac9{64}\right)e^{-2s}.
\]
This bounds $\sum\rho_j e^{-js}$ by retaining the first two binomial coefficients. For $M=\sum\rho_j e^{-2jt}$ one has $P(t)\le(1+M/2)/(1-M/2)$ when $M<2$. Indeed, average the row equation for $w_i$ with weights $\rho_i e^{-2it}$. Under the normalized weights the increasing $w_j$ and the decreasing average of $i/(i+j)$ in $j$ have nonpositive covariance, and the latter has mean $1/2$. Thus $P-1\le M+M(P-1)/2$. For $t\ge s$ this gives
\[
 C_t(0)\le1+m(s)\frac{1+m(2s)/2}{1-m(2s)/2}.
\]
The following four cuts suffice. The lower row uses $\zeta(s)\le .013+.62(s-T)$ in $\Psi$ and the preceding elementary lower bound on $E_1$.
\[
\begin{array}{c|rrrr}
 s&.16&.22&.33&.50\\ \hline
 C_s(0)\text{ at most}&1.78&1.60&1.43&1.29\\
 \Psi(\zeta(s))\text{ at least}&2.40&1.89&1.35&.89
\end{array}
\]
Since the integrating measure is $-\dd\Psi(\zeta(t))$, the bound is
$1.97\cdot4.20-.19\cdot2.40-.18\cdot1.89-.17\cdot1.35-.14\cdot.89<7.15$.

\paragraph{A Value and a Derivative.}
Set $x=T e^{-w}$ with $w\ge0$, and
\[
 S=L_\theta+\frac{29}{27}\frac{2N}{\beta}.
\]
We claim
\begin{align}
 D(x)-L_\theta&\le4.10-S-(1.34+b)w+1.19\int_0^w F(v)\dd v,\label{eq:upper8}\\
 -xD'(x)&\ge F(w)-2-1.60 e^{-w/2}.\label{eq:lower8}
\end{align}
Use the baseline
\[
 vp_0 x^{-\beta}=\int_x^\infty 2t^{-1-\beta} M(x/t)\dd t .
\]
Both sides are pure powers with the same exponential average by $F_0(0)=c_\beta v$ and $p_0\Gamma(1-\beta)=c_\beta$. Lemma~\ref{lem:zero8} permits subtraction of this baseline for the value and of its negative logarithmic derivative for the derivative. Above $T$, the baseline contributes at least $(29/27)2N/\beta$ by $R_0(d)\ge1+d/9$ and the mean of $1-x/t$ under $t^{-1-\beta}\dd t$ being at least $1/(1+\beta)$. Use \eqref{eq:inttail9} for the actual integral. Also
\[
 g(x)\le\int_0^x P(t)\zeta'(t)\dd t\le .025e^{-(2-\beta)w}
\]
by \eqref{eq:cut9} and the integral identity in Lemma~\ref{lem:zero8}. Thus $-E_1(l(x))\le .578+\log(.025/.975)-(2-\beta)w$.

On $[x,T]$ put $d=1-x/t$. Removing the common factor $2M_1t^{-1-\beta}$ leaves $B_tR_t(d)/(1-D_\delta t^\delta)-R_0(d)$. The geometric excess with numerator $R_0$ gives at most $1.19\int_0^w F$. The remaining numerator is at most $.142\sqrt t+.32t^2(1+\log(2)/\pi)$ by \eqref{eq:bdang8}. Its integral costs at most
$2H_*(.142\sqrt T+.392T^2)w<.16w$ since $\beta\le1/2$. This proves \eqref{eq:upper8}.

For \eqref{eq:lower8} the cost of differentiating the grouped term is $xg'(x)/l(x)\le2$. At the moving lower endpoint the excess is $F(w)$ up to a downward error at most $2H_*\,6.5 T^{5/3}e^{-w/2}$. Within the integral the angular derivative has multiplier $x/t$. The geometric excess times $R_0'$ is nonnegative, and
\[
 B_t R_t'(d)-R_0'(d)\ge -(.254+6.5T^{7/6}/\pi)\sqrt t .
\]
Above $T$ discard the nonnegative actual derivative contribution and use $R_0'\le1/\pi$ in the baseline. The three errors together are bounded by $e^{-w/2}$ times
\[
 2H_*\left(6.5T^{5/3}
       +\frac{(.254+6.5T^{7/6}/\pi)\sqrt T}{1/2+\beta}\right)
       +\frac{2N}{\pi(1+\beta)}<1.60 .
\]

\paragraph{Separating the Two Bounds.}
Suppose $F(w)\le2+1.60e^{-w/2}$. We show the right side in \eqref{eq:upper8} is negative. Write
\[
 a_0=3e^{-9.68b},\quad
 K(b)=\frac{1.19}{6}(a_0+2+4\sqrt{2a_0})-1.34-b .
\]
Then $F(0)=2H_*u/(1+b)\le a_0$ by $\log(1+b)\ge .92 b$. A positive sum of exponentials is log convex, so $F(v)$ lies below the geometric interpolation of its endpoint values. Its average is at most $(a+c+4\sqrt{ac})/6$ for endpoints $a,c$ by the one-panel Simpson bound applied to this interpolation (the fourth derivative is nonnegative). The derivative of this expression in $c$ is $(1+2\sqrt{a/c})/6$. Consequently, writing $G$ for the last two terms in \eqref{eq:upper8},
\begin{equation}\label{eq:sim9}
 G\le w K(b)+\begin{cases}
 1.10 w e^{-w/2},& b<.05,\\
 .96 w e^{-w/2},& b\ge.05 .
 \end{cases}
\end{equation}
The estimates at $w=0$ have their limiting meaning. For the negative term use
\[
 S\ge \frac1{2b}+b\,B(b),\qquad
 B(b)=\frac{60.3e^{-4.39b}}{1-2b}-18.5 .
\]
Indeed $1/\sin x\ge1/x+x/6$ on $(0,\pi/3]$ by the sine series, and $\tan(\pi b)\le 2\sqrt3\,b$ by convexity. The positive term uses $\tan(\pi b/2)\ge\pi b/2$. The function $B$ decreases.

If $0<b<.05$, then $F(0)>1.6$. In fact $P_*>1.5$ in this range by $\sinh(\ell b)/(\ell b)<1.01$, and $H_*/P_*\ge1/(1+1/(2\ell))$. Since $1-e^{-2bw}\le2bw$ and $2bu/(1+b-u)\le1/\ell$, we have $F(w)\ge1.6e^{.35w}/(1+w/\ell)$. This increasing lower bound exceeds $2+1.60e^{-w/2}$ at $w=3$, so $w<3$. Thus $G<3\cdot1.6+1.10\cdot2/e<5.62$ whereas $S>10$.

For $b\ge.05$ the simple lower bound $F(w)\ge 2Nu e^{\theta w}/(1+b)$ gives
\[
 \theta w\le J(b)+.8 e^{-w/2},\qquad
 J(b)=\log\frac{1+b}{14b}+13.17b .
\]
Both $K$ and $J$ are convex, and $K$ decreases. On each row $[l,h]$ below, $K\le K_+$ and $K\le m\theta$, $J\le J_+$. Only the two endpoints need checking, since $\theta$ is affine. The last column is a lower bound for $S$ obtained by minimizing $1/(2b)+bB(h)$ on the row.
\[
 \begin{array}{c|rrrr}
 [l,h]&K_+&m&J_+&S_-\\\hline
 {[.05,.07]}&.90&2.58&1.07&9.44\\
 {[.07,.09]}&.68&2.33&1.05&8.33\\
 {[.09,.11]}&.48&2.06&1.13&7.74\\
 {[.11,.13]}&.30&1.73&1.24&7.41\\
 {[.13,1/6]}&.14&1.20&1.51&7.06
 \end{array}
\]
For $w\le5$, \eqref{eq:sim9} gives $G\le5K_++ .71$. For $w\ge5$ it gives $G\le m(J_++ .067)+.40$. In each row both bounds are less than $S_--4.10$. All entries here and at the four tail cuts are elementary rational inequalities. For example, to check them by hand one may take $3.14159<\pi<3.14160$, use the exponential series through degree $20$ for arguments of magnitude at most $3$ with remainder at most $21\cdot3^{21}/21!$, and reduce logarithms by powers of two to $1\le z\le2$. In the series for $2\operatorname{arctanh}((z-1)/(z+1))$ the remainder after ten terms is at most $3^{-21}\cdot 2/(21(1-1/9))$. Square roots can be compared by squaring.

This proves $D(x)<L_\theta$ whenever \eqref{eq:lower8} fails to imply $D'(x)<0$. Thus any level at least $L_\theta$ with zero centered exponential average is crossed just once, from above. The subtraction in Lemma~\ref{lem:single8} proves \eqref{eq:down7}. Apply Proposition~\ref{prop:down7}, Theorem~\ref{thm:count7} and Corollary~\ref{cor:round7}.
\end{proof}

\Needspace{22\baselineskip}
\section{Prediction and Repeated Exploration}\label{sec:pred}
We now fix the surface and compare two ways of learning from the loops. Set $X=L-T_D$, $\sigma_D^2=\EE[X^2\mid\FF]$ and $\lambda_R=\EE[-\log R]$. Use the filtration $\mathcal G_n$ of Theorem~\ref{thm:noise}, with $\mathcal G_0$ the marked field alone and $\tau_0=0$.

\begin{proposition}[Prediction at Each Generation]\label{prop:prediction}
The least mean square predictor of $X$ at level $n$ is
\begin{equation}\label{eq:predict}
 M_n=\EE[X\mid\mathcal G_n]=\dg(P(\tau_n)-n\lambda_R).
\end{equation}
With $R_n=\EE[(X-M_n)^2\mid\FF]$ and $p_u=A_u/A$,
\begin{align}
 R_n&=\EE\left[\sum_{|u|=n}p_u^2\sigma_{D_u}^2\ \middle|\ \FF\right],
 \label{eq:risk}\\
 R_n-R_{n+1}
 &=\dg^2\EE\left[\sum_{|u|=n}p_u^2
 \Var_{D_u}(P_u(\tau_1))\ \middle|\ \FF\right]>0
 \quad\text{a.s.}\label{eq:gain}
\end{align}
Here $P_u$ denotes the normalized area in the child, and the variance integrates one fresh generation in that reduced disk. The risks decrease from $\sigma_D^2$ to zero exponentially fast, almost surely with a disk-dependent prefactor.
\end{proposition}
\begin{proof}
For $m>n$ condition the radius expression in \eqref{eq:radiusfluct} at level $m$ on $\mathcal G_n$. The remaining loss at a fixed point has conditional mean $(m-n)\lambda_R$. Conditional Fubini followed by the $L^2$ limit gives \eqref{eq:predict}.

For the exact residual, refine Shannon entropy $j$ more steps. With $e_j=H_j-jv-L$,
\[
 \EE\sum_{|u|=n} A_u|e_j^{(u)}|
  =m(2)^n\EE[A|e_j|]\longrightarrow0 .
\]
Use the conditional disk law, \eqref{eq:momarea}, H\"older and Lemma~\ref{lem:noiseexp}. Dividing by $A$ gives convergence in probability. Subtract \eqref{eq:generation} from the resulting refinement identity to obtain
$X-M_n=\sum p_u X^{(u)}$. Given $\mathcal G_n$ these errors are independent and centered. The sum converges in conditional $L^2$, since $\sum p_u\EE[(X^{(u)})^2\mid\mathcal G_n]$ is finite almost surely by the same calculation before division with $\EE[AX^2]<\infty$. Jensen bounds the squared tails. This proves \eqref{eq:risk}. Conditional orthogonality gives $R_n-R_{n+1}=\EE[(M_{n+1}-M_n)^2\mid\FF]$. Apply the same reasoning to the independent fresh radius losses in this difference, using \eqref{eq:predict} and Proposition~\ref{prop:noise} for positivity. Finally $\EE R_n$ decays exponentially by Lemma~\ref{lem:noiseexp}. Summing $\EE R_n$ against a sufficiently slowly growing exponential gives the almost sure bound. The strict decrease is after averaging over the observed geometry at each depth.
\end{proof}

\subsection{Independent Decorations of the Same Disk}
\begin{corollary}[Repeated Sampling]\label{cor:mc}
On almost every disk draw $m$ independent decorations and average the $m$ values of $H_m-mv$, using depth $m$ in each. The error from $T_D$ multiplied by $\sqrt m$ converges in conditional distribution to a centered normal of variance $\Var(L\mid\FF)\in(0,\infty)$.
\end{corollary}
\begin{proof}
Couple each draw with its infinite continuation. For almost every disk,
$\sqrt m\,\EE[|H_m-mv-L|\mid\FF]\to0$
by the summability of its expectations. Thus the scaled difference between the two averages tends to zero in conditional probability. On that disk apply the ordinary iid central limit theorem to the copies of $L$ and use \eqref{eq:single}.
\end{proof}

\Needspace{14\baselineskip}
For the limiting errors themselves one can use the stronger mode of convergence suggested by the entropic central limit theorem. Write $\mathcal N(0,1)$ for the standard Gaussian law, and $h_{\rm diff}$ for differential entropy with respect to Lebesgue measure.

\begin{corollary}[Gaussian Approximation in Relative Entropy]\label{cor:clt}
Given the disk let $X_i$ be independent copies of $X$, and set $S_m=\sum_{i=1}^m X_i/(\sigma_D\sqrt m)$. Almost surely,
\[
 \KL(\Law(S_m\mid\FF)\Vert\mathcal N(0,1))
 =\tfrac12\log(2\pi e)-h_{\rm diff}(\Law(S_m\mid\FF))
 \ \downarrow\ 0 .
\]
The expected deficit also decreases to zero. In particular
\[
 \MI(D;S_m)+\KL(\Law(S_m)\Vert\mathcal N(0,1))\longrightarrow0 ,
\]
where $\MI$ is mutual information with the original surface.
\end{corollary}
\begin{proof}
For the density $f_{\FF}$ of $Z$ in Theorem~\ref{thm:noise}, the standardized density is bounded by $A\sigma_D\|f_{\FF}\|_\infty$. This gives a finite initial relative entropy bounded above by
\[
 \tfrac12\log(2\pi e)+\log^+(A\sigma_D\|f_{\FF}\|_\infty).
\]
Indeed the positive part is integrable by the density bound and second moment, and the negative part of $z\log z$ is bounded under the Gaussian reference. The displayed bound is integrable over the disk by \eqref{eq:momarea}, $\EE\sigma_D^2<\infty$ and the inversion estimate. Apply the entropy monotonicity theorem of Artstein, Ball, Barthe and Naor \cite[Theorem 1]{ABBN} and the entropic central limit theorem of Barron \cite{Barron} on each such disk. Now use dominated convergence. The final sum equals the expected deficit by disintegration of relative entropy. This does not assert separate monotonicity of the summands.
\end{proof}

Theorem~\ref{thm:tilt} compares different generations of a single nested partition. Corollary~\ref{cor:clt} applies the classical iid theorem to repeated draws at infinite depth. Neither supplies an iid addition rule in the half-perimeter of a Boltzmann map. The simultaneous depth truncation in Corollary~\ref{cor:mc} is controlled in probability after coupling, which alone does not transfer convergence in relative entropy.

\subsection{Questions Suggested by the Comparison}
Three questions remain even for the rigid model. Can one rule out an exact tie at the reversal for all sufficiently large perimeters at a fixed parameter? Can one determine the first correction for singleton stopping below $24/7$, where the leading loss from grouping disappears? Finally, does the conditional mean at exact volume tend to zero along the full sequence? The moment argument in Theorem~\ref{thm:exact} controls a weighted average and a lower limit. Resolving the last question would require more information on volumes at individual integers.

For other quantum surfaces the first task is geometric. On an annulus one can distinguish loops separating its boundaries from loops enclosing a disk. On a sphere one can choose a root and start with a separating loop. In both settings a law for the cut surfaces would be needed to identify the correct centering. Figure~\ref{fig:surfaces6} indicates why the marked disk example admits an immediate answer.

\clearpage
\appendix
\section{Analytic Estimates for the Global Reversal}\label{sec:cert8}

This appendix proves Lemma~\ref{lem:eff8}. Two different representations are useful. Differentiation of the marked equations reduces the radial estimate to one family of positive weights. For the angular estimate the natural comparison is with a positive integral operator.

\subsection{A Pointed Generating Function in the Elliptic Coordinate}

We use the elliptic coordinate for the rigid model as in \cite[\S6.3]{BBG} and \cite[Appendices A and B]{BBD}. For the specific normalizations needed here we derive the expressions from the marked equations. For the theta products and duplication identities see \cite[\S\S20.5, 20.7]{DLMF}, and for the elliptic functions and their periods see \cite[\S\S22.2, 22.4]{DLMF}. We use the modulus convention for $K$ and $\operatorname{sn}$. Write
\[
 k=e^{-t},\quad k'=\sqrt{1-k^2},\quad K=K(k),\quad K'=K(k'),
\]
\[
 \mu=\pi/K',\quad L=\mu K,\quad q=e^{-L},\quad a=\cos(\pi b).
\]
Here $k$ is local to the appendix. This $q$ is the complementary nome. Put $h_j=4^{-j}\binom{2j}j$. For $\sigma=\pm a$, let $w^\sigma$ solve the second equation in \eqref{eq:eval7} with $\rho_j=\sigma h_j^2$.
The Neumann series converges in the weight $f^\beta$ by domination as in Lemma~\ref{lem:point5}. Its solution is bounded for fixed $t>0$ by the equation. Define
\[
 B_\sigma(y)=1+\sum_{j\ge1}h_j w^\sigma_j y^j,\qquad
 F_\ell(v)=\frac{\sinh(\ell v)}{\sinh v},\qquad
 \ell=\frac{\arccos\sigma}{\pi}.
\]
For $\sigma=a$ we have $\ell=b$ and for $\sigma=-a$ we have $\ell=1-b$. Then
\begin{equation}\label{eq:strip8}
 B_\sigma(k^2\operatorname{sn}^2(u,k))=
 \frac{\sigma}{1+\sigma}+
 \frac{\sum_{m\in\mathbb Z}F_\ell((2m+1)L+\mu u)}
 {(1+\sigma)\sum_{m\in\mathbb Z}F_\ell((2m+1)L)}
 \qquad (|\Im u|<K').
\end{equation}

\begin{proof}
For $P_\sigma=1+\sigma\sum_j h_j^2 k^{2j}w^\sigma_j$, summing the rows gives the continuation off $[1,\infty)$
\[
 B_\sigma(y)=\frac{P_\sigma}{\sqrt{1-y}}
 -\sigma\sum_{j\ge1} h_j^2 k^{2j}w^\sigma_j
       j\int_0^1\frac{v^{j-1}}{\sqrt{1-yv}}\dd v.
\]
The integral is bounded at one, and the series converges locally uniformly. At complex infinity the function is $O(|y|^{-1/2})$, also up to the cut, by splitting at $2/|y|$. For $y>1$ the real part of the last integral times $j$ is $y^{-j}/h_j$ by the beta integral. Thus $\Re B_\sigma(y+i0)=-\sigma(B_\sigma(k^2/y)-1)$. Subtracting $\sigma/(1+\sigma)$ makes this equation homogeneous.

For completeness, $k^2\operatorname{sn}^2(u,k)$ is $2K$-periodic and maps the horizontal edges at $\Im u=\pm K'$ to $[1,\infty]$ by $\operatorname{sn}(u+iK',k)=1/(k\operatorname{sn}(u,k))$. The open strip avoids the cut. Indeed this elliptic map has degree two on a period rectangle by its one double pole, and the two preimages of each value greater than one lie on the identified edges. At $u=K+iK'$ the expansion starts with $1+(k')^2(u-K-iK')^2$. Consequently the subtracted function on the strip has only the indicated simple edge poles modulo the real period. At a preimage of infinity it is bounded.

The sum of $F_\ell$ in \eqref{eq:strip8} converges normally away from its poles, has the same periods in the real direction and solves the homogeneous relation, since $\Re F_\ell(v+i\pi)=-\sigma F_\ell(v)$ for real $v\ne0$. To match residues, approach $K+iK'$ from below, writing $u=K+iK'-ih$ with $h\downarrow0$. The leading term of the continued function is $P_\sigma/(k'h)$. In the sum only $m=-1$ is singular and its leading term is $\sin(\pi\ell)/(\mu h)$. Their ratio is real. Subtract the corresponding real multiple of the sum. Evenness and conjugation match the lower pole as well. The bounded difference has Fourier coefficients on the horizontal lines obtained from those at height zero by the factors $e^{\mp n\pi K'/K}$ at the edges. This follows by contour displacement inside the strip and dominated convergence. The average of its upper and lower boundary values equals $-\sigma$ times its value on the real axis. Thus every coefficient is killed by the nonzero multiplier $\cosh(n\pi K'/K)+\sigma$. The difference vanishes. Evaluation at zero supplies the constant in \eqref{eq:strip8}.
\end{proof}

\paragraph{Diagonal and Volume.}
Put
\[
 S_j(d)=\sum_{n\ge0}\left(
 \frac{(2n+d)^j q^{2n+d}}{1-q^{2(2n+d)}}
 -\frac{(2n+2-d)^j q^{2n+2-d}}{1-q^{2(2n+2-d)}}\right).
\]
By geometric expansion the denominator sum in \eqref{eq:strip8} is $2S_0(1-\ell)$. Matching the singular coefficient there gives
\begin{equation}\label{eq:diag8}
 P(t)=\frac{k'\sin(\pi b)}{2\mu(1+a)S_0(1-b)}.
\end{equation}
\paragraph{Differentiating Before Taking the Quotient.}
Put $m_i=\rho_i k^{2i}$ and $T_{ij}=i m_j/(i+j)$ on positive indices. Temporarily write $w^\pm=w^{\pm a}$ and $P^\pm=1\pm\sum m_jw^\pm_j$, so $P^+=P$. The adjoint with respect to $m_i$ has entries $j m_j/(i+j)$. Hence
\[
 (I+T^*)w^+=P{\bf1},\qquad (I+T)w^-={\bf1},\qquad P^-=1/P,
\]
where the last identity follows by pairing the first two. By the same adjoint relation in \eqref{eq:eval7},
$z=Rk w^-_1-g_2k^2 w^-_2$. Indeed $Y_i$ is bounded for fixed $t$ by the nonnegative terms in \eqref{eq:eval7}. Pair its positive-index equation with $w^-$ in the weights $m_i$ to obtain
\[
 \sum_{i\ge1}m_iY_i
 =Rk\sum_{i\ge1}\frac{m_i w_i^-}{1+i}
 -g_2k^2\sum_{i\ge1}\frac{2m_i w_i^-}{2+i}
 = Rk(1-w_1^-)-g_2k^2(1-w_2^-).
\]
Substitute this in the row at zero.

There is a useful way to remove the minus system entirely. Differentiate the equations for $k^i w_i^-$, whose kernel is $i\rho_j k^{i+j}/(i+j)$ with a minus sign. Differentiation of the exponential cancels the denominator. In detail, for $u_i=k^iw_i^-$ the equation is $u_i+\sum_j i\rho_j k^{i+j}u_j/(i+j)=k^i$. Differentiating and dividing by $-ik^i$ gives
\[
 v_i+\sum_{j\ge1}\frac{j m_j}{i+j}v_j
   =1-\sum_{j\ge1}m_j w_j^-=P^-,
 \qquad v_i=-k^{-i}u_i'/i.
\] These operations are justified locally for $t>0$ by exponential summability and the convergent resolvent above. More explicitly $T$ contracts the $f^\beta$-weighted supremum norm by at most $e^{-2t}$, and its derivative is locally bounded in the same norm. The rows for $w^-$ and their derivatives then give bounded sequences at every $t>0$. If $(I+T^*)d=0$ with $d$ bounded, pairing against $(I+T)^{-1}\mathbf e_i$ gives $m_i d_i=0$ for each $i$. Thus $v=P^{-2}w^+$. Differentiating the above formula for $z$ gives
\begin{equation}\label{eq:plus9}
 P^2\zeta'=Rk w_1^+-2g_2k^2 w_2^+,\qquad
 0<\zeta'\le Rk-2g_2k^2\le R^2/(8g_2)\le\pi^2/16<.62 .
\end{equation}
Indeed $w_1^+\le w_2^+\le P$ by the rows. In the last bound use $1-a\le\pi^2 b^2/2$ and $D_b/(2-b)\le3/2$, where
\[
 D_b=b^2-2b+3,\qquad R=\frac{(1-a)D_b}{2b^2(2-b)^2},\qquad
 g_2=\frac{9R}{8D_b}.
\]

Put $d=1-b$ locally and $S_j=S_j(d)$. Expanding \eqref{eq:strip8} at zero, using $\operatorname{sn}^2(u,k)=u^2-(1+k^2)u^4/3+O(u^6)$, gives
\[
 w_1^+=\frac{\mu^2S_2}{(1+a)k^2 S_0},\qquad
 w_2^+=\frac{\mu^4 S_4+4(1+k^2)\mu^2 S_2}{9(1+a)k^4 S_0}.
\]
Write $X=q^2$, $U=X^b$, $Y=X^{5/6}$,
$\eta=\vartheta_4(X)^4$, $C=\vartheta_3(X)^4+\vartheta_2(X)^4$, with theta constants at zero. The theta products and duplication formulas give
\[
 \mu=2/\vartheta_3(q)^2,\quad k=\vartheta_4(q)^2/\vartheta_3(q)^2,\quad
 \eta=\vartheta_3(q)^2\vartheta_4(q)^2,\quad
 2C=\vartheta_3(q)^4+\vartheta_4(q)^4.
\]
Set
\begin{align*}
 \mathcal T&=\frac{t}{8q}=\sum_{n\ge0}\frac{X^n}{(2n+1)(1-X^{2n+1})},
 & Q_*&=\left(\sum_{n\ge0}X^{n(n+1)/2}\right)^2,\\
 \mathcal D&=\frac{S_0}{q^{1-b}(1-U)}
  =\sum_{n\ge0}\frac{X^n(1+X^{2n+1})}{(1-X^{2n+1}/U)(1-X^{2n+1}U)},\\
 H&=2C-D_b\eta+d^2,\qquad
 \Phi_*=\frac{(d^2-H)S_2-S_4}{4b(1+b)^2 q^{1+b}} .
\end{align*}
The series for $\mathcal T$ comes from the logarithm of the product for $k$. The series for $\mathcal D$ pairs the frequencies $2n+1\pm b$. Since $k'/\mu=\vartheta_2(q)^2/2$, \eqref{eq:diag8} and the limit $t^\beta P(t)\to M_1$ give
\[
 M_1=2\sqrt{2}\,8^{-b}\tan(\pi b/2),\qquad
 P(t)=\frac{M_1(8q)^{-\beta}}{1-U}\frac{Q_*}{\mathcal D}.
\]
To see the cancellation in \eqref{eq:plus9}, use $\mu^2/k=4/\eta$ and $(1+k^2)/k=2C/\eta$. The right hand side becomes
\[
 \frac{4R}{(1+a)D_b\eta^2 S_0}
 \left((D_b\eta-2C)S_2-S_4\right).
\]
The bracket is $4b(1+b)^2 q^{1+b}\Phi_*$. Dividing by $P^2$ and using $Z'=2ct(1-(t/8)^{2b})$ gives the two factorizations
\begin{equation}\label{eq:factor9}
 \frac{\zeta'}{Z'}=\frac{1-U}{1-U\mathcal T^{2b}}
       \frac{\mathcal D\Phi_*}{\mathcal T\eta^2 Q_*^2},
 \qquad B_t=\frac{\mathcal T^{\beta-1}\Phi_*}{\eta^2 Q_*}\frac{Z}{y}.
\end{equation}
In particular, the two small denominators in $P$ and $\zeta'$ cancel in $B_t$.

\subsection{Monotone Remainders in the Odd Frequencies}

Throughout $0<t\le1/10$, so $X\le1/6400$ and $-\log X>8.76$. We give details of the bounds since $b$ can be arbitrarily small. The elementary series above imply
\begin{gather}
 1\le\mathcal T\le1+1.34X,\quad
 1\le Q_*\le1+2.01X,\quad 1\le\mathcal D\le1+4.1Y,\notag\\
 1-8X\le\eta\le1-7.9X,\qquad
 0<H\le73X,\qquad X H'\ge .98 H .\label{eq:series9}
\end{gather}
Here $H'$ denotes the $X$ derivative. For the first line bound the sums after the first term by geometric series, using $X/U\le Y$ in the two denominators of $\mathcal D$. For the second line, $\vartheta_4(X)=1-2X+O(X^4)$ with error at most $3X^4$. The series for $\vartheta_4^4$ and $\vartheta_3^4$ have first two terms $1\mp8X$. Their tails in absolute value and after $X\partial_X$ are bounded by $60X^2$. Indeed the positive majorant is $(1+2X+2X^4/(1-X))^4$, also after differentiation. Likewise $\vartheta_2(X)^4=16X(\sum_{j\ge0}X^{j(j+1)})^4$ has error at most $200X^3$ after either operation. Thus $H=(48+8D_b)X$ up to $310X^2$, also after $X\partial_X$, proving the bounds.

\paragraph{Pairing the Losses.}
We claim that
\begin{equation}\label{eq:loss9}
 \Phi_*=\frac1{1-XU}-\mathcal L(X),\qquad
 0\le\mathcal L(X)\le165Y,\qquad \mathcal L'(X)\ge0 .
\end{equation}
For $r_\pm=2n+1\pm b$, the summands at $n=0$ have $d^2-r_-^2=0$ and $r_+^2-d^2=4b$. Remove the latter term, which gives $1/(1-XU)$. What remains, with sign reversed and multiplied by $4b(1+b)^2$, is the sum of expressions
\[
 X^n J\left(\frac{p(r_-)}{U(1-X^{2n+1}/U)}
                 -\frac{p(r_+)}{1-X^{2n+1}U}\right).
\]
Use $J=H$, $p(r)=r^2$ for every $n\ge0$, and in addition $J=1$, $p(r)=r^2(r^2-d^2)$ for $n\ge1$. In both cases $\alpha=p(r_+)/p(r_-)\le e^{4.2b}$. For $r^2$ use $2\log((1+b)/(1-b))\le4b/(1-b^2)$. For the other polynomial integrate $2/r+2r/(r^2-d^2)<2.1$ on $r\ge17/6$.

Expand the two denominators. After removing $p(r_-)$ the term of index $m\ge0$ is
\[
 X^{n+(2n+1)m}J\,U^{-m-1}(1-\alpha U^{2m+1}).
\]
It is positive. The logarithmic derivative of the last two factors involving $U$, with respect to $\log X$, is bounded below by
\[
 -\frac{(2m+1)b}{1-e^{-4.56 b}}>-.32(2m+1).
\]
This uses monotonicity of $b/(1-e^{-4.56b})$. For $n=0$ the total logarithmic derivative is at least $m+.98-.32(2m+1)>0$. For $n\ge1$ it is at least $1+3m-.32(2m+1)>0$. Every term is therefore increasing. These comparisons pass to the sum by positivity. On each compact subinterval of $0<X<1/6400$ and for fixed $b>0$ the geometric expansions and their derivatives converge normally.

For an upper bound replace $p(r_+)$ by $p(r_-)$. The parentheses are then at most $1.003\,p(r_-)(1-U)/U$, by combining the fractions. Moreover
\[
 H\sum_{n\ge0}X^n(2n+1)^2+\sum_{n\ge1}X^n r_-^2(r_-^2-d^2)
 \le148 X .
\]
Indeed the $n=1$ polynomial is at most $72$ since $(3-b)^2(8-4b)\le72$, and the remaining fourth powers are bounded by $\sum_{n\ge2}X^n(2n+1)^4\le626X^2$. Finally
\[
 \frac{X^{1/6}(1-U)}{bU(1+b)^2}
 =\frac{e^{-s/6}}{(1+b)^2}\int_0^s e^{bu}\dd u
 \le \frac6{(1+1/6)^2},\qquad s=-\log X.
\]
The right endpoint in $b$ maximizes the middle expression since the exponentially weighted mean of $u$ is at least $s/2>2$. This proves \eqref{eq:loss9}.

\paragraph{Integration Preserves the Useful Sign.}
We have $1\le(1-U)/(1-U\mathcal T^{2b})\le1+.32 X$, by $\mathcal T^{2b}-1\le 2b(\mathcal T-1)$ and $U/(1-U)\le1/(8.76b)$. In particular the formula for $P$ gives \eqref{eq:bdvol8} for that factor. Equations \eqref{eq:series9}--\eqref{eq:loss9} give
\[
 1-\mathcal L(X)\le\frac{\zeta'}{Z'}\le 1+10Y .
\]
For the lower bound $\mathcal T\eta^2 Q_*^2\le1$ since its logarithm is at most $(1.34-2\cdot7.9+2\cdot2.01)X<0$. For the upper bound use $\eta^{-2}\le1+16.1X$, $(1-XU)^{-1}\le1+1.01X$ and $X\le .233 Y$. The monotonicity just proved gives $\zeta/Z\ge1-\mathcal L(X)$ by integration. This is the reason to keep the sign of the remainder. We also have
\[
 1-\frac{165}{32}\frac6{11}\,t^{5/3}\le \frac{\zeta}{Z}\le1+10Y .
\]
Indeed $Y\le t^{5/3}/32$, and the mean of $s^{5/3}$ on $(0,t)$ under $Z'(s)\dd s$ is at most its mean with weight $s\dd s$, since the remaining factor decreases. This identifies $c$ by the leading term and gives \eqref{eq:bdvol8} for $\zeta$.

For the upper bound in \eqref{eq:bdG8}, use $y\ge\zeta$ and
$\Phi_* Z/\zeta\le 1+1.01X/(1-165Y)$. For the lower bound use $\zeta\le 27Y$, which follows from
\[
 Z=32 X\mathcal T^2\frac{1+b}{(2-b)^2}
 \left(1+\frac{1-(t/8)^{2b}}{b}\right)
 \le32 X\mathcal T^2\frac{1+b}{(2-b)^2}(1-\log X)
\]
and $(1+s)e^{-s/6}\le 2.28$ for $s\ge8.76$. In the second formula in \eqref{eq:factor9} use $\zeta/y\ge1-\zeta$ and $Z/\zeta\ge1-10Y$. Since $\eta\le1$, the total loss is at most $(165+27+10)Y+(1.34+2.01)X<204Y$. Thus $B_t\ge1-204Y$. Also $P\zeta'/(2cM_1t^{1-\beta})=B_t y/Z\le1.01$ by \eqref{eq:factor9}. For clarity, in the upper estimate $Y<.000674$, so
\[
 B_t\le(1+16.1X)\left(1+\frac{1.01X}{1-165Y}\right)
 \le1+18X\le1+.32t^2 .
\]
For the lower estimate $204Y\le(204/32)t^{5/3}$. The formula for $P$ also gives $P(t)(1-At^\delta)/(M_1t^{-\beta})=1+O(t^{5/3})$ uniformly.

\subsection{The Angular Factor as a Positive Integral Operator}

Here the index $d$ again belongs to $[0,1]$. Put
\[
 K_t(z)=t\sum_{j\ge1}j\rho_j e^{-jtz},\quad K_0(z)=c_0/z,\qquad
 H_t(r)=t\sum_{j\ge1}j\rho_j e^{-jt(2+r)}\frac{w_j(t)}{P(t)},\quad r\ge-1 .
\]
These kernels are local to this argument. In particular $R_t'(d)=H_t(-d)$ and $R_t(0)=1$. Subtract the $i$th row of the marked equation from its limit at infinity. It yields
\[
 \frac{w_i(t)}{P(t)}=1-\int_0^\infty e^{-its}H_t(s)\dd s,\qquad
 H_t(r)+\int_0^\infty K_t(2+r+s)H_t(s)\dd s=K_t(2+r).
\]
Here $i$ in the first exponential is a positive integer. Also $\int_0^\infty H_t=1-1/P(t)\le1$.

On $L^2(0,\infty)$ write $\mathcal K_t$ for the operator with kernel $K_t(2+r+s)$. For $t\ge0$ it is positive semidefinite by the Laplace representation. Its norm is at most $\pi c_0\le1$ by the Schur test with weight $r^{-1/2}$, using $K_t\le K_0$. Thus $(I+\mathcal K_t)^{-1}$ has norm at most one. Define $H_0$ by the same equation for $t=0$ and extend it using the equation to $-1\le r<0$. For fixed $b$, $H_t\to H_0$ in $L^2$ and pointwise. Indeed $K_t(z)\to c_0/z$ by $j\rho_j\to c_0$, and dominated convergence gives strong operator convergence by domination with $\mathcal K_0|f|$. Apply the inverse bound to the difference of equations, then use the equation at each $r$. In particular $H_0\ge0$ and $\int_0^\infty H_0\le1$. The limit in Lemma~\ref{lem:point5} gives $R_0'(d)=H_0(-d)$ by integration, since $0\le H_t(r)\le c_0/(2+r)$.

By integrating first in the Laplace variable in $M$, $R_0(d)$ is the expectation of $(1-dU/2)^{-\beta}$ for $U$ of beta law with parameters $1-\beta,\beta$. This follows on putting $U=1/(1+u)$ in the integral for $W$. Thus
\[
 1+d/9\le R_0(d)\le\sum_{j\ge0}h_j^2\,2^{-j}<1.19 .
\]
Indeed the linear coefficient is $\beta(1-\beta)/2\ge1/9$ and each factor $(j+\beta)(j+1-\beta)$ in the coefficient products is at most $(j+1/2)^2$. For the last bound sum through $j=9$ and use the geometric tail. For every $t>0$, $R_t(1)\le1+c_0\log2$ by integrating $H_t$.

\paragraph{A One-Sided Error Estimate.}
Set $\Delta=K_0-K_t$. Then $\Delta$ is nonnegative and decreasing. The coefficient bounds
$1-1/(4j)\le\pi j h_j^2\le1$ follow by the ratio of consecutive central binomial coefficients and the limit at infinity. More explicitly $\pi j h_j^2/(1-1/(4j))$ decreases to one and $\pi jh_j^2$ increases to one. Thus $-K_t'(z)\le c_0 t^2/(4\sinh^2(tz/2))\le c_0/z^2$ and
\[
 \Delta(z)\le c_0 t\,m(tz),\qquad
 m(u)=\min(1/2,1/u)-\tfrac14\log(1-e^{-u}).
\]
Use $1/u-1/(e^u-1)\le1/2$ here. The $L^2$ norm of $m$ is less than $1.39$. The first term has norm one and $\int_0^\infty\log^2(1-e^{-u})\dd u=2\sum_{j\ge1} j^{-3}<2.41$, by the substitution $v=1-e^{-u}$. Subtracting the equations gives, for $J=H_0-H_t$,
\[
 J(r)+\int_0^\infty K_t(2+r+s)J(s)\dd s
  = E(r):=\Delta(2+r)-\int_0^\infty\Delta(2+r+s)H_0(s)\dd s .
\]
Since $0\le E(r)\le\Delta(2+r)$, we have $\|J\|_2\le1.39 c_0\sqrt t$. At $r=-d$, the kernel row has norm at most $c_0$ and $\Delta(2-d)\le .112\sqrt t$. The last estimate uses $1-e^{-t}\ge t/(1+t)$ and the increase of $\sqrt t(1/2+\log(1+1/t)/4)$ up to $1/10$. Consequently
\[
 -.142\sqrt t\le J(-d)\le .254\sqrt t .
\]
This proves the explicit angular estimates in Lemma~\ref{lem:eff8}.

\paragraph{A Little More Than Half a Power.}
For the uniform remainder in Corollary~\ref{cor:sharp8} we need a gain beyond $1/2$ in the exponent. Conjugate the integral equation by the weight $r^{-\epsilon}$, $0<\epsilon<1/4$. The difference between the conjugated operator and $\mathcal K_t$ has norm bounded by
\[
 \frac1\pi\int_0^\infty\frac{|v^\epsilon-1|\,v^{-1/2}}{1+v}\dd v .
\]
This follows by the same Schur test, changing $v$ to $1/v$ for columns. Choose $\epsilon>0$ so small that this bound is below $1/2$ by dominated convergence. Since $J$ is bounded near zero, $r^{-\epsilon}J$ lies in $L^2$. The conjugated equation gives
\[
 \|r^{-\epsilon}J\|_2\le2\|r^{-\epsilon}E\|_2
 \le 2c_0 t^{1/2+\epsilon}\|u^{-\epsilon}m(u)\|_2 .
\]
Evaluating at $-d$ uses $\|s^\epsilon K_t(2-d+s)\|_2=O(1)$ and $E(-d)=O(t(1+|\log t|))$. This proves $J(-d)=O(t^{1/2+\epsilon})$ uniformly and completes the proof of Lemma~\ref{lem:eff8}.

\paragraph{Lean Formalization.}
In the accompanying Lean~4 library, \texttt{AnalyticProfile.down} formalizes the level-crossing argument of Lemma~\ref{lem:single8}. Under the weighted sum and derivative hypotheses used in Proposition~\ref{prop:down7}, \texttt{AnalyticProfile.unique} proves that an existing zero is unique and simple. The estimates for the map model, including those in Appendix~\ref{sec:cert8}, remain outside the formalization. The source and verification record are available at
\begin{center}
\small\url{https://github.com/DWuuuuuu/lqg-entropy-lean/tree/stage-9}
\end{center}

\paragraph{Use of Generative AI.}
OpenAI Codex assisted with developing and checking proofs, including the analytic comparison in Section~\ref{sec:single8} and Appendix~\ref{sec:cert8}, preparing numerical diagnostics, searching the literature and writing the manuscript.

\phantomsection

\end{document}